\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{longtable,array}
\usepackage{enumitem}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,hypertexnames=false,hyperfootnotes=false,pdftitle={Optimal Taxation with Multidimensional Private Information: Joint Taxation, the Onset of Pooling, and Equilibrium Prices},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  % program paths

\makeatletter   % title footnote marks: *, dagger, double dagger
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\lth}{\underline{\theta}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\cK}{\mathcal K}
\newcommand{\norm}[1]{\left\|#1\right\|}
\allowdisplaybreaks[2]
\title{\vspace{-3em}Optimal Taxation with Multidimensional Private Information\\[0.6ex] \large Joint Taxation, the Onset of Pooling, and Equilibrium Prices}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.0, 23 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check\\ \mbox{\small\url{https://github.com/tatashbar/optimal-taxation-multidimensional-private-information}.}}}

\begin{document}
\maketitle

\begin{abstract}
\noindent We study how a government should tax several sources of income of the same person when productivity in each source is private information and the tax may depend on all earnings. In a benchmark economy with independent, uniformly distributed productivities, quadratic effort cost and exponential welfare, we determine the optimal tax on two sources and prove its optimality against every tax. Its value is certified with an error below $10^{-12}$, and no two types choose the same earnings. At an optimum that separates types near the least productive one, that type's welfare weight is below $d+1$ times the average, where $d$ is the number of sources. With two sources and unrestricted transfers there is one threshold in inequality aversion, between $1.324$ and $1.326$: all types separate up to it, and a positive share pools above it. In the benchmark all types separate with up to three sources, and a positive share pools with four or more. Separate taxes are never optimal there. With two sources they lose between $0.000553$ and $0.000574$ units of consumption per person. With many sources a tax on total earnings attains the first two terms of the loss from private information, and the further gain from joint taxation is of exact order $\sqrt d/\log d$. When prices are endogenous, a price-indexed tax implements the optimum as the only equilibrium, while a nominal schedule can have a second one. Some proofs are computer-assisted and use exact or interval arithmetic. The paper has not yet been peer reviewed.
\end{abstract}

\section{Introduction}\label{sec:intro}

People earn from several sources: a main job and a second one, labor and a business, the two members of a couple. The government sees the earnings from each source and does not see how productive a person is in each. Should the tax on one source depend on the others? When should different people be led to the same choices? How much is lost if each source, or only the total, is taxed on its own?

With one source these questions belong to a well understood theory that begins with \citet{mirrlees1971}. With several sources, private information is a vector, and local incentive constraints no longer line up in one direction. The first-order conditions have been known since \citet{mirrlees1976}. But a solution of these conditions may fail to be implementable, and then it is not the optimum. For this reason much of what is known holds under the assumption that the first-order approach is valid, or for small inequality aversion. We work with one explicit economy and prove what the optimum is, without that assumption.

\subsection{Results}
In the benchmark economy productivities $\theta_1,\dots,\theta_d$ are independent and uniform on $[1,2]$, effort cost is quadratic, utility is linear in consumption, welfare is $\E[-e^{-\gamma U}]$ with $\gamma=1$, and the government must raise $\frac12$ per person. Consumption cannot be negative, and people may stay out. The tax may be any function of the vector of earnings.

\emph{Two sources.} The optimal tax is given by an explicit minimum formula in a smooth function $v$ that solves a nonlinear elliptic equation (Theorem~\ref{thm:two}). It is optimal against every tax. No two types choose the same earnings, and the chosen vectors fill the square $[1,4]^2$. The optimal value is known with an error below $10^{-12}$. An explicit polynomial gives a tax that is optimal up to $7\cdot10^{-13}$. The marginal rate on each source is zero at the ends, at most $18.5\%$ in between, and it falls when earnings from the other source rise.

\emph{Redistribution and pooling.} Suppose that at an optimum all types near the least productive one are separated, with a smooth and strictly convex utility there. Then the welfare weight of the least productive type is less than $d+1$ times the average (Proposition~\ref{prop:corner}). For two sources this bound decides everything in the economy where transfers may have any sign and nobody can stay out: there is a unique $\widehat\gamma_2$, between $1.324$ and $1.326$, such that all types separate for $\gamma\le\widehat\gamma_2$ and a positive share pools for $\gamma>\widehat\gamma_2$ (Theorem~\ref{thm:threshold}).

\emph{The number of sources.} In the benchmark all types separate when $d$ is one, two or three, and a positive share of the population pools for every $d\ge4$ (Theorem~\ref{thm:dim}). The step from a failure of the first-order system to a positive share of pooled people is a result of its own (Theorem~\ref{thm:mass}): if almost nobody pools, then nobody does, and the first-order system holds.

\emph{Simpler taxes.} The best separate tax is strictly worse than the optimal joint tax for every $d\ge2$. For $d=2$ the difference is between $0.000553$ and $0.000574$ in consumption per person, about $0.03\%$ of the certainty equivalent (Theorem~\ref{thm:separate}). A tax on total earnings is strictly worse as well (Proposition~\ref{prop:total}).

\emph{Many sources.} As $d$ grows, the loss from private information is $\sigma\sqrt{d\log d}$ plus a second term that we determine, with $\sigma^2=17/90$. The best tax on the total attains both terms. What joint taxation adds beyond it is of exact order $\sqrt d/\log d$ (Theorem~\ref{thm:many}).

\emph{Prices.} When wages depend on labor supply through a concave technology, the optimal allocation solves the same problem at its own prices, and a tax that is indexed to prices has the optimum as its only equilibrium. A nominal schedule that implements the optimum can have a second equilibrium in which everybody pools and the revenue requirement fails (Section~\ref{sec:prices} and \hyperref[annex:prices]{Annex~2}).

\subsection{What is known and what this text adds}
\citet{klevenkreinersaez2007} study the same kind of model with two continuous earnings. They prove that the marginal rate on one source falls with the other when types are independent and marginal welfare is convex, and that nobody pools when inequality aversion is small enough and the type set has a smooth boundary. \citet{golosovkrasikov2025} solve a case in which the optimal joint tax splits into separate ones and characterize there when the first-order approach is valid. \citet{dodds2023} shows that pooling must occur when almost all welfare weight is at the lowest type.
\citet{spiritus2025} give first-order conditions for several incomes and types and show that they are sufficient under concavity. The sign of jointness, the sufficiency of the first-order system, and the message that optimal taxation, unlike monopoly pricing, need not pool are therefore not new.

We searched the literature on 22 and 23 December 2026. In that search we did not find the following in earlier work: a certified optimum in a case where the optimal tax does not split into separate taxes, with a proof that nobody pools at a stated inequality aversion; the bound $d+1$ in general form and the single threshold for two sources; the change from separation to pooling between three and four sources; a proven size of the loss from separate taxes; and, for many sources, the second term for taxes and the order of the gain from joint taxation. Section~\ref{sec:lit} gives details and names the closest earlier results.

\subsection{Scope}
Most numbers belong to the benchmark: uniform and independent productivities on $[1,2]$, quadratic cost, exponential welfare. In particular, four sources and the value $1.325$ are not general constants. Each statement names its economy. Some proofs are computer-assisted. In a theorem or proposition we use only programs that work with exact integers, exact rational numbers or interval arithmetic with rigorous error bounds. Floating-point numbers appear as numerical values and are called so.

\subsection{How to read this text}
Section~\ref{sec:model} sets up the model, reduces incentive compatibility to convexity and states the dual problem. Sections~\ref{sec:two} to~\ref{sec:many} contain the results in the order above, and each can be read after Section~\ref{sec:model}. Section~\ref{sec:prices} summarizes the results on prices. Sections~\ref{sec:open} and~\ref{sec:lit} discuss open questions and related work, and Section~\ref{sec:how} says how the work was carried out and what has been checked. Proofs that are not in the main text are in Appendices~\ref{app:model} to~\ref{app:G}, one appendix for each section from \ref{sec:model} on, with two appendices each for Sections~\ref{sec:two} and~\ref{sec:dim} and one for Sections~\ref{sec:separate} and~\ref{sec:many} together. Two annexes can be read on their own. \hyperref[annex:geometry]{Annex~1} describes the geometry of pools and the computation of taxes, and \hyperref[annex:prices]{Annex~2} treats endogenous prices. Appendix~\ref{app:programs} lists the programs. A reader who wants the economics and not the proofs can read Sections~\ref{sec:model} to~\ref{sec:prices}; each main theorem is followed by a paragraph that says what it means for tax design and what it does not say.
Theorems, propositions, lemmas and corollaries are numbered separately.

\section{The model and its dual}\label{sec:model}

\subsection{The economy}\label{sec:economy}
A population of mass one has productivities $\theta=(\theta_1,\dots,\theta_d)$ in $d$ activities, with $\theta_i>0$. A person who works
$l_i\ge0$ in activity $i$ earns $y_i=\theta_il_i$ there. Consumption is $c$ and utility is
\[
 c-\tfrac12\sum_{i=1}^d l_i^2=c-\sum_{i=1}^d\frac{y_i^2}{2\theta_i^2}.
\]
The government observes the vector of earnings $y=(y_1,\dots,y_d)\in\R^d_+$ and nothing else. It chooses a tax $T:\R^d_+\to\R$ on the whole vector,
so that $c=\sum_iy_i-T(y)$. Social welfare is $\E[-e^{-\gamma U}]$, where $U$ is a person's utility and $\gamma>0$ measures inequality aversion. The tax must raise
at least $G$ per person. A tax is \emph{separate} if $T(y)=\sum_iT_i(y_i)$, and it is a \emph{tax on the total} if it depends only on $\sum_iy_i$.

Most explicit results concern independent productivities that are uniform on $[1,2]$. Write $\Theta=[1,2]^d$ and let $\E$ be the expectation under the uniform law.
Two versions of this economy occur.

\begin{definition}[The two economies]\label{def:econ}
\emph{(a) The benchmark economy.} The law is uniform on $\Theta=[1,2]^d$, $\gamma=1$ and $G=\frac12$. Consumption must be nonnegative at every earnings vector, $T(y)\le\sum_iy_i$ for
all $y\in\R^d_+$, and people may stay out, with utility zero and no tax payment.
\emph{(b) The economy with signed transfers.} The law is uniform on $\Theta=[1,2]^d$, and $\gamma>0$ and $G\in\R$ are arbitrary. Net consumption may have any sign
and nobody can stay out.
\end{definition}

Every result says which economy it concerns. In the benchmark economy zero earnings always give utility at least zero, so the option to stay out never
beats every choice under the tax, and every feasible tax gives utility at least zero to all types. An admissible tax is one under which every type has a best choice, the choices can be selected measurably, and
the expected revenue under the selected choices is at least $G$. No upper limit on earnings and no regularity of $T$ is imposed.

\paragraph{Units.} We report values as certainty equivalents, in units of consumption per person, net of the revenue $G$. For a distribution of utilities $U$ this is
$C(U)=-\gamma^{-1}\log\E e^{-\gamma U}$, so that welfare is $-e^{-\gamma C(U)}$. In the benchmark economy with $d$ sources the optimal value is $C_d$. For $d=2$ we write $K=C_2$ and
$W^*=-e^{-K}$ for the optimal welfare.

\subsection{Incentives as convexity}\label{sec:convex}
Put $x_i=-1/\theta_i^2$ and $q_i=y_i^2/2$. A person's utility from $(c,y)$ is then $c+x\cdot q$, which is linear in $x$. Let $X=\prod_i[a_i,b_i]\subset(-\infty,0)^d$ be the box of
transformed types. For a convex function $V$ on $X$ let $\partial V(x)$ be the set of slopes of affine functions that lie below $V$ on the closed box and touch it at $x$. The next fact is standard
\citep{mirrlees1971,rochet1987}.

\begin{proposition}[Incentives]\label{prop:ic}
An assignment $(c(x),y(x))$ with finite choices can be implemented by a tax on earnings if and only if there is a finite convex function $V$ on $X$, nondecreasing in each coordinate, with
\begin{equation}\label{eq:ic}
 q(x)\in\partial V(x)\cap\R^d_+,\qquad c(x)=V(x)-x\cdot q(x),\qquad y_i(x)=\sqrt{2q_i(x)} .
\end{equation}
Then $V(x)$ is the utility of type $x$, $V$ is continuous on $X$, and $q=\nabla V$ almost everywhere. The tax payment of type $x$ is
\begin{equation}\label{eq:receipt}
 \sum_iy_i(x)-c(x)=\sum_i\bigl(\sqrt{2q_i(x)}+x_iq_i(x)\bigr)-V(x).
\end{equation}
\end{proposition}

The government therefore chooses one convex function. In terms of $\theta$ write $v(\theta)=V(x(\theta))$ and $p_i=\partial v/\partial\theta_i$. Then $q_i=\theta_i^3p_i/2$, and the surplus
from the choice of a type, output less effort cost, is
\begin{equation}\label{eq:S}
 S(\theta,p)=\sum_i\Bigl(\theta_i^{3/2}\sqrt{p_i}-\tfrac12\theta_ip_i\Bigr),\qquad y_i=\theta_i^{3/2}\sqrt{p_i}.
\end{equation}
Without distortion $y_i=\theta_i^2$ and $p_i=\theta_i$. We use $v(\theta)$ and $V(x)$ for the same object, and say in each proof which coordinates are used.
Convexity in $x$ is the condition that the \emph{curvature matrix}
\begin{equation}\label{eq:curv}
 M(v)(\theta)=D^2_\theta v(\theta)+\diag\Bigl(\frac{3p_i(\theta)}{\theta_i}\Bigr)
\end{equation}
is positive semidefinite wherever $v$ is twice differentiable, because $\partial^2V/\partial x_i\partial x_j=\frac14\theta_i^3\theta_j^3M(v)_{ij}$.

\paragraph{Terms.} Two types \emph{pool} if they have the same uniquely optimal earnings vector. A type is \emph{separated} if no other type shares its choice. An \emph{atom} is an earnings vector chosen by a
set of types of positive probability. A positive share of the population can pool although there is no atom: each bundle is then shared, but by a set of types of probability zero.
We say that an optimum \emph{separates} if no two types share a choice, and that \emph{a positive share pools} if the set of types that have a partner has positive probability.

\subsection{Existence and uniqueness}\label{sec:exist}
With signed transfers the level of $V$ can be adjusted freely. Raising all utilities by a constant costs the same constant in revenue. The value net of $G$ is therefore the maximum of
\begin{equation}\label{eq:J}
 J(V)=C(V)-\E V+\E\sum_i\bigl(\sqrt{2\,\partial_iV}+x_i\,\partial_iV\bigr),\qquad C(V)=-\frac1\gamma\log\E e^{-\gamma V},
\end{equation}
minus $G$, over convex nondecreasing $V$, and $J$ does not change when a constant is added to $V$.

\begin{proposition}[Optimum with signed transfers]\label{prop:exist}
Let $x$ have a density on the box $X$ between two positive constants; the coordinates may be dependent. For all $d\ge1$, $\gamma>0$ and $G\in\R$ the functional $J$ has a maximizer among
convex nondecreasing functions, unique up to a constant, and it is Lipschitz with an explicit bound that depends only on the primitives. The optimal assignment is unique almost everywhere. With the
constant $k$ that meets the revenue requirement, one optimal tax is
\begin{equation}\label{eq:tax}
 T^*(y)=\sum_iy_i-k-\min_{x\in X}\bigl\{V^*(x)-x\cdot q(y)\bigr\},\qquad q_i(y)=\tfrac12y_i^2 .
\end{equation}
Lotteries over earnings and transfers that are drawn after the choice of a contract, with welfare evaluated at expected utility, do not raise the optimal value.
\end{proposition}

The difficulty is that marginal utilities and earnings are not bounded in advance. The proof in Appendix~\ref{app:model} deletes the contracts that cost the treasury most and shows that a bounded menu does at least as well.
The next result treats the constraint that utility be nonnegative. It allows the resources $H(L)$ produced by the aggregate earnings vector $L=\E y$ to be a concave function, which is needed when
wages depend on labor supply. In the benchmark economy $H(L)=\sum_iL_i$.

\begin{proposition}[Optimum with voluntary participation]\label{prop:exit}
Let the law of $x$ be as in Proposition~\ref{prop:exist}. Let $H$ be concave, with increments per unit of each input between two positive constants $m\le m'$. For every feasible $G$ there is a unique solution of
\[
 \max_V\ C(V)\quad\text{subject to}\quad V\ge0\text{ convex and nondecreasing},\qquad \E c+G\le H(\E y),
\]
where $(c,y)$ is given by \eqref{eq:ic}. It is Lipschitz with an explicit bound. There are $\alpha\in[0,1]$ and a price vector $s\in[m,m']^d$ such that the solution maximizes
$\alpha C(V)-\E[c-s\cdot y]$ over all convex nondecreasing $V\ge0$.
\end{proposition}

\subsection{The dual problem}\label{sec:dual}
Let $\cK$ be the cone of convex nondecreasing Lipschitz functions on $X$. A dual pair $(w,h)$ consists of a probability density $w$ with respect to the law of $x$, with finite entropy, and an
integrable vector $h$ with $h_i>x_i$ almost everywhere, such that
\begin{equation}\label{eq:polar}
 \mathcal L_{w,h}(f):=\E\bigl[(w-1)f+h\cdot\nabla f\bigr]\le0\qquad(f\in\cK).
\end{equation}
The first component is the social value of a unit of utility for each type, in units of public funds. The second prices an increase of the slope of utility.

\begin{proposition}[Duality and error bound]\label{prop:dual}
Under the hypotheses of Proposition~\ref{prop:exist} the following minimum is attained, uniquely up to null sets:
\begin{equation}\label{eq:dual}
 \max J=\min_{w,h}\Bigl\{\frac{\E[w\log w]}{\gamma}+\E\sum_i\frac1{2(h_i-x_i)}\Bigr\}.
\end{equation}
For $V\in\cK$ put $w_V=e^{-\gamma V}/\E e^{-\gamma V}$, and let $D(w,h)$ be the value in braces. Then
\begin{equation}\label{eq:gap}
 D(w,h)-J(V)=\frac1\gamma\E\Bigl[w\log\frac w{w_V}\Bigr]-\mathcal L_{w,h}(V)+\E\sum_i\frac{h_i-x_i}2\Bigl(y_i-\frac1{h_i-x_i}\Bigr)^2,
\end{equation}
where $y$ belongs to $V$, and all three terms are nonnegative. For every $V\in\cK$ the loss $\max J-J(V)$ is at least $\E\sum_i(y_i-y_i^*)^2/(2y_i^*)$, where $y^*$ are the optimal earnings, which are positive almost everywhere.
\end{proposition}

\subsection{Marginal rates and the first-order equation}\label{sec:foc}
From here on the law is uniform on $\Theta=[1,2]^d$, unless something else is said. The marginal tax rate on source $i$ that type $\theta$ faces is $T_i=1-y_i/\theta_i^2$. Define the flux
\begin{equation}\label{eq:B}
 B_i=\frac{\partial S}{\partial p_i}=\frac12\Bigl(\frac{\theta_i^{3/2}}{\sqrt{p_i}}-\theta_i\Bigr),\qquad\text{so that}\qquad T_i=\frac{2B_i}{\theta_i+2B_i} .
\end{equation}
With $w_v=e^{-\gamma v}/\E e^{-\gamma v}$, the first-order system is
\begin{equation}\label{eq:pde}
 \sum_i\frac{\partial B_i}{\partial\theta_i}=w_v-1\quad\text{in }\Theta,\qquad p_i=\theta_i\ \text{ where }\theta_i\in\{1,2\}\quad(i=1,\dots,d).
\end{equation}
The boundary condition says that $B_i$, and hence the marginal rate on source $i$, vanishes for the least and the most productive in source $i$.

\begin{proposition}[Sufficiency of the first-order system]\label{prop:foc}
Consider the economy with signed transfers. Let $v\in C^2(\Theta)$ have positive partial derivatives and satisfy \eqref{eq:pde}.
\begin{enumerate}[label=(\roman*),nosep]
\item $v$ maximizes $C(v)-\E v+\E S(\theta,\nabla v)$ over all Lipschitz functions with nonnegative partial derivatives. We call this larger problem the \emph{relaxed problem}.
\item If the curvature matrix $M(v)$ is positive semidefinite on $\Theta$, then $v$ plus a constant is the optimum of Proposition~\ref{prop:exist}. If $M(v)$ is positive definite on $\Theta$, then the optimum separates.
\item If, in the situation of (ii), $\gamma=1$, $G=\frac12$ and the utility at the lowest type is nonnegative, then the same function is the optimum of the benchmark economy.
\end{enumerate}
\end{proposition}

The system \eqref{eq:pde} is the multidimensional form of the first-order conditions in \citet{mirrlees1976} and \citet{klevenkreinersaez2007}; \citet{spiritus2025} state a sufficiency result of the same type.
A solution of \eqref{eq:pde} is not always implementable. Whether $M(v)$ stays positive semidefinite is the question of Sections~\ref{sec:two} to~\ref{sec:dim}.

\section{Two sources: the optimal tax}\label{sec:two}

\subsection{The theorem}
With two sources we can determine the optimal tax completely, except that the solution of the first-order system is not known in closed form. Existence of a solution, the positive definite curvature matrix and the
numerical value are proved with exact integer arithmetic.

\begin{theorem}[The optimal joint tax on two sources]\label{thm:two}
Consider the benchmark economy with $d=2$: independent uniform productivities on $[1,2]$, quadratic effort cost, $\gamma=1$, revenue $\frac12$, nonnegative consumption at every earnings vector, and
the option to stay out.
\begin{enumerate}[label=(\alph*),nosep]
\item The first-order system
\begin{equation}\label{eq:pde2}
 \sum_{i=1}^2\frac{\partial}{\partial\theta_i}\Bigl(\frac{\theta_i^{3/2}}{2\sqrt{p_i}}-\frac{\theta_i}2\Bigr)=e^{-v}-1,\qquad p_i=\frac{\partial v}{\partial\theta_i},\qquad p_i=\theta_i\ \text{ where }\theta_i\in\{1,2\},
\end{equation}
has exactly one solution $v\in C^2(\Theta)$ with positive partial derivatives. It satisfies $M(v)\succeq0.17\,I$ on $\Theta$.
\item The optimal utility of every type is $U^*=v+K$ with $K=\E[S(\theta,\nabla v)-v]-\frac12$. It is the same under every optimal tax. Optimal earnings $y_i^*=\theta_i^{3/2}\sqrt{p_i}$ and consumption are the same for almost every type.
\item The map $\theta\mapsto y^*(\theta)$ is a continuous bijection from $[1,2]^2$ onto $[1,4]^2$. Under every optimal tax, no two types choose the same earnings vector.
\item The tax that leaves the consumption
\begin{equation}\label{eq:rule2}
 c(y)=K+\min_{\theta\in\Theta}\Bigl\{v(\theta)+\sum_{i=1}^2\frac{y_i^2}{2\theta_i^2}\Bigr\}\ \ (y\in[1,4]^2),\qquad c(y)=0\ \ \text{otherwise}
\end{equation}
is optimal. Under it every type has exactly one best choice, and every type strictly prefers that choice to staying out. Every optimal tax agrees with it on $[1,4]^2$ up to earnings vectors that only a set of types of probability zero chooses.
\item The value satisfies
\[
 \begin{gathered}
 1.6976733424508\le K\le1.6976733424514,\\ -0.1831090609004\le W^*\le-0.1831090609002 .
 \end{gathered}
\]
\end{enumerate}
The comparison is with every admissible tax: it may be discontinuous, negative or unbounded, and no first-order approach and no limit on earnings is assumed. Parts (a) and (e), and the bounds on $v$ used in (c) and (d), are computer-assisted, with exact integer arithmetic.
\end{theorem}

What does this say about tax design? With two sources, this distribution and this degree of inequality aversion, the best tax tells all people apart: whoever is slightly more productive in one activity earns slightly more there, and nobody is led to a common bundle. The best schedule can be written as one smooth function of the two earnings and needs no kinks or excluded combinations. The theorem does not say that this holds elsewhere. It concerns one distribution, one cost function and utility without income effects, and the numbers are not estimates for an actual economy. Section~\ref{sec:aversion} shows that people pool when the preference for redistribution is stronger, and Section~\ref{sec:dim} that they pool when there are more sources.

The proof is in Appendix~\ref{app:two}. It has three steps. First, a solution of \eqref{eq:pde2} gives an upper bound against every tax by concavity (Proposition~\ref{prop:foc}). Second, a polynomial with 378 integer coefficients
satisfies the equation up to an error whose maximum is below $10^{-5}$ and whose mean square is below $(3\cdot10^{-7})^2$, and a continuation argument turns this into an exact solution whose first and second derivatives stay within
stated distances of those of the polynomial. Third, these distances are small enough to keep the curvature matrix positive definite everywhere, including at the corners. The third step cannot be skipped: convexity can fail for larger inequality aversion
(Section~\ref{sec:aversion}) and for more sources (Section~\ref{sec:dim}), so it has to be checked.

Knowledge of $v$ to finite precision gives a tax that can be written down and that is optimal up to a certified amount.

\begin{proposition}[An explicit tax]\label{prop:explicit}
In the benchmark economy with $d=2$, replace $v$ in \eqref{eq:rule2} by the polynomial $z$ of Appendix~\ref{app:poly} and $K$ by $1.697673342456$. The resulting tax is admissible, every type has a unique best choice, no two types choose the same earnings vector, and
its certainty equivalent is within $7\cdot10^{-13}$ of the optimum. Its bills differ from those of \eqref{eq:rule2} on $[1,4]^2$ by at most $0.0000600001$. The proof is computer-assisted, with exact integer arithmetic.
\end{proposition}

\subsection{The shape of the optimum}
\begin{proposition}[Marginal rates]\label{prop:rates}
In the benchmark economy with $d=2$ the marginal rate on source $i$ satisfies $0<T_i<1$ for $1<\theta_i<2$ and $T_i=0$ for $\theta_i\in\{1,2\}$. In the interior of $[1,4]^2$ the cross derivative of the optimal tax is negative, $\partial^2T^*/\partial y_1\partial y_2<0$.
\end{proposition}

So the marginal rate on each source falls when earnings from the other source rise. This negative jointness is the result of \citet[Theorem~1]{klevenkreinersaez2007}, who proved it for a solution of the first-order system that is implementable. Theorem~\ref{thm:two}
shows that the hypothesis holds here. We keep a short proof in Appendix~\ref{app:rates}, because \hyperref[annex:prices]{Annex~2} uses it.

\begin{proposition}[Certified numbers]\label{prop:numbers}
In the benchmark economy with $d=2$:
\begin{enumerate}[label=(\alph*),nosep]
\item $U^*(1,1)\in[0.789426,0.789428]$ and $U^*(2,2)\in[3.202790,3.202792]$.
\item The tax payments of the corner types are $T^*(1,1)\in[0.210572,0.210574]$, $T^*(1,2)=T^*(2,1)\in[0.555476,0.555478]$ and $T^*(2,2)\in[0.797208,0.797210]$. Every type pays between $0.21057$ and $0.79721$.
\item The largest marginal rate lies between $18.23\%$ and $18.47\%$.
\item The welfare weight $e^{-U^*}/\E e^{-U^*}$ of the lowest type lies in $[2.47996,2.47998]$.
\end{enumerate}
The proof is computer-assisted, in ball arithmetic with $192$ bits.
\end{proposition}

The number in (d) will matter below: the weight of the lowest type is less than $3=d+1$. The proof in Appendix~\ref{app:enclosure} encloses the first and second derivatives of $U^*$ around another polynomial, of degree $32$. It is independent of the proof of Theorem~\ref{thm:two}, and it gives a second proof
that the optimum is $C^2$, separates all types and leaves nobody out.

\subsection{The revenue requirement}
\begin{proposition}[Other revenue targets]\label{prop:revenue}
In the benchmark economy with $d=2$ let the revenue requirement be $G$ instead of $\frac12$, and put $\bar G=\frac12+U^*(1,1)$. Then $1.2894267\le\bar G\le1.2894280$, and in particular the following holds for every $G\le1.2894$: the optimal utility is $U^*-(G-\frac12)$,
earnings and marginal rates do not depend on $G$, and all tax payments shift by $G-\frac12$. For every feasible $G>\bar G$ the participation constraint binds and the optimum is not of this form. The bounds on $\bar G$ are computer-assisted.
\end{proposition}
\begin{proof}
The weight $w_v$ and the system \eqref{eq:pde} do not change when a constant is added to $v$. For $G\le\bar G$ the function $U^*-(G-\frac12)$ is nonnegative, convex in $x$ and raises $G$, and it is optimal by the argument for Proposition~\ref{prop:foc}(iii), with $G$ in place of $\frac12$. Without the participation constraint the
unique optimum for the requirement $G$ is $U^*-(G-\frac12)$, which is negative at $(1,1)$ when $G>\bar G$. Suppose participation were slack at the constrained optimum $\tilde U$. For every convex nondecreasing $V$ that meets the requirement, $\tilde U+s(V-\tilde U)$ would then be feasible for small $s>0$, and by concavity $\tilde U$ would be optimal without the constraint as well, a contradiction.
The bounds on $\bar G$ come from the enclosure of $U^*(1,1)$ in Appendix~\ref{app:enclosure}.
\end{proof}

\section{Redistribution and the onset of pooling}\label{sec:aversion}

How strong must the preference for redistribution be before the optimal tax gives some types the same bundle? The answer is governed by one number, the social weight of the least productive type relative to the average.

\subsection{A bound at the lowest type}\label{sec:corner}
The bound holds in a more general economy. Let effort cost in activity $i$ be $l_i^{1+1/\varepsilon_i}/(1+1/\varepsilon_i)$ with elasticity $\varepsilon_i>0$, and let the convex coordinates be $x_i=-\theta_i^{-(1+1/\varepsilon_i)}$. Productivities have a positive $C^1$ density $f$ on a product of
intervals $\Theta=\prod_i[\underline\theta_i,\overline\theta_i]$ with $\underline\theta_i>0$; they may be dependent. Welfare is $\E\Phi(U)$ with $\Phi$ smooth, increasing and concave, and people may stay out with utility zero. By the first-order system we mean the interior equation and the boundary conditions that appear in the proof in Appendix~\ref{app:corner}; for
$\varepsilon_i=1$, uniform productivities and exponential welfare it is \eqref{eq:pde}.

\begin{proposition}[Corner bound]\label{prop:corner}
Let $G$ be below the largest feasible revenue, and let $V$ be an optimum with $V>0$ on $\Theta$. Suppose that near the lowest type $\underline\theta$, up to the faces, $V$ is $C^2$ in $x$ with positive slopes and positive definite Hessian. Then
\[
 \omega:=\frac{\Phi'(V(\underline\theta))}{\E\,\Phi'(V)}<d+1 .
\]
If a $C^2$ solution of the first-order system with positive slopes is convex in $x$, its weight satisfies $\omega\le d+1$. So a solution of the first-order system with $\omega>d+1$ is not incentive compatible.
\end{proposition}

The argument is short. At the lowest type all marginal rates are zero, the derivatives of the rates along their own sources must add up to a multiple of $\omega-1$, and incentive compatibility bounds each of the $d$ terms by one. For one source the bound is $2$ and can be read off the monotonicity conditions of \citet[eq.~38]{simulatrannoy2023} and
\citet[eq.~32 in the authors' version of 2025]{golosovkrasikov2025}; for two sources with independent types and separable weights the bound $3$ can be read off eq.~(31) of the same version. We have not found the general statement, for weights and densities that need not separate, in earlier work. The proposition does not say that some types pool as soon as $\omega$ would exceed $d+1$; for the uniform economy
that conclusion follows from Theorem~\ref{thm:mass}. It also does not say that more redistribution means more pooling when $d=1$. The hypotheses matter: the weight must be continuous at the lowest type, and the statement is false for a weight with an atom there.

\subsection{The relaxed solution as inequality aversion varies}
We now return to the economy with signed transfers and uniform productivities (Definition~\ref{def:econ}(b)). In this section $\gamma>0$ varies, $G$ is arbitrary and plays no role, and nobody can stay out.

\begin{proposition}[The relaxed solution and the curvature test]\label{prop:relaxed}
For every $d\ge2$ and $\gamma>0$ the first-order system \eqref{eq:pde} has a classical solution $v$ with positive partial derivatives, unique up to a constant. It is $C^{2,\alpha}$ on the closed box for every $\alpha<1$, it is real analytic in the interior, and it depends continuously on $\gamma$. Let $b_d(\gamma)$ be the smallest eigenvalue of the curvature matrix $M(v)$ over all types.
If $b_d(\gamma)\ge0$, then $v$ is the optimum up to a constant, it is strictly convex in $x$, and all types separate. If $b_d(\gamma)<0$, then a positive share of types pools.
\end{proposition}

Write $\omega_d(\gamma)=w_v(1,\dots,1)$ for the welfare weight of the lowest type in the relaxed solution. The relaxed solution itself changes with $\gamma$, but its weight at the lowest type moves in one direction only.

\begin{proposition}[The weight of the lowest type]\label{prop:weight}
For every $d\ge2$ the function $\omega_d$ increases strictly from $1$ to infinity. There is a unique $\widehat\gamma_d$ with $\omega_d(\widehat\gamma_d)=d+1$, and for every $\gamma>\widehat\gamma_d$ a positive share of types pools. For $d\ge3$ pooling may begin at a smaller value of $\gamma$.
\end{proposition}

\subsection{Two sources: one threshold}
For two sources the corner decides everything.

\begin{theorem}[A single threshold in inequality aversion]\label{thm:threshold}
Consider the economy with signed transfers and $d=2$: independent uniform productivities on $[1,2]$, quadratic effort cost, any $\gamma>0$ and any $G$. Let $\widehat\gamma_2$ be the unique value of $\gamma$ at which the lowest type of the relaxed solution has weight $3$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $0<\gamma\le\widehat\gamma_2$, all types separate. If $\gamma>\widehat\gamma_2$, a positive share of types pools.
\item For $\gamma<\widehat\gamma_2$ the curvature matrix is positive definite everywhere. At $\gamma=\widehat\gamma_2$ it vanishes at the lowest type and is positive definite at every other type.
\item $1.324<\widehat\gamma_2<1.326$.
\end{enumerate}
Part (c) is computer-assisted, with exact integer arithmetic.
\end{theorem}

So convexity is lost first at the lowest type, and once lost it does not return. \citet[Theorem~2]{klevenkreinersaez2007} proved for type sets with a smooth boundary that nobody pools when inequality aversion is small enough, and asked how large it must be for pooling to appear. \citet[Proposition~4 in the version of July 2023]{dodds2023} proved that pooling must occur when almost all weight is
at the lowest type. Theorem~\ref{thm:threshold} connects the two regimes in this economy and locates the transition. The benchmark value $\gamma=1$ lies in the separating range, with $\omega_2(1)\in(2.47,2.49)$; Proposition~\ref{prop:numbers}(d) gives more digits.

For tax design the theorem says that a stronger wish to redistribute has a price in the form of the schedule. Up to a definite degree of inequality aversion the government can treat every type differently. Beyond it, the least productive people should receive so much support that some different types must be given the same bundle. The theorem does not say how many types pool just above the threshold or who they are. The number $1.325$ belongs to uniform productivities on $[1,2]$ and quadratic cost, and the option to stay out is not part of this economy.

\subsection{More sources}
\begin{proposition}[Bounds for two to ten sources]\label{prop:table}
Consider the economy with signed transfers. For the values $\underline\gamma_d$ and $\overline\gamma_d$ in the table, all types separate for every $0<\gamma\le\underline\gamma_d$, and a positive share pools for every $\gamma\ge\overline\gamma_d$.
\[
\begin{array}{c|rrrrrrrrr}
d&2&3&4&5&6&7&8&9&10\\\hline
\underline\gamma_d&1.324&0.79&0.65&0.55&0.48&0.43&0.39&0.36&0.33\\
\overline\gamma_d&1.326&1.30&1.00&1.00&1.00&1.00&0.96&0.91&0.87
\end{array}
\]
The table is computer-assisted, with exact integer arithmetic.
\end{proposition}
The entries are proved bounds and not approximations of a threshold. The column $d=2$ repeats Theorem~\ref{thm:threshold}. The entries $1.00$ for $d=4$ and $d=5$ come from Corollary~\ref{cor:one} below. For $d\ge3$ we do not know whether separation can return between the first loss of convexity and $\widehat\gamma_d$. For $d=3$ we also know that all types separate at $\gamma=1$
(Theorem~\ref{thm:dim} and the remark after it), but not that they separate at every $\gamma$ between $0.79$ and $1$.

\begin{corollary}[At least four sources]\label{cor:one}
In the economy with signed transfers, for every $d\ge4$ and every $\gamma\ge1$ a positive share of types pools. The proof is computer-assisted for $4\le d\le9$ and analytic for $d\ge10$.
\end{corollary}

\begin{proposition}[Many sources]\label{prop:onset}
In the economy with signed transfers let $\gamma_d^0$ be the infimum of the values $\gamma>0$ at which a positive share of types pools. Then
\[
 \lim_{d\to\infty}\frac{d\,\gamma_d^0}{\log d}=\lim_{d\to\infty}\frac{d\,\widehat\gamma_d}{\log d}=\frac32 .
\]
\end{proposition}
\begin{corollary}\label{cor:fixed}
In the economy with signed transfers, for each fixed $\gamma>0$ there is a number $d(\gamma)$ such that a positive share of types pools for every $d\ge d(\gamma)$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:onset}, $\widehat\gamma_d\to0$, so $\gamma>\widehat\gamma_d$ for all large $d$, and Proposition~\ref{prop:weight} applies.
\end{proof}
The limit gives no value for $d(\gamma)$. These statements concern whether some types pool. They do not say how many pool or how much welfare depends on it. Proofs are in Appendix~\ref{app:aversion}.

\section{Three sources separate, four or more pool}\label{sec:dim}

We now fix the benchmark data and let the number of sources grow. More sources give the government more to distinguish, and one might expect finer schedules. The opposite happens to the choices: from four sources on, some types must be treated alike.

\begin{theorem}[Three and four sources]\label{thm:dim}
Consider the benchmark economy with $d$ sources: independent uniform productivities on $[1,2]$, quadratic effort cost, $\gamma=1$, revenue $\frac12$, nonnegative consumption at every earnings vector, and the option to stay out.
\begin{enumerate}[label=(\alph*),nosep]
\item For $d=1,2,3$ no two types share a choice under any optimal tax. There is an optimal tax under which every type has a unique best choice, and the chosen earnings vectors fill $[1,4]^d$, one for each type.
\item For every $d\ge4$ a positive share of types pools under every optimal tax: a set of types of positive probability have a uniquely optimal earnings vector that is also uniquely optimal for another type.
\end{enumerate}
The proof is analytic for $d=1$ and for $d\ge10$, and it is computer-assisted for $2\le d\le9$, with exact integer arithmetic.
\end{theorem}

\begin{remark}[Without exit]\label{rem:noexit}
Theorem~\ref{thm:dim} also holds in the economy with signed transfers at $\gamma=1$, for every $G$. For $d\le3$ the solution $v$ of \eqref{eq:pde} does not depend on $G$, and the comparison with other taxes uses neither exit nor the floor on consumption, so $v+\E[S-v]-G$ is optimal and strictly convex in $x$ for every $G$. For $d\ge4$ the
argument uses only the facts in Theorem~\ref{thm:mass}(b), which hold for every $G$. With exit, separation for $d\le3$ extends to every $G$ with $\min v+\E[S-v]-G>0$.
\end{remark}

The number four belongs to these data: it is the first number of sources at which pooling appears for uniform productivities on $[1,2]$, quadratic cost and $\gamma=1$. By Proposition~\ref{prop:table}, more redistribution lowers it and less redistribution raises it. The theorem gives no lower bound for the pooled share, it does not say that the share grows with $d$, and it does
not say that any single bundle is chosen by a positive share of types.

\subsection{What a pooled share of zero would imply}
The step that turns a failure of the first-order approach into a statement about people is the next theorem. A solution of the first-order system that is not implementable shows at once that the first-order approach fails. It does not show that a positive share pools: the optimum could give a common choice to a set of types of probability zero only.
In the one-dimensional problem the two statements coincide, because a pooling interval has positive length. With several sources a segment in type space has volume zero, and an argument is needed.

\begin{theorem}[When the pooled share is zero]\label{thm:mass}
Let $d\ge2$, let productivities be independent and uniform on $[1,2]$, and let $\gamma>0$. Let $v^{\rm r}$ be the solution of the relaxed problem (Proposition~\ref{prop:relaxed}), let $V$ be the optimal utility, and let $\mathcal B$ be the set of types that share a choice with another type.
\begin{enumerate}[label=(\alph*),nosep]
\item In the economy with signed transfers, $\mathcal B$ has positive probability if and only if it is not empty, and if and only if $v^{\rm r}$ is not convex in $x$.
\item With signed transfers, and also with exit and $0\le G<d/2$, the following holds. If $\mathcal B$ has probability zero, then $\mathcal B$ is empty, $V=v^{\rm r}$ up to a constant, and the welfare weight of the lowest type is at most $d+1$.
\item With exit and $0\le G<d/2$, if $v^{\rm r}$ is not convex in $x$, then $\mathcal B$ has positive probability.
\end{enumerate}
\end{theorem}

In words: in this economy pooling is either absent or it concerns a positive share of people. If a planner solves the simpler problem that ignores global incentives and finds a solution that is not implementable, the true optimum does not repair it by bunching a negligible group. The theorem gives no size of the pooled share, and it does not say which types pool. It is proved for independent uniform productivities, and with exit only for revenue requirements below $d/2$.

The proof is in Appendix~\ref{app:mass}. Its main steps are the following. The optimal $V$ is $C^{1,1}$ in the open box, whether types pool or not, and all slopes are positive there. If almost nobody pools, almost every type can be moved up and down independently of the others, and this forces the first-order equation in the interior. The difficulty is the boundary:
a type on a face could share its choice with interior types, and then the boundary condition need not hold. We show that such contacts, if they had positive area on the face, would spread to a set of positive volume inside. So they have area zero, the boundary conditions follow, and $V$ solves the relaxed problem.

\subsection{From the bound at the corner to the count of sources}
By Theorem~\ref{thm:mass}(b) it suffices for $d\ge4$ to show that the relaxed solution gives the lowest type a weight above $d+1$. This does not require solving the equation. A comparison function suffices.

\begin{proposition}[Comparison]\label{prop:super}
Let $d\ge2$ and $\gamma=1$, and let $z\in C^2(\Theta)$ have positive partial derivatives and $z_i=\theta_i$ where $\theta_i\in\{1,2\}$. If
\begin{equation}\label{eq:super}
 1+\dv B(z)>(d+1)\,e^{z(1,\dots,1)-z}\qquad\text{on }\Theta,
\end{equation}
then a positive share of types pools, in the benchmark economy and in the economy with signed transfers.
\end{proposition}

For $d=4$ we use a polynomial with $216$ integer coefficients, for which \eqref{eq:super} holds even with $5.01$ in place of $5$. For $5\le d\le9$ one explicit function serves for all five values of $d$, and a convexity argument over the coordinates of a type reduces \eqref{eq:super} to inequalities in two real variables. For $d\ge10$ no function is needed: the slopes of $V$ are at least $\frac12$, and this alone
would force the weight above $(192/151)^d>d+1$. For $d=3$ we construct the solution by continuation from a polynomial with $2487$ integer coefficients, as for two sources, with separate estimates because the exponents of the heat kernel change with the dimension. The proofs are in Appendix~\ref{app:dim}.

\subsection{Four sources: the value and an explicit tax}
With four sources the optimum pools and we do not know its shape. Its value is nevertheless known to within $1.7\cdot10^{-5}$, because the dual problem of Section~\ref{sec:dual} does not require the trial to be implementable.

\begin{proposition}[Four sources]\label{prop:four}
In the benchmark economy with $d=4$ the optimal value satisfies
\[
 3.8975158<C_4<3.8975322 .
\]
Let $z$ be the polynomial of Appendix~\ref{app:checks} for $d=4$, let $v_i=0.026-(\theta_i-1)-0.03\sum_{j\ne i}(\theta_j-1)$, and
\[
 Z=z+6\sum_{i=1}^4\max(v_i,0)^3,\qquad K_Z=\E[S(\theta,\nabla Z)-Z]-\tfrac12 .
\]
The tax that leaves the consumption $c(y)=K_Z+\min_{\theta\in\Theta}\{Z(\theta)+\sum_iy_i^2/(2\theta_i^2)\}$ at every $y\in\R^4_+$ is admissible, and its certainty equivalent is less than $1.15\cdot10^{-7}$ below the optimum. The proof is computer-assisted, with exact integer arithmetic.
\end{proposition}

So the optimal welfare with four sources is known although the set of pooled types is not.

\section{Separate taxes and the tax on the total}\label{sec:separate}

A joint tax uses the whole vector of earnings. This section asks what is lost by two simpler rules: one tax for each source, and one tax on total earnings.

\subsection{The best separate taxes}
\begin{proposition}[The best separate tax]\label{prop:sep}
Consider the benchmark economy with $d\ge2$ sources. Let $u$ be the solution of the one-source problem
\begin{equation}\label{eq:sepode}
 u'=\frac{\theta^3}{(\theta+2B)^2},\qquad B'=e^{-u}-1\quad(1\le\theta\le2),\qquad B(1)=B(2)=0 .
\end{equation}
It exists, $0\le B\le\min(\theta-1,2-\theta)$, and earnings $\theta^3/(\theta+2B)$ increase strictly. The separate tax that induces the utility $\sum_iu(\theta_i)+k$, with the constant $k$ that meets the revenue requirement, is optimal among all separate taxes. For $d=2$ its welfare is, numerically, $-0.183211357$.
\end{proposition}

The number is a floating-point value. The next theorem uses certified bounds instead.

\begin{theorem}[Separate taxes are not optimal]\label{thm:separate}
In the benchmark economy with any $d\ge2$, every separate tax gives strictly less welfare than the optimal joint tax, and so does the best one. For $d=2$ the certainty equivalent of the best separate tax is below that of the optimum by at least $0.000553$ and at most $0.000574$, in units of consumption per person. The bounds for $d=2$ are computer-assisted, with exact rational and integer arithmetic.
\end{theorem}

For two earnings with independent types, a small joint reform that raises welfare above that of the best separate tax was constructed by \citet[Proposition~9]{klevenkreinersaez2006}. The theorem adds the case $d>2$, and for $d=2$ the size of the loss. The loss is small. The optimum gives a certainty equivalent of $1.69767$, so
separate taxes lose about $0.03\%$ of it. A lump-sum tax is a more useful yardstick: numerically, separate taxes forgo $1.27\%$ of the gain that the optimal joint tax achieves over the tax $\min(\frac12,\sum_iy_i)$, which takes $\frac12$ from everybody. In this economy most of the value of nonlinear taxation can be had with separate schedules. This agrees with the finding of \citet{golosovkrasikov2025} that
jointness is small in their calibration.

When is a separate tax exactly optimal? \citet[Theorem~1]{klevenkreinersaez2007} show that quadratic welfare is enough. The converse also holds.

\begin{proposition}[When separate taxes are enough]\label{prop:quad}
Consider the economy of Section~\ref{sec:corner} with $d\ge2$ independent sources that have $C^1$ densities, and let $\tilde U=\sum_iu_i(\theta_i)$ be the best separable outcome. Suppose that $\tilde U>0$, $u_i\in C^2$, and that $u_i'$ and the derivative of $y_i$ in $\theta_i$ are positive on the closed intervals. Then $\tilde U$ is optimal among all taxes if and only if
$\Phi'$ is affine on the range of $\tilde U$.
\end{proposition}

So under these conditions separate taxes are optimal only if welfare is quadratic on the relevant range. For $\Phi(U)=-e^{-\gamma U}$ this never happens.

\subsection{A tax on total earnings}
Suppose the government observes, or uses, only $\sum_iy_i$. At a given total $Y$ a person chooses the split that minimizes effort cost, $y_i=Y\theta_i^2/\sum_j\theta_j^2$, and the cost is $Y^2/(4S)$ with
$S=\frac12\sum_i\theta_i^2$. The number $S$ is the surplus of the type without distortion.

\begin{proposition}[The tax on the total]\label{prop:total}
In the benchmark economy with any $d\ge2$, the supremum of welfare over all taxes on total earnings is strictly below the optimum.
\end{proposition}

For many sources the loss is of lower order than the loss from private information itself, as the next section shows. Proofs are in Appendix~\ref{app:sepproofs}.

\section{Many sources}\label{sec:many}

What does private information cost when there are many sources, and how much of the optimum can a simple tax achieve? Averages become predictable as $d$ grows, and simple rules do well for that reason. This idea is known from bundling \citep{armstrong1999,bakosbrynjolfsson1999}. We determine the size of the errors.

\subsection{The loss from private information}
With full information every person earns $y_i=\theta_i^2$ and mean surplus is $\mu d$, where $\mu=\frac76$ is the mean of $\theta_i^2/2$. Put
\[
 \sigma^2=\Var(\theta_i^2/2)=\tfrac{17}{90},\qquad L=\log d,\qquad h=\sigma\sqrt{d/L},\qquad \kappa_0=\frac\mu{\sigma\sqrt{2\pi}},\qquad \log\kappa_0=0.0685\ldots
\]
Let $J_d^*$ be the optimal certainty equivalent with $d$ sources before the revenue $G$ is subtracted, and let $J_d^{\rm sum}$ be the supremum over taxes on the total $\sum_iy_i$. With signed transfers neither depends on $G$, by Proposition~\ref{prop:exist}. The loss from private information is $\mu d-J_d^*$.

\begin{theorem}[Many sources]\label{thm:many}
Let productivities be independent and uniform on $[1,2]$, and let $\gamma>0$ be fixed. In the economy with signed transfers, as $d\to\infty$:
\begin{enumerate}[label=(\alph*),nosep]
\item the loss from private information is
\[
 \mu d-J_d^*=\sigma\sqrt{d\log d}+\sigma\sqrt{\frac d{\log d}}\,\log\kappa_0+o\Bigl(\sqrt{\frac d{\log d}}\Bigr);
\]
\item the best tax on total earnings attains both terms, $\mu d-J_d^{\rm sum}=\sigma\sqrt{d\log d}+h\log\kappa_0+o(\sqrt d/\log d)$;
\item the gain from taxing the sources jointly rather than taxing their total satisfies
\[
 c\,\frac{\sqrt d}{\log d}\ \le\ J_d^*-J_d^{\rm sum}\ \le\ C\,\frac{\sqrt d}{\log d}\qquad(d\ge d_0),
\]
with positive numerical constants $c$ and $C$ and with $d_0$ depending on $\gamma$.
\end{enumerate}
The same statements hold with nonnegative consumption at every earnings vector and with exit, for every fixed $G$; this includes the benchmark data $\gamma=1$, $G=\frac12$.
\end{theorem}

All parts are proved without a computer. Part (c) is a statement about the order of the gain; the constants $c$, $C$ and $d_0$ are not computed, and the theorem gives no number for any particular $d$. The gain grows without bound in total units of consumption. But it is small beside the loss in (a): the ratio is of order $(\log d)^{-3/2}$. Per source, both the loss and the gain tend to zero.

The leading term in (a) has the form that is known for a monopolist who sells a bundle of goods at zero cost, where the shortfall from full surplus is asymptotically $\sigma\sqrt{N\log N}$ \citep{abdallah2021}. Here the variance is that of the surplus $\theta_i^2/2$ from one source. In our search we did not find the tax version, the second term or part (c) in earlier work.

A very simple tax already attains the leading term: a fee for working at all, returned to everybody as a grant.

\begin{proposition}[A fee for working]\label{prop:fee}
In the economy of Theorem~\ref{thm:many} put
\[
 A=d\sigma^2,\quad r=\sqrt{AL},\quad c=A-5r,\quad T=\sqrt{cL},\quad K=3/\sqrt c,\quad a=\tfrac5{12}.
\]
Let $d$ be so large that $c\ge9d/64$, $T>1$, $s=\sqrt{L/A}/(1+\frac29\sqrt{L/A})\le1$ and $F=\mu d-r-L/9>0$, and define
\begin{align*}
 p&=d^{-2}+\frac{\sqrt{a+3s/16}}{(A-r)s},\\
 B&=T-1-2\sqrt{A+r^2}\,d^{-1/3}-\frac{aK\sqrt A}2-\frac{2c}T\log(1+aK\sqrt d)-\frac{\log(1+adK\sqrt d)}\gamma .
\end{align*}
Then
\[
 B\ \le\ \mu d-J_d^*\ \le\ r+\frac L9+Fp .
\]
If $p<1$, the tax $G-F(1-p)+F\,\one_{\{\sum_iy_i>0\}}$ has a loss of at most $r+L/9+Fp$. For fixed $\gamma$ both bounds are $\sigma\sqrt{d\log d}+O(\sqrt{d/\log d})$.
\end{proposition}
The letters in this proposition are used only here and in its proof. The fee does not distort the earnings of those who work, and it is the counterpart of the two-part tariff of \citet{armstrong1999}.

\subsection{Why joint taxation still helps, and a comparison with bundling}
Under a tax on the total, all sources of a person face the same marginal rate. A joint tax can also use the sum of the amounts by which single productivities exceed a level close to $2$. The menu in the proof does this for the highest fraction of productivities of order $(\log d)^{-1/2}$. A larger fraction would raise the direct gain, but it would also move the common rate further from its best value, and the two effects balance at this order.

For a monopolist selling $N$ independent uniform goods at zero cost, \citet{thelen2026} obtains a gain of order $\sqrt N/(\log N)^{3/2}$ over the best bundle price, smaller than the order $\sqrt d/\log d$ found here. We cite this result as it is stated there and have not checked its proof.
The two results do not conflict: here earnings respond continuously and output net of effort cost is strictly concave in the marginal rate, so the errors that a richer menu makes in the common rate cost only their square, and
the menu can treat a fraction of order $(\log d)^{-1/2}$ of the highest productivities separately.
When goods are sold or not sold, revenue is linear in the allocation and such errors have a first-order cost, and the corresponding fraction is only of order $1/\log N$. This last explanation of the order for goods is a heuristic argument and not a proof.

\subsection{Pooling with many sources}
By Corollary~\ref{cor:fixed}, at every fixed $\gamma>0$ a positive share of types pools when $d$ is large, and by Proposition~\ref{prop:onset} pooling begins at $\gamma$ of order $\log d/d$. This does not contradict the good performance of simple taxes: that some types share a bundle at the optimum says nothing about the welfare at stake.
Proofs for this section are in Appendices~\ref{app:fee} to~\ref{app:upper}.

\section{Endogenous prices: a summary}\label{sec:prices}

So far a unit of effective labor in each activity was worth one unit of output. This section states the main results for the case in which wages depend on what everybody does. All proofs for this section are in \hyperref[annex:prices]{Annex~2}.

Let $Y_i=\theta_il_i$ be a person's effective input in activity $i$ and let $X=\E Y$ be the vector of aggregate inputs. A competitive firm produces $F(X)$, where $F$ is continuous and concave on $\R^d_+$ and has positive marginal products on the interior. Its profit belongs to the government. A person earns $y_i=p_iY_i$, where $p=\nabla F(X)$ is the vector of wages. A \emph{nominal} tax depends on $y$ only. A \emph{price-indexed} tax $T(y;p)$ may also depend on the public wages. An equilibrium consists of
wages and choices such that every person chooses best at these wages and the wages equal the marginal products at the aggregate inputs. The government needs $G$ units of output per person. The \emph{planner's problem} maximizes welfare over incentive-compatible assignments $(c,Y)$ with utility at least zero and $\E c+G\le F(X)$.

\begin{proposition}[The planner's problem and the indexed tax]\label{prop:planner}
Let productivities be independent and uniform on $[1,2]$, let $F$ be as above, and let the planner's problem be feasible.
\begin{enumerate}[label=(\alph*),nosep]
\item Incentive compatibility, stated for effective inputs, does not involve prices. In every equilibrium that meets the revenue requirement, welfare is at most the planner's value.
\item The planner's problem is concave. Its allocation, aggregate inputs $X^F$ and supporting wages $p^F=\nabla F(X^F)$ are unique, and $X^F$ and $p^F$ are strictly positive.
\item The planner's allocation solves the problem with fixed prices $p^F$ and the requirement $G$ less profit. It is the only allocation that solves the fixed-price problem at the prices that it generates.
\item Let $c^F(Y)$ be the consumption rule that implements the planner's allocation. The price-indexed tax $T(y;p)=\sum_iy_i-c^F(y_1/p_1,\dots,y_d/p_d)$ has exactly one equilibrium allocation, and it is the planner's.
\end{enumerate}
\end{proposition}

By (c) the formulas for marginal rates at given prices also hold at the equilibrium prices. For instance, let $d=2$ and let $F$ be symmetric and homogeneous of degree one with $\nabla F(1,1)=(1,1)$, as for a symmetric CES technology. Then the benchmark optimum of Theorem~\ref{thm:two} is also the planner's optimum.

Indexation matters. The next result shows a nominal schedule that has the planner's optimum as one equilibrium and also has a second one.

\begin{proposition}[A nominal schedule with two equilibria]\label{prop:twoeq}
Take one source, $\theta$ uniform on $[1,2]$ and $\gamma=1$. Let $u$ be the optimal utility at unit wage when the tax must raise $\frac14$ on average, let $c_u(y)=\min_\theta\{u(\theta)+y^2/(2\theta^2)\}$, and let $X^{**}$ be the aggregate input at this optimum. Let the technology be $F(X)=\bar K-B/X$ on $X>0$ with $B=(X^{**})^2$ and $\bar K>4$, and let the revenue requirement be $\bar K-2X^{**}+\frac14$. Then $u$ is the planner's
optimum, at the wage one. Under the capped nominal tax $T(y)=y-c_u(\min\{y,4\})$ there are exactly two equilibria: this one, and one at the wage $16/(X^{**})^2>2$. In the second equilibrium all types earn $4$, every worker is better off, and the revenue requirement fails. Numerically $X^{**}=2.0960$ and the second wage is $3.642$.
\end{proposition}

The bound in Proposition~\ref{prop:planner}(a) therefore needs its condition that the requirement is met. That policies can have several equilibria is not a new idea; see \citet{enniskeister2005}. What the example shows is that a tax that is optimal at the intended prices can fail its budget at other prices that clear the market.

A third result allows several market-clearing wages for the same inputs and an arbitrary rule that selects among equilibria. Let the wage vector lie in a compact set $\mathcal P$ of positive vectors. For aggregate inputs $L$ let $P(L)\subset\mathcal P$ be the nonempty set of clearing wages, with closed graph, and let $F(p,L)$ be output, which is continuous. The government receives $F(p,L)$ less consumption. The tax may be indexed to the wage, and it is admissible if at least one wage clears and the requirement is met at every
clearing wage. Let $\mathcal C=\bigcap_{L\ge0}P(L)$ be the set of wages that clear whatever people do. Write $\mathcal V(H)$ for the optimal value in Proposition~\ref{prop:exit} when resources are $H(L)$, where $H$ need not be concave; the maximum is attained for such $H$ too, but it need not be unique. Put $H_p(L)=F(p,L)$ and $H_+(L)=\max_{p\in P(L)}F(p,L)$.

\begin{proposition}[Arbitrary selection of equilibria]\label{prop:select}
Suppose that $H_+$ and all $H_p$ with $p\in\mathcal C$ have increments per unit of each input between two common positive constants, and that the requirement is feasible for each of them. Then the largest certainty equivalent that some admissible tax attains in its best equilibrium is $\mathcal V(H_+)$. The largest certainty equivalent that some admissible tax guarantees in every equilibrium is $\mathcal V(H_+)$ if $\mathcal C$ is empty, and $\inf_{p\in\mathcal C}\mathcal V(H_p)$ otherwise. Both are attained. One tax is optimal under every
rule that selects an equilibrium for each tax if and only if the two values are equal.
\end{proposition}

\hyperref[annex:prices]{Annex~2} contains the proofs and further results: when one fixed nominal schedule has only the intended equilibrium, what can be guaranteed when the tax depends on earnings alone, and which conclusions of the main text survive when prices are endogenous.

\section{Scope and what stays open}\label{sec:open}

\paragraph{The economy.} Utility is linear in consumption, so there are no income effects. Productivities are fixed, sources are independent in all explicit results, and everybody has the same quadratic cost. Section~\ref{sec:model}, the corner bound and Proposition~\ref{prop:quad} are more general. We do not know how the number four and the threshold $\widehat\gamma_2$ change with the density, the range of productivities or the elasticity, and we make no claim about calibrated economies. Results for other distributions of productivities are left out of this version, except for upper and lower bounds on computation in \hyperref[annex:geometry]{Annex~1}.

\paragraph{How many people pool.} Theorem~\ref{thm:dim} gives a positive share for every $d\ge4$, and we have no lower bound for it. The size of the pooled share is therefore left out of this version; \hyperref[annex:geometry]{Annex~1} describes what we know about the pools. For $d\ge4$ it shows that a positive share chooses bundles that each have probability zero. The welfare at stake can be tiny: with four sources an explicit formula comes within $1.15\cdot10^{-7}$ of the optimum. We also do not know whether at $d=4$ some single bundle is chosen by a positive share.

\paragraph{Three and more sources.} For $d\ge3$ we do not know whether there is a single threshold in $\gamma$. For $d=3$ all types separate for $\gamma\le0.79$ and at $\gamma=1$, and a positive share pools for $\gamma\ge1.30$. The behavior between these values is open.

\paragraph{Many sources.} In Theorem~\ref{thm:many}(c) the constants are not computed, and we do not know whether the ratio of the gain to $\sqrt d/\log d$ converges. No statement about a particular finite $d$ follows. The results of Section~\ref{sec:many} are proved for the uniform law only.

\paragraph{Voluntary participation.} Theorem~\ref{thm:threshold} and Propositions~\ref{prop:relaxed} to~\ref{prop:onset} concern the economy with signed transfers in which nobody can stay out. Theorem~\ref{thm:mass} covers voluntary participation at small revenue targets. We have no threshold result when participation constraints bind.

\paragraph{Endogenous prices.} The uniqueness result for a fixed nominal tax covers two sources and symmetric technologies with constant returns. No adjustment process is modeled, so we cannot say which equilibrium is likely when there are several.

\section{Related literature}\label{sec:lit}

\paragraph{Joint taxation of several incomes.} The first-order conditions for many characteristics go back to \citet{mirrlees1976}. \citet{klevenkreinersaez2006,klevenkreinersaez2007} study couples with two continuous earnings. Their Theorem~1 gives the sign of jointness from the third derivative of the welfare function; Proposition~\ref{prop:rates} is an instance, and we claim nothing new for it. Their Theorem~2 rules out pooling for small enough inequality aversion on a type set with a smooth boundary, and they name the
question how large inequality aversion must be for pooling. Our Theorem~\ref{thm:threshold} answers it for one economy. In the published version \citep{klevenkreinersaez2009} the second earner only chooses whether to work. \citet{golosovkrasikov2025} give an exact joint optimum with independent types and separable weights, where the optimal tax is a sum of separate taxes, and a necessary and sufficient condition for the first-order approach. Lemma~4 in the authors' version assumes that the welfare weight at the bottom is more than twice the average. The subject there is different, but the number
is the one in our corner bound for $d=1$. In \citet{klevenkreinersaez2006}, Proposition~9 shows that for two earnings and independent types a small joint reform improves on the best separate tax. \citet{spiritus2025} and \citet{reneszoutman2017} derive optimality conditions with several incomes and types; \citet{spiritus2025} also remark that pooling is more likely with several incomes. \citet{habermanetal2026} show without the first-order approach that any tax that beats separate taxation under a Rawlsian objective has a marginal discount at some joint income. \citet{bierbraueretal2026} study tax reforms with multidimensional types.
\citet{boermaetal2022} compute optima with bunching in a model of sorting.

\paragraph{When types must pool.} \citet{dodds2023} proves that pooling must occur when the welfare weight concentrates at the lowest type; his Proposition~4, in the version of July 2023, has no number and holds for all dimensions from two on. For one source, \citet{ebert1992} and \citet{simulatrannoy2023} study bunching, and the bound $2$ can be read off published formulas, as said in Section~\ref{sec:corner}. We found no earlier statement of a critical number of sources, in taxation or in monopoly screening.

\paragraph{Multidimensional screening.} \citet{rochet1987} characterizes implementable assignments. For a monopolist, \citet{rochetchone1998} show how bunching arises when buyers may stay out, and \citet{armstrong1996} shows that some buyers are excluded. \citet{mccannzhang2024} and \citet{mccannrankinzhang2024} describe the free boundary between regions with different kinds of pooling. The dual method that we use in Section~\ref{sec:dual} is standard for monopoly pricing \citep{daskalakisetal2017}; \citet{carlieretal2024} give a numerical algorithm with a tax example. The contrast between taxation, where nobody may
be able to stay out, and monopoly pricing is emphasized in \citet{klevenkreinersaez2007} and \citet{golosovkrasikov2025}.

\paragraph{Many goods and many sources.} That a simple tariff does well with many independent goods is due to \citet{armstrong1999} and \citet{bakosbrynjolfsson1999}. \citet{abdallah2021} obtain the leading term of the loss for a bundle at zero cost. \citet{frickiijimaishii2026} compare convergence rates of pure bundling and separate sales. \citet{basfordcondorelli2026} and \citet{thelen2026} treat optimal mechanisms for uniform goods, and the latter compares them with pure bundling. Section~\ref{sec:many} is the counterpart for taxes. We found no earlier limit theorem for the optimal income tax with many sources.

\paragraph{Endogenous prices.} \citet{rothschildscheuer2013,rothschildscheuer2014} and \citet{sachstsyvinskiwerquin2020} study optimal taxes and tax incidence when wages depend on labor supply. \citet{piketty1993} uses generalized tax schedules to implement an allocation uniquely, and \citet{enniskeister2005} study policy when there can be several equilibria. We found no uniqueness result for a tax on several separately observed incomes, but we searched this part less thoroughly than the others.

\paragraph{Limits of the search.} We used catalogues, publishers' pages, working paper archives and repositories. Several articles were seen only in abstract or in an earlier version; Section~\ref{sec:how} says which. A search that finds nothing proves nothing.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this text was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the
results, their proofs, the programs and the first version of the text were obtained with Astra. Separate checks were then made with
\mbox{Claude Fable~5.2}. They went through the proofs in separate readings, one for each part of the text, and reran the programs.

This text was put together from five drafts on the same model. A result entered it only if its proof had been read line by line and found correct, or correct after stated repairs, and the repairs were made. Where two drafts proved the same result, one proof was kept. Each part was read once. A few arguments that were newly written during these readings, among them
parts of the proofs of Theorem~\ref{thm:threshold}, of Proposition~\ref{prop:table} and Corollary~\ref{cor:one}, and of the results in \hyperref[annex:prices]{Annex~2}, were read a second time. Eight proofs and connecting passages were written for the joined text: those of Propositions~\ref{prop:foc}, \ref{prop:corner}, \ref{prop:quad}, \ref{prop:twoeq}, \ref{prop:contresp} and~\ref{prop:alone}, and passages in the proofs of Propositions~\ref{prop:thin} and~\ref{prop:flat}. They were read once more in the form in which they stand here, and three of them, those for Propositions~\ref{prop:quad}, \ref{prop:twoeq} and~\ref{prop:thin}, were repaired after that reading. Repairs in other parts, among them the written-out proof in Appendix~\ref{app:mass}, were not. The joined text was not read again in full by a separate reader. Parts of the drafts that are not used here were not all checked.

\emph{Corrections.} The readings found no theorem that had to be withdrawn. They changed several statements. The corner bound is stated as a condition for incentive compatibility and no longer as a statement that people must pool; that conclusion rests on Theorem~\ref{thm:mass}. In the proof of the second term in Theorem~\ref{thm:many} a sign was wrong and is corrected. In Proposition~\ref{prop:twoeq} the technology is stated on the range where it is defined, and that there is no third equilibrium is now proved.

\emph{Rerun of the programs.} The programs of all five drafts were run again on a second machine. Every certificate gave its stored verdict. The exact programs reproduced the stored outputs; the floating-point searches that produce starting polynomials differ in the last digits. Three long floating-point programs of one draft did not finish within the time allowed. They are not used in this text and are not in the repository. The C++ program for three and four sources needed a 64-bit integer type and a small stand-in for one header of the GMP library to compile on the second machine, and that stand-in is part of what the rerun trusts. The exact Python programs of the repository were then run once more from a copy of the repository, in seventeen runs, and all outputs agree with the saved ones. A rerun shows that a program gives what is stated; it does not check the written argument that connects the output with the theorem. That argument was read as part of the proofs.

\emph{Sources.} The bibliographic data of all entries were compared with catalogues, publishers' pages or the reference lists of later papers. The content was not always seen. The following were seen only in abstract: \citet{armstrong1999}, \citet{bakosbrynjolfsson1999}, \citet{carlieretal2024}, \citet{cenerietal2026}, \citet{daskalakisetal2014}, \citet{frickiijimaishii2026}, \citet{rothschildscheuer2013,rothschildscheuer2014} and \citet{sachstsyvinskiwerquin2020}. Of \citet{babaioffetal2022}, \citet{bergemannetal2021}, \citet{enniskeister2005}, \citet{gonczarowski2018}, \citet{hartnisan2019} and \citet{piketty1993} only the bibliographic data were seen, and \citet{mirrlees1971} was not opened.
The textbook theorems that the appendices use were mostly checked through later works that quote them, and not in the books; in particular \citet{gt} was not opened. Some numbered citations could not be checked against the printed version. \citet{abdallah2021} was read in the version of 2017, \citet{dodds2023} in the version of July 2023, \citet{golosovkrasikov2025} in the authors' version, and \citet{simulatrannoy2023} in the working paper of 2020, whose equation number we cite. \citet{thelen2026} is a preprint that has not been refereed; its result is quoted and was not checked.

The author has read the statements of the results and followed the overall structure of the proofs, but
has not checked every argument line by line. The line-by-line verification was delegated to a second AI
system, \mbox{Claude Fable~5.2}, which checked the arguments in separate readings and corrected them where
needed. The author is responsible for the content and for any errors. The results have not yet been peer
reviewed.\par}

\textbf{What rests on programs and what does not.} Computer-assisted are Theorem~\ref{thm:two}, Propositions~\ref{prop:explicit}, \ref{prop:numbers}, \ref{prop:table} and~\ref{prop:four}, the bounds on $\bar G$ in Proposition~\ref{prop:revenue}, part (c) of Theorem~\ref{thm:threshold}, Theorem~\ref{thm:dim} for $2\le d\le9$, Corollary~\ref{cor:one} for $4\le d\le9$, the bounds $0.000553$ and $0.000574$ in Theorem~\ref{thm:separate}, Proposition~\ref{prop:thin} and the positive share in Proposition~\ref{prop:detect} for $4\le d\le9$, and Proposition~\ref{prop:flat}. Propositions~\ref{prop:rates}, \ref{prop:revenue}, \ref{prop:alone} and~\ref{prop:noattain} have written proofs that start from results in this list.
The programs verify finitely many inequalities, in exact integer or rational arithmetic, or in ball arithmetic with $192$ bits for Proposition~\ref{prop:numbers} and the bounds on $\bar G$. For Proposition~\ref{prop:flat} the enclosures are in ball arithmetic, and the final sums are in double precision with a safety margin that is much larger than the rounding error. Appendix~\ref{app:programs} names the programs. All other theorems, propositions and corollaries rest on written proofs. Values called numerical are floating-point results and are not used in a proof. No proof has been formally verified.

\textbf{What stays open.} Section~\ref{sec:open} gives the details. No outside referee has read the text.

\appendix
\section{Proofs for Section~\ref{sec:model}}\label{app:model}

\subsection{Incentives: proof of Proposition~\ref{prop:ic}}
The utility of type $z$ from the contract of type $x$ is $c(x)+z\cdot q(x)=V(x)+(z-x)\cdot q(x)$, where $V(x)$ is the utility of $x$ from its own contract. Incentive compatibility says that this is at most $V(z)$ for all $x,z$,
which is the statement that $q(x)$ is a slope of an affine minorant that touches $V$ at $x$. The function $V$ is then the maximum of these affine functions. It is convex, lower semicontinuous and nondecreasing, and it is bounded by its
values at the corners of the box. A bounded convex function on a box is upper semicontinuous: extend each sufficiently short ray that enters a point to a fixed positive length in the box, and use convexity and boundedness along it. Hence $V$ is continuous.
A convex function is differentiable almost everywhere, and its supporting slope at an interior point of differentiability is the gradient. Conversely, given $V$ and a selection of supporting slopes as in \eqref{eq:ic}, offer the consumption
$\min_{x\in X}\{V(x)-x\cdot q(y)\}$ at each $y$. Every type $x$ then gets at most $V(x)$ at every $y$, and exactly $V(x)$ at its assigned $y$. Formula \eqref{eq:receipt} is a substitution. \hfill$\square$

\subsection{Existence with signed transfers: proof of Proposition~\ref{prop:exist}}\label{app:exist}
Normalize $V(a)=0$ at the lowest type $a$ and write $L(x)=c(x)-\sum_iy_i(x)$ for the net cost of the contract of type $x$, so that $J(V)=C(V)-\E L$. Write $\rho$ for the density of $x$.

\begin{lemma}[A bound obtained by deleting contracts]\label{lem:cut}
There is an explicit finite constant $Q$ that depends only on $X$, $\gamma$ and a lower bound of the density, such that the supremum of $J$ is unchanged if one requires a supporting assignment with $\|q\|_1\le Q$ everywhere.
\end{lemma}
\begin{proof}
Write $A=\min_i(-b_i)>0$, $D=\max_i(b_i-a_i)$, $B=d/A$ and $M=2BD/A$. The elementary inequality $\sqrt{2s}\le As/2+1/A$ implies
\[
 L\ge V+(A/2)\|q\|_1-B .
\]
The zero assignment achieves $J=0$. For $J\ge0$, Jensen gives $\E L\le C(V)\le \E V$, hence $\E\|q\|_1\le2B/A$. The supporting inequality at $a$ yields $0\le V(x)\le D\|q(x)\|_1$, so $\E V\le M$.

For $b'\ge0$ keep contracts of loss $L\le b'$, close that set in $(c,q)$, and add zero consumption and output. It is compact, since both $q$ and $c=L+\sum y_i$ are bounded there, with $c\ge0$. Its maximum utility $V_{b'}$ lies between $0$ and $V$, equals $V$ on retained types, and still vanishes at $a$. Keep old choices there and elsewhere choose a measurable maximizer (the graph of maximizers is compact, so a measurable selection exists). The mean loss falls by at least $H=\E(L-b')_+$. Write $p=P(L>b')$. The certainty-equivalent cost is bounded by
\[
 C(V)-C(V_{b'})\le e^{\gamma M} \E(V-V_{b'}),
\]
by $\log(1+s)\le s$, the Lipschitz constant $\gamma$ of the exponential on nonnegative utilities with exponent $-\gamma$, and $\E e^{-\gamma V}\ge e^{-\gamma M}$.

Let $\rho_0$ be the density lower bound and $\ell$ the shortest side. Each sup-norm ball of radius $r\le\ell$ centered in the box has mass at least $\rho_0 r^d$ in it. For $0<p$ small enough, every point is within $(2p/\rho_0)^{1/d}$ of a retained type $z$. The old plane at $x$ bounds $V(x)-V(z)$ from above by $q(x)\cdot(x-z)$. For $V_{b'}(x)$ one must also allow for moving away from $z$. Its retained plane has slope norm at most $2(b'+B)/A$. Therefore on removed types
\[
 0\le V(x)-V_{b'}(x)
 \le \frac{4}{A}(2p/\rho_0)^{1/d}(L(x)+B).
\]
Both plane comparisons are needed when $z$ is not coordinatewise below $x$. If deletion fails to improve $J$, then with $K=(4/A)e^{\gamma M}(2/\rho_0)^{1/d}$,
\[
 H\le K p^{1/d}\{H+(b'+B)p\}.
\]
Choose $b_0\ge0$ so $(M+B)/(b_0+B)\le\min\{\rho_0\ell^d/2,(2K)^{-d},1/2\}$. Markov's inequality for $L+B$ ensures these smallness tests for all $b'\ge b_0$. Consequently $H\le2K(b'+B)p^{1+1/d}$. Replace $b'$ by $b'+4K(b'+B)p^{1/d}$. Markov's inequality now halves the tail probability of the \emph{original} assignment. Iterate unless there is an improvement or zero tail. All thresholds are bounded by
\[
 B_*=(b_0+B)\exp\!\left(\frac{4K}{1-2^{-1/d}}\right)-B.
\]
Indeed $1+s\le e^s$ and the probability roots are bounded by a geometric sequence. If no improvement occurs the tail above $B_*$ is null, so deletion there preserves the objective. Thus in all cases one obtains a weakly better bounded menu with $Q=2(B_*+B)/A$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:exist}]
The bounded normalized class is uniformly bounded and equicontinuous. A uniform limit has a nonnegative supporting slope of norm at most $Q$ at each point by taking a cluster point of the corresponding slopes there. The compact graph admits a measurable selection. At every differentiability point in the interior of the limit, \emph{all} selected slopes converge, by the same argument and uniqueness of the supporting slope. Dominated convergence therefore gives continuity of $J$ along such limits and the compactness theorem of Arzel\`a and Ascoli gives attainment.

The class of assignments is convex in $(V,q)$. H\"older's inequality implies concavity of $C$. Strict concavity of each square root forces the gradients of any two optimal envelopes to agree almost everywhere. The difference is constant on the open box by local Lipschitz continuity and integration on coordinate lines, and continuity extends equality to the boundary. The same argument applies to a maximizer that is not known to be bounded in advance, because the bounded one has the same value. Normalization fixes the constant. The payment formula in \eqref{eq:ic} gives the assignment.

For any $y$, the consumption in \eqref{eq:tax} is no larger than $V^*(x)+k-x\cdot q(y)$ for every $x$. At a supporting slope it attains that type's bound. This proves household optimality against \emph{all} income choices and permits any stated selection. Conversely every tax with this envelope must offer no more than the displayed consumption at any output, with equality on the chosen set.

For a lottery take mean consumption and replace each output by its root mean square. This preserves the utility of every possible deviator, since effort costs depend linearly on $q$. It weakly raises receipts, strictly for any nonconstant output, by Jensen's inequality. A positive aggregate saving can be rebated uniformly. Deterministic tax implementation follows as above. If welfare is evaluated after the draw, concavity also favors removing utility risk. These comparisons assume finite second moments of earnings, and that a contract cannot be abandoned after its draw is seen.
\end{proof}

\subsection{Voluntary participation: proof of Proposition~\ref{prop:exit}}\label{app:exit}
In this proof $\ell$ and $\ell_0$ are numbers or functions defined where they occur, $m\le m'$ are the bounds on the increments of $H$, and $\mathcal A=\min_i(-b_i)>0$.

\paragraph{Attainment on the open box.}
Allow finite convex nondecreasing $V\ge0$ on the open box with finite expected consumption. Set $D_0=dm'^2/\mathcal A$. Then $m'\sum_iY_i\le(\mathcal A/2)\sum_i q_i+D_0$. Feasibility gives
\[
 \E[V+(\mathcal A/2)\textstyle\sum q_i]\le H(0)-G+D_0=:D_1 .
\]
On interior compact subsets, monotonicity and the lower density bound turn the mean bound into a uniform upper bound by looking in an upper orthant. Convexity then bounds slopes on smaller compact subsets by secants. A maximizing sequence has a locally uniformly convergent subsequence. At differentiability points of the limit its gradients converge almost everywhere by the two secant bounds, discarding the countable union of null sets. Bounded second moments give uniform integrability of $Y$, hence convergence of $L$. Fatou preserves the budget, and bounded convergence gives welfare convergence. This proves attainment on the open box. Optimal budgets bind since raising all promised utilities by a constant raises consumption by that constant.

\paragraph{Supporting prices.}
Fix an open-box optimizer $V$, with aggregates $L,c_0=\E c$. For each rival envelope in the open-box class before imposing the budget, form the vector
$(C'-C,c_0-c_0',L'-L)$. Its coordinatewise downward closure is convex by concavity of $C$ (Hölder's inequality), linearity of expected consumption and concavity of square root. It is disjoint from the open cone
\[
 \{(u,r,z):u>0,\ r+\min_{s\in[m,m']^d}s\cdot z>0\}.
\]
Indeed $H(L+z)-H(L)\ge\min_s s\cdot z$ for actual aggregates. Separating the two sets gives a nonzero nonnegative functional $(\alpha',\beta,\xi)$ nonpositive on the downward set and nonnegative on the cone. Testing arbitrary $z$ gives $\beta m\le\xi_i\le\beta m'$. If $\beta=0$, raising $V$ by a constant contradicts separation. Divide by $\beta$ to obtain $\alpha\ge0$ and $s\in[m,m']^d$ such that $V$ maximizes
\begin{equation}
 \alpha C(V)-\E\ell,\qquad \ell=c-s\cdot Y .
 \label{x:shadow}
\end{equation}
Translation up gives $\alpha\le1$. The prices $s$ value effective inputs at the margin. Uniqueness follows directly from mixing envelopes. If gradients differ on a positive-measure set, strict square-root concavity yields budget slack and a strict improvement after translation. Otherwise envelopes differ by a constant, fixed by budget equality.

\paragraph{Removing expensive contracts.}
We prove an actual support bound for every optimizer. Since
$\ell\ge V+(\mathcal A/2)\sum q_i-D_0$, retain the contracts with $\ell\le b'$ for $b'\ge0$, close this bounded menu and add the zero option. Use differentiability types for the original menu. Their planes recover $V$ by local boundedness and density. Write $V_b$ for the retained envelope, $p=P(\ell>b')$ and $H_b=\E(\ell-b')_+$. Old choices on retained types remain optimal. The mean saving at shadow prices is at least $H_b$. From \eqref{x:shadow} and $\E V\le D_1$,
\[
 H_b\le C(V)-C(V_b)\le e^{\gamma D_1}\E(V-V_b).
\]
The second inequality uses the exponential derivative bound on nonnegative levels and Jensen's inequality. Let $\rho_0$ be the density floor and $\ell_0$ the shortest box side. For $p>0$ and $r=(2p/\rho_0)^{1/d}\le\ell_0$, each removed type lies within sup distance $r$ of a retained differentiability type. Comparing both supporting planes yields
\[
 0\le V(x)-V_b(x)\le r(\|q(x)\|_1+\|q_{\rm retained}\|_1)
 \le (4r/\mathcal A)(\ell(x)+D_0).
\]

Put $J_0=(4/\mathcal A)e^{\gamma D_1}(2/\rho_0)^{1/d}$. The last estimate gives
\[
 H_b\le J_0p^{1/d}(H_b+(b'+D_0)p).
\]
Choose $b_0\ge0$ with
$(D_1+D_0)/(b_0+D_0)\le\min(\rho_0\ell_0^d/2,(2J_0)^{-d},1/2)$.
This bounds $p$ by Markov's inequality, since $\E\ell\le\alpha C(V)\le D_1$ by comparison with zero in \eqref{x:shadow}. For all $b'\ge b_0$ it follows that $H_b\le2J_0(b'+D_0)p^{1+1/d}$. Raising the threshold by $4J_0(b'+D_0)p^{1/d}$ at least halves the original tail probability. The iteration either stops at zero tail or has bounded limit, giving
\[
 \ell+D_0\le (b_0+D_0)\exp\!\left(\frac{4J_0}{1-2^{-1/d}}\right)=:B_0
 \quad\text{almost everywhere}.
\]
Therefore $V\le B_0$ and $\|q\|_1\le Q:=2B_0/\mathcal A$. The supporting planes on a full-measure dense set extend the envelope continuously to the closed box with these bounds. At every point take a cluster slope. The compact graph admits a Borel selection, for example by nested closed covers of shrinking diameter and taking the first piece still meeting the fiber. This proves the proposition, for boundary types and for the largest feasible revenue as well. \hfill$\square$

\subsection{Duality: proof of Proposition~\ref{prop:dual}}\label{app:dual}
The identity \eqref{eq:gap} follows by expanding its right side.
The relative entropy is nonnegative by $s\log s\ge s-1$ with equality only at $s=1$. The remaining terms are nonnegative by feasibility. So $D(w,h)\ge J(V)$ for every $V\in\cK$, and by Proposition~\ref{prop:exist} this bounds the full problem. Equivalently, the adjusted surplus at each type maximizes $y_i-(h_i-x_i)y_i^2/2$.

Take the optimal $V$ and add $t x_i$ with $t>0$. In $J$ the changes in the two linear terms involving $x_i$ cancel. The difference quotients of $\sqrt{2(q_i+t)}$ increase to $1/y_i$ as $t$ decreases to zero, interpreted as infinity at zero. Optimality and monotone convergence give
\begin{equation}\label{u:eq:inv}
 \E(1/y_i)\le-\E[w_V x_i] .
\end{equation}
Set $h_i=x_i+1/y_i$. This is integrable. For any $f\in\cK$ the derivative along $V+tf$ is $\mathcal L_{w_V,h}(f)$ by domination with the bounded test slopes times $1/y_i$. It is nonpositive. Scaling $V$ in both directions gives equality at $V$, with the negative direction justified by bounded $y_i$. Thus the pair attains equality. Uniqueness and the last statement of the proposition follow from the three terms of \eqref{eq:gap}: with the optimal pair, $h_i-x_i=1/y_i^*$, and the third term is $\E\sum_i(y_i-y_i^*)^2/(2y_i^*)$. The same term shows that $y_i^*=1/(h_i-x_i)>0$ almost everywhere. \hfill$\square$

\subsection{The first-order system: proof of Proposition~\ref{prop:foc}}\label{app:foc}
Let $v$ be as stated and let $f$ be any Lipschitz function with nonnegative partial derivatives. Put $h=f-v$. The function $C$ is concave with derivative $\E[w_vh]$ at $v$ in the direction $h$, and $S$ is concave in $p$ with derivative $B_i$. Hence
\[
 \bigl(C(f)-\E f+\E S(\theta,\nabla f)\bigr)-\bigl(C(v)-\E v+\E S(\theta,\nabla v)\bigr)\le\E[(w_v-1)h]+\E\sum_iB_ih_{\theta_i}.
\]
Integration by parts in $\theta_i$ is allowed because $h$ is Lipschitz and $B_i\in C^1$. The boundary terms vanish, since $B_i=0$ where $\theta_i\in\{1,2\}$. The right side is therefore $\E[(w_v-1-\sum_i\partial_iB_i)h]=0$. This proves (i).
Every convex nondecreasing Lipschitz $V$ gives such an $f$, and by Proposition~\ref{prop:exist} the optimum is of this kind. If $M(v)\succeq0$, then $v$ itself is convex in $x$ and admissible, which proves the first part of (ii). If $M(v)$ is positive definite, then $V$ is strictly convex on
$X$. A slope that supported $V$ at two types would make $V$ affine on the segment between them. So no two types share a choice.

For (iii) let $U=v+k$ meet the revenue requirement $\frac12$ with equality, with $U\ge0$. A feasible tax of the benchmark economy gives a convex nondecreasing utility function $V\ge0$ on $X$ with $J(V)-\frac12\ge C(V)$, and by (i) and (ii) $J(V)\le J(v)=C(U)+\frac12$; if $V$ is not Lipschitz, the
inequality $J(V)\le J(v)$ still holds by Proposition~\ref{prop:exist}. So $C(V)\le C(U)$, with equality only if $V=U$. It remains to see that $U$ is implementable with nonnegative consumption at every $y$. By \eqref{eq:tax} the consumption offered at $y$ is
$\min_x\{U(x)-x\cdot q(y)\}\ge0$, because $U\ge0$, $x\le0$ and $q\ge0$. \hfill$\square$

\section{Two sources: proof of Theorem~\ref{thm:two}}\label{app:two}

In this appendix $d=2$ and $\gamma=1$, and $t=\theta$ denotes the type, so that $D=[1,2]^2$ is the type space, $t_i^{3/2}\sqrt{p_i}$ are earnings and $x_i=-t_i^{-2}$. The solution $v$ is normalized by $\E e^{-v}=1$, which follows from \eqref{eq:pde2} by integration.

\subsection{The comparison with every tax}\label{app:compare}
Let a tax be admissible, let $V$ be its utility function on $X=[-1,-\frac14]^2$ and write $u(t)=V(x(t))$. Participation bounds the receipts from a type by $\sum_i(y_i-y_i^2/(2t_i^2))\le8-\sum_iy_i^2/16$, so a feasible expected budget forces integrable squares of earnings and integrable consumption.
Almost everywhere $u_i=y_i^2/t_i^3$, and receipts equal $S(t,\nabla u)-u$. Every type line parallel to a coordinate is a smooth reparametrization of a finite continuous convex function, hence absolutely continuous. The derivatives are integrable by monotonicity and boundedness. This justifies integration by parts below without a Lipschitz restriction on competing taxes.

Suppose \eqref{eq:pde2} has a solution $v$ with positive slopes. Write $B_i(t,p_i)=\partial_{p_i}S$ for its flux and $w=e^{-v}$. The zero boundary flux gives $\E w=1$. For $U^*=v+K$ and $h=u-U^*$, pointwise concavity in $p$ and integration by parts give
\begin{equation}
 \tfrac12\le\E[S(t,\nabla u)-u]
 \le\tfrac12+\E[B\cdot\nabla h-h]=\tfrac12-\E[wh].
 \label{b:tangent}
\end{equation}
Consequently
\begin{equation}
 -e^{-K}-\E[-e^{-u}]
 = e^{-K}\E[w(e^{-h}-1)]\ \ge\ e^{-K}\E[w(e^{-h}-1+h)]\ \ge0 .
 \label{b:gap}
\end{equation}
Equality forces $h=0$ everywhere by continuity and the strictly positive density. All optimal taxes therefore have the same indirect utility and the same choices almost everywhere. The upper bound has used neither an output cap nor a tax differentiability assumption. We next establish that it is attained.

\subsection{Implementation}\label{app:impl}
\paragraph{The occupied square.}
Sections~\ref{b:cont} to~\ref{b:heat} prove existence and the strict matrix inequality
\begin{equation}
 M(v)=D_t^2v+\diag(3p_i/t_i)\ \succeq\ 0.17 I .
 \label{b:curv}
\end{equation}
The value bounds in Section~\ref{b:arithmetic} give $v+K>0.74$ throughout. Write $V^*(x)=v(t(x))+K$ and $J=\diag(2/t_i^3)$. Direct differentiation gives
\[
 M(v)=J D_x^2V^* J,\qquad V^*_{x_i}=t_i^3 p_i/2 .
\]
Thus $V^*$ is strictly convex on the closed box, and its gradient is injective. Each gradient coordinate increases strictly in its own coordinate and takes the endpoint values $1/2$ and $8$, independently of the other coordinate.

For any $q\in[1/2,8]^2$, minimize $V^*(x)-x\cdot q$ on $X$. At an interior coordinate the derivative vanishes. At a lower endpoint the derivative must be nonnegative but is $1/2-q_i\le0$. At an upper endpoint it must be nonpositive but is $8-q_i\ge0$. Thus $q=\nabla V^*(x)$ in every coordinate. The minimizer is unique. This proves surjectivity as well as injectivity, and continuity of the inverse follows by compactness.

\paragraph{Every possible deviation.}
For $y$ in the occupied square, the rule \eqref{eq:rule2} offers consumption $\min_z(V^*(z)-z\cdot q)$, which is positive. A type $x$ gets at most $V^*(x)$, with equality exactly at $q=\nabla V^*(x)$ by the preceding argument. At every other nonnegative earnings vector the rule offers zero consumption and utility at most zero. Opting out yields zero too. The prescribed choice is strictly better than each alternative. No tie-breaking discretion is necessary. Its mean tax is $1/2$ by the definition of $K$.

A common maximizing bundle for distinct types under \emph{any} optimum would support the unique indirect utility at two points. Strict convexity rules this out.

\paragraph{Other optimal taxes.}
For any implementing law, feasible consumption at every $y$ must be at most $\min_z(V^*(z)-z\cdot q)$. Equality is compulsory at selected bundles. For almost every type the selected bundle is the gradient, which fixes the tax at all chosen vectors in $[1,4]^2$ up to a set that a null set of types chooses. Off this square the authority may lower consumption, provided it preserves the selected offers.

For a continuous alternative, write $m(y)=\min_z(V^*(z)-z\cdot q(y))$ and offer consumption $\max(0,m(y)-\mathrm{dist}(y,[1,4]^2)^2)$ at every $y\ge0$. The deduction is strictly positive off the square and the floor there can give at most zero utility. This preserves all choices and makes the boundary marginal rates continuous from both sides.

\subsection{Existence by continuation from a polynomial}
\label{b:cont}
Set $k_i(t,p)=\frac14(t_i/p)^{3/2}$ and
\[
 A_i(t,p,j)=\tfrac34\sqrt{t_i/p}-k_i(t,p)j,\qquad
 F(v)=1+\diver B-e^{-v}=\sum_i A_i(t,v_i,v_{ii})-e^{-v}.
\]
The last equality uses two sources. Throughout the proof the subscript on a function of $t$ denotes a derivative unless explicitly used as a component index.

\paragraph{A finite input to the proof.}
The rational polynomial $z$ defined and verified in Section~\ref{b:arithmetic} has the prescribed normal derivatives. Write $R=F(z)$ and $\delta=3\cdot10^{-7}$. The following bounds hold on the entire square.
\begin{align}
 &-0.95\le z\le1.55,\quad z_i\ge 0.82,\quad 0.65\le z_i/t_i\le1.01,\notag\\
 &-2.1\le z_{ii}\le4,\quad z_{ii}+3z_i/t_i\ge1,\quad |z_{12}|\le 0.2,\quad
 |\partial^\beta z|\le1000\quad (|\beta|=3),\notag\\
 &\|R\|_\infty\le10^{-5},\qquad \|R\|_2\le\delta .
 \label{b:trial}
\end{align}
Consider $F(v)=\tau R$ with the same boundary data, starting at $\tau=1$, $v=z$, and ending at $\tau=0$. We work with $0\le\tau\le1$ while $p_i=v_i>0$ and
\begin{equation}
 h=v-z,\qquad \max_{i,j}\|h_{ij}\|_\infty\le 0.30 .
 \label{b:tube}
\end{equation}
At a maximum of $h$ its gradient vanishes, including on faces by the normal data, and $h_{ii}\le0$ by one-sided tests. Hence $(\tau-1)R\ge e^{-z}(1-e^{-h})$ there. The minimum gives the reverse inequality. Since $0.2(1-e^{-0.00006})>10^{-5}$, we get $\|h\|_\infty\le 0.00006$. Reflect $h$ evenly across all sides, with period two. The normal conditions and their tangential derivatives give a $C^2$ extension. Centered differences with step $s$ bound $|h_i|$ by $\|h\|_\infty/s+0.30s/2$. Optimizing gives $|h_i|<0.007$.

Along every segment from $\nabla z$ to $\nabla v$ the slope $p$ in coordinate $i$ therefore satisfies
\[
 p\ge 0.8,\qquad 0.64\le p/t_i\le1.02,\qquad 0.24\le k_i\le 0.50 .
\]
The exponential on the corresponding level segment is between $0.2$ and $2.6$. These bounds prevent any slope degeneracy. To keep the branch inside \eqref{b:tube} we need a second derivative estimate. A small error in levels alone would not suffice.

\subsection{Energy and bounds on the first derivatives}
\label{b:energy}
A bar denotes averaging the coefficient on the segment between the polynomial and the proposed solution. The fundamental theorem of calculus gives
\[
 -\sum_i\partial_i(\bar k_i h_i)+\bar w h=(\tau-1)R,\qquad
 \bar w=\int_0^1\exp(-z-sh)\dd s.
\]
Test with $h$. The boundary terms vanish, and Cauchy--Schwarz gives
\[
 0.24\|\nabla h\|_2^2+\E[\bar w h^2]\le\delta\|h\|_2 .
\]
It follows that $\|h\|_2\le5\delta$, $\|\nabla h\|_2\le 2.3\delta$ by maximizing $\delta u-0.2u^2$, and $\|\bar w h\|_2\le\sqrt{13}\,\delta$.

\paragraph{A square-integrable Hessian estimate.}
Subtract the two equations in nondivergence form. With $k_i=k_i(t,v_i)$,
\[
 -\sum_i k_i h_{ii}=f,\quad
 f=(\tau-1)R-\bar w h-\sum_i b_i h_i,\qquad
 b_i=\int_0^1 \partial_p A_i(t,z_i+sh_i,z_{ii})\dd s .
\]
Here $\partial_p A_i=\frac{3k_i}{2p}(j-p/t_i)$, so $|b_i|\le3.2$ and $|b|\le4.6$. Thus $\|f\|_2\le 15.2\delta$. The Fourier series of the reflection, with normalized measure on the period square, gives
\[
 H:=\left(\sum_{ij}\|h_{ij}\|_2^2\right)^{1/2}=\|\Delta h\|_2 .
\]
Subtract the constant coefficient $0.37$ in the principal part. Then
\begin{equation}
 (0.37-0.13\sqrt2)H\le\|f\|_2,\qquad H\le83\delta<0.000025 .
 \label{b:h2}
\end{equation}
\paragraph{Averaging at one small scale.}
Average $h_i$ over the square of radius $r=10^{-6}$ in the reflected domain. By \eqref{b:tube} this changes the value by at most $0.60r$. Modes have frequencies $\pi n$ for $n\in\mathbb Z^2$. On the shell $\|n\|_\infty=j\ge1$ the multiplier of averaging has magnitude at most $\min(1,1/(rj))$ by the sinc formula. The squared norm of the coefficient functional after taking out the Hessian weights is bounded by
\[
 \sum_{j\ge1}\frac{8j}{\pi^2j^2}\min(1,(rj)^{-2})
 \le\frac{8}{\pi^2}\left(1+\log(10^6)+\tfrac12\right)<16.
\]
Cauchy--Schwarz gives $\|h_i\|_\infty\le4H+10^{-6}<0.00011$. In particular $\|f\|_\infty<0.0009$. The reflected scalar coefficients and right side are taken by even reflection of their values on $D$. This convention leaves the equation for the reflected $h$ valid on the seams.

\subsection{Bounds on the second derivatives and the end of the continuation}
\label{b:heat}
On $D$, $\Lip(k_i)\le5$. Indeed its gradient norm is bounded by
$0.75[(1+4.3/0.8)^2+(0.5/0.8)^2]^{1/2}$. Also $\Lip(f)\le10^5$. To see this, use
$f=\tau R+e^{-v}-\sum_i A_i(t,v_i,z_{ii})$ and expand $R$. Each term $A_i$ here or in $R$ has gradient norm below $1000$ since $|\nabla z_{ii}|\le1000\sqrt2$, $k_i\le 0.5$, $|\nabla k_i|\le5$ and $|\nabla\sqrt{t_i/p_i}|<6$. Exponential terms have gradient norm below $10$. The bounds persist under reflection.

\paragraph{Freezing the coefficients.}
Fix a point $x$ of the reflected domain, put $A=\diag(k_i(x))$, and let $S_s$ be Gaussian convolution with covariance $2sA$, holding $A$ fixed when differentiating. Put $g(y)=\sum_i A_{ii}h_{ii}(y)$. Integration of the heat equation gives
\[
 h_{ij}(x)=\partial_{ij}S_T h(x)-\int_0^T\partial_{ij}S_s g(x)\dd s,\qquad T=10^{-6}.
\]
First integrate from positive time and use continuity of the Hessian. The following estimates give absolute integrability. The second derivative kernel has integral zero, absolute integral $\le3/s$, and absolute integral weighted by distance $\le4.2/\sqrt s$. In standard normal variables $Z$, its factor is $(Z_i Z_j-\mathbf1_{i=j})/(2s\sqrt{A_{ii}A_{jj}})$, whose numerator has second moment at most two. The displacement has second moment at most $2s$. This proves both bounds.

The time-$T$ term is at most $H(1+1/\sqrt{2\pi(0.24)T})<0.025$ by Fourier Cauchy--Schwarz, bounding the one-dimensional Gaussian sum by one plus its integral. Now $g(y)=-f(y)+\sum_i(k_i(x)-k_i(y))h_{ii}(y)$. The latter sum is at most $3|x-y|$ in magnitude. For $f$ use its Lipschitz bound up to $s_0=10^{-20}$ and its sup bound thereafter. Thus
\[
 |h_{ij}(x)|\le 0.025+8.4(3\sqrt T+10^5\sqrt{s_0})+3(0.0009)\log(T/s_0)<0.14 .
\]
\paragraph{Continuation.}
On homogeneous Neumann perturbations the linearization is $-\sum_i\partial_i(k_i\partial_i)+e^{-v}$. It is an isomorphism $C^{2,\alpha}\to C^{0,\alpha}$ for $0<\alpha<1$. For the principal part plus identity use even reflection on the torus, the maximum principle and the interior Schauder estimate along interpolation from $-\Delta+1$. Uniqueness preserves symmetry. Lower-order changes on the original box are compact and the kernel is zero by the energy identity. 

Let $I$ be the set of $\tau\in[0,1]$ for which $F(v)=\tau R$ has a solution $v\in C^{2,\alpha}$ with the normal data, $v_i>0$ and \eqref{b:tube}. Then $1\in I$. For $\tau\in I$ the estimates give $|h_{ij}|<0.14$ and $|h_i|<0.00011$, so solutions near $v$ in $C^{2,\alpha}$ still satisfy \eqref{b:tube}. With the invertible linearization, $I$ is open in $[0,1]$. For $\tau_n\in I$ with $\tau_n\to\tau$, the coefficients $k_i(t,v_i)$ and the right sides $f$ have Lipschitz constants at most $5$ and $10^5$ independent of $n$, so $h_n$ is bounded in $C^{2,\beta}$ for some $\beta>\alpha$, and a subsequence converges in $C^{2,\alpha}$ to a solution with \eqref{b:tube}. Thus $I$ is closed, and $0\in I$.

 The energy identity for differences gives uniqueness among all positive-slope solutions. Finally \eqref{b:trial} gives $M(v)\succeq(1-0.2-2(0.30)-3(0.007))I$, proving \eqref{b:curv}. \hfill$\square$

\subsection{Marginal rates: proof of Proposition~\ref{prop:rates}}\label{app:rates}
Let $x$ be the minimizing transformed type at an earnings vector in the interior of $[1,4]^2$. Differentiating the minimum gives
\[
 T_i=1+x_iy_i=1-\frac{y_i}{t_i^2},\qquad T_{12}=y_1y_2\bigl[(D_x^2V^*)^{-1}\bigr]_{12}.
\]
\paragraph{Signs of the rates.}
Let $w=e^{-v}$ and $k_i=\frac14(t_i/p_i)^{3/2}$. Fix $i$ and let $\varphi$ be smooth on $D$ and vanish near the two faces $t_i\in\{1,2\}$. Multiply $\dv B=w-1$ by $\partial_i\varphi$ and integrate. For $j\ne i$,
\[
 \int\partial_jB_j\,\partial_i\varphi=-\int B_j\,\partial_j\partial_i\varphi=\int\partial_iB_j\,\partial_j\varphi,
\]
because $B_j=0$ on $t_j\in\{1,2\}$ and $\varphi=0$ on $t_i\in\{1,2\}$. Since $\partial_iB_j=-k_jv_{ij}=(k_j/k_i)\,\partial_jB_i$,
\[
 \int\Bigl(\partial_iB_i\,\partial_i\varphi+\frac{k_j}{k_i}\,\partial_jB_i\,\partial_j\varphi\Bigr)=\int w\,p_i\,\varphi .
\]
By density this holds for every $\varphi\in H^1$ with zero trace on $t_i\in\{1,2\}$. The choice $\varphi=(B_i)_-=\max(-B_i,0)$ makes the left side nonpositive and the right side nonnegative, so $(B_i)_-=0$. After even reflection in $t_j$, the function $B_i\ge0$ is a weak
supersolution of an equation with continuous positive coefficients, and it is not identically zero because $wp_i>0$. The strong maximum principle gives $B_i>0$ for $1<t_i<2$, also on the faces of the other coordinate. As $T_i=2B_i/(t_i+2B_i)$, the rate lies strictly between $0$ and $1$ there and is $0$ on $t_i\in\{1,2\}$.

\paragraph{The sign of the interaction.}
Let $H_0=v_{12}$. It vanishes on all sides. Differentiating \eqref{eq:pde2} in distributions gives
\[
 -\sum_i\partial_{ii}(k_i H_0)+wH_0=w p_1p_2.
\]
For nonnegative smooth $g$ of compact interior support solve $-\sum k_i\psi_{ii}+w\psi=g$ with zero boundary data. Reflect $g$ oddly and the coefficients evenly in both coordinates. Periodic Schauder theory and the maximum principle as in Section~\ref{b:heat} give a $C^{2,\alpha}$ solution with the indicated symmetry and $\psi\ge0$ on $D$. Test the distributional identity with $\psi$ times a cutoff vanishing within distance $\epsilon$ of the sides and equal to one beyond $2\epsilon$. The first and second cutoff derivatives are $O(1/\epsilon)$ and $O(1/\epsilon^2)$. Since $\psi=O(\epsilon)$ and $H_0=O(\epsilon^\alpha)$ on the strip, the errors vanish. Thus $\int H_0 g\ge0$. Interior elliptic bootstrapping gives smoothness. An interior zero of $H_0\ge0$ contradicts the strictly positive right side at its minimum. Hence $v_{12}>0$ inside, and inversion gives $T_{12}<0$ there.

\subsection{The polynomial and the value}\label{app:poly}

\label{b:arithmetic}
\paragraph{Specifying the polynomial.}
Let $L_0=1$, $L_{j+1}(s)=\int_0^s r(1-r)T_j(2r-1)\dd r$ for $0\le j<26$, where $T_j$ is the Chebyshev polynomial. For $s=t-\one$ use
\[
 z(t)=\tfrac12(t_1^2+t_2^2)-1+
 \sum_{0\le i\le j\le26}
 \frac{a_{ij}}{2\cdot10^{14}}
 [L_i(s_1)L_j(s_2)+L_j(s_1)L_i(s_2)] .
\]
The 378 signed integers $a_{ij}$ are ordered by $i$ and then $j$, starting with $-90824603426074$. They are listed with the programs (Appendix~\ref{app:programs}). The formula enforces the normal derivatives exactly. The integers were found by a least-squares computation in floating point; the proof uses only the resulting rational polynomial and not how it was found.

\paragraph{How to check the inequalities.}
The program uses exact integer arithmetic and dyadic subdivision. On each tile put $s=((a+u)/m,(b+v)/m)$ with $|u|,|v|\le1$. Differentiate the full degree-28-in-each-variable array. Keep total degree 11, charging omitted absolute coefficient sums to the error. Every pair $(P,e)$ encloses the polynomial plus an error of magnitude at most $e$, with integers scaled by $10^{24}$. Each rounded coefficient costs at most one lattice unit. For products, add the omitted absolute products and $e\|Q\|_1+f\|P\|_1+ef$ in real units, using coefficient norms.

For powers $\pm1/2$ divide out the positive constant. For the exponential subtract the constant. For a remaining argument bounded by $b<1$ use the series through degree 11 and charge $b^{12}/(1-b)$ since the scalar coefficients have magnitudes at most one. Constant square roots use integer square roots with one unit of slack. For the constant exponential on $[-2,2]$, the degree-60 remainder is $\le9\cdot 2^{61}/61!$ and nested rounding costs at most $e^2$ units, covered together by ten units. A sign is certified when the constant covers all remaining terms and errors. For averages each odd power integrates to zero and each even power $j$ contributes $1/(j+1)$. Symmetry doubles off-diagonal tiles. The program sums area times the squared local residual bound before taking the square root.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Inverse half-width $m$ &64&128&256&512\\
Accepted tiles up to exchange &408&450&74&53\\\bottomrule
\end{tabular}
\end{center}
It obtains $\|R\|_\infty\le 0.000008038397$ and $\|R\|_2\le 0.000000231934$. The two additional integrated quantities satisfy
\[
 \begin{aligned}
 1.697673342456099&\le K_z:=\E[S(t,\nabla z)-z]-1/2\le1.697673342456130,\\
 1.000000000005266&\le Z_z:=\E e^{-z}\le1.000000000005267 .
 \end{aligned}
\]
\paragraph{Value bounds.} Put $\mathcal G(b)=\E[S(t,\nabla b)-b-e^{-b}]+1/2$ for functions $b$ with the prescribed normal data. It is concave in levels and slopes, $\mathcal G(v)=K$, and its derivative at such a $b$ in the direction $f$ is $-\E[F(b)f]$. So $v$ maximizes $\mathcal G$, and
$0\le K-\mathcal G(z)\le-\E[R h]\le5\delta^2$ by Section~\ref{b:energy}. Since $\mathcal G(z)=K_z+1-Z_z$, this proves the bounds in Theorem~\ref{thm:two}(e). In particular $v+K\ge-0.95-0.00006+K>0.74$.

\paragraph{Proof of Proposition~\ref{prop:explicit}.} Put $\widehat K=1.697673342456$. By \eqref{b:trial} the polynomial $z$ has positive slopes, the prescribed normal data and $M(z)\succeq(1-0.2)I$, and the argument of Section~\ref{app:impl} applies to $z$ in place of $v$. The receipts are $\frac12+K_z-\widehat K\ge\frac12$. The certainty equivalent is $\widehat K-\log Z_z$. The enclosures above and
$\log s\le s-1$ give a loss below $7\cdot10^{-13}$. The bill differs from that of the optimum by at most $\norm h_\infty+|K-\widehat K|\le.0000600001$, because minima preserve bounds in the maximum norm. The statement concerns the rule with exact minimization. \hfill$\square$

\section{Two sources: enclosure of the optimum with two derivatives}\label{app:enclosure}

This appendix proves Proposition~\ref{prop:numbers} and the bounds on $\bar G$ in Proposition~\ref{prop:revenue}. It does not use Appendix~\ref{app:two}. The economy is the benchmark economy with $d=2$; types are again denoted by $\theta$. We write
$a(\theta,p)=\theta^{3/2}p^{-1/2}-\theta$ for twice the flux, $v_i=a(\theta_i,\partial_iU)=\theta_iT_i/(1-T_i)$ and $g=e^{-U}/\lambda$ with $\lambda=\E e^{-U}$. The first-order system is then
\begin{align}
&\sum_{i}\partial_i\bigl[a(\theta_i,\partial_iU)\bigr]=2(g-1)\quad\text{in }\Theta,\label{c:EL}\\
&\partial_iU=\theta_i\quad\text{on the faces }\theta_i\in\{1,2\},\quad i=1,2.\label{c:BC}
\end{align}
Put $R(U)=\E[S(\theta,\nabla U)-U]$ and $W(U)=-\E e^{-U}$. Let $\cK^r$ be the set of functions $U\in W^{1,1}(\Theta)$ with $\partial_iU\ge0$ almost everywhere. The relaxed problem is
\begin{equation}\label{c:Pr}
 \max W(U)\quad\text{subject to}\quad U\in\cK^r,\ R(U)\ge\tfrac12 .
\end{equation}

\subsection{The relaxed problem}
\begin{lemma}\label{c:thm:relaxed}
\begin{enumerate}[label=(\roman*),nosep]
\item Problem \eqref{c:Pr} has a unique solution $U^r$. It belongs to $H^2(\Theta)$, satisfies \eqref{c:EL} almost everywhere and \eqref{c:BC} in the sense of traces, with $\lambda=\int e^{-U^r}$.
\item $0\le v_i\le6.35\,(\theta_i-1)(2-\theta_i)$. Hence $0\le T_i<0.53$ and $0.31\le\partial_iU^r\le\theta_i$.
\item $\partial_1\partial_2U^r\ge0$ almost everywhere: earnings from each source are nondecreasing, and the marginal rate on it is nonincreasing, in the productivity of the other source.
\item If $U^r\ge0$ and the curvature matrix of $U^r$ is positive semidefinite, then $U^r$ is the optimal utility $U^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $c(u)=2(1-e^{-u}/\lambda)$, so that \eqref{c:EL} reads $\sum_i\partial_i[a(\theta_i,\partial_iU)]=-c(U)$. Fix $\lambda>0$.

\paragraph{Step 1: a truncated problem and its $H^2$ solution.}
Let $p_0=0.05$. Let $\tilde a(\theta,\cdot)$ coincide with $a(\theta,\cdot)$ on $[p_0,3]$ and be extended affinely, with
matching slope, outside; then $\tilde a$ is $C^1$ with Lipschitz derivatives, $-\alpha_1\le\partial_p\tilde a\le-\alpha_0<0$,
and $\tilde a(\theta,\theta)=0$. Let $\tilde c=c$ on $[u_0,\infty)$, $u_0=-\log\lambda-4$, extended affinely with matching
slope below; $\tilde c$ is strictly increasing, $C^1$, and bounded above by $2$. With $Z=U-\tfrac12|\theta|^2$ and
$A_i(\theta_i,\zeta)=-\tilde a(\theta_i,\theta_i+\zeta)$, which is increasing in $\zeta$ with $A_i(\theta_i,0)=0$, consider
\[
\text{(T)}\qquad Z\in H^1(\Theta):\qquad\int_\Theta\sum_iA_i(\theta_i,\partial_iZ)\,\partial_i\phi+\int_\Theta\tilde c(U)\,\phi=0\quad\text{for all }\phi\in H^1(\Theta).
\]
Denote the left side by $\langle\mathcal T(Z),\phi\rangle$. The operator $\mathcal T:H^1\to(H^1)^*$ is Lipschitz and
strictly monotone, and $\langle\mathcal T(Z),Z\rangle\ge\alpha_0\|\nabla Z\|_{L^2}^2+c_1\|Z\|_{L^1}-c_2$ (because
$A_i(\theta,\zeta)\zeta\ge\alpha_0\zeta^2$ and $\tilde c$ has opposite signs at $\pm\infty$), which is positive outside
a ball of $H^1$ by the Poincar\'e--Wirtinger inequality. By the Browder--Minty theorem (T) has exactly one solution, and
the same holds in every finite-dimensional subspace, with a bound in $H^1$ that does not depend on the subspace. Let $V_N$ be spanned by $\cos(j\pi(\theta_1-1))\cos(l\pi(\theta_2-1))$, $j,l\le N$, and $Z_N\in V_N$
the Galerkin solution. $V_N$ is invariant under $\partial_k^2$, so $\phi=-\partial_k^2Z_N$ is admissible. Integrating by
parts in $\theta_k$, the boundary terms vanish: $A_k(\theta_k,\partial_kZ_N)=0$ on the faces $\theta_k\in\{1,2\}$ because
$\partial_kZ_N=0$ there, and for $i\ne k$, $\partial_i\partial_kZ_N=0$ there for the same reason. This gives
\[
\sum_i\int\partial_\zeta A_i\,(\partial_k\partial_iZ_N)^2=-\int\partial_\theta A_k(\theta_k,\partial_kZ_N)\,\partial_k^2Z_N-\int\tilde c'(U_N)(\theta_k+\partial_kZ_N)\,\partial_kZ_N .
\]
Since $\partial_\zeta A_i\ge\alpha_0$, $|\partial_\theta A_k(\theta,\zeta)|\le C|\zeta|$ and $0\le\tilde c'\le C$, and
$\|Z_N\|_{H^1}$ is bounded, $\|D^2Z_N\|_{L^2}\le C$ uniformly in $N$. A subsequence converges weakly in
$H^2$ and strongly in $H^1$ to the solution of (T). Hence $Z\in H^2(\Theta)$, $\partial_iZ=0$ on the faces
$\theta_i\in\{1,2\}$, the fluxes $\tilde v_i=\tilde a(\theta_i,\partial_iU)$ belong to $H^1$, vanish on those faces, and
$\partial_1\tilde v_1+\partial_2\tilde v_2=-\tilde c(U)$ a.e.

\paragraph{Step 2: crude bounds by comparison.} $U^\pm=\tfrac12|\theta|^2+\kappa^\pm$ with $\kappa^+=-\log\lambda-1$,
$\kappa^-=-\log\lambda-4$ are a super- and a subsolution of (T) (their fluxes vanish and $\tilde c(U^+)\ge0\ge\tilde c(U^-)$).
Testing the difference of the equations with $(U-U^+)^+$ and $(U^--U)^+$ and using monotonicity gives $U^-\le U\le U^+$.
So $\tilde c(U)=c(U)$ and $g:=e^{-U}/\lambda\le e^{4-|\theta|^2/2}$.

\paragraph{Step 3: maximum principle for the fluxes.} Let $\kappa=\partial_p\tilde a(\theta_2,\partial_2U)/\partial_p\tilde a(\theta_1,\partial_1U)$,
a measurable function with values in $[\alpha_0/\alpha_1,\alpha_1/\alpha_0]$. By the chain rule
$\partial_1\tilde v_2=\kappa\,\partial_2\tilde v_1$. For $w,\phi\in H^1(\Theta)$ with $w=0$ on the faces
$\theta_2\in\{1,2\}$ and $\phi=0$ on the faces $\theta_1\in\{1,2\}$, $\int(\partial_1w\,\partial_2\phi-\partial_2w\,\partial_1\phi)=0$
(for smooth functions the integral equals $\oint w\,\partial_{\mathrm{tan}}\phi$, which vanishes; then by density). Applying
this to $w=\tilde v_2$ and inserting $\partial_1\tilde v_1=-c(U)-\partial_2\tilde v_2$:
\begin{equation}\label{c:eq:vweak}
\int_\Theta\big[\partial_1\tilde v_1\,\partial_1\phi+\kappa\,\partial_2\tilde v_1\,\partial_2\phi\big]=\int_\Theta c'(U)\,\partial_1U\,\phi
\qquad\text{for all }\phi\in H^1(\Theta),\ \phi=0\text{ on }\theta_1\in\{1,2\}.
\end{equation}
\emph{Lower bound.} Take $\phi=(\tilde v_1)^-$. The left side is $-\int[(\partial_1\phi)^2+\kappa(\partial_2\phi)^2]$. On
$\{\tilde v_1<0\}$ we have $\partial_1U>\theta_1>0$, so the right side is nonnegative. Hence $\phi=0$:
$\tilde v_1\ge0$, i.e.\ $\partial_1U\le\theta_1$.
\emph{Upper bound.} Let $b(\theta_1)=\bar K(\theta_1-1)(2-\theta_1)$ and $\phi=(\tilde v_1-b)^+$. Subtracting
$\int b'\partial_1\phi=\int2\bar K\phi$ from \eqref{c:eq:vweak},
$\int[(\partial_1\phi)^2+\kappa(\partial_2\phi)^2]=\int(c'(U)\partial_1U-2\bar K)\phi$. On $\{\tilde v_1>b\}$,
$\partial_1U<\theta_1$ and $c'(U)=2g$, so the right side is nonpositive as soon as $\bar K\ge\sup g\,\theta_1$. With the
crude bound of Step~2, $\bar K=e^3$ works: $0\le\tilde v_1\le e^3(\theta_1-1)(2-\theta_1)$.

\paragraph{Step 4: the truncation is inactive; better constants.} One checks that
$a(\theta,p_0)>e^3(\theta-1)(2-\theta)$ on $[1,2]$; since $\tilde a$ is decreasing in $p$, Step~3 gives
$p_0<\partial_iU\le\theta_i<3$. So $U$ solves the original system, $U$ is continuous and nondecreasing, and
$U(\theta)-U(1,1)\le\tfrac12\sum_i(\theta_i^2-1)$. Integrating the equation, $\int e^{-U}=\lambda$, whence
$g\le(\int_1^2e^{-(\theta^2-1)/2}\dd\theta)^{-2}\le3.1701$. Repeating the upper bound of Step~3 with $\bar K=6.35\ge2\cdot3.1701$
gives (ii); the bounds on $T_i=v_i/(\theta_i+v_i)$ and on $\partial_iU=\theta_i^3/(\theta_i+v_i)^2$ follow by
maximizing over $\theta_i$.

\paragraph{Step 5: normalization, optimality, uniqueness.} By uniqueness in (T) and Steps~2--4 for every $\lambda$, the
solution for $\lambda$ is $U_1-\log\lambda$; since $R(U+\text{const})=R(U)-\text{const}$, exactly one $\lambda$ gives
$R=\tfrac12$. Call the solution $U^r$. For $V\in\mathcal K^r$ with $R(V)\ge\tfrac12$ the inequality for the supergradient of the concave functional $W+\lambda(R-\frac12)$ holds at $U^r$ (because $\partial_iU^r\ge0.31$), with $b_i=\tfrac\lambda2v_i^r\in H^1\cap L^\infty$
vanishing on the faces; integrating by parts, which is allowed because $W^{1,1}(\Theta)\subset L^2(\Theta)$ in two dimensions and the derivatives of $b_i$ are in $L^2$, and using the equation, the linear term vanishes, so
$W(V)\le W(U^r)$. Uniqueness follows from strict concavity of $W$. This proves (i).

\paragraph{Step 6: the mixed derivative.} Put $z=\partial_1\partial_2U^r\in L^2$,
$\beta_i=-\partial_pa(\theta_i,\partial_iU^r)\in[\beta_-,\beta_+]$, $0<\beta_-$. Take $\phi=\partial_1\partial_2w$ in the weak
form of the equation, with $w\in C^3(\Theta)$, $w=0$ on $\partial\Theta$. Integrating by parts (the boundary terms contain
$\partial_1^2w$ on $\theta_2\in\{1,2\}$, $\partial_2^2w$ on $\theta_1\in\{1,2\}$, or $w$, all zero) and using
$\partial_2v_1=-\beta_1z$, $\partial_1v_2=-\beta_2z$, $\partial_1\partial_2c(U)=-2g\,\partial_1U\partial_2U+2gz$:
\begin{equation}\label{c:eq:zweak}
\int_\Theta z\,\big(\beta_1\partial_1^2w+\beta_2\partial_2^2w-2gw\big)=-\int_\Theta2g\,\partial_1U^r\,\partial_2U^r\,w ,
\end{equation}
and by density this holds for all $w\in H^2(\Theta)\cap H^1_0(\Theta)$. Let
$\mathcal Mw=\beta_1\partial_1^2w+\beta_2\partial_2^2w-2gw$.
We claim that for every $\varphi\in L^2$, $\varphi\ge0$, there is $w\in H^2\cap H^1_0$ with $\mathcal Mw=-\varphi$ and
$w\ge0$. Then \eqref{c:eq:zweak} gives $\int z\varphi=\int2g\,\partial_1U^r\partial_2U^r\,w\ge0$ for all such $\varphi$,
i.e.\ $z\ge0$. \emph{Proof of the claim.} For $w\in H^2\cap H^1_0$ on the rectangle,
$\int\partial_1^2w\,\partial_2^2w=\int(\partial_1\partial_2w)^2$, so $\|D^2w\|_{L^2}\le\|\Delta w\|_{L^2}$. With
$\gamma=(\beta_1+\beta_2)/(\beta_1^2+\beta_2^2)$, $|\gamma(\beta_1\partial_1^2w+\beta_2\partial_2^2w)-\Delta w|\le\sqrt{1-\epsilon}\,|D^2w|$
where $\epsilon=2\beta_-\beta_+/(\beta_-^2+\beta_+^2)>0$ (in two dimensions the Cordes condition always holds). Hence
for the family $\mathcal L_s=(1-s)\Delta+s\gamma\mathcal M$, $s\in[0,1]$,
$\|\Delta w\|\le(1-\sqrt{1-\epsilon})^{-1}\allowbreak(\|\mathcal L_sw\|+C\|w\|)$; and $\|w\|_{L^\infty}\le C\|\mathcal L_sw\|_{L^2}$ by the
Aleksandrov--Bakelman--Pucci maximum principle for strong solutions, the zeroth-order coefficient being nonpositive
\citep[Theorem~9.1]{gt}. The method of continuity \citep[Theorem~5.2]{gt} gives solvability of $\gamma\mathcal Mw=-\gamma\varphi$,
and the same maximum principle applied to $-w$ gives $w\ge0$. This proves (iii).

\paragraph{Step 7: the relaxed solution and the optimum.} Let $V$ be the utility function of an admissible tax with $\E[S-V]\ge\frac12$, written as a function of $\theta$. It is locally Lipschitz inside $\Theta$, $V\ge0$, $\int V\le\frac{11}6$, and
$\sqrt{\theta_i^3p}-\frac12\theta_ip\le\theta_i^2-\frac14\theta_ip$ for $p\ge0$. Hence $\frac14\int\sum_i\theta_i\partial_iV\le\int\sum_i\theta_i^2-\int V-R(V)<\infty$, so $V\in W^{1,1}(\Theta)$ and $V\in\cK^r$. So the optimal welfare is at most $W(U^r)$. If the curvature matrix of $U^r$ is positive semidefinite, then $U^r$ is convex in $x$, and with $U^r\ge0$ it is
the utility function of an admissible tax, which then is optimal. This proves (iv).
\end{proof}

\subsection{The enclosure}
Let
\begin{equation}\label{c:ansatz}
 \hat U(\theta)=\tfrac12(\theta_1^2+\theta_2^2)+k+\sum_{j,l=0}^{32}\hat a_{jl}\,\psi_j(2\theta_1-3)\,\psi_l(2\theta_2-3),\qquad\psi_m=T_m-\Bigl(\frac m{m+2}\Bigr)^2T_{m+2},
\end{equation}
where $T_m$ are the Chebyshev polynomials. The symmetric array $\hat a$ consists of exact binary numbers that are listed with the programs, and $k$ is chosen such that $R(\hat U)=\frac12$. Since $\psi_m'(\pm1)=0$, $\hat U$ satisfies \eqref{c:BC} exactly.

\begin{lemma}[Enclosure; computer-assisted]\label{c:thm:convex}
$U^r\in C^{2,\alpha}(\Theta)$ for some $\alpha>0$, and on $\Theta$
\[
|U^r-\hat U|\le6.1\times10^{-7},\qquad|\partial_i(U^r-\hat U)|\le3.3\times10^{-5},\qquad|\partial_i\partial_j(U^r-\hat U)|\le5.4\times10^{-3} .
\]
The curvature matrix of $U^r$ is at least $1.021\,I$. Consequently $U^*=U^r$.
\end{lemma}

The rest of this appendix proves the lemma. In short: the first-order operator is strongly monotone, so the mean square of the residual of $\hat U$ bounds the error in $H^1$. The error solves an elliptic equation in two dimensions that is not in divergence form. Such an equation satisfies the Cordes condition, and
known norm bounds for the Beurling--Ahlfors transform give bounds on second derivatives in $L^p$ with $p=\frac{11}5$. The same estimate for the differentiated equation and Morrey's inequality give pointwise bounds on second derivatives.

\subsection{Setting}
Recall $a(\theta,p)=\theta^{3/2}p^{-1/2}-\theta$, and put
$\beta(\theta,p)=-\partial_pa=\tfrac12\theta^{3/2}p^{-3/2}$, $U=U^r$, $\lambda=\int_\Theta e^{-U}$, $g=e^{-U}/\lambda$.
Subscripts denote derivatives with respect to $\theta$. In non-divergence form \eqref{c:EL} reads
\begin{equation}\label{c:eq:nd}
\sum_i\beta(\theta_i,U_i)\,U_{ii}=\sum_i\partial_\theta a(\theta_i,U_i)+2(1-g)\qquad\text{a.e. in }\Theta .
\end{equation}
Let $\hat U$ be the polynomial of the lemma (additive constants play no role until Step~7 below), $\hat\lambda=\int e^{-\hat U}$,
$\hat g=e^{-\hat U}/\hat\lambda$, and let
\[
\bar r=\sum_i\partial_i\big[a(\theta_i,\hat U_i)\big]+2(1-\hat g)
\]
be its residual. $\hat U$ satisfies \eqref{c:BC} identically and is symmetric in $(\theta_1,\theta_2)$. Put
$s=\log(\hat\lambda/\lambda)$ and
\[
e=U-\hat U-s ,
\]
so that $\hat U+s$ has the same $\lambda$ as $U$, the same weights $\hat g$ and the same residual $\bar r$.
$\|\cdot\|_p$ is the norm of $L^p(\Theta)$, $|D^2w|=(w_{11}^2+2w_{12}^2+w_{22}^2)^{1/2}$, and $\mathbb T=(\R/2\mathbb Z)^2$.
A function on $\Theta$ is extended to $\mathbb T$ by reflection across the faces, evenly or oddly in each variable; an
extension that is even (odd) in $\theta_i$ is in $W^{2,q}(\mathbb T)$ when the function is in $W^{2,q}(\Theta)$ and its
derivative in $\theta_i$ (the function itself) vanishes on the faces $\theta_i\in\{1,2\}$. $L^p$ norms on $\mathbb T$ are
$4^{1/p}$ times those on $\Theta$.

\subsection{Regularity}
\begin{lemma}\label{c:lem:reg}
$U\in C^{2,\alpha}(\Theta)$ for some $\alpha\in(0,1)$ and $U\in W^{3,q}(\Theta)$ for every $q<\infty$. The even extension of
$e$ belongs to $W^{2,q}(\mathbb T)$, and so does the extension of $e_k$ that is odd in $\theta_k$ and even in the other
variable $(k=1,2)$.
\end{lemma}
\begin{proof}
Let $Z^\#$ be the even extension of $Z=U-\tfrac12|\theta|^2\in H^2(\Theta)$; it is in $H^2(\mathbb T)$ because
$\partial_iZ=0$ on the faces $\theta_i\in\{1,2\}$. Write $\vartheta_i(x)$ for the reflected coordinate (a Lipschitz
function of $x_i$) and $s_i$ for the even extension of $\partial_iZ$. By \eqref{c:eq:nd}, almost everywhere on $\mathbb T$,
\begin{equation}\label{c:eq:torus}
\sum_ib_i\,\partial_{x_i}^2Z^\#=h,\qquad b_i=\beta(\vartheta_i,\vartheta_i+s_i),\quad
h=\sum_i\big[\partial_\theta a(\vartheta_i,\vartheta_i+s_i)-b_i\big]+2(1-g^\#),
\end{equation}
with $\tfrac12\le b_i\le\beta_+$ and $h$ bounded (Lemma~\ref{c:thm:relaxed}(ii)).
\emph{(a) $Z^\#\in W^{2,p_1}(\mathbb T)$ for some $p_1>2$.} Let $\gamma=(b_1+b_2)/(b_1^2+b_2^2)$,
$\mathcal L_0=\Delta-1$ and $\mathcal Ew=\Delta w-\gamma\sum_ib_iw_{ii}$, so that
$|\mathcal Ew|\le\chi(w_{11}^2+w_{22}^2)^{1/2}$ with $\chi<1$ (see Lemma~\ref{c:lem:cordes}). The map
$\phi\mapsto(\partial_1^2,\partial_2^2)\mathcal L_0^{-1}\phi$ has norm at most one from $L^2(\mathbb T)$ to
$L^2(\mathbb T;\R^2)$ and is bounded on $L^4$; by the Riesz--Thorin theorem its norm on $L^p$ tends to one as
$p\downarrow2$. Hence, for $p\in\{2,p_1\}$ with $p_1>2$ close to $2$, $\mathcal E\mathcal L_0^{-1}$ is a contraction of
$L^p(\mathbb T)$, and $\mathcal L_0-\mathcal E$ is an isomorphism of $W^{2,p}(\mathbb T)$ onto $L^p(\mathbb T)$. Since
$(\mathcal L_0-\mathcal E)Z^\#=\gamma h-Z^\#\in L^{p_1}$, the solution in $W^{2,p_1}$ coincides with $Z^\#$ by uniqueness in
$H^2$.
\emph{(b) H\"older regularity.} By (a), $\nabla Z^\#\in C^{0,\alpha}(\mathbb T)$ with $\alpha=1-2/p_1$; then $s_i$, $b_i$ and
$h$ are in $C^{0,\alpha}(\mathbb T)$, and \citep[Chapter~9]{gt} gives $Z^\#\in C^{2,\alpha}(\mathbb T)$.
\emph{(c) Third derivatives.} Now $\partial_iZ$ is $C^{1,\alpha}$ and vanishes on the faces $\theta_i\in\{1,2\}$, so its even
extension $s_i$ is Lipschitz; hence $b_i$ and $h$ are Lipschitz on $\mathbb T$, and \citep[Chapter~9]{gt} gives
$Z^\#\in W^{3,q}_{\mathrm{loc}}$ for every $q<\infty$. The statements about $e$ and $e_k$ follow, because $\hat U-\tfrac12|\theta|^2$ is
a polynomial with vanishing normal derivatives on the faces, $e_k=0$ on the faces $\theta_k\in\{1,2\}$, and
$\partial_je_k=\partial_ke_j=0$ on the faces $\theta_j\in\{1,2\}$, $j\ne k$.
\end{proof}

\subsection{Three inequalities}
\begin{lemma}[Cordes estimate in $L^p$]\label{c:lem:cordes}
Let $b_1,b_2$ be measurable on $\mathbb T$ with $0<b_-\le b_i\le b_+$,
\[
\chi=\operatorname*{ess\,sup}\frac{|b_1-b_2|}{(b_1^2+b_2^2)^{1/2}},\qquad\gamma=\frac{b_1+b_2}{b_1^2+b_2^2},\qquad
K_p=\Big(\frac{7}{\sqrt2}\Big)^{2-4/p}\quad(2\le p\le4).
\]
If $\chi K_p<1$, then for every $w\in W^{2,p}(\mathbb T)$
\[
\big\||D^2w|\big\|_{L^p(\mathbb T)}\le\frac{K_p}{1-\chi K_p}\,\big\|\gamma\,(b_1w_{11}+b_2w_{22})\big\|_{L^p(\mathbb T)} .
\]
\end{lemma}
\begin{proof}
Pointwise, $\gamma(b_1w_{11}+b_2w_{22})-\Delta w=(\gamma b_1-1)w_{11}+(\gamma b_2-1)w_{22}$ and
$(\gamma b_1-1)^2+(\gamma b_2-1)^2=(b_1-b_2)^2/(b_1^2+b_2^2)$, so
$|\gamma(b_1w_{11}+b_2w_{22})-\Delta w|\le\chi\,(w_{11}^2+w_{22}^2)^{1/2}\le\chi|D^2w|$. Let $f=\Delta w$ and
$Sf=w_{11}-w_{22}+2\mathrm i\,w_{12}$; then $|D^2w|^2=\tfrac12(|f|^2+|Sf|^2)$. $S$ is the Fourier multiplier
$(k_1+\mathrm ik_2)^2/|k|^2$, the periodic version of the adjoint of the Beurling--Ahlfors transform, whose norm on
$L^q(\R^2)$ is at most $2(\max\{q,q'\}-1)$ \citep{nv}. The same bound holds on $\mathbb T$ by transference \citep[Chapter~VII, Section~3]{sw}. To apply it at the frequency $0$, where the multiplier $m(\xi)=(\xi_1+\mathrm i\xi_2)^2/|\xi|^2$ is not continuous, put $m(0)=0$ and take a radial mollifier $\varphi_\epsilon$. The continuous multiplier $m*\varphi_\epsilon$ has on $L^q(\R^2)$ at most the norm of $m$, and by transference so has its restriction to the lattice on $L^q(\mathbb T)$. As $\epsilon\to0$, $m*\varphi_\epsilon\to m$ at every lattice point (at $0$ because $m$ has mean zero on circles), and the bound passes to the limit on trigonometric polynomials. So the operator $f\mapsto2^{-1/2}(f,Sf)$ has norm at most $1$ from $L^2(\mathbb T)$ to $L^2(\mathbb T;\mathbb C^2)$
and at most $7/\sqrt2$ from $L^4$ to $L^4$, and by the Riesz--Thorin theorem for Hilbert-space-valued functions
\citep[Theorem~5.1.2]{bl} at most $K_p$ on $L^p$: $\||D^2w|\|_p\le K_p\|f\|_p$. Therefore
$\|f\|_p\le\|\gamma(b_1w_{11}+b_2w_{22})\|_p+\chi K_p\|f\|_p$.
\end{proof}
\noindent In two dimensions $\chi<1$ for every uniformly elliptic diagonal operator; this is the Cordes condition \citep{talenti}.

\begin{lemma}\label{c:lem:morrey}
(a) For $w\in W^{1,p}(\Theta)$, $p>2$, and $p'=p/(p-1)$:
$\ \sup_\Theta|w-\int_\Theta w|\le C_M(p)\,\|\nabla w\|_p$ with $C_M(p)=\big(2\pi^{p'/2}/(2-p')\big)^{1/p'}$.
(b) For $w\in H^1(\Theta)$: $\ \|w\|_4^2\le2\|w\|_2\|\nabla w\|_2+\|w\|_2^2$.
\end{lemma}
\begin{proof}
(a) $\Theta$ is convex with diameter $\sqrt2$ and area $1$, so $|w(x)-\int w|\le\int_\Theta|x-y|^{-1}|\nabla w(y)|\dd y$
\citep[Lemma~7.16]{gt}. By H\"older's inequality and because $\int_\Theta|x-y|^{-p'}\dd y$ is at most the integral of
$|y|^{-p'}$ over the disc of area one, which is $2\pi^{p'/2}/(2-p')$, the claim follows.
(b) For $\phi\in W^{1,1}(0,1)$, $\sup|\phi|\le\int|\phi'|+\int|\phi|$. Applied to $w^2$ in each variable,
$\int_\Theta w^4\le\int\sup_{\theta_1}w^2\,\dd\theta_2\cdot\int\sup_{\theta_2}w^2\,\dd\theta_1\le(2\|w\|_2\|w_1\|_2+\|w\|_2^2)(2\|w\|_2\|w_2\|_2+\|w\|_2^2)$.
\end{proof}

\subsection{The error equations}
Subtracting from \eqref{c:eq:nd} the same identity for $\hat U+s$, which holds with $\hat g$ in place of $g$ and with $-\bar r$ added on the right, gives
\begin{equation}\label{c:eq:F0}
\begin{aligned}
\sum_i\beta(\theta_i,U_i)\,e_{ii}=F_0:={}&\sum_i\big[\partial_\theta a(\theta_i,U_i)-\partial_\theta a(\theta_i,\hat U_i)\big]
-\sum_i\big[\beta(\theta_i,U_i)-\beta(\theta_i,\hat U_i)\big]\hat U_{ii}\\
&-2(g-\hat g)+\bar r .
\end{aligned}
\end{equation}
Differentiating \eqref{c:eq:nd} in $\theta_k$ (Lemma~\ref{c:lem:reg}),
\begin{align*}
\sum_i\beta(\theta_i,U_i)U_{iik}=Q_k[U]:={}&a_{\theta\theta}(\theta_k,U_k)+\sum_ia_{\theta p}(\theta_i,U_i)U_{ik}
-\beta_\theta(\theta_k,U_k)U_{kk}\\
&-\sum_i\beta_p(\theta_i,U_i)U_{ik}U_{ii}+2gU_k ,
\end{align*}
and the same for $\hat U+s$ with $Q_k[\hat U]-\partial_k\bar r$ on the right. Hence
\begin{equation}\label{c:eq:Fk}
\sum_i\beta(\theta_i,U_i)\,\partial_i^2(e_k)=F_k:=Q_k[U]-Q_k[\hat U]+\partial_k\bar r-\sum_i\big[\beta(\theta_i,U_i)-\beta(\theta_i,\hat U_i)\big]\hat U_{iik}.
\end{equation}
The extensions of Lemma~\ref{c:lem:reg} satisfy \eqref{c:eq:F0} and \eqref{c:eq:Fk} on $\mathbb T$ with reflected coefficients
and right-hand sides, so Lemma~\ref{c:lem:cordes} applies with $b_i=\beta(\theta_i,U_i)$ and all norms taken on $\Theta$.

Let $\mathcal R$ be a set of pairs $(\theta,p)$ that contains $(\theta_i,U_i)$, $(\theta_i,\hat U_i)$ and the segment
between them, for all points of $\Theta$ and $i=1,2$, and put
\begin{align*}
A_1&=\sup_{\mathcal R}\tfrac34\theta^{1/2}p^{-3/2},&A_2&=\sup_{\mathcal R}\tfrac98\theta^{1/2}p^{-5/2},&
A_3&=\sup_{\mathcal R}\tfrac38\theta^{-1/2}p^{-3/2},\\
B_1&=\sup_{\mathcal R}\tfrac34\theta^{3/2}p^{-5/2},&B_2&=\sup_{\mathcal R}\tfrac{15}8\theta^{3/2}p^{-7/2},
\end{align*}
which bound $|a_{\theta p}|=|\beta_\theta|$, $|a_{\theta pp}|$, $|a_{\theta\theta p}|$, $|\beta_p|$ and $|\beta_{pp}|$. Let
$S_1,S_2,S_{12},S_3$ bound $|\hat U_i|$, $|\hat U_{ii}|$, $|\hat U_{12}|$ and all third derivatives of $\hat U$, and let
$g_*\ge\max\{g,\hat g\}$. Since $g-\hat g=\hat g(e^{-e}-1)$, the mean value theorem gives
\begin{align}
|F_0|&\le(A_1+B_1S_2)(|e_1|+|e_2|)+2g_*|e|+|\bar r|,\label{c:eq:F0b}\\
|F_k|&\le A_3|e_k|+A_1\big(\textstyle\sum_i|e_{ik}|+|e_{kk}|\big)+A_2\Bigl(\textstyle\sum_i|e_i||\hat U_{ik}|+|e_k||\hat U_{kk}|\Bigr)\notag\\
&\quad+B_1\textstyle\sum_i\big(|e_{ik}||e_{ii}|+|e_{ik}||\hat U_{ii}|+|\hat U_{ik}||e_{ii}|\big)\notag\\
&\quad+B_2\textstyle\sum_i|e_i||\hat U_{ik}||\hat U_{ii}|+B_1S_3\textstyle\sum_i|e_i|+2g_*(|e_k|+S_1|e|)+|\partial_k\bar r| .\label{c:eq:Fkb}
\end{align}
By the triangle inequality in $L^p$, the norms of the three groups of terms without derivatives $e_{ij}$ and with the factors $A_2$, $B_2$, $S_3$ are at most $A_2(2S_2+S_{12})$, $B_2(S_2^2+S_{12}S_2)$ and $2B_1S_3$ times $\max_i\|e_i\|_p$.

\subsection{The chain}
The certified data of $\hat U$, computed as described in Section~\ref{c:sec:c2data}, are
\begin{gather*}
\|\bar r\|_2\le2.11\times10^{-8},\qquad\|\partial_k\bar r\|_2\le1.30\times10^{-5},\qquad\sup|\bar r|\le0.096,\qquad\sup|\partial_k\bar r|\le4.77,\\
\iota\le2.1\times10^{-3},\qquad S_1=2.0002,\qquad S_2=3.626,\qquad S_{12}=0.1812,\qquad S_3=23.25,\\
0.2219\le\hat g\le2.4800,\qquad\sup\hat g\,\theta_i\le2.4959,\qquad\hat M\ge1.032\,I ,
\end{gather*}
where $\hat M$ is the curvature matrix of $\hat U$. The constants produced by the chain are in Table~\ref{c:tab:chain}. We
write $p=\tfrac{11}5$, $\vartheta=2-\tfrac4p=\tfrac2{11}$ (so that $\|w\|_p\le\|w\|_2^{1-\vartheta}\|w\|_4^{\vartheta}$),
$K_p\le1.3375$, $C_M(p)\le6.875$, $C_M(4)\le4.041$.

\emph{Step 1: $H^1$.} The weak forms of \eqref{c:EL} for $U$ and for $\hat U+s$ differ by $\int\bar r\phi$ (integrate by
parts; the boundary terms vanish because $\hat U$ satisfies \eqref{c:BC}). Testing with $\phi=e$,
\[
\int_\Theta\sum_i\beta(\theta_i,\xi_i)\,e_i^2+2\int_\Theta\frac{e^{-\xi}}{\lambda}\,e^2=-\int_\Theta\bar r\,e
\]
with $\xi_i$ between $U_i$ and $\hat U_i$ and $\xi$ between $U$ and $\hat U+s$. Since $U_i\le\theta_i$ and
$\hat U_i\le(1+\iota)\theta_i$, the first coefficient is at least $\beta_{\rm seg}=\tfrac12(1+\iota)^{-3/2}$; the second
is at least $g_{\rm low}=\min\{\inf g,\inf\hat g\}$. Hence
\begin{equation}\label{c:eq:h1}
\|e\|_2\le\delta_0:=\frac{\|\bar r\|_2}{2g_{\rm low}},\qquad\|\nabla e\|_2\le\delta_1:=\frac{\|\bar r\|_2}{(8g_{\rm low}\beta_{\rm seg})^{1/2}} .
\end{equation}
A priori $g\ge e^{-3}$: $U(2,2)-U(1,1)\le3$ and $\lambda\le e^{-U(1,1)}$ by Lemma~\ref{c:thm:relaxed}(ii), so $g(\theta)\ge e^{-(U(\theta)-U(1,1))}\ge e^{-3}$.

\emph{Step 2: a crude $H^2$ bound and $\sup|e|$.} By Lemma~\ref{c:thm:relaxed}(ii), $0.31\le U_i\le\theta_i$ and
$g\le3.1701$; so one can take $\mathcal R=\{p\ge0.31\}$, $\beta(\theta_i,U_i)\in[\tfrac12,\beta_+]$ with
$\beta_+=\sqrt2\cdot0.31^{-3/2}$, $\chi\le(\beta_+-\tfrac12)/(\beta_+^2+\tfrac14)^{1/2}\le0.9373$ and
$\gamma\le2$; in \eqref{c:eq:F0b}, $A_1\le\tfrac34\sqrt2\cdot0.31^{-3/2}$, $B_1\le\tfrac34\,2^{3/2}\cdot0.31^{-5/2}$ and
$g_*\le3.1701$. Lemma~\ref{c:lem:cordes} with $p=2$ ($K_2=1$), \eqref{c:eq:F0b} and \eqref{c:eq:h1} give
$\||D^2e|\|_2\le3.7\times10^{-4}$. By Lemma~\ref{c:lem:morrey}(b), $\|e_i\|_4^2\le2\delta_1\||D^2e|\|_2+\delta_1^2$, and by
Lemma~\ref{c:lem:morrey}(a) with $p=4$,
\[
\sup|e|\le\|e\|_2+C_M(4)\,\big(\|e_1\|_4+\|e_2\|_4\big)\le m_1:=4.8\times10^{-5} .
\]

\emph{Step 3: a barrier.} Now $g=\hat g\,e^{-e}\le e^{m_1}\hat g$, so $\sup_\Theta g\,\theta_i\le K_b:=e^{m_1}\sup\hat g\,\theta_i\le2.4960$,
and the comparison argument in Step~3 of the proof of Lemma~\ref{c:thm:relaxed} gives
$0\le v_i\le b(\theta_i):=K_b(\theta_i-1)(2-\theta_i)$, that is, $\theta_i^3/(\theta_i+b(\theta_i))^2\le U_i\le\theta_i$.
On this range $\beta(\theta_i,U_i)\le\sup_\theta(\theta+b)^3/(2\theta^3)$, which gives $\chi\le0.6216$, and the constants in
\eqref{c:eq:F0b} can be taken as the larger of their values on this range and on the range of $\hat U_i$:
$A_1\le1.600$, $B_1\le3.222$. Also $g_{\rm low}\ge e^{-m_1}\inf\hat g$ and $g_*\le e^{m_1}\sup\hat g$ in \eqref{c:eq:h1}.

\emph{Step 4: $L^p$ bounds and $\sup|\nabla e|$.} With these constants, Lemma~\ref{c:lem:cordes} for $p=2$ bounds
$\||D^2e|\|_2$; Lemma~\ref{c:lem:morrey}(b) bounds $\|e_i\|_4$ and $\|e\|_4$; interpolation gives $\|e_i\|_p$ and
$\|e\|_p$; $\|\bar r\|_p\le\|\bar r\|_2^{2/p}\sup|\bar r|^{1-2/p}$; and Lemma~\ref{c:lem:cordes} for $p=\tfrac{11}5$, which
applies because $\chi K_p\le0.6216\cdot1.3375<1$, bounds $\||D^2e|\|_p$. Lemma~\ref{c:lem:morrey}(a) then gives
\[
\sup|e_i|\le\|e_i\|_2+C_M(p)\,\||D^2e|\|_p\le1.5\times10^{-4} .
\]

\emph{Step 5: the sharp range.} Hence $U_i\in[\hat U_i-\varepsilon,\hat U_i+\varepsilon]$ with $\varepsilon=1.5\times10^{-4}$, and
$\mathcal R$ can be taken as the corresponding neighborhood of the graph of $\hat U_i$. Repeating Steps~1 and 4 on this
range (twice, the second time with the smaller $\varepsilon$ just obtained) gives the constants of the third column of
Table~\ref{c:tab:chain}, in particular
\begin{equation}\label{c:eq:step5}
\begin{gathered}
\|e\|_2\le4.8\times10^{-8},\qquad\|\nabla e\|_2\le2.3\times10^{-8},\qquad\||D^2e|\|_2\le\varepsilon_2:=1.6\times10^{-6},\\
\||D^2e|\|_p\le\varepsilon_{2,p}:=4.8\times10^{-6},\qquad\sup|e_i|\le\varepsilon_\infty:=3.3\times10^{-5} .
\end{gathered}
\end{equation}

\emph{Step 6: third derivatives and $\sup|D^2e|$.} Let $\eta=\sup_\Theta\max_{i,j}|e_{ij}|$, finite by
Lemma~\ref{c:lem:reg}. In \eqref{c:eq:Fkb} the only term that is not linear in $e$ is bounded by $2B_1\eta\,|D^2e|$; using
$\sum_i|e_{ik}|\le\sqrt{3/2}\,|D^2e|$, $|e_{ii}|\le|D^2e|$ and $|e_{12}|\le|D^2e|/\sqrt2$,
\begin{align*}
\|F_k\|_p&\le\mathcal T+2B_1\varepsilon_{2,p}\,\eta,\\
\mathcal T&=\big[A_3+A_2(2S_2+S_{12})+B_2(S_2^2+S_{12}S_2)+2g_*+2B_1S_3\big]\max_i\|e_i\|_p+2g_*S_1\|e\|_p\\
&\quad+\big[(1+\sqrt{3/2})A_1+B_1(2S_2+S_{12}+S_2/\sqrt2)\big]\varepsilon_{2,p}\\
&\quad+\|\partial_k\bar r\|_2^{2/p}\sup|\partial_k\bar r|^{1-2/p}\ \le\ 1.4\times10^{-4} .
\end{align*}
Lemma~\ref{c:lem:cordes} applied to the extension of $e_k$ gives
$\||D^2e_k|\|_p\le c\,\|F_k\|_p$ with $c=\sup\gamma\cdot K_p/(1-\chi K_p)\le5.957$. Finally $e_{kk}$ has mean zero on
$\Theta$ (because $e_k=0$ on the faces $\theta_k\in\{1,2\}$) and $|\int e_{12}|\le\varepsilon_2/\sqrt2$, so
Lemma~\ref{c:lem:morrey}(a) gives
\[
\eta\le\frac{\varepsilon_2}{\sqrt2}+C_M(p)\,c\,\big(\mathcal T+2B_1\varepsilon_{2,p}\,\eta\big)\le5.39\times10^{-3}+6.0\times10^{-4}\,\eta,
\qquad\text{hence}\qquad\eta\le5.4\times10^{-3} .
\]

\emph{Step 7: conclusion.} The curvature matrices of $U$ and $\hat U$ differ by the matrix with diagonal entries
$3e_i/\theta_i+e_{ii}$ and off-diagonal entry $e_{12}$, whose norm is at most $3\varepsilon_\infty+2\eta$. Since that of
$\hat U$ is at least $1.032\,I$, that of $U$ is at least $1.021\,I$. For the bound on $|U-\hat U|$: $R(U)=\tfrac12$ and
$|R(U)-R(\hat U+s)|\le\sup\tfrac12|v_i|\,(\|e_1\|_1+\|e_2\|_1)+\|e\|_1\le0.6\cdot2\|\nabla e\|_2+\|e\|_2$, so, when
$R(\hat U)=\tfrac12$, $|s|$ is at most this number and $|U-\hat U|\le\sup|e|+|s|\le6.1\times10^{-7}$. Here $\frac12|v_i|\le0.6$ on the segment between the two gradients is one of the certified inequalities. In particular $U\ge\hat U(1,1)-6.1\times10^{-7}>0.78$, and Lemma~\ref{c:thm:relaxed}(iv) gives $U^*=U^r$. \qed

\begin{table}[ht]\centering\small
\caption{Certified constants in the proof of Lemma~\ref{c:thm:convex} (upper bounds unless stated; degree 32, $p=\tfrac{11}5$).
The three columns are the a priori range of Step~2, the barrier range of Steps~3--4 and the sharp range of Steps~5--6.}\label{c:tab:chain}
\begin{tabular}{lccc}\toprule
 & a priori & barrier & sharp\\\midrule
$\|e\|_2$ & $2.2\times10^{-7}$ & $4.8\times10^{-8}$ & $4.8\times10^{-8}$\\
$\|\nabla e\|_2$ & $4.8\times10^{-8}$ & $2.3\times10^{-8}$ & $2.3\times10^{-8}$\\
$\chi$ & 0.9373 & 0.6216 & 0.4058\\
$\sup\gamma$ & 2 & 2 & 2.0364\\
$A_1,\ B_1$ & -- & 1.600,\ 3.222 & 1.044,\ 1.536\\
$A_2,\ A_3,\ B_2$ & -- & -- & 1.813,\ 0.436,\ 4.382\\
$\||D^2e|\|_2$ & $3.7\times10^{-4}$ & -- & $1.6\times10^{-6}$\\
$\||D^2e|\|_p$ & -- & -- & $4.8\times10^{-6}$\\
$\sup|e_i|$ & -- & $1.5\times10^{-4}$ & $3.3\times10^{-5}$\\
$\sup|e|$ & $4.8\times10^{-5}$ & -- & $5.4\times10^{-7}$\\\bottomrule
\end{tabular}
\end{table}

\subsection{The certified data}\label{c:sec:c2data}
All inputs are properties of the explicit polynomial $\hat U$ and are evaluated in ball
arithmetic (Arb, 192 bits).
\emph{Norms.} $\hat\lambda$, $\|\bar r\|_2^2$ and $\|\partial_k\bar r\|_2^2$ are integrals of analytic functions, computed
by a tensor Gauss--Legendre rule on $32^2$ boxes with 16 nodes per box and
direction, the remainder being bounded through the Bernstein ellipse with parameter $4$ from exact local Taylor
expansions (the remainders are below $10^{-15}$). If $f$ is analytic and bounded by $M_f$ on the Bernstein ellipse with parameter $\rho$ of an interval of half-length $h$, its Chebyshev truncation of degree $n$ has error at most $2M_f\rho^{-n}/(\rho-1)$ \citep[Theorem~8.2]{atap}, so a Gauss rule with $m$ points has error at most $8hM_f\rho^{-(2m-1)}/(\rho-1)$. 
\emph{Ranges.} $\hat U$ and its derivatives up to order two are enclosed on $256^2$ cells by their values at the cell
centres and Lipschitz constants, the latter and the third derivatives being enclosed on $32^2$ boxes by Taylor
expansion. All the suprema and infima in Table~\ref{c:tab:chain}, including $A_j$, $B_j$, $\chi$ and $\sup\gamma$ on the
range $\hat U_i\pm\varepsilon$, are taken over these cells.
\emph{Curvature.} The smallest eigenvalue of $[[m_1,z],[z,m_2]]$ is nondecreasing in $m_1$, $m_2$ and nonincreasing in
$|z|$, so it is bounded below by its value at the lower ends of the enclosures of $m_1$, $m_2$ and the upper end of that
of $|z|$. At $\lth$ the curvature matrix equals $2(3-\hat g(\lth))I$ up to the residual. On the 27 cells where the bound just described falls below the smallest eigenvalue there, the cell is cut into $32^2$ pieces on which the fields are enclosed from the Taylor expansion of $\hat U$ at the
centre of the cell. This raises the bound from $0.999$ to $1.032$.
\emph{Arithmetic.} The chain itself is evaluated in ball arithmetic, an upper bound being extracted after every step.

\subsection{Proof of Proposition~\ref{prop:numbers}}\label{app:numbers}
The enclosures of $\hat U$, $\hat U_i$ and $\hat g$ on $1024^2$ cells, widened by the radii of Lemma~\ref{c:thm:convex}, give (c) and (d) and the values of $U^*$ at the corners. By \eqref{c:BC}, $y_i^*=\theta_i^2$ at a corner, hence $T^*=\frac12\sum_i\theta_i^2-U^*$ there, which gives the three tax payments in (b). For the bounds that hold for every type, note that on the range of the optimum
$T^*=\sum_i(y_i-\frac12y_i^2/\theta_i^2)-U^*$, so $\partial T^*/\partial\theta_j=\sum_iT_i\,\partial y_i^*/\partial\theta_j$. All factors are nonnegative: $T_i\ge0$ by Lemma~\ref{c:thm:relaxed}(ii), the cross derivatives of $y^*$ by (iii), and the own derivatives because $V^*$ is convex in $x$. Hence $T^*(1,1)\le T^*\le T^*(2,2)$. The certified intervals behind (a) and (b) have length $1.3\cdot10^{-6}$:
$U^*(1,1)\in[0.7894267,0.7894280]$, which gives the interval for $\bar G$. \hfill$\square$

\section{Proofs for Section~\ref{sec:aversion}}\label{app:aversion}

\subsection{The corner bound: proof of Proposition~\ref{prop:corner}}\label{app:corner}
For a type $\theta$ with earnings $y$ the marginal rate is $T_i=1-y_i^{1/\varepsilon_i}\theta_i^{-(1+1/\varepsilon_i)}$. The derivative of the surplus with respect to $\partial V/\partial\theta_i$ is
\[
 \phi_i=\frac{\varepsilon_i}{1+\varepsilon_i}\,\frac{\theta_iT_i}{1-T_i}.
\]
A multiplier $\lambda\ge0$ for the revenue requirement exists because the problem is concave and revenue above $G$ is feasible. Since $V>0$, constants may be added with both signs, so $\lambda=\E\Phi'(V)>0$. Let $h\in C^2$ be supported near $\underline\theta$, not necessarily zero on the faces. For small $|\epsilon|$ the function $V+\epsilon h$ is convex, nondecreasing and positive. Hence
\[
 \E[\Phi'(V)h]-\lambda\E h+\lambda\,\E\sum_i\phi_i\,\partial_ih=0 .
\]
Put $g=\Phi'(V)/\lambda$. Integration by parts gives
\begin{equation}\label{eq:gfoc}
 \sum_i\partial_i(f\phi_i)=(g-1)f\ \text{ near }\underline\theta,\qquad\phi_i=0\ \text{ on }\{\theta_i=\underline\theta_i\} .
\end{equation}
The same equation on all of $\Theta$, with $\phi_i=0$ on both faces of source $i$, is what we call the first-order system. At $\underline\theta$ all $\phi_i$ vanish, hence all $T_i$, and \eqref{eq:gfoc} reads
\[
 \omega-1=\sum_i\frac{\varepsilon_i}{1+\varepsilon_i}\,\underline\theta_i\,\partial_iT_i .
\]
Convexity in $x$ makes $y_i$ nondecreasing in $\theta_i$. Since $\log y_i=\varepsilon_i\log(1-T_i)+(1+\varepsilon_i)\log\theta_i$,
\[
 \partial_i\log y_i=\frac{1+\varepsilon_i}{\theta_i}-\frac{\varepsilon_i\,\partial_iT_i}{1-T_i}\ge0,
\]
which at $\underline\theta$ bounds every term of the sum by one, strictly if the Hessian is positive definite. So $\omega\le d+1$ for a convex solution of the first-order system, and $\omega<d+1$ in the first statement. \hfill$\square$

\subsection{The relaxed solution: proof of Proposition~\ref{prop:relaxed}}\label{app:relaxedgamma}
In the rest of this appendix $t=\theta$ is the type, $D=[1,2]^d$, $p_i=\partial_iv$, $B_i=\frac12(t_i^{3/2}/\sqrt{p_i}-t_i)$, $k_i=t_i^{3/2}/(4p_i^{3/2})$, and $w_v=e^{-\gamma v}/\int_De^{-\gamma v}$. The solution $v$ is normalized to mean zero, unless something else is said. By Proposition~\ref{prop:foc}(i) a classical solution with positive slopes maximizes the relaxed objective. The square roots in the surplus
are strictly concave, so all relaxed maximizers have the same gradient almost everywhere. This gives uniqueness.

\emph{Uniform estimates for continuation.}
Consider any classical $C^{2,\alpha}$ solution with positive slopes and $0\le\gamma\le\Gamma$, for fixed finite $\Gamma$. For $j\ne i$ the identity $\partial_i B_j=(k_j/k_i)\partial_j B_i$ follows from the common mixed partial. Differentiation in distributions gives
\[
 -\partial_{ii} B_i-\sum_{j\ne i}\partial_j[(k_j/k_i)\partial_j B_i]=\gamma w_v p_i .
\]
Here $B_i$ vanishes on its two own faces and has zero transverse flux at all other faces by tangential differentiation of their boundary data. The weak mixed-boundary identity follows by integration with interior cutoffs, using continuity of the flux and zero test trace on the own faces. Testing with the negative part gives $B_i\ge0$. In particular $0<p_i\le t_i$, so $\operatorname{osc}v\le3d/2$ and $w_v\le e^{3d\Gamma/2}$. The comparison function $\Gamma e^{3d\Gamma/2}(t_i-1)(2-t_i)$ has left side $2\Gamma e^{3d\Gamma/2}$ and the same boundary conditions. Testing the difference by its positive part gives
\[
 0\le B_i\le\Gamma e^{3d\Gamma/2}(t_i-1)(2-t_i),\qquad
 p_i=\frac{t_i^3}{(t_i+2B_i)^2}.
\]
Thus all $p_i$ and $k_i$ have uniform positive lower and finite upper bounds.

To treat the corners, extend $B_i$ by odd reflection at its own faces and even reflection at transverse faces, periodically in every coordinate. Extend the diagonal coefficients evenly and the right side with the signs of $B_i$. These extensions satisfy the displayed divergence equation weakly by splitting a test into reflected pieces. At own faces the paired test vanishes, and at transverse faces the flux vanishes. The interior H\"older estimate for uniformly elliptic divergence equations with bounded forcing \citep[Chapter~8]{gt} on a finite cover now bounds all $B_i$ in $C^{0,\beta}$ for some $\beta>0$ depending only on the common bounds and dimension. Hence the same is true of $p_i,k_i$. Put $u=v-v_0$, where $v_0=\sum_i t_i^2/2-7d/6$. Then
\[
 -\sum_i k_i u_{ii}
 =w_v-1-\sum_i\left(\tfrac34\sqrt{t_i/p_i}-\tfrac12-k_i\right).
\]
Extend $u$ evenly. Its homogeneous Neumann data and their tangential derivatives make this a $C^2$ extension, also at edges. Extend the coefficients and right side evenly as scalar functions. Interior Schauder estimates \citep[Chapter~6]{gt} yield a common $C^{2,\beta}$ bound. The coefficients and right side are now uniformly Lipschitz on the original box and remain so on reflection. Repeating the estimate gives uniform $C^{2,\alpha}$ bounds for every fixed $\alpha<1$.

\emph{Local invertibility and existence.}
On $C^{2,\alpha}$ functions with homogeneous Neumann data, impose the mean normalization by adding $\int_D u$ to the equation $\sum_i\partial_i B_i-w_v+1=0$. Integration forces this added constant to vanish. The resulting map to $C^{0,\alpha}$ is real analytic on the open positive-slope set. Its derivative is
\[
 Lf=-\sum_i\partial_i(k_i f_i)+\gamma w_v\left(f-\int_D w_v f\right)+\int_D f .
\]
Its kernel is zero by testing with $f$, which gives a positive gradient integral, a nonnegative weighted variance and the square of the mean. It is onto as follows. The operator $-\sum_i k_i f_{ii}+f$ is invertible by even reflection on a torus. For the reflected $C^{0,\alpha}$ coefficients, interpolate from the identity matrix. The maximum principle bounds the sup norm by that of the forcing, and the interior Schauder estimate on a finite periodic cover gives the uniform inverse estimate along the interpolation. The constant-coefficient inverse follows from the periodic Poisson theory, and the method of continuity gives the inverse for these coefficients. Uniqueness preserves even symmetry. The difference from $L$ is compact by the compact embedding into $C^{1,\alpha}$ and finite rank of the integral terms. The Fredholm alternative gives the assertion. Starting at $v_0$ for $\gamma=0$, the implicit function theorem gives openness, and the preceding estimates with a slightly higher exponent give closedness on $[0,\Gamma]$. This proves existence and continuous dependence in $C^{2,\alpha}$.

\emph{Tangential analyticity.}
At a point in the relative interior of any face, including the full-dimensional interior, choose a smooth cutoff $\chi$ equal to one near the point, supported away from all nonincident faces and independent of the incident normal coordinates near those faces. For small vectors $s$ tangent to the face, $F_s(t)=t+\chi(t)s$ is a diffeomorphism of the box preserving the homogeneous Neumann condition on $u$. Pull the augmented equation back by $F_s$, treating $u\circ F_s$ as unknown. Its map between the same spaces is real analytic in $(s,u\circ F_s)$: the chain rule uses derivatives of $F_s$, matrix inversion, positive powers or inverse powers on positive arguments, and the transformed integrals include the Jacobian. The cutoff is fixed, with no evaluation at a translated argument. The derivative in the unknown at zero is $L$. The implicit function theorem gives an analytic branch, and this branch is $u\circ F_s$ by local uniqueness and continuity in $C^{2,\alpha}$, the latter following from a higher H\"older exponent. Evaluating at the point gives real analyticity in all tangential variables. The analytic change from $t$ to $x$ preserves this conclusion on each relative interior.

\emph{The curvature test.}
The curvature matrix is the congruence of $D_x^2V$ by the positive diagonal Jacobian $D_t x$. Consequently $b_d\ge0$ means precisely convexity. In that case the relaxed solution is implementable. Suppose that it were affine on a nontrivial segment. In the smallest face containing that segment, the open segment is in the relative interior. Analyticity extends the affine restriction to the whole chord in that face. The tangential gradient in $x$ is constant along the chord because the positive semidefinite tangential Hessian kills its direction. At an endpoint some free coordinate reaches its lower or upper boundary. For that coordinate the slope $q_i=t_i^3p_i/2$ is therefore $1/2$ or $8$, respectively, throughout the open chord. Along the corresponding coordinate line through a relative interior point this nondecreasing slope attains one of its endpoint values in the interior. It must be constant on an interval and hence by analyticity on the entire open line. Continuity contradicts the distinct endpoint values. Thus convexity already implies strict convexity.

So $b_d(\gamma)\ge0$ implies that $v$ is the optimum and is strictly convex in $x$, and then no two types share a choice. If $b_d(\gamma)<0$, then $v$ is not convex in $x$. By Theorem~\ref{thm:mass}(b) a pooled share of zero would make the relaxed solution the optimum, hence convex. So a positive share pools. The proof of
Theorem~\ref{thm:mass} uses from the present proposition only the existence and regularity of $v$ and the implication for $b_d(\gamma)\ge0$. \hfill$\square$

\subsection{The weight of the lowest type: proof of Proposition~\ref{prop:weight}}\label{app:weight}
By the implicit function theorem in the preceding proof $v$ is an analytic function of $\gamma$. Write $\dot v$ for the derivative in $\gamma$, $a=v-\int_D w_v v$, and $z=-\gamma(\dot v-\int_D w_v\dot v)$. Differentiation of the relaxed equation gives
\[
 -\sum_i\partial_i(k_i\partial_i z)+\gamma w_v z=\gamma w_v a,
 \qquad \partial_n z=0.
\]
For $\gamma>0$, $z>\min_D a$ everywhere by the strong minimum principle. Indeed subtract the constant minimum, use the weak test with the negative part, and reflect evenly across the sides to apply the interior strict result. The right side after subtraction is nonnegative and not identically zero. Since $v$ is increasing in each coordinate,
\[
 \partial_\gamma\log\omega_d=z(\mathbf 1)-a(\mathbf 1)>0 .
\]
At zero $\omega_d=1$ by continuity. If $\omega_d$ were bounded by $M$, then $w_v\le M$ everywhere. For $\gamma\ge1$ compare $B_i$ with
$P_i=(M\gamma)^{1/3}[1+(t_i-1)(2-t_i)]$. On $\{B_i>P_i\}$, the right side $\gamma w_v p_i$ in the equation for $B_i$ is at most $2M\gamma/P_i^2\le 2(M\gamma)^{1/3}=-\partial_{ii}P_i$. The transverse flux of $P_i$ vanishes, and the own-face value exceeds that of $B_i$. Testing by the positive difference gives $B_i\le P_i$. Thus $p_i\ge c_M\gamma^{-2/3}$ with some $c_M>0$. This implies $\int_D\exp(-\gamma[v-v(\mathbf 1)])\to0$ by dominated convergence, contradicting the bound on its reciprocal. So $\omega_d$ increases strictly from one to infinity.

At the lowest type the mixed derivatives of $v$ vanish by the boundary conditions, and by symmetry each diagonal entry of the curvature matrix equals
\begin{equation}\label{eq:cornerdiag}
 4\Bigl(1-\frac{\omega_d-1}d\Bigr).
\end{equation}
It is negative when $\omega_d>d+1$, and Proposition~\ref{prop:relaxed} gives the claim. \hfill$\square$

\subsection{The first loss of curvature}\label{app:cutoff}
The next proposition holds for every $d\ge2$. It says that convexity in $x$ can be lost first only in a direction normal to a lower face. The proof uses auxiliary coordinates in which a second derivative of the equation has a strict sign. The derivative test is related to the microscopic convexity principle of \citet{bianguan2009}; we prove the pointwise inequality that is needed, including a one-sided version at the boundary.

\begin{proposition}[First loss of curvature]\label{prop:first}
For $d\ge2$ let $N_d(\gamma)=\min(v_{ii}+3p_i/t_i)$, where the minimum is over all $i$ and all types with $t_i=1$, and let $g_d=\inf\{\gamma>0:N_d(\gamma)\le0\}$. Then $0<g_d\le\widehat\gamma_d$, the first zero of $b_d$ occurs at $g_d$, and for $0\le\gamma\le g_d$
\[
 D_t^2v+\diag(3p_i/t_i)\ \succeq\ \diag\bigl(\tfrac72(1-t_i^{-2})\,p_i/t_i\bigr).
\]
\end{proposition}
\begin{proof}
\emph{A change of variables.}
In each coordinate set
\[
 A(t)=\tfrac72(1-t^{-2}),\qquad
 \mu(t)=3-A(t),\qquad
 h(t)=\exp\!\left(\int_1^t \frac{\mu(u)}{u}\,du\right),
 \qquad s(t)=\int_1^t\frac{du}{h(u)} .
\]
Thus $dt/ds=h$, $0\le A\le21/8$ and $\mu\ge3/8$. Write $U(s)=v(t)$, $P_i=U_i=h_i p_i$, where subscripts on one-variable functions indicate evaluation in the corresponding coordinate. Then
\[
 D_s^2 U=\operatorname{diag}(h_i)
 \left[D_t^2v+\operatorname{diag}(\mu_i p_i/t_i)\right]
 \operatorname{diag}(h_i).
\]
Expanding $\sum_i\partial_i B_i=w_v-1$ gives
\begin{equation}\label{k:eq:truecutpde}
 \sum_i {\mathsf k}(s_i,P_i) U_{ii}=1-\tfrac d2+\sum_i f(s_i,P_i)-w_v,\qquad
 {\mathsf k}=\frac{t^{3/2}}{4h^{1/2}P^{3/2}},\qquad
 f=\frac{6-A}{4}\sqrt{\frac{th}{P}} .
\end{equation}
Here $w_v$ is the original normalized weight evaluated at $t(s)$. Its denominator is a scalar independent of the point of evaluation.

\emph{Two scalar signs.}
For fixed $P>0$, $\sqrt {\mathsf k}$ is convex and $f$ is strictly concave in $s$. To check this, let a dot denote $t\,d/dt$, put $S=h/t$, $r=\sqrt{th/P}$ and use $\partial_s=S\,t\,d/dt$. We have
\[
 \dot A=7-2A,\quad \ddot A=-2\dot A,\quad
 \dot S/S=2-A,\quad \dot {\mathsf k}/{\mathsf k}=A/2,\quad \dot r/r=2-A/2 .
\]
In particular
\[
 \frac{{\mathsf k}_{ss}-{\mathsf k}_s^2/(2{\mathsf k})}{{\mathsf k} S^2}
 =A-\frac38 A^2+\frac{\dot A}{2}>0 .
\]
Also
\begin{align*}
 \frac{4 f_{ss}}{r S^2}
 &=(6-A)(8-5A+3A^2/4)-(9-5A/2)\dot A-\ddot A\\
 &=-\frac{3A^3-18A^2+26A+4}{4}<0 .
\end{align*}
The cubic has no interior minimum on $[0,21/8]$, since its derivative has roots $2\pm\sqrt{10}/3$ and the larger root lies above the interval. Its values at the two ends are $4$ and $1271/512$.

\emph{A null direction cannot occur in the interior or tangent to a face.}
Suppose at a fixed parameter that $D_s^2U$ is nonnegative on the entire box. Suppose it has a unit null vector $e$ at an interior point, or a unit null vector tangent to the smallest face containing a boundary point. All derivatives needed below are available even at intersections of sides. Indeed, the localized translation argument in the proof of Proposition~\ref{prop:relaxed} gives analytic dependence of the translated function in $C^{2,\alpha}$ for translations in all free coordinates of this face. Near the point the cutoff is one. Differentiation twice in the translation parameter thus gives $C^{2,\alpha}$ regularity up to the closed box for the tangential derivatives of order two. The smooth coordinate changes preserve this property. In particular $U_{ee}$ is $C^2$ locally up to every incident face, and derivatives commute there by the interior identities and continuity.

We have
\[
 \partial_e P_i=0,\qquad
 \partial_{ee} P_i=\partial_i U_{ee}=0\quad\text{for every }i.
\]
Indeed $U_{ee}$ is at a minimum, and in the boundary case derivatives normal to incident sides vanish too because the normal derivative of $U$ is constant along each such side and $e$ is tangent. Thus when differentiating the coefficients of \eqref{k:eq:truecutpde} twice in direction $e$, their gradient arguments can be held fixed.

Let $\E_i$ be the $i$th coordinate vector. Test the Hessian at $s+\delta \E_i$ in the direction $e+\delta c \E_i$. The resulting nonnegative quantity vanishes at $\delta=0$ and has zero first derivative there, even for a one-sided normal test. Its quadratic term is nonnegative, giving
\[
 U_{iiee}+4c U_{iie}+2c^2 U_{ii}\ge0 .
\]
Choose $c=(\partial_e {\mathsf k}_i)/(2{\mathsf k}_i)$, where ${\mathsf k}_i={\mathsf k}(s_i,P_i)$. Multiplying by ${\mathsf k}_i$ and applying the product rule yields
\[
 \partial_{ee}({\mathsf k}_iU_{ii})\ge
 e_i^2 \left({\mathsf k}_{ss}-{\mathsf k}_s^2/(2{\mathsf k})\right)(s_i,P_i)\, U_{ii}\ge0.
\]
The second derivative of the right side of \eqref{k:eq:truecutpde} is
\[
 \sum_i e_i^2 f_{ss}(s_i,P_i)-\gamma^2 w_v(\partial_e U)^2<0
\]
since $U_{ee}=0$. This contradicts the equation.

\emph{The normal directions and continuation.}
At a face all mixed derivatives involving an incident normal are zero. On $t_i=2$ the endpoint equality $p_i=t_i$ and $p_i\le t_i$ give $v_{ii}\ge1$, so the normal entry is positive. On $t_i=1$ we have $\mu_i=3$. The normal entry divided by $h_i^2$ is $L_i=v_{ii}+3p_i/t_i$. At $\gamma=0$ the new Hessian is strictly positive throughout, since $p_i=t_i$ and $\mu_i>0$. At $\widehat\gamma_d$ the lower corner has zero normal entries by \eqref{eq:cornerdiag}. Thus $0<g_d\le\widehat\gamma_d$ by continuity.

If the smallest eigenvalue of the new Hessian anywhere first reached zero below $g_d$, continuity on the compact box would give a globally nonnegative Hessian with a null vector. The normal entries exclude vertices and force any boundary null vector to be tangent to the smallest incident face. The preceding contradiction rules out every remaining possibility. Thus the new Hessian stays positive definite up to $g_d$ and is nonnegative there by continuity. Transforming back gives the claimed matrix bound and strict positivity before $g_d$. At $g_d$ a lower normal entry is zero and the mixed entries along that normal vanish, proving $b_d(g_d)=0$.
\end{proof}

\subsection{Two sources: proof of Theorem~\ref{thm:threshold}(a) and (b)}\label{app:onethreshold}
\begin{lemma}[The mixed derivative]\label{lem:mixed}
Let $d=2$, $\gamma>0$ and $H=v_{12}$. Then $H>0$ inside the square, $H=0$ on its boundary, and the inward normal derivative of $H$ is positive on every open side.
\end{lemma}
\begin{proof}
Tangential differentiation of $v_i=t_i$ gives $H=0$ on the boundary. Applying $\partial_1\partial_2$ to $\sum_i\partial_iB_i=w_v-1$ and using $\partial_jB_i=-k_iH$ $(j\ne i)$ gives, in distributions,
\begin{equation}\label{eq:mixed}
 -\partial_{11}(k_1H)-\partial_{22}(k_2H)+\gamma w_vH=\gamma^2w_vp_1p_2 .
\end{equation}
For $0\le g\in C_c^\infty$ let $\psi$ solve $-\sum_ik_i\psi_{ii}+\gamma w_v\psi=g$ with $\psi=0$ on the boundary. It exists in $C^{2,\alpha}$ of the closed square: reflect $k_i,w_v$ evenly and $g$ oddly; on periodic functions the operator is invertible (positive term of order zero, maximum principle, Schauder estimate, method of continuity), and uniqueness keeps the odd symmetry. The minimum
principle gives $\psi\ge0$. Test \eqref{eq:mixed} by $\chi_\epsilon\psi$, where $\chi_\epsilon=0$ within $\epsilon$ of the boundary, $\chi_\epsilon=1$ beyond $2\epsilon$ and $|D^j\chi_\epsilon|\le C\epsilon^{-j}$. On the strip $H=O(\epsilon^\alpha)$, $\psi=O(\epsilon)$, $\nabla\psi=O(1)$ and the area is $O(\epsilon)$, so the terms with derivatives of $\chi_\epsilon$ are $O(\epsilon^\alpha)$. In the
limit $\int Hg=\gamma^2\int w_vp_1p_2\psi\ge0$. Hence $H\ge0$. Inside, $v$ is analytic. At an interior zero of $H$ one has $\nabla H=0$ and $H_{ii}\ge0$, and the left side of \eqref{eq:mixed} is $-\sum_ik_iH_{ii}\le0$, a contradiction.

Now take a point of the open side $t_1=1$; the other sides are alike. By tangential analyticity $v_2,v_{22},v_{222}$ are $C^{2,\alpha}$ up to the side near it. The equation, solved for $v_{11}$ by $k_1>0$, expresses $v_{11}$ smoothly in $(t,v,\nabla v,v_{22})$, and one derivative in $t_2$ shows $v_{112}\in C^{1,\alpha}$. Thus
$H_1=v_{112}$ and $H_2=v_{122}$ are $C^{1,\alpha}$ and $H\in C^{2,\alpha}$ up to the side. The formula for $v_{11}$ also shows $v_{11}\in C^{1,\alpha}$, so $\nabla v\in C^{2,\alpha}$ and $k_1,k_2\in C^2$ up to the side. Hence \eqref{eq:mixed} holds pointwise there by continuity. If $H_1=0$ at the point,
then $H=H_2=H_{22}=0$ there, and $H_{11}\ge0$ because $H\ge0$. The left side of \eqref{eq:mixed} is then $-k_1H_{11}\le0$, because every other term contains $H$, $H_1$, $H_2$ or $H_{22}$. This is a contradiction.
\end{proof}

Put $L_1=v_{11}+3p_1/t_1$. On the open side $t_1=1$ one has $p_1/t_1=1$ and $\partial_2L_1=v_{112}=\partial_1H>0$, and by continuity $L_1(1,t_2)>L_1(1,1)=2(3-\omega_2)$ for $1<t_2\le2$, by \eqref{eq:cornerdiag}. The same holds for $L_2$. Hence $N_2\ge2(3-\omega_2)$, so $g_2\ge\widehat\gamma_2$, and Proposition~\ref{prop:first} gives $g_2=\widehat\gamma_2$. For $\gamma<\widehat\gamma_2$ the proof of
Proposition~\ref{prop:first} gives a positive definite curvature matrix. At $\gamma=\widehat\gamma_2$ the argument with null vectors in that proof excludes every point except the lowest corner, where the matrix is $2(3-\omega_2)I=0$. For $\gamma>\widehat\gamma_2$ it is negative there. Proposition~\ref{prop:relaxed} completes the proof. \hfill$\square$

\subsection{Two sources: the location of the threshold}\label{app:location}
This subsection proves Theorem~\ref{thm:threshold}(c), and $2.47<\omega_2(1)<2.49$.
For each test take a symmetric polynomial $z$ with $z(\mathbf1)=0$, positive slopes and the required normal derivatives. In two dimensions put
\[
 A_z=1+\operatorname{div} B(z)
 =\sum_{i=1}^2\left[\tfrac34\sqrt{t_i/z_i}
        -\tfrac14(t_i/z_i)^{3/2}z_{ii}\right].
\]
If $A_z>W e^{-\gamma z}$ everywhere, compare $v-C(v)$ with $z-\log(W)/\gamma$ at a maximum of their difference . At such a point the gradients agree, on faces because of the common normal data, and the second derivatives of the difference in the coordinate directions are nonpositive. Hence the weight $w_v=1+\dv B(v)$ there is at least $A_z$ and exceeds $We^{-\gamma z}$. The maximum difference is strictly negative, giving $\omega_2>W$ at the corner. A strict reverse inequality everywhere gives $\omega_2<W$ by comparison at a minimum.

The coefficients are integers, listed with the programs (Appendix~\ref{app:programs}). Write $L_0=1$ and $L_{j+1}(x)=\int_0^x s(1-s)T_j(2s-1)\,ds$ for $0\le j\le12$, with $T_j$ the Chebyshev polynomial of the first kind. Add to $(t_1^2+t_2^2)/2-1$ the symmetrized products $[L_i(t_1-1)L_j(t_2-1)+L_j(t_1-1)L_i(t_2-1)]/2$ times the listed integers divided by $10^{12}$ in lexicographic order $0\le i\le j\le13$. The first integer vanishes and derivatives of the correction vanish on the own faces. The integers were found by least squares in floating point and are then verified. The program proves, in integer arithmetic, the following strict comparisons on closed squares covering the box up to symmetry.
\begin{center}
\begin{tabular}{@{}rcrr@{}}
\toprule
$\gamma$ & Comparison & Squares & Smallest side length\\\midrule
$1$ & $2.47 e^{-z}< A_z<2.49e^{-z}$ & 43 & $1/16$\\
$1.324$ & $A_z<3e^{-\gamma z}$ & 128 & $1/32$\\
$1.326$ & $A_z>3e^{-\gamma z}$ & 190 & $1/64$\\\bottomrule
\end{tabular}
\end{center}

For the verification substitute centered coordinates in $[-1,1]^2$ on each dyadic square. The program transforms the arrays by the binomial formula with integer scaling and differentiates the full polynomials before truncating. It carries a polynomial of total degree four and an absolute remainder. Write $\|p\|$ for the absolute coefficient sum. For a product of pairs $(p,e),(q,f)$ the new remainder includes $e\|q\|+f\|p\|+ef$ and all discarded absolute products. Coefficient rounding on the $10^{-22}$ lattice charges one unit per rounded coefficient. Square roots of positive constant ratios use integer square roots with one unit of error. The nonconstant relative parts of $t_i$ and $z_i$ are bounded in magnitude by some $m<1$, which also verifies positivity. Expand their powers $1/2,-1/2$ through degree four, charging $m^5/(1-m)$ since the binomial coefficients have magnitude at most one. The same estimate applies to the nonconstant part of the exponential. For its constant argument in $[-8,0]$ use the degree 80 Taylor sum. The remainder is below one unit because $8^{81}10^{22}<81!$, and nested evaluation costs at most $e^8$ units of rounding, covered together by 7000 units. The sign test requires the signed constant to exceed the absolute sum of every nonconstant term and the full remainder. Squares failing a test are bisected in both coordinates. The upper triangle suffices by symmetry.

Strict monotonicity of $\omega_2$ (Proposition~\ref{prop:weight}) turns the last two lines into $1.324<\widehat\gamma_2<1.326$. A second program confirms the signs in the table by another expansion. \hfill$\square$

\subsection{A sufficient condition for separation}\label{app:power}
\begin{lemma}[A test with first derivatives]\label{lem:power}
Let $d\ge2$. If $\gamma e^{2\gamma d/3}\le\frac12$, then $M(v)\succeq\diag(8p_i/(3t_i))$ everywhere, and all types separate.
\end{lemma}
\begin{proof}
We first show that the conclusion holds if
\begin{equation}\label{eq:powertest}
 p_i(t)>t_i^{-1/3}\quad\text{whenever }t_i>1 .
\end{equation}
Put $s_i=3t_i^{2/3}/2$ and write $U(s)=v(t)$, $P_i=U_i=t_i^{1/3}p_i$. Substitution in the relaxed equation gives
\[
 \sum_i\frac{s_i^2}{9P_i^{3/2}}U_{ii}
   =1-d/2+\sum_i\frac{5s_i}{9\sqrt{P_i}}-w_v .
\]
In fact $v_{ii}=t_i^{-2/3}U_{ii}-p_i/(3t_i)$. At a fixed gradient the square roots of the principal coefficients are linear in the corresponding new coordinates.

Suppose $U$ is not convex. By continuity there is a strictly positive maximum of
\[
 U((a+b)/2)-\tfrac12[U(a)+U(b)]
\]
over the product of two copies of the new box. Write $m=(a+b)/2$ at a maximizer. If $a_i$ is at its lower end and $b_i$ is higher, increasing $a_i$ strictly improves the expression because $P_i(a)=1<P_i(m)$. If $a_i$ is at its upper end and $b_i$ is lower, decreasing $a_i$ strictly improves it since $P_i(a)=2^{4/3}>P_i(m)$ by $p_i\le t_i$. The same holds for $b_i$. Thus in each coordinate either both endpoints are interior or they agree on the same face. In the first case stationarity gives equality of the three partial derivatives, and in the second case the boundary data give it. Denote the common gradient by $P$.

Multiply $a_i,b_i$ simultaneously by $1+h$, fixing all other entries. If they lie on the same face use the inward sign only. The first derivative at zero vanishes even for this one-sided test. The second derivative must be nonpositive, giving
\[
 m_i^2 U_{ii}(m)\le\tfrac12[a_i^2 U_{ii}(a)+b_i^2 U_{ii}(b)] .
\]
Divide by $9P_i^{3/2}$ and sum. The linear terms on the right of the equation cancel. But $w_v(m)<(w_v(a)+w_v(b))/2$ in the new coordinates by strict decrease and convexity of the exponential applied to utility. This gives the opposite strict inequality. Thus $U$ is convex. Transforming its Hessian back gives $D_t^2v+\operatorname{diag}(p_i/(3t_i))\succeq0$, which is the asserted bound.

For the primitive test, integrate $p_i\le t_i$ along coordinates and average to obtain $\E v-v(\mathbf 1)\le 2d/3$. Thus $\omega_d=\exp(\gamma[C(v)-v(\mathbf 1)])\le e^{2\gamma d/3}$. The equation for $B_i$ in the proof of Proposition~\ref{prop:relaxed} has source at most $\gamma\omega_d t_i$. Comparison with $\gamma\omega_d b(t_i)$, where $b(t)=(t-1)(2-t)(t+3)/6$ has $-b''(t)=t$ and zero endpoint data, yields
\[
 B_i\le\gamma\omega_d b(t_i)\le(t_i-1)/3
    <(t_i^{5/3}-t_i)/2\quad (t_i>1).
\]
Here $b(t)\le2(t-1)/3$ and the last inequality is strict convexity of the power. So $p_i>t_i^{-1/3}$ for $t_i>1$, which is \eqref{eq:powertest}.
\end{proof}
The argument with midpoints is a maximum principle at two points in the tradition of \citet{korevaar1983}, applied after a change of variables.

\subsection{Many sources: proof of Proposition~\ref{prop:onset}}\label{app:onset}
\emph{The separating side.} Fix $0<c<3/2$. For $0\le\gamma\le c\log d/d$ one has
$\gamma e^{2\gamma d/3}\le c(\log d)d^{2c/3-1}\to0$.
Lemma~\ref{lem:power} gives separation throughout this interval for large $d$. This proves the required lower limit.

\emph{The corner.} For the relaxed optimizer write $v_{\min}=v(\mathbf1)$. The bound $p_i\le t_i$ implies $\E v-v_{\min}\le 2d/3$, by integrating along coordinate lines. Hence $\log\omega_d=\gamma(C(v)-v_{\min})\le 2\gamma d/3$. At the crossing this gives $\widehat\gamma_d\ge3\log(d+1)/(2d)$.

Fix $c>3/2$, take $\gamma=c\log d/d$ and suppose along a subsequence that $\omega_d\le d+1$. The comparison with $P_i$ in Section~\ref{app:weight} applies with $M=d+1$, since it uses only positivity of $\gamma$ and the upper bound on the weight. It gives $p_i\ge c_1(\log d)^{-2/3}$ with $c_1>0$ independent of dimension for large $d$. For each fixed $k>0$ introduce the product probability $P_k$ with marginal density proportional to $e^{-k(t-1)}$ on $[1,2]$, and use $\E_k$ for expectation. The weight obeys
\[
 \frac{\E_kw_v}{d+1}\le
 \left(\E_k e^{-\gamma c_1(\log d)^{-2/3}(t_1-1)}\right)^d\longrightarrow0.
\]
Indeed $\E_k(t_1-1)>0$ and the exponent coefficient times $d$ diverges. Integrating the divergence equation against this density gives
\[
 k \E_k\sum_i B_i=\E_k(w_v-1).
\]
The boundary terms vanish. Thus $d^{-1}\E_k\sum_i(t_i-p_i)\to0$ since $0\le t_i-p_i\le4 B_i$ by the explicit flux formula.

It remains to compare the value at the lowest type with the mean. Write $g(t)=(\sum_i(t_i^2-1)/2)-(v(t)-v_{\min})\ge0$. Its partial derivatives are $t_i-p_i\in[0,2]$. Along the family of tilts,
\[
 -\frac{d}{dk}\E_k g=\sum_i\operatorname{Cov}_k(g,t_i)
       =\sum_i \E_k[\tau_k(t_i)(t_i-p_i)] ,
\quad
 \tau_k(s)=\frac{\int_1^s(\E_kt_1-z)f_k(z)\,dz}{f_k(s)},
\]
where $f_k$ is the marginal density. This identity follows by integration by parts. On $0\le k\le K$ for fixed $K$, $\tau_k$ is nonnegative and uniformly bounded. Integrate in $k$ and divide by $d$. Dominated convergence gives $(Eg-\E_Kg)/d\to0$ since the estimate holds for each $k>0$. But $\E_Kg/d\le2\E_K(t_1-1)\to0$ as $K\to\infty$. Therefore $(\E v-v_{\min})/d\to2/3$.

Finally $0\le \E v-C(v)\le\gamma d/2$. To see this, reveal the independent coordinates one at a time. Each increment of the conditional mean has conditional range of length at most two, because $p_i\le2$. By Hoeffding's lemma a centered variable $\xi$ with range of length at most $2$ has $\E e^{-\gamma\xi}\le e^{\gamma^2/2}$, so $\E e^{-\gamma(v-\E v)}\le e^{d\gamma^2/2}$. It follows that $\log\omega_d=(2c/3+o(1))\log d$, contradicting $\omega_d\le d+1$. Strict monotonicity puts the crossing below $c\log d/d$ for all sufficiently large $d$. Now use $\gamma_d^{\,0}\le\widehat\gamma_d$ and let $c$ decrease to $3/2$.
\hfill$\square$

\subsection{Two to ten sources: proof of Proposition~\ref{prop:table}}\label{app:table}
The column $d=2$ is Theorem~\ref{thm:threshold}(c). In this subsection $\gamma_-$ and $\gamma_+$ are the entries $\underline\gamma_d$ and $\overline\gamma_d$ for a given $d\ge3$, except that $\gamma_+$ is $1.17$ for $d=4$ and $1.08$ for $d=5$; these two are replaced by $1$ with Corollary~\ref{cor:one}. We prove
$\gamma_-<g_d$ and $\widehat\gamma_d<\gamma_+$. The first gives $b_d>0$ on $[0,\gamma_-]$ by Proposition~\ref{prop:first}, and the second gives pooling for $\gamma\ge\gamma_+$ by Proposition~\ref{prop:weight}.

Put $x=t_i-1$, $P(x,q)=(1+x)^3/(1+x+2q)^2$ and
$F_q(x)=\int_0^x P(s,q(s))\,ds$. Write $u=v-v(\mathbf 1)$ so
$\operatorname{div}B=\omega e^{-\gamma u}-1$. We use concave $C^1$
piecewise quadratic functions $q$ with $q(0)=0$, $q(1)>0$.

First we obtain a primitive upper bound for $\omega(\gamma_-)$. Take
$R=1.35$ and a function $r$ of the above form with $r'(0)=A$ and
$-r''\ge R\gamma_- P(x,r)$ almost everywhere. Hence
$r'\le A-R\gamma_- F_r$. The function $U=\sum_i F_r(t_i-1)$ has flux entries
$r(t_i-1)$ and
\[
 1+\operatorname{div}B(U)\le 1+dA-R\gamma_- U
 \le C_0 e^{-\gamma_-U},\qquad C_0=R\exp((1+dA)/R-1).
\]
The last inequality follows by maximizing the affine function times
the exponential. If $\omega(\gamma_-)>C_0$, then $U+\epsilon$ satisfies the
subsolution inequality with right side $\omega(\gamma_-)e^{-\gamma_-(U+\epsilon)}-1$
for small $\epsilon>0$. Its outward flux is nonnegative.
Subtract the equation for $u$ and test by $(U+\epsilon-u)_+$. The
integrated left side is nonnegative since flux decreases in slope.
The right side is strictly negative wherever the test is positive.
This contradicts the values at the lowest type. Thus $\omega(\gamma_-)\le C_0$.

For $T>0$ suppose $\omega(T)\le C$ and take $q$ satisfying
\[
 -q''\ge C P(x,q)\max_{0\le s\le T}s e^{-s F_q(x)}.
\]
Then $B_i\le q(t_i-1)$ for all $\gamma\le T$. To see this, let $\gamma_0<T$ be the first parameter at which $\max_{i,t}[B_i-q(t_i-1)]/(t_i-1)=0$, with the continuous extension at $t_i=1$. At $\gamma=0$ this maximum is at most $-q(1)<0$, because $q(x)\ge q(1)x$. At $\gamma_0$ one has $B_i\le q$, so $p_i\ge P(x_i,q(x_i))$, $u\ge\sum_jF_q(x_j)\ge F_q(x_i)$ and $w\le\omega(\gamma_0)e^{-\gamma_0F_q(x_i)}$, with $\omega(\gamma_0)<\omega(T)\le C$. Put $Q=q-\epsilon x$ with $0<\epsilon<q(1)$; then $Q\ge0$, and $Q>0$ at $x=1$. For small $\epsilon$, almost everywhere $-Q''=-q''\ge CP(x,q)\gamma_0e^{-\gamma_0F_q}\ge\gamma_0wP(x,Q)$; the second inequality holds for small $\epsilon$ because $\omega(\gamma_0)<C$ strictly. Where $B_i>Q$ the source of the equation for $B_i$ is $\gamma_0wP(x,B_i)\le\gamma_0wP(x,Q)$. Testing the difference of the two equations by $(B_i-Q)_+$, which vanishes on the own faces, gives $B_i\le Q$. So the maximum above is at most $-\epsilon$, a contradiction. Continuity includes $\gamma=T$.

For $T=\gamma_-$ take for $C$ a rational upper bound of $C_0$, so that $\omega(\gamma_-)\le C$, and $q'(0)=0.9999$. Since $q$ is concave and $q(0)=0$, $B_i\le q(t_i-1)\le0.9999(t_i-1)$ for every $0\le\gamma\le\gamma_-$, hence $\partial_iB_i\le0.9999$ on $t_i=1$. There $k_i=\frac14$ and $p_i=t_i=1$, so $\partial_iB_i=\frac14(1-v_{ii})$ and $v_{ii}+3p_i/t_i=4(1-\partial_iB_i)\ge4\cdot10^{-4}$. Thus $N_d>0$ on $[0,\gamma_-]$. As $N_d$ is continuous in $\gamma$, $\gamma_-<g_d$.

For the other endpoint suppose $\omega(\gamma_+)\le C=d+1$ and apply the
same comparison at $T=\gamma_+$ with a different $q$. Abbreviate $F=F_q$,
$e(x)=e^{-\gamma_+F(x)}$, $Z=\int_0^1 e$, $I=\int_0^1 1/e$,
$L(x)=x+x^2/2-F(x)$, and $c(x)=\gamma_+-\gamma_+^2L(x)/2\ge0$ as certified below.
A bar denotes integration over the other $d-1$ coordinates $y$.
The divergence equation with zero boundary flux gives
\[
 \overline{B_i}(x)=\int_0^x(\bar w(s)-1)\,ds
 \le b(x):=CZ^{d-1}\int_0^x e(s)\,ds-x.
\]
Put $\xi(y)=\prod_{j\ne i} e(t_j-1)$ and $D=q-B_i$. Weighted
Cauchy--Schwarz gives
$\overline{\xi D}\ge(\overline D)^2/\overline{D/\xi}
\ge(q-b)_+^2/(q I^{d-1})$, with zero used if $D$ vanishes.
By convexity of $P$ in flux,
$p_i-P(x,q)\ge k(x)D$ with $k=4(1+x)^3/(1+x+2q)^3$.
Thus $h(x,y)=\int_0^x[p_i-P(s,q(s))]\,ds$ lies in $[0,L(x)]$
and $u\ge\sum F+h$. From $1-e^{-\gamma_+h}\ge c(x)h$ we get
\[
 1=\int w\le C\left[Z^d-
 \int_0^1 e(x)c(x)\int_0^x
 k(s)\frac{(q(s)-b(s))_+^2}{q(s) I^{d-1}}\,ds\,dx\right].
\]
The right side is strictly below one in every column. This proves
$\omega(\gamma_+)>d+1$ and the upper enclosure.
The right side of the last display is below one in every column with $d\ge3$. The functions $r$ and $q$ are constructed on $8192$ equal intervals with constant $-q''$ on each, chosen by rounding the required bound up, and all bounds are computed in integer arithmetic in units of $10^{-16}$ with outward rounding. \hfill$\square$

\subsection{Proof of Corollary~\ref{cor:one}}\label{app:one}
Let $4\le d\le9$. The comparison functions $z$ of Appendix~\ref{app:dim} are smooth on the closed box, have $z_i=t_i$ on $t_i\in\{1,2\}$ and positive slopes, and satisfy $1+\dv B(z)>(d+1)e^{z(\one)-z}$ on $D$. Let $v\in C^{2,\alpha}(D)$ be the relaxed solution at $\gamma=1$
and $C(v)=-\log\int_De^{-v}$, so that $w_v=e^{C(v)-v}$. Take a maximum point of $\varphi=(v-C(v))-(z-z(\one)-\log(d+1))$ on $D$. For every
$i$ one has $\varphi_i=0$ there: in a free coordinate by maximality, on a face $t_i\in\{1,2\}$ by the common normal data. Hence
$\varphi_{ii}\le0$ for every $i$, on faces, edges and vertices too, by the one-sided second-order expansion. Since
$\dv B$ depends on $v_{ii}$ through $-\sum_ik_iv_{ii}$ with $k_i>0$ and the gradients agree,
\[
 e^{C(v)-v}=1+\dv B(v)\ge1+\dv B(z)>(d+1)e^{z(\one)-z},
\]
that is $\varphi<0$ at the maximum point, hence everywhere. At $\one$ this says $\omega_d(1)>d+1$. By
Proposition~\ref{prop:weight}, $\widehat\gamma_d<1$ and a positive share pools for every $\gamma\ge1$.

Let $d\ge10$ and suppose that at some $\gamma\ge1$ the share of pooled types is zero. By Theorem~\ref{thm:mass}(b) the optimum is the relaxed
solution, and it is convex in $x$. The entry \eqref{eq:cornerdiag} is then nonnegative, so $\omega_d\le d+1$. The slope
$q_i=t_i^3p_i/2$ equals $\frac12$ on $t_i=1$ and is nondecreasing in $x_i$, so $q_i\ge\frac12$ and
$v(t)-v(\one)\ge\frac12\sum_i(1-t_i^{-2})\ge0$. As $\gamma\ge1$ and $e^{-s}\le1-s+s^2/2$ for $s\ge0$,
\begin{equation}\label{eq:ten}
 \omega_d^{-1}=\int_De^{-\gamma(v-v(\one))}\le\Bigl(\int_1^2e^{-(1-t^{-2})/2}\dd t\Bigr)^d
 \le\Bigl(1-\tfrac14+\tfrac7{192}\Bigr)^d=\Bigl(\tfrac{151}{192}\Bigr)^d<\frac1{d+1}.
\end{equation}
The last step holds at $d=10$, where $11(151/192)^{10}<0.996$, and then for all larger $d$, because consecutive values of $(d+1)(151/192)^d$ have
ratio at most $\frac{12}{11}\cdot\frac{151}{192}<1$. This contradicts $\omega_d\le d+1$. \hfill$\square$

\section{The pooled share: proof of Theorem~\ref{thm:mass}}\label{app:mass}

\subsection{Setting and notation}\label{e:0}
Let $d\ge2$, $X=[a,b]^d$ with $a=-1$, $b=-1/4$, $x_i=-\theta_i^{-2}$, and let $\rho(x)=2^{-d}\prod_i(-x_i)^{-3/2}$ be the density of $x$
when the productivities are independent and uniform on $[1,2]$. Integrals are with respect to Lebesgue measure unless $\E$ is written. Put $\nu(s)=(2s)^{-1/2}$ for
$s>0$, so that $\nu(q_i)=1/y_i$. Let $V$ be the optimal indirect utility. It is convex, nondecreasing, continuous on $X$, invariant under permutations of the coordinates (by
uniqueness), and its slopes are bounded: there is $Q\ge8$ such that every subgradient of $V$ at an interior point lies in $[0,Q]^d$. We treat two economies.
\begin{itemize}
\item[(F)] \emph{Signed transfers}: no exit, any revenue $G$, any $\gamma>0$. Put $g=w_V=e^{-\gamma V}/\E{}e^{-\gamma V}$. An envelope is \emph{admissible} if it is convex, nondecreasing and Lipschitz on $X$.
\item[(B)] \emph{Exit}: utility must be nonnegative, $0\le G<d/2$, any $\gamma>0$. An envelope is admissible if in addition it is nonnegative. Put
$g=\gamma e^{-\gamma V}/\lambda$ with the multiplier $\lambda>0$ of Lemma~\ref{e:lem}.
\end{itemize}
Write $r=\nabla V$ (defined almost everywhere), $h_i=x_i+\nu(r_i)$ and
\begin{equation}\label{e:q1}
 \mathcal L(f)=\int_X\rho\,[(g-1)f+h\cdot\nabla f],\qquad f \text{ Lipschitz on }X .
\end{equation}
Two types \emph{share a contract} if they have a common supporting slope. This holds for $x\ne z$ exactly when $V$ is affine on $[x,z]$, that is, when
$V(x)+V(z)=2V(\frac{x+z}2)$: a supporting plane at the midpoint then touches $V$ at both ends. Let $\mathcal B\subset X$ be the set of types that share a contract with another type.

\begin{proposition}[Interior regularity and signs at the faces]\label{prop:interior}
In both economies $V\in C^{1,1}_{\rm loc}(\operatorname{int}X)$ and every component of $\nabla V$ is strictly positive in $\operatorname{int}X$. At every point of the relative interior of
a face the one-sided derivative in the direction of the face's own coordinate satisfies
\[
  V_i(a+,x_{-i})\le\tfrac12,\qquad V_i(b-,x_{-i})\ge8 .
\]
\end{proposition}

In this notation Theorem~\ref{thm:mass} says the following. (a) In (F), $P(\mathcal B)>0$ if and only if $\mathcal B\ne\varnothing$, if and only if $v^{\rm r}$ is not convex in $x$. (b) In both economies, if $P(\mathcal B)=0$, then $\mathcal B=\varnothing$, $V=v^{\rm r}$ up to a constant, $g=w_V$ and $w_V(a,\dots,a)\le d+1$. (c) In (B), if $v^{\rm r}$ is not convex in $x$, then $P(\mathcal B)>0$.

\subsection{The first variation}\label{e:s1}
\begin{lemma}[First variation]\label{e:lem}
In both economies $\int_X\nu(r_i)<\infty$ for every $i$, in particular $r_i>0$ almost everywhere, and
\begin{equation}\label{e:q2}
 \mathcal L(W-V)\le0\quad\text{for every admissible }W .
\end{equation}
In (F), moreover, $\mathcal L(1)=0$. In (B), $\mathcal L(1)\le0$, and $V>0$ on $X\setminus\{(a,\dots,a)\}$.
\end{lemma}
\begin{proof}
Let $S(x,q)=\sum_i(\sqrt{2q_i}+x_iq_i)$.

\emph{(a) Economy (F).} $V$ maximizes the concave functional $J(U)=C(U)-\E{}U+\E{}S(x,\nabla U)$ over admissible $U$, where $C(U)=-\gamma^{-1}\log \E{}e^{-\gamma U}$, and the derivative of $C-\E$ at $V$
in the direction $f$ is $\E{}(g-1)f$. As $\E{} g=1$, $\mathcal L(1)=0$.

\emph{(b) Economy (B).} Let $R(U)=\E{}S(x,\nabla U)-\E{}U$ be the revenue and $\mathcal W(U)=-\E{}e^{-\gamma U}$; both are concave. The set of $(\rho_1,\rho_2)\in\mathbb R^2$ for which some admissible $U$ has
$\rho_1\le R(U)-G$ and $\rho_2\le\mathcal W(U)-\mathcal W(V)$ is convex and does not meet $(0,\infty)^2$, since a surplus of revenue could be returned as a constant. Hence there are $\mu,\kappa\ge0$, not
both zero, with $\mu(R(U)-G)+\kappa(\mathcal W(U)-\mathcal W(V))\le0$ for all admissible $U$. If $\kappa=0$, then $R(U)\le G$ for all $U$; but $U^0=\sum_i\theta_i^2/2-c_0$ with $G<c_0<d/2$ is
positive and has $y_i=\theta_i^2$, $R(U^0)=c_0>G$. If $\mu=0$, then $V+1$ gives a contradiction. Normalize $\kappa=1$, $\lambda=\mu>0$. Taking $U=V$ gives $R(V)=G$, so $V$ maximizes $\mathcal W+\lambda R$
over all admissible $U$, whatever their revenue. Divide this functional by $\lambda$; the derivative of $\mathcal W/\lambda-\E$ at $V$ in the direction $f$ is $\E{}(g-1)f$.

\emph{(c) Both economies.} Use $W=V+t(x_i-a)$, $t>0$. This is admissible, also in (B), because $x_i-a\ge0$. The quotients $t^{-1}(\sqrt{2(r_i+t)}-\sqrt{2r_i})$ increase to $\nu(r_i)$ (to $+\infty$
where $r_i=0$) as $t\downarrow0$, and all other terms have finite limits. Optimality and monotone convergence give $\E{}\nu(r_i)<\infty$. For a general admissible $W$ with gradient $r'$ use $V+t(W-V)$, $0<t\le1$. By
concavity $t^{-1}(\sqrt{2(r_i+t(r_i'-r_i))}-\sqrt{2r_i})$ increases as $t\downarrow0$; at $t=1$ it is at least $-\sqrt{2r_i}$, which is bounded, and its limit is $\nu(r_i)(r_i'-r_i)$. Monotone convergence and
optimality give \eqref{e:q2}.

\emph{(d)} In (B), $W=V+1$ gives $\mathcal L(1)\le0$. Suppose $V(x)=0$ with $x\ne(a,\dots,a)$. By symmetry $V$ vanishes at all permutations of $x$, and by convexity and $V\ge0$ it vanishes at their mean
$(m,\dots,m)$, $m>a$. By monotonicity $V=0$ on $[a,m]^d$, against $r_i>0$ almost everywhere.
\end{proof}

\subsection{An estimate for sections}\label{e:s2}
Let $L$ be an affine function with slope $m\in[0,Q]^d$ and $L\le V$ on $X$, let $0<\delta<1$,
\[
 f=(L+\delta-V)_+,\qquad S=\{f>0\},\qquad u=\nu(\delta),\qquad
 H_i=x_i+\begin{cases}\nu(m_i),&m_i>0,\\ u,&m_i=0.\end{cases}
\]
$S$ is convex and relatively open in $X$, and $0\le f\le\delta$. Since $V+f=\max(V,L+\delta)$ is admissible, \eqref{e:q2} gives $\mathcal L(f)\le0$. On $S$, $\partial_if=m_i-r_i$. If $m_i>0$,
\begin{equation}\label{e:q3}
 \mathcal E_{m_i}(r_i):=(\nu(r_i)-\nu(m_i))(m_i-r_i)\ \ge\ (2Q)^{-3/2}(r_i-m_i)^2
\end{equation}
by the mean value theorem, because $|\nu'(s)|=(2s)^{-3/2}$. If $m_i=0$,
\[
 (\nu(r_i)-u)(0-r_i)=-\sqrt{r_i/2}+u\,r_i\ \ge\ -\frac1{8u}=-\frac{\sqrt{2\delta}}8 .
\]
Write $h_i\partial_if=H_i\partial_if+(h_i-H_i)\partial_if$ and integrate the first product by parts ($\rho H$ is smooth, $f$ is Lipschitz). With $n$ the outward normal,
\begin{equation}\label{e:q4}
 \int_S\rho\sum_{m_i>0}\mathcal E_{m_i}(r_i)+\int_{\partial X}\rho fH\cdot n
 \le\int_Sf\,[\operatorname{div}(\rho H)-\rho(g-1)]+\frac{d\sqrt{2\delta}}8\int_S\rho .
\end{equation}
\emph{Area of the section on a face.} If $x\in S$ has distance at least $\eta>0$ from a face $F$, the pyramid with vertex $x$ and base $S\cap F$ lies in $S$; hence
\begin{equation}\label{e:q5}
 |S\cap F|\le d\,|S|/\eta .
\end{equation}
Suppose some $x\in S$ has distance at least $\eta$ from \emph{all} faces. Since $g\ge0$, $f\le\delta$, $|H|\le C(1+\sum_{m_i>0}\nu(m_i)+u\mathbf 1_{\{\min m_i=0\}})$ and $\delta u=\sqrt{\delta/2}$, \eqref{e:q4} and \eqref{e:q5} give
\begin{equation}\label{e:q6}
 \int_S\sum_{m_i>0}\mathcal E_{m_i}(r_i)\le C_\eta|S|\Big[\delta\Big(1+\sum_{m_i>0}\nu(m_i)\Big)+\sqrt\delta\,\mathbf 1_{\{\min_i m_i=0\}}\Big].
\end{equation}
Here and below $C_\eta,c_\eta>0$ depend only on $\eta,d,Q$ and may change from line to line.

\subsection{Comparison of two supports}\label{e:s3}
Let $x,z$ have distance at least $\eta$ from $\partial X$, with supports $p$ at $x$ and $q$ at $z$, and planes $L_p,L_q$. Put
\[
 D=(q-p)\cdot(z-x)=[V(z)-L_p(z)]+[V(x)-L_q(x)]\ \ge0,\qquad L=\tfrac12(L_p+L_q),\quad m=\tfrac12(p+q),
\]
and let $0<\delta<1$, $\delta\ge D$. Then $f(x)=\delta-\frac12[V(x)-L_q(x)]\ge\delta-\frac D2\ge\frac\delta2$, so $x\in S$. On $S$ we have $\frac12(L_p+L_q)+\delta>V\ge\max(L_p,L_q)$, hence $|L_p-L_q|<2\delta$.
Let $e$ be a unit vector with $A=|(p-q)\cdot e|>0$. Every chord of $S$ parallel to $e$ has length at most $4\delta/A$.

Let $\alpha=\min(\frac12,\eta/(2\operatorname{diam}X))$ and $S'=x+\alpha(S-x)\subset S$. Then $|S'|=\alpha^d|S|$; as $f$ is concave on $S$, $f\ge(1-\alpha)f(x)\ge\delta/4$ on $S'$; and $S'$ has distance at least
$\eta/2$ from $\partial X$. Suppose $4\delta/A<\eta/2$. A line parallel to $e$ that meets $S'$ meets $S$ in an interval whose two ends lie in $\operatorname{int}X$, so $f=0$ there. The variation of $f$ on
this interval is at least $\delta/4$ and its length at most $4\delta/A$, so the mean of $|\partial_ef|$ on it is at least $A/16$. Integration over these lines gives
\begin{equation}\label{e:q7}
 \int_S|\partial_ef|\ \ge\ \alpha^d|S|\,A/16\qquad\text{if }4\delta/A<\eta/2 .
\end{equation}
Let $p\ne q$ and $e=(q-p)/|q-p|$, so $A=|p-q|$. If $m_i=0$ then $p_i=q_i=0$ and $e_i=0$. Therefore $|\partial_ef|^2\le\sum_{m_i>0}(r_i-m_i)^2$, and \eqref{e:q7}, Cauchy--Schwarz and \eqref{e:q3} give
\begin{equation}\label{e:q8}
 \int_S\sum_{m_i>0}\mathcal E_{m_i}(r_i)\ \ge\ c_\eta|S|\,|p-q|^2\qquad\text{if }4\delta/|p-q|<\eta/2 .
\end{equation}
\emph{$V$ is $C^1$ inside.} If $z=x$, then $D=0$ and every $\delta\in(0,1)$ is allowed. For fixed $p\ne q$ the bound \eqref{e:q6} divided by $|S|$ tends to zero as $\delta\downarrow0$, against \eqref{e:q8}. So the support at each interior
point is unique, $V$ is differentiable there, and $\nabla V$ is continuous, because the graph of bounded supports is closed.

\subsection{No slope vanishes inside}\label{e:s4}
\emph{Order of slopes.} Let $\tau$ exchange coordinates $i$ and $j$. Since $V\circ\tau=V$, monotonicity of $\nabla V$ gives $0\le(\nabla V(x)-\nabla V(\tau x))\cdot(x-\tau x)=2(x_i-x_j)(V_i(x)-V_j(x))$. So
$x_i<x_j$ implies $V_i(x)\le V_j(x)$, and $x_i=x_j$ implies $V_i(x)=V_j(x)$.

Suppose $V_j(x)=0$ for some interior $x$ and some $j$. Let $\eta$ be the distance of $x$ from $\partial X$, $x_{\min}=\min_ix_i$, $x_{\max}=\max_ix_i$. All points below have coordinates in
$[x_{\min},x_{\max}]$, hence distance at least $\eta$ from $\partial X$. Let $I$ be the set of the $k$ coordinates with $x_i=x_{\min}$. By the order of slopes $V_i(x)=0$ for $i\in I$.

\emph{One step.} We claim that there is $s_0>0$, depending only on $\eta,d,Q$, such that for $0<s\le s_0$ the point $z=x+s\mathbf 1_I$ also has $V_i(z)=0$ for $i\in I$, provided that no coordinate of $I$ exceeds one outside $I$ at $z$.
The slopes $V_i(z)$, $i\in I$, have a common value $\beta\ge0$. Suppose $\beta>0$. Put $p=\nabla V(x)$, $q=\nabla V(z)$, $m=\frac12(p+q)$. Then $m_i=\beta/2$ for $i\in I$, and $m_i\ge q_i/2\ge\beta/2$ for $i\notin I$. So no
component of $m$ vanishes and $\nu(m_i)\le\beta^{-1/2}$. Take $\delta=D=ks\beta$ (below $1$ for small $s$) and $e=k^{-1/2}\mathbf 1_I$; then $A=\sqrt k\,\beta$ and $4\delta/A=4\sqrt k\,s<\eta/2$ for small $s$. By \eqref{e:q6} and $\beta\le Q$,
\begin{equation}\label{e:q9}
 \int_S\sum_i\mathcal E_{m_i}(r_i)\le C_\eta|S|\,ks\beta(1+d\beta^{-1/2})\le C_\eta\,s\sqrt\beta\,|S| ,
\end{equation}
and by \eqref{e:q7}, as $|\partial_ef|\le k^{-1/2}\sum_{i\in I}|r_i-\beta/2|$,
\[
 \int_S\sum_{i\in I}|r_i-\beta/2|\ \ge\ \alpha^dk\beta|S|/16 .
\]
Put $\kappa=\alpha^d/32$. The parts where $|r_i-\beta/2|<\kappa\beta$ contribute at most $k\kappa\beta|S|=\alpha^dk\beta|S|/32$, so the other parts contribute at least as much. On these other parts write $2r_i/\beta=1+\sigma$ with
$|\sigma|\ge2\kappa$. Then $\nu(r_i)=\beta^{-1/2}(1+\sigma)^{-1/2}$ and $\nu(m_i)=\beta^{-1/2}$, and $|(1+\sigma)^{-1/2}-1|\ge c(\kappa)>0$. Hence $\mathcal E_{m_i}(r_i)\ge c(\kappa)\beta^{-1/2}|r_i-\beta/2|$ there, and
\[
 \int_S\sum_i\mathcal E_{m_i}(r_i)\ \ge\ c(\kappa)\,\beta^{-1/2}\,\alpha^dk\beta|S|/32=c_\eta\sqrt\beta\,|S| .
\]
This contradicts \eqref{e:q9} if $s$ is smaller than a number that depends only on $\eta,d,Q$. So $\beta=0$.

\emph{Iteration.} Repeat steps of length at most $s_0$ until the raised coordinates meet the next larger coordinate. This takes finitely many steps because $s_0$ is the same at every step. At the tie the order of slopes
shows that the slopes of the larger block all vanish. After at most $d-1$ mergers we reach $\bar x=(x_{\max},\dots,x_{\max})\in\operatorname{int}X$ with $\nabla V(\bar x)=0$. Then $V\ge V(\bar x)$ on $X$, and monotonicity gives
$V=V(\bar x)$ on $[a,x_{\max}]^d$, so $r=0$ on a set of positive measure, against Lemma~\ref{e:lem}. Hence all slopes are positive in $\operatorname{int}X$.

\emph{Lipschitz gradient.} Let $K\subset\operatorname{int}X$ be compact, with distance at least $\eta$ from $\partial X$. By continuity all slopes are at least some $c_K>0$ on $K$. Let $x,z\in K$, $p=\nabla V(x)\ne q=\nabla V(z)$.
Then $D>0$, by the argument for $z=x$ above: if $D=0$, every $\delta\in(0,1)$ is allowed and $\delta\downarrow0$ gives a contradiction. If $|x-z|$ is small, $\delta=D\le|p-q|\,|x-z|$ is below $1$ and $4\delta/|p-q|\le4|x-z|<\eta/2$.
As $m_i\ge c_K$, \eqref{e:q6} and \eqref{e:q8} give $c_\eta|p-q|^2\le C_{K}D\le C_K|p-q||x-z|$, so $|p-q|\le C_K'|x-z|$. This proves the first part of Proposition~\ref{prop:interior}.

\subsection{Signs at the faces}\label{e:s5}
\emph{Lower face.} Let $x$ be in the relative interior of $F=\{x_i=a\}$ and let $p_i$ be the inward derivative $V_i(a+,x_{-i})$. Limits of $\nabla V(x+te_i)$, $t\downarrow0$, give a support
$p\in[0,Q]^d$ of $V$ at $x$ with this $i$th component. Suppose $p_i>\frac12$. Choose $m_i\in(\frac12,p_i)$ and $m_j=p_j$ for $j\ne i$. The plane $L$ through $(x,V(x))$ with slope $m$ satisfies
$L=L_p-(p_i-m_i)(y_i-a)\le L_p\le V$. Use Section~\ref{e:s2} with this $L$. Then $f(x)=\delta$, so $x\in S$. On $S$, $L+\delta>V\ge L_p$, so
\[
 S\subset\{y:\ 0\le y_i-a<\delta/(p_i-m_i)\}.
\]
For small $\delta$ the set $S$ does not meet the opposite face. The distance of $x$ from every face other than $F$ is at least a fixed $\eta>0$, so \eqref{e:q5} holds for these faces. On $F$ itself $H\cdot n=-(a+\nu(m_i))=1-\nu(m_i)>0$, because
$m_i>\frac12$; this term in \eqref{e:q4} is nonnegative and may be dropped. As $m$ is fixed, \eqref{e:q4}, \eqref{e:q5} and \eqref{e:q3} give
\begin{equation}\label{e:q10}
 \int_S(r_i-m_i)^2\le C\sqrt\delta\,|S| ,
\end{equation}
with $C$ independent of $\delta$. Let $S'=x+\frac12(S-x)$. Then $|S'|=2^{-d}|S|$ and $f\ge\delta/2$ on $S'$. A line parallel to $e_i$ that meets $S'$ meets $S$ in an interval of length at most $\delta/(p_i-m_i)$; $f$ is at least
$\delta/2$ at one of its points and $0$ at its upper end. So the mean of $|\partial_if|=|r_i-m_i|$ on the interval is at least $(p_i-m_i)/2$, and
\[
 \int_S|r_i-m_i|\ \ge\ 2^{-d}|S|\,(p_i-m_i)/2 .
\]
By Cauchy--Schwarz $\int_S(r_i-m_i)^2\ge c|S|$ with $c>0$ independent of $\delta$, against \eqref{e:q10} for small $\delta$.

\emph{Upper face.} Let $x$ be in the relative interior of $\{x_i=b\}$ and suppose $p_i=V_i(b-,x_{-i})<8$ ($p_i=0$ is possible). Choose $m_i\in(p_i,8)$, so $m_i>0$, and $m_j=p_j$ otherwise. Then
$L=L_p-(m_i-p_i)(b-y_i)\le V$, $S\subset\{b-y_i<\delta/(m_i-p_i)\}$, and on the face $H\cdot n=b+\nu(m_i)>-\frac14+\nu(8)=0$. The rest is the same with the direction reversed. This proves Proposition~\ref{prop:interior}. \hfill$\square$

\subsection{Zero pooled share}\label{e:s6}
\emph{Step 0. Measurability.} $\mathcal B=\bigcup_{k\ge1}\{x:\ \exists z\in X,\ |z-x|\ge1/k,\ V(x)+V(z)=2V(\tfrac{x+z}2)\}$. Each set in the union is the projection of a compact set, hence compact. So $\mathcal B$ is a
countable union of compact sets.

From here to the end of Step 4 assume $P(\mathcal B)=0$, that is, $|\mathcal B|=0$.

\emph{Step 1. Almost no point of a face shares a contract with an interior type.} Let $F$ be a face of codimension one, write points of $X$ as $(z,t)$ with $z\in Y$ (a closed box in $\mathbb R^{d-1}$) and $t$ the distance from $F$, and let
$N\subset F$ be the set of points that share a contract with some interior type. If $(z,0)$ is such a point, $V$ is affine on a segment from $(z,0)$ that reaches some height $t_1>0$, hence every rational height $t\in(0,t_1)$. So
$N\subset\bigcup_tN_t$ over rational $t$, with the compact sets
\[
 N_t=\{z\in Y:\ \exists y\in Y,\ V(z,0)+V(y,t)=2V(\tfrac{z+y}2,\tfrac t2)\}.
\]
Suppose $|N|>0$. Then $|N_t|>0$ for some $t$; fix it and put $u(z)=V(z,0)$, $v(y)=V(y,t)$, $v^*(p)=\max_{y\in Y}\{p\cdot y-v(y)\}$, and let $M(p)$ be the convex compact set of maximizers. The convex function $u$ is differentiable almost
everywhere, so there is a compact set $K\subset N_t\cap\operatorname{int}Y$ with $|K|>0$ on which $u$ is differentiable.

For $z\in K$ and $y\in Y$: $(z,0)$ and $(y,t)$ share a contract if and only if $y\in M(\nabla u(z))$. Indeed let $(y,t)$ share a plane with $(z,0)$, with tangential slope $p$ and normal slope $\tau$. Its restriction to $t=0$ supports $u$ at $z$,
so $p=\nabla u(z)$. On the slice, $v(y')\ge u(z)+p\cdot(y'-z)+\tau t$ for all $y'\in Y$, with equality at $y$; so $y\in M(p)$, and every other $y'\in M(p)$ also gives equality, that is, touches the same plane. Since $z\in N_t$, at least one such $y$
exists, and the equivalence follows. Therefore
\[
 \Gamma=\{(z,y):z\in K,\ y\in M(\nabla u(z))\}=\{(z,y)\in K\times Y:\ V(z,0)+V(y,t)=2V(\tfrac{z+y}2,\tfrac t2)\}
\]
is compact, and so is $C_s=\{(1-s)z+sy:(z,y)\in\Gamma\}$ for $0<s<1$.

We show $|C_s|\ge(1-s)^{d-1}|K|$. Extend $u$ to $\mathbb R^{d-1}$ as the supremum of its supporting planes with slopes in $[0,Q]^{d-1}$; this extension is convex and Lipschitz. The function $v^*$ is convex and Lipschitz on $\mathbb R^{d-1}$ with subgradients in $Y$.
Let $u_\epsilon$ be the convolution of $u$ with a smooth kernel of width $\epsilon$, plus $\epsilon|z|^2$, and let $v^*_\epsilon$ be the same convolution of $v^*$. Put
\[
 F_\epsilon(z)=(1-s)z+s\,\nabla v^*_\epsilon(\nabla u_\epsilon(z)).
\]
For $z\ne z'$ put $\pi=\nabla u_\epsilon(z)$, $\pi'=\nabla u_\epsilon(z')$. Then
\[
 (F_\epsilon(z)-F_\epsilon(z'))\cdot(\pi-\pi')=(1-s)(z-z')\cdot(\pi-\pi')+s(\nabla v^*_\epsilon(\pi)-\nabla v^*_\epsilon(\pi'))\cdot(\pi-\pi')>0,
\]
since the first term is positive by strict convexity and the second is nonnegative. So $F_\epsilon$ is injective. Its derivative is $(1-s)I+sBA$ with $A=D^2u_\epsilon(z)$ positive definite and $B=D^2v^*_\epsilon$ positive semidefinite. $BA$ is similar
to $A^{1/2}BA^{1/2}$, so its eigenvalues are nonnegative and the determinant is at least $(1-s)^{d-1}$. Hence $|F_\epsilon(K)|\ge(1-s)^{d-1}|K|$.

Let $\epsilon\downarrow0$ and $z_\epsilon\in K$, $z_\epsilon\to z\in K$. Since $u_\epsilon\to u$ locally uniformly, every limit of $\nabla u_\epsilon(z_\epsilon)$ is a subgradient of $u$ at $z$, so $\nabla u_\epsilon(z_\epsilon)\to\nabla u(z)$. In the same way every limit
of $\nabla v^*_\epsilon(\nabla u_\epsilon(z_\epsilon))$ is a subgradient of $v^*$ at $\nabla u(z)$. The subdifferential of $v^*$ at $p$ is $M(p)$, because the directional derivative of $v^*$ at $p$ in the direction $e$ is $\max_{y\in M(p)}y\cdot e$ and $M(p)$ is
convex and compact. So all limits of $F_\epsilon(z_\epsilon)$ lie in $C_s$. By compactness, $F_\epsilon(K)$ lies in any given neighborhood of $C_s$ for small $\epsilon$. The area of the closed neighborhoods of the compact set $C_s$ decreases to $|C_s|$, so
$|C_s|\ge(1-s)^{d-1}|K|$.

All points of $C_s\times\{st\}$ lie on nontrivial segments on which $V$ is affine, so they belong to $\mathcal B$. For every $s\in(0,1)$ the slice of $\mathcal B$ at height $st$ thus has area at least $(1-s)^{d-1}|K|>0$, and Fubini's theorem gives
$|\mathcal B|>0$, a contradiction. So $|N|=0$.

\emph{Step 2. The interior residual is nonnegative.} By Proposition~\ref{prop:interior}, $\nu_i:=\nu(V_i)$ is locally Lipschitz in $\operatorname{int}X$ and nonincreasing in $x_i$. Therefore
\begin{equation}\label{e:q11}
 \mathcal R:=\rho(g-1)-\operatorname{div}(\rho h)=\rho\sum_i(-\partial_i\nu_i)+\rho(g-1-d)-\nabla\rho\cdot h
\end{equation}
is locally bounded in $\operatorname{int}X$; the first sum has nonnegative terms, and the other two terms are integrable on $X$ by Lemma~\ref{e:lem}. For Lipschitz $f$ with compact support in $\operatorname{int}X$, $\mathcal L(f)=\int f\mathcal R$.

Let $\mathcal G$ be the closure of the set of all $(z,\nabla V(z))$, $z\in\operatorname{int}X$. It is compact, projects onto $X$ and consists of supports. Let $\phi\ge0$ be continuous with compact support in $\operatorname{int}X$ and
\[
 V_{-\delta}(x)=\max_{(z,q)\in\mathcal G}\{V(z)+q\cdot(x-z)-\delta\phi(z)\},\qquad f_\delta=(V-V_{-\delta})/\delta .
\]
The plane based at $x$ itself gives $0\le f_\delta\le\phi$. So $V_{-\delta}=V$ outside $\operatorname{supp}\phi$, and $V_{-\delta}\ge V-\delta\max\phi$; in economy (B), $V$ has a positive minimum on $\operatorname{supp}\phi$ by Lemma~\ref{e:lem}, so $V_{-\delta}\ge0$ for
small $\delta$. Hence $V_{-\delta}$ is admissible, \eqref{e:q2} gives $\mathcal L(f_\delta)\ge0$, that is $\int f_\delta\mathcal R\ge0$.

Let $x\notin\mathcal B$ and let $(z_\delta,q_\delta)$ attain the maximum at $x$. Any limit $(z,q)$ as $\delta\downarrow0$ is a support with $V(z)+q\cdot(x-z)=V(x)$, so $x$ and $z$ share a contract and $z=x$. Hence $z_\delta\to x$. Since
$V(x)\ge V(z_\delta)+q_\delta\cdot(x-z_\delta)$, $f_\delta(x)\ge\phi(z_\delta)\to\phi(x)$. So $f_\delta\to\phi$ almost everywhere, and dominated convergence gives $\int\phi\mathcal R\ge0$ for every such $\phi$. Thus $\mathcal R\ge0$ almost everywhere.

\emph{Step 3. The interior residual vanishes.} Let $K\subset\operatorname{int}X$ be compact and let
\[
  \begin{gathered}
 W(x)=\max_{z\in K}\{V(z)+\nabla V(z)\cdot(x-z)\}\le V(x),\\
 C=\{x\in X:W(x)=V(x)\}\supset K,\qquad f_\delta=(W+\delta-V)_+/\delta .
 \end{gathered}
\]
Then $0\le f_\delta\le1$, $f_\delta=1$ on $C$, and $f_\delta(x)=0$ for small $\delta$ if $x\notin C$. So $f_\delta\to\mathbf 1_C$ \emph{everywhere on} $X$, also on the faces. The function $V+\delta f_\delta=\max(V,W+\delta)$ is admissible, so $\mathcal L(f_\delta)\le0$. A point of
$C\cap\partial X$ shares a contract with a point of $K$; by Step 1, $C\cap\partial X$ has area zero.

Let $c>0$ be the minimum over $K$ and $i$ of $V_i$. Then $\partial_iW\ge c$ almost everywhere. For $M\ge\nu(c)$ let $\nu_i^M=\min(\nu_i,M)$, $h^M_i=x_i+\nu_i^M$, and let $\mathcal L^M$ be $\mathcal L$ with $h^M$ in place of $h$. Where $\nu_i>M$ we have $V_i<c$, and there
$\partial_if_\delta=(\partial_iW-V_i)/\delta>0$ almost everywhere on $\{f_\delta>0\}$ and $\partial_if_\delta=0$ almost everywhere on $\{f_\delta=0\}$. Hence
\[
 \mathcal L^M(f_\delta)=\mathcal L(f_\delta)-\int\rho\sum_i(\nu_i-\nu_i^M)\partial_if_\delta\ \le\ 0 .
\]
On each line parallel to $e_i$ through the interior, $\nu_i^M$ is nonincreasing with values in $[0,M]$ and locally Lipschitz in the open interval. So it is absolutely continuous up to both ends, with total variation at most $M$. Integration by parts on lines gives, for
Lipschitz $f$,
\begin{equation}\label{e:q12}
 \mathcal L^M(f)=\int_{\operatorname{int}X}f\,\mathcal R^M+\int_{\partial X}\rho f\,h^M\!\cdot n,\qquad
 \mathcal R^M=\rho\sum_i(-\partial_i\nu_i^M)+\rho(g-1-d)-\nabla\rho\cdot h^M ,
\end{equation}
where $\mathcal R^M\in L^1$ and the face densities are bounded for fixed $M$.

\emph{First} let $\delta\downarrow0$ with $M$ fixed. Dominated convergence in \eqref{e:q12} and the zero area of $C\cap\partial X$ give $\int_{C\cap\operatorname{int}X}\mathcal R^M\le0$. \emph{Then} let $M\uparrow\infty$. Almost everywhere
$-\partial_i\nu_i^M=-\partial_i\nu_i\,\mathbf 1_{\{\nu_i<M\}}$, which increases to $-\partial_i\nu_i$; the other terms converge in $L^1$. Monotone convergence gives $\int_{C\cap\operatorname{int}X}\mathcal R\le0$. With Step 2, $\mathcal R=0$ almost everywhere on
$C\supset K$. As $K$ was arbitrary, $\mathcal R=0$ almost everywhere in $\operatorname{int}X$. (The order matters: before this point the face densities without truncation are not known to be integrable.)

\emph{Step 4. The fluxes at the faces vanish.} By \eqref{e:q11} with $\mathcal R=0$, $\rho\sum_i(-\partial_i\nu_i)$ is integrable on $X$; its terms are nonnegative and $\rho$ is bounded below, so each $\partial_i\nu_i\in L^1(X)$. On almost every line $\nu_i$ has finite limits
at both ends, each bounded by the mean of $\nu_i$ on the line (times a constant) plus its total decrease; so the traces are integrable on the faces. They equal $\nu(V_i(a+,x_{-i}))$ and $\nu(V_i(b-,x_{-i}))$. Integration by parts gives, for every Lipschitz $f$,
\begin{equation}\label{e:q13}
 \mathcal L(f)=\int_{\partial X}\rho f\,h\cdot n .
\end{equation}
By Proposition~\ref{prop:interior}, $h\cdot n=1-\nu(V_i(a+))\le1-\nu(\tfrac12)=0$ on lower faces and $h\cdot n=-\tfrac14+\nu(V_i(b-))\le-\tfrac14+\nu(8)=0$ on upper faces. So $\rho h\cdot n$ is a nonpositive density, and it vanishes almost everywhere if its integral
$\mathcal L(1)$ is not negative. In (F), $\mathcal L(1)=0$. In (B), $W=(V-\epsilon)_+$ is admissible for $\epsilon>0$, and \eqref{e:q2} gives $\mathcal L(\min(V/\epsilon,1))\ge0$. Apply \eqref{e:q13} to $\min(V/\epsilon,1)$, which tends to $1$ where $V>0$, that is, everywhere on
$\partial X$ except possibly at one vertex, a set of area zero because $d\ge2$. Dominated convergence gives $\mathcal L(1)\ge0$. In both economies, therefore,
\begin{equation}\label{e:q14}
 h\cdot n=0\ \text{ a.e. on }\partial X,\qquad\mathcal L(f)=0\ \text{ for every Lipschitz }f,\qquad \E{}g=1,\ \text{ hence } g=w_V .
\end{equation}

\emph{Step 5. Conclusion.} Let $J(f)=C(f)-\E{}f+\E{}S(x,\nabla f)$ on Lipschitz $f$ with nonnegative slopes, convex or not (the relaxed problem). Concavity of $C$ and of the square root give $J(f)\le J(V)+\mathcal L(f-V)=J(V)$ by \eqref{e:q14}, with equality only if $\nabla f=\nabla V$ almost
everywhere. So $V$ solves the relaxed problem and $V=v^{\rm r}$ up to a constant. In particular $v^{\rm r}$ is convex in $x$. This proves (c), and the implication from nonconvexity to $P(\mathcal B)>0$ in (a).

\emph{A convex relaxed solution is strictly convex.} The function $v^{\rm r}$ is $C^2$ on the closed box, real analytic in the free variables on the relative interior of each face (including the full-dimensional one), and its own slope is $\frac12$ on lower and $8$ on upper faces.
Suppose it is convex and affine on a nontrivial segment. The open segment lies in the relative interior of the smallest face $\Phi$ that contains it, and by analyticity $v^{\rm r}$ is affine on the whole chord of $\Phi$ through the segment. The Hessian in the free variables is positive
semidefinite and its quadratic form vanishes in the direction of the chord, so it maps this direction to zero, and the gradient in the free variables is constant along the chord. At an end of the chord some free coordinate $i$ reaches a face, so $V_i\in\{\frac12,8\}$ along the
chord. Take a point of the open chord and the line through it parallel to $e_i$. On this line $V_i$ is nondecreasing, equals $\frac12$ and $8$ at the two ends and equals one of these values at an inner point. So it is constant on an interval, hence by analyticity on the whole line,
a contradiction. Thus $\mathcal B=\varnothing$ in (b). In economy (F) a convex $v^{\rm r}$ is admissible, hence equal to $V$ up to a constant, and $\mathcal B=\varnothing$; this completes (a).

\emph{The weight at the lowest type.} By \eqref{e:q14}, $\nu(V_i)=1$ almost everywhere on lower faces. As $\nu(V_i)$ is nonincreasing in $x_i$ and continuous inside, $\nu(V_i)\le1$, that is $V_i\ge\frac12$, everywhere in $\operatorname{int}X$. In $\mathcal R=0$ drop the nonnegative terms
$-\partial_i\nu_i$ and use $\partial_i\log\rho=\frac3{2(-x_i)}>0$:
\[
 w_V(x)-1-d\ \le\ \sum_i\frac3{2(-x_i)}\,(x_i+\nu(V_i))\ \le\ \sum_i\frac{3(x_i+1)}{2(-x_i)}
\]
almost everywhere, hence everywhere by continuity. Let $x\to(a,\dots,a)=(-1,\dots,-1)$. \hfill$\square$

\subsection{A local test, without an assumption on the pooled share}\label{e:s7}
\begin{proposition}[A local test]\label{prop:local}
In both economies the residual $\mathcal R$ of \eqref{e:q11} vanishes almost everywhere on $\operatorname{int}X\setminus\mathcal B$. So if $\mathcal R\ne0$ on a set of positive measure, almost every type in this set pools.
\end{proposition}
\begin{proof}
Let $K\subset\operatorname{int}X\setminus\mathcal B$ be compact. \emph{Downward.} Let $\phi$ be continuous, $0\le\phi\le1$, $\phi=1$ on $K$, with compact support in $\operatorname{int}X$. As in Step 2, $0\le f_\delta\le\phi$, $\int f_\delta\mathcal R\ge0$ and $f_\delta\to1$ on $K$. So
$\int_K\mathcal R+\int_{\operatorname{supp}\phi\setminus K}|\mathcal R|\ge0$. Shrink the support of $\phi$ to $K$: $\int_K\mathcal R\ge0$. \emph{Upward.} Define $W$, $C$, $f_\delta$ from $K$ as in Step 3. A point of $C$ shares a contract with a point of $K$; as
$K\cap\mathcal B=\varnothing$, $C=K$. So $V-W$ has a positive minimum outside any neighborhood of $K$, and for small $\delta$ the function $f_\delta$ is supported in a fixed compact subset of $\operatorname{int}X$. Hence $\int f_\delta\mathcal R=\mathcal L(f_\delta)\le0$, and $\delta\downarrow0$
gives $\int_K\mathcal R\le0$. So $\int_K\mathcal R=0$ for every compact $K\subset\operatorname{int}X\setminus\mathcal B$, and $\mathcal R=0$ almost everywhere on this set by inner regularity.
\end{proof}

\begin{remark}
There is a second proof of the direction that is used in Theorem~\ref{thm:dim}, that a pooled share of zero implies the first-order system and a weight of at most $d+1$ at the lowest type. It disintegrates the first variation over the contacts and shows that no singular part and no wrong sign on a face can remain. It does not give the regularity in Proposition~\ref{prop:interior}, nor the converse direction
in part (a), so we do not reproduce it.
\end{remark}

\section{Three, four and more sources}\label{app:dim}

This appendix proves Theorem~\ref{thm:dim}, Remark~\ref{rem:noexit} and Propositions~\ref{prop:super} and~\ref{prop:four}. The type is $t=\theta$, $D=[1,2]^d$, $\gamma=1$, and $p_i=\partial_iv$, $B_i$, $S$ and $k_i$ are as in Section~\ref{sec:foc} and Appendix~\ref{app:two}, with sums over $d$ coordinates.

\subsection{One source}
Let $B_+=\max(B,0)$ and solve $v'=t^3/(t+2B_+)^2$, $B'=e^{-v}-1$, $B(1)=0$ from the initial value $v(1)$. The value $v(1)=0$ gives $B(2)<0$, and $v(1)=-2$ gives $B(2)>0$ because $v'\le t$. The solution depends continuously on $v(1)$, so some initial value gives $B(2)=0$. Since $v$ increases strictly, $B$ is strictly concave, so $B>0$ inside and
$v'=t^3/(t+2B)^2$. Integration of $B'$ gives $\E e^{-v}=1$. Jensen's inequality and $v'\le t$ give $e^{-v(1)}\le e^{2/3}<2$. With $p=v'$ and $k=\frac14(t/p)^{3/2}$,
\begin{equation}\label{eq:oned}
 k\Bigl(v''+\frac{3p}t\Bigr)=\tfrac12+\tfrac32\sqrt{t/p}-e^{-v}\ge2-e^{-v(1)}>0 .
\end{equation}
So $v$ solves \eqref{eq:pde} for $d=1$ and is strictly convex in $x$. It remains to check that the lowest type participates.
Write $u(t)=v(t)-v(1)$ and let $Y=t^3/(t+2B)$. Then by Fubini
\[
 \E(S-u)=\int_1^2\left(Y-\frac{4-t}{2t^3}Y^2\right)\dd t .
\]
Since $0<B<2-t$ inside, $t^3/(4-t)<Y<t^2$. The integrand is decreasing in $Y$ on this interval. Replacing $Y$ by $t^2$ gives integral $1/2$. Thus $\E(S-u)>1/2$ and the lowest type strictly participates. By Proposition~\ref{prop:foc} the function $v$ plus a constant is optimal in the benchmark economy, earnings $Y$ increase strictly from $1$ to $4$, and all types separate.

\subsection{Three sources}\label{app:three}
In dimension $d$ write $A_i(t,p,q)$ as in Appendix~\ref{app:two}. The differential equation with the prescribed normal data is
\begin{equation}
 F_d(v)=1-\tfrac d2+\sum_i A_i(t,v_i,v_{ii})-e^{-v}=0 .
 \label{n:eqd}
\end{equation}
Whenever it has a positive-slope solution with positive transformed curvature and $\min v+\E(S-v)-g>0$, the proofs of Sections~\ref{app:compare} and~\ref{app:impl} apply with sums over $d$ coordinates, with the same rule for consumption outside $[1,4]^d$. In three dimensions we use continuation from a new polynomial. The energy bound needs a separate estimate of the \emph{mean} residual. Also, the time smoothing estimate for two dimensions no longer has the same exponent. 

\paragraph{Three sources and the mean of the equation.}
Let $z$ be the three-dimensional trial defined in Section~\ref{app:checks}. Put $R=F_3(z)$. The certified input bounds on $[1,2]^3$ are
\begin{align*}
 -1.35\le z\le2.30,\quad & z_i\ge 0.80,\quad 0.61\le z_i/t_i\le1.01,\quad
 |z_{ii}|\le4.6,\quad \textstyle\sum_{j\ne i}|z_{ij}|\le.65,\\
 z_{ii}+3z_i/t_i&\ge 0.29+\textstyle\sum_{j\ne i}|z_{ij}|,\qquad
 |\partial^\beta z|\le10^5\quad (|\beta|=3),\\
 |\partial_p A_i(t,p,z_{ii})|&\le1.65\quad (|p-z_i|\le 0.01),\\
 \|R\|_\infty\le 5\cdot10^{-5},\quad&
 \|R\|_2\le 2.6\cdot10^{-7},\qquad |\E R|\le3\cdot10^{-8}.
\end{align*}
Continue $F_3(v)=\tau R$ from $\tau=1$ to zero, writing $h=v-z$. Work while $\max_i\|h_i\|_\infty\le 0.01$ and $\sup\|D^2 h\|_{\rm op}\le 0.25$. The same extremum argument as in Section~\ref{b:cont} gives $\|h\|_\infty\le 0.0006$. Throughout the interpolation from $z$ to $v$ the slopes are at least $0.79$, the ratios of slopes to $t_i$ are in $[0.60,1.02]$, and $0.24\le k_i\le.54$. The averaged exponential $a=\int_0^1 e^{-z-sh}\dd s$ is in $[0.099,3.9]$. Also $\E a\ge 0.999$ since $\E e^{-z}=1-\E R$ and $|h|\le 0.0006$.

\paragraph{Center at an endogenous mean.}
Let $c=\E(ah)/\E a$ and $u=h-c$. The averaged divergence equation in Section~\ref{b:energy} gives $|c|\le|\E R|/0.999$. Moreover
\[
 |\E u|\le\sqrt{\E a^2/(\E a)^2-1}\,\|u-\E u\|_2
 \le2\|\nabla h\|_2/\pi
\]
by $\E(au)=0$ and the Neumann Poincaré inequality on the unit cube. Testing with $u$ gives
\[
 0.24\|\nabla h\|_2^2+\E(au^2)
 \le(\|R\|_2+2|\E R|)\|\nabla h\|_2/\pi .
\]
Completing the square and using $\E(ah^2)=\E(au^2)+c^2\E a$ yields, in units of $10^{-6}$,
\[
 \|\nabla h\|_2<0.43,\qquad \|ah\|_2<0.22,\qquad \|h\|_2<0.35 .
\]
In the nondivergence equation $-\sum k_i h_{ii}=f$ we have
$f=(\tau-1)R-ah-b\cdot\nabla h$ with $|b|\le1.65\sqrt3<2.86$. Reflection and subtraction of $0.39\Delta h$ as in \eqref{b:h2} give
\[
 H=\|D^2h\|_{L^2({\rm Frobenius})}
 \le \frac{(0.26+0.22+2.86\cdot.43)10^{-6}}{0.39-0.15\sqrt3}<13.5\cdot10^{-6}.
\]
Since the shell of max norm $j$ in $\mathbb Z^3$ has $24j^2+2$ points, the nonconstant Fourier series of $h$ has absolute sum at most $H\sqrt{52/\pi^4}<0.75H$. Thus $\|h\|_\infty<11\cdot10^{-6}$.

\paragraph{A bound at every point.}
In $\nabla k_i(t,v_i)$ the terms without $D^2 h$ have combined norm at most $\sqrt{1.65^2+(0.81\cdot.65/0.79)^2}$. The diagonal term follows from the bound on $\partial_p A_i$. The remaining row contributes at most $0.81\cdot 0.25/0.79$. Hence $\Lip(k_i)\le2.2$ after even reflection. As in Section~\ref{b:heat}, the expression $f=\tau R+e^{-v}-(1-3/2)-\sum A_i(t,v_i,z_{ii})$ gives $\Lip(f)\le10^7$, using the third derivative bound only for $z$.

Freeze $A=\diag(k_i(x))$ at an arbitrary point of the reflected cube. Use the same Gaussian convolution $S_s$ and set $r=0.004$, $T=r^2$. The scalar source for the frozen equation satisfies
\[
 g(y)=A:D^2h(y)=-f(y)+b_0(y),\qquad |b_0(y)|\le1.65|x-y|
\]
by $3\cdot2.2\cdot.25=1.65$. Reflection preserves the operator norm bound by orthogonal conjugation. Write $P=\sup|\nabla h|$, $Q=\sup|f|$. For any unit direction $e$ the smoothed derivative is bounded by
\[
 |\partial_e S_T h|\le 0.65 H/\sqrt r.
\]
Indeed the squared factor from Fourier Cauchy--Schwarz is at most
\[
 \frac13\sum_{n\ne0}\frac{\exp(-2\pi^2(0.24)r^2|n|^2)}{\pi^2 |n|^2}
 \le \frac{26}{3\pi^2}\int_0^\infty e^{-2\pi^2(0.24)r^2 u^2}\dd u
 <0.65^2/r.
\]
The $1/3$ follows by sign and permutation symmetry after replacing $A$ by its scalar lower bound. The first derivative kernel has absolute integral at most $1/\sqrt{0.48s}$ and distance-weighted integral at most $\sqrt{3(1.08)/0.48}<3$. The integrated heat identity and the expression for $f$ give
\[
 P\le 0.65H/\sqrt r+3rQ+3(1.65)r^2,\qquad
 Q\le 5\cdot10^{-5}+3.9(11\cdot10^{-6})+2.86P .
\]
Solving gives $P<0.00024$, $Q<0.0008$. For the second directional derivative the Gaussian factor has root mean square at most $\sqrt2/(0.48s)$, by rotating the normal in the direction $A^{-1/2}e$. The absolute and distance-weighted integrals are at most $3/s$ and $5.31/\sqrt s$. With $s_0=10^{-24}$ we get
\[
 |h_{ee}(x)|\le H(1+0.815/r)^{3/2}+2(5.31)(1.65r+10^7\sqrt{s_0})
      +3Q\log(T/s_0)<0.22 .
\]
The first term uses the product Gaussian sum in three dimensions. Both continuation bounds improve strictly, so the argument at the end of Section~\ref{b:heat} gives $\tau=0$. The curvature matrix $M(v)$ is bounded below by $(0.29-0.25-3(0.01))I>0$. Finally $\E(v-v_{\min})\le 3(1.02)(2/3)$ and $\E S\ge3(2\sqrt{0.60}-0.60)(7/6)$ by the slope ratios. The minimum utility after balancing the budget exceeds $0.77$. This proves Theorem~\ref{thm:dim}(a) for $d=3$. The case $d=2$ is Theorem~\ref{thm:two}.

\subsection{The comparison: proof of Proposition~\ref{prop:super}}\label{app:super}
Suppose that the pooled share is zero, in either economy. By Theorem~\ref{thm:mass}(b) and \eqref{e:q14} the optimum $V$ satisfies $\mathcal L(f)=0$ for every Lipschitz $f$, with $g=w_V$. Put $v(t)=V(x(t))-C(V)$. Since $\partial_{x_i}=\frac12t_i^3\,\partial_{t_i}$ and $\frac12t_i^3(x_i+1/y_i)=B_i(v)$, this says
\[
 \E[B(v)\cdot\nabla\varphi-\varphi+e^{-v}\varphi]=0\qquad\text{for every Lipschitz }\varphi .
\]
Let $z$ satisfy \eqref{eq:super} and put $b=z-z(\one)-\log(d+1)-\epsilon$. For small $\epsilon>0$ the function $F_d(b)=1+\dv B(b)-e^{-b}$ is positive. Let $\varphi=(v-b)_+$. The zero normal flux of $b$ gives
\[
 \E[B(b)\cdot\nabla\varphi-\varphi+e^{-b}\varphi]=-\E[F_d(b)\varphi],
\]
and by subtraction
\[
 \E\bigl[(B(v)-B(b))\cdot\nabla\varphi+(e^{-v}-e^{-b})\varphi\bigr]=\E[F_d(b)\varphi]\ge0 .
\]
On $\{v>b\}$ the first product is at most zero, because $B_i$ decreases in its slope, and the second is negative. Hence $\varphi=0$, that is $v\le b$, and the weight of the lowest type is $e^{-v(\one)}\ge e^{-b(\one)}=(d+1)e^\epsilon>d+1$. This contradicts Theorem~\ref{thm:mass}(b). \hfill$\square$

\subsection{Four to nine sources}\label{app:nine}
\emph{Four sources.} For $d=4$ the polynomial in Section~\ref{app:checks} satisfies the stronger inequality
\[
 1+\diver B(z)>5.01\,e^{z(\one)-z}.
\]
This gives \eqref{eq:super}.

\emph{Five to nine sources.} Here one comparison function works for all five dimensions. Write $s=t-1$ in a single coordinate, $E(s)=s+s^2/2$, and set
\begin{align*}
 L(0)&=0,\qquad L'(s)=s(1-s)(1-2s+4.09s^2-2.26s^3),\\
 g(S)&=0.01S+\tfrac{0.34}{48}(1-e^{-48S})+\tfrac{3.82}{2.53}(1-e^{-2.53S}),\\
 S&=\sum_i L(s_i),\qquad z(t)=\sum_i E(s_i)-g(S).
\end{align*}
The cubic in $L'$ has positive Bernstein coefficients of degree three, so $0\le L\le L(1)=31/240=:m$. This gives $z(\one)=0$ and the required normal data. Define, for a scalar pair $(s,S)$ with $L(s)\le S\le L(s)+(d-1)m$,
\[
 \begin{aligned}
 p&=1+s-g'(S)L'(s),\quad
 j=1-g'(S)L''(s)-g''(S)L'(s)^2,\\
 D&=1+d\left[\tfrac14\sqrt{(1+s)/p}\big(3-(1+s)j/p\big)-\tfrac12\right],\quad
 q=dL(s)-S .
 \end{aligned}
\]
For each fixed $S$, the certificate gives two rational numbers $\beta,\lambda$ common to all feasible $s$, such that $p>0$ and
\begin{equation}
 D-\lambda q>(d+1)\exp\big(g(S)-dE(s)+\beta q\big).
 \label{n:single}
\end{equation}
Average over the $d$ coordinates of an arbitrary type. The left side becomes $1+\diver B(z)$ because the $q$ sum to zero. Jensen's inequality bounds the right side below by $(d+1)e^{-z}$. This proves \eqref{eq:super} for every type, including repeated productivity coordinates.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Dimension&5&6&7&8&9\\\midrule
Intervals of $S$ &96&68&61&56&54\\
Rectangles checked or excluded &7966&3864&2939&2468&2238\\
\bottomrule
\end{tabular}
\end{center}
The program reads the rational multipliers in units of $0.001$ and checks the entire dyadic partition of $[0,dm]$. On each interval it subdivides $[0,1]$ in $s$. It skips a rectangle only when its $S$ and $L$ ranges exclude every admissible pair. The ranges of $L$ use its endpoints, those of its derivatives use the centered polynomial and absolute coefficient sums. All interval operations round outward on the $10^{-15}$ lattice. Integer square roots enclose roots. The exponential uses degree 20 at the argument divided by 128 and seven squarings. For reduced magnitude at most one, four lattice units cover Horner rounding and truncation together. This completes the proof for $4\le d\le9$. \hfill$\square$

\subsection{Ten and more sources}\label{app:tenmore}
Suppose that the pooled share is zero, in either economy. By Theorem~\ref{thm:mass}(b) the optimum is the relaxed solution, which is convex in $x$, and the lowest type has weight $\omega\le d+1$. The computation \eqref{eq:ten} with $\gamma=1$ uses nothing else and gives $\omega^{-1}<1/(d+1)$, a contradiction. This completes the proof of Theorem~\ref{thm:dim}. Remark~\ref{rem:noexit} follows because every step above
for $d\ge4$ covers the economy with signed transfers, and because $v$ and the comparison in Appendix~\ref{app:compare} do not involve $G$ or exit when $d\le3$. \hfill$\square$

\subsection{The polynomials for three and four sources}\label{app:checks}
For $d=3,4$ the trials use the integrated Chebyshev basis of Appendix~\ref{app:poly}, extending its definition to $0\le j<n$. Put $s_i=t_i-1$ and let $\mathcal I$ consist of nondecreasing index tuples in $\{0,\ldots,n\}^d$ with sum at most $g_0$. The integer coefficients $a_I$ are listed with the programs in lexicographic order. The exact formula is
\[
 z(t)=\tfrac12\sum_i(t_i^2-1)+
 \frac1{10^{14}d!}\sum_{I\in\mathcal I} a_I
 \sum_{\pi\in\mathfrak S_d}\prod_{j=1}^d L_{I_j}(s_{\pi(j)}).
\]
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Dimension & $n$ & $g_0$ & Integers & Accepted cubes up to permutation\\\midrule
3 &32&42&2487&7206\\
4 &9&14&216&7267\\
\bottomrule
\end{tabular}
\end{center}
The program expands the monomials as integers over a common denominator. For a sorted tuple of exponents, each occurrence before symmetrization contributes to the sorted monomial with multiplicity equal to the product of the factorials of the exponent counts. The program restores every permutation and checks the normal derivatives at both ends by coefficient identities.

\paragraph{Continuum enclosures.}
The program substitutes $s_i=(a_i+u_i)/m$, $|u_i|\le1$, exactly by integer shifts and polynomial translation. It refines dyadic cubes until all tests pass. Sort the centers and multiply each volume by the number of distinct center permutations. This partitions the original cube up to shared faces. The program verifies mass one. The Taylor models use total degree eight and lattice unit $10^{-16}$. Products charge the complete absolute omitted sum and both input errors as in Appendix~\ref{app:poly}. Series use a geometric tail. For the constant exponential, $|a|\le5$ and the degree-70 Horner rounding and remainder together are below 160 units. All decisions use integer arithmetic. Arbitrary-precision integers handle translation, with bounded signed intermediates in the local polynomial arithmetic.

For the third derivative bound, a monomial of total degree $j$ contributes at most its absolute coefficient times $j(j-1)(j-2)m^3$. To check the bound on $\partial_p A_i$, enlarge the error of the slope model by $0.01$ before evaluating the inequality with its positive denominator cleared. For the mean of $R$ sum signed local means with outward errors. For its second moment integrate the square of the retained polynomial up to two lattice-square units of upward rounding per product, round the root upward and add the local error before squaring and averaging. The resulting bounds are
\[
 \|R\|_\infty\le4.97515730840\cdot10^{-5},\qquad
 \|R\|_2\le2.514353459\cdot10^{-7},\qquad
 |\E R|\le2.51271014\cdot10^{-8}.
\]
For $d=4$ the program instead checks the strict pointwise sign with $5.01$ on every cube. The trial coefficients are proof inputs. Their discovery uses floating point, but the inequalities, subdivisions and margins do not rely on a floating-point solver's accuracy.

\subsection{Four sources: proof of Proposition~\ref{prop:four}}\label{app:four}
\paragraph{An upper bound for every tax.} Use the polynomial $z$ from Section~\ref{app:checks} with $d=4$. In this section $p_i=z_{t_i}$, $Y_i=(t_i^3p_i)^{1/2}$,
\[
 E=e^{-z},\qquad A=1+\diver B(z),\qquad R=A-E,\qquad
 B_i(z)=\tfrac12 t_i\big(\sqrt{t_i/p_i}-1\big).
\]
The checked normal data give $\int A=1$. The program gives $A>0$ everywhere. All integrals here use uniform productivity. For any feasible utility $u$ with earnings $y$, put $w=e^{C(u)-u}$ and $D(A,w)=A\log(A/w)-A+w$. Define
\[
 U=\int\big[S(t,p)-z+A\log(A/E)\big]-1/2.
\]
Then
\begin{equation}
 U-C(u)\ \ge\
 \int\left[D(A,w)+\sum_i\frac{(y_i-Y_i)^2}{2Y_i}\right].
 \label{n:dualidentity}
\end{equation}
The difference is precisely excess receipts. Indeed the tangent of $S$ has derivative $B$, and subtracting its value at the true gradient from the tangent gives the displayed squares. Integrate $B\cdot\nabla(u-z)$ by parts. The normal terms vanish, giving the identity by $\log w=C(u)-u$. The argument on lines in Section~\ref{app:compare} covers every admissible tax.

\paragraph{A correction near the lowest type.}
Write $s_i=t_i-1$, $h=0.026$, $b=0.03$, $v_i=h-s_i-b\sum_{j\ne i}s_j$. Put
\[
 \Delta=6\sum_i(v_i)_+^3,\qquad Z=z+\Delta,\qquad
 K_Z=\int[S(t,\nabla Z)-Z]-1/2.
\]
Use $Z+K_Z$ as the promised utility. The trial has earnings $\sqrt{t_i^3 Z_{t_i}}$. Its tax is given by the minimum formula in Proposition~\ref{prop:four} on the whole orthant. By the supporting inequality no deviation is profitable; positive utility is proved below.

\paragraph{The shape.}
In $t$ coordinates convexity in $x$ is equivalent by diagonal congruence to positive semidefiniteness of
$D^2 Z+\diag(3 Z_{t_i}/t_i)$. Write
\[
 L_i=t_i z_{ii}+3p_i-t_i\sum_{j\ne i}|z_{ij}|.
\]
The row margin, multiplied by $t_i$, is bounded below by
\[
 \begin{split}
 L_i &+18(v_i)_+\big[1.82t_i-3(v_i)_+\big]\\
 &-0.54\sum_{j\ne i}(v_j)_+\big[2.06t_i+3(v_j)_+\big].
 \end{split}
\]
Indeed differentiating each cubic gives a rank-one Hessian with coefficient $36(v_j)_+$. Charge the entire off-diagonal absolute sum in that row. The program proves nonnegativity. It may replace the positive correction by zero or by its polynomial using $v_i$ with either sign, since both are lower bounds. Also $p_i\ge.7$ and $Z_{t_i}\ge.7-18(1+3b)h^2>0.82^2$.

\paragraph{The levels.} Temporarily allow the trial utility to take any sign. The shift imposes the exact budget algebraically. Its normalized weight is $E e^{-\Delta}/\int E e^{-\Delta}$. By $\log x\le x-1$ and $e^{-r}\le 1-r+r^2/2$ for $r\ge0$,
its integrated divergence in \eqref{n:dualidentity} is at most
\[
 \int\big[D(A,E)+R\Delta+E\Delta^2/2\big]
 \le \frac{\sigma^2}{1.8}+\sigma\sqrt{M}+M/2,\qquad
 \sigma^2=\int R^2/E,\quad M=\int E\Delta^2 .
\]
For the first step let $I=\int Ee^{-\Delta}$ and $w=Ee^{-\Delta}/I$. Since $\int A=\int w=1$, $\int D(A,w)=\int A\log\frac AE+\int A\Delta+\log I$, and $\log I\le I-1\le\int E-\int A-\int E\Delta+\frac12\int E\Delta^2$. The sum is $\int[D(A,E)+R\Delta+\frac12E\Delta^2]$. For the second step use $|R|\le E/10$ and the second derivative of $D$ in its first argument.

\paragraph{Certified errors.}
The program proves, for the continuum integrals,
\[
 \begin{gathered}
 0.04<E<6,\quad |R|\le E/10,\quad \sigma\le 0.000447,\quad
 0.7\le p_i\le1.01t_i,\\
 3.897516\le\int [S(t,p)-z+R]-1/2\le3.897532.
 \end{gathered}
\]
Adding $\int D(A,E)\in[0,\sigma^2/1.8]$ gives the upper value $U$.

For any nonnegative integer $j$, change variables on a simplex to obtain
\[
 I_j=\int (v_i)_+^j\mathbf1_{\{v_i>0\}}=
 \frac{h^{j+4}j!}{b^3(j+4)!}.
\]
Its intercepts are at most one since $h<b$. Thus $M\le 6\cdot16\cdot36 I_6<(2\cdot10^{-6})^2$. For the earnings term in \eqref{n:dualidentity} write $D_i=-\Delta_{t_i}$. Its $i$th summand is
\[
 \frac{t_i^{3/2}D_i^2}{2\sqrt{p_i}\,(\sqrt{p_i}+\sqrt{p_i-D_i})^2}.
\]
The $L^2$ norm of $t_i^{3/4}D_i$ is at most $18\sqrt{I_4}(1.02+3b\cdot1.69)$ by the triangle inequality, since $t_i\le1+h$ on its own simplex. With $\sqrt{p_i}\ge.83$ the integrated sum is below $1.82\cdot10^{-9}$. Including the divergence gives a total gap below $1.15\cdot10^{-7}$.

To verify participation, note that $\int A=1$ and $A\ge\frac9{10}E$ give $\int E\le\frac{10}9$. By Cauchy--Schwarz $|\int R|\le\sigma(\int E)^{1/2}$ and $\int E\Delta\le(\int E)^{1/2}\sqrt M$. As $e^{-\Delta}\ge1-\Delta$, $\int Ee^{-\Delta}\ge1-\int R-\int E\Delta\ge1-2\sigma-2\sqrt M>0.99$. Hence $C(Z)<0.02$ before the shift. The preceding comparison gives $C(Z)+K_Z>3.8975158$. Since $z(\one)>-1.722$ and $z$ is increasing, even the minimum shifted utility exceeds two. This proves admissibility and both assertions about values. Every interior type has a unique best choice; boundary types have probability zero. \hfill$\square$

\section{Separate taxes, the tax on the total, and many sources}\label{app:G}

\subsection{Proofs for Section~\ref{sec:separate}}\label{app:sepproofs}
Productivities are written $t_i$, and $X=[-1,-\frac14]^d$ is the box of transformed types $x_i=-t_i^{-2}$. By Proposition~\ref{prop:exit} with $H(L)=\sum_iL_i$ there is $\alpha\in[0,1]$ such that the optimal utility $V$ of the benchmark economy maximizes
\begin{equation}\label{n:shadow}
 \alpha C(U)-\E\,\ell(U),\qquad \ell(U)=c-\sum_iy_i ,
\end{equation}
over all convex nondecreasing $U\ge0$ on $X$, where $(c,y)$ belongs to $U$ by \eqref{eq:ic}. We write $q=\nabla V$.

\begin{lemma}[Activity]\label{lem:active}\label{n:alljoint}
In the benchmark economy with $d\ge2$, $q_i>0$ almost everywhere for every $i$, and $V>0$ in the interior of $X$.
\end{lemma}
\begin{proof}
In \eqref{n:shadow} mix $V$ with a nonnegative affine envelope of slope $\one$, giving the latter weight $\lambda$. The losses in $C$ and changes in mean consumption are bounded by a constant times $\lambda$. Output on a coordinate with $q_i=0$ increases by $\sqrt{2\lambda}$, and elsewhere it is at least $\sqrt{1-\lambda}$ times the old output. Thus $q_i>0$ almost everywhere. An interior zero of $V$ would force a full subbox of zeros by monotonicity. Hence $V>0$ throughout the interior.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sep} and of the first part of Theorem~\ref{thm:separate}]
Consumption is nonnegative at every earnings vector under an admissible tax, so staying out is never better than zero earnings. Under $T=\sum_iT_i(y_i)$ a person therefore maximizes $\sum_i(y_i-T_i(y_i)-y_i^2/(2t_i^2))$ term by term, and utility is additive, that is, a sum of functions of one productivity.

\emph{A limit of separate taxes.}
If a sequence of separate taxes approached the optimum, the compactness argument on the open box in Appendix~\ref{app:exit} would give local uniform convergence along a subsequence to the unique optimum. Each utility in the sequence is additive. So all rectangular differences in pairs of coordinates vanish in the limit. Telescoping coordinate replacements from a common base point gives an additive limit, including on the boundary by continuity.

\emph{The best additive utility.}
For a single $t$, uniform on $[1,2]$, solve $v'=p=t^3/(t+2B)^2$, $B'=e^{-v}-1$, $B(1)=B(2)=0$. This is \eqref{eq:sepode} with $u=v$. For existence replace $B$ in the denominator by $B_+=\max(B,0)$ for the shooting problem. The initial value $v(1)=0$ gives $B(2)<0$, and $v(1)=-2$ gives $B(2)>0$ since $v'\le t$. Continuous dependence gives a root. Strict increase of $v$ makes $B$ strictly concave, so $B>0$ inside and the original equations hold. Normalization gives $e^{-v(1)}\le e^{2/3}<2$ by Jensen and $p\le t$.  With $k=\frac14(t/p)^{3/2}$ this gives
\[
  k(v''+3p/t)=\tfrac12+\tfrac32\sqrt{t/p}-e^{-v}>0 .
\]
So $v$ is strictly convex as a function of $-t^{-2}$, and earnings increase strictly.
The combination of these one-source rules, with a common shift of the budget, is optimal among additive envelopes. Indeed, after translating to budget equality the criterion is $C(V)-\E V+\E S-\frac12$. Independence makes it a sum up to $\frac12$, and the one-dimensional integration by parts of Appendix~\ref{app:foc} proves the separate upper bounds, even allowing arbitrary shifts. Participation is slack. Since $B\le\min(t-1,2-t)$, $Y/t^2=t/(t+2B)\ge3/5$. Thus $\E S\ge(21/25)(7/6)$ per source and $\E[v-v(1)]\le2/3$. The lowest utility exceeds $d/4-1/2$. The rule $\sum_i\min_{\theta}\{u(\theta)+y_i^2/(2\theta^2)\}$, shifted by the same constant, implements it, leaves positive consumption at every earnings vector and belongs to a separate tax. This proves Proposition~\ref{prop:sep}.

\emph{An improvement.} At this rule the derivative of the translated criterion against a smooth interior bump is integration against $\prod_i w_i-1-\sum_i(w_i-1)$, where $w_i=e^{-v(t_i)}$. It is strictly positive near the low corner since every $w_i>1$ there. A small positive bump supported inside that region preserves strict convexity in $x$, positive slopes and participation after rebalancing. It strictly improves the best additive shape, contradicting the proposed limit.

\end{proof}

\begin{proof}[Proof of the bounds for $d=2$ in Theorem~\ref{thm:separate}]
Let $C_{\rm sep}$ be the certainty equivalent of the best separate tax. We show
\begin{equation}\label{eq:sepbounds}
 2.1970999\le C_{\rm sep}+\tfrac12\le2.197119874 .
\end{equation}
With $1.6976733424508\le K\le1.6976733424514$ from Theorem~\ref{thm:two}(e) this gives $0.000553\le K-C_{\rm sep}\le0.000574$.

\emph{Upper bound.} Divide $[1,2]$ into $256$ equal bins and let $w$ be a step function on them, positive, nonincreasing and with mean one. Its values are rational and listed with the programs. Let $A(t)=\int_1^t(w-1)$, which is nonnegative and zero at both ends. For one source and any nondecreasing Lipschitz $v$, concavity of the logarithm gives $C(v)\le\E[wv]+\E[w\log w]$, and
$\E[(w-1)v]=-\int_1^2Av'$. Maximizing the surplus in $p=v'$ after this adjustment,
\[
 \begin{aligned}
 C(v)-\E v+\E S(t,v')&\le\int_1^2w\log w\dd t+\int_1^2\sup_{p\ge0}\Bigl\{t^{3/2}\sqrt p-\bigl(\tfrac t2+A(t)\bigr)p\Bigr\}\dd t\\
 &=\int_1^2w\log w\dd t+\int_1^2\frac{t^3}{2(t+2A(t))}\dd t .
 \end{aligned}
\]
Twice the right side bounds $C_{\rm sep}+\frac12$. Within a bin $D=t+2A$ is positive and affine, and the second derivative of $t^3/(2D)$ is $t[(tD'-\frac32D)^2+\frac34D^2]/D^3>0$, so the trapezoid rule gives an upper bound for the last integral. The bound holds for additive utilities of any sign, with or without exit.

\emph{Lower bound.} Let earnings from each source be an increasing step function $y$ on the same bins, with rational values that are listed with the programs, and let $f(t)$ be continuous with $f(1)=0$ and $f'=y^2/t^3$. On each bin $f$ is $-y^2/(2t^2)$ plus a constant. It is convex in $x$ because the slopes increase. Take the utility $f(t_1)+f(t_2)+k$, where $k$ is mean receipts less $\frac12$. Here $k>0.767$. The tax
that implements this utility is separate and leaves consumption at least $k>0$ at every earnings vector, so it is admissible. Receipts are computed exactly on the bins, and because $f$ is concave in $t$ on each bin, trapezoids bound $\int e^{-f}$ from above. The program evaluates both bounds with exact rational sums and outward rounding of logarithms and exponentials, and gives \eqref{eq:sepbounds}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:quad}]
Let $f=\prod_if_i$, let $\phi_i$ be as in Appendix~\ref{app:corner}, and $\lambda=\E\Phi'(\tilde U)$. Variations of one function $u_i$ alone are allowed in the class of separable outcomes, and so are constants. Since $\tilde U>0$, revenue above the requirement is feasible in this class (subtract a small constant), so a multiplier exists, and it equals $\lambda$. These variations give the one-source conditions
\[
 \frac{\partial_i(f_i\phi_i)}{f_i}=\frac{\E[\Phi'(\tilde U)\mid\theta_i]}\lambda-1,\qquad\phi_i=0\ \text{ at both ends}.
\]
So the residual of $\tilde U$ in the first-order system for $d$ sources is $r/\lambda$ with
\[
 r=\Phi'(\tilde U)-\sum_i\E[\Phi'(\tilde U)\mid\theta_i]+(d-1)\,\E\Phi'(\tilde U).
\]
If $r\equiv0$, then $\tilde U$ solves the first-order system. It is convex in $x$, meets the revenue requirement with equality and is positive. Let $V$ be the utility under any other feasible tax and $h=V-\tilde U$. On $\Theta$ the function $V$ is bounded and continuous, and it is absolutely
continuous on every line parallel to an axis, since it is convex in $x_i$ there. Expected surplus is concave in the slopes. Because $V$ raises at least the required revenue,
\[
 \E\Phi(V)-\E\Phi(\tilde U)\le\E[(\Phi'(\tilde U)-\lambda)h]+\lambda\,\E\sum_i\phi_i\,\partial_ih=0 ,
\]
by integration by parts in each $\theta_i$, where $\phi_i=0$ at both ends, and by the first-order system. So $\tilde U$ is optimal.

If $r\not\equiv0$, choose a smooth $h$ with $\int rhf>0$. The Hessian of $\tilde U$ in $x$ is diagonal and positive definite on the closed box, so for small $\epsilon>0$ the function $\tilde U+\epsilon h$ plus the
constant that restores revenue is admissible. The derivative of its welfare at $\epsilon=0$ is $\int rhf>0$. So $\tilde U$ is not optimal.

Finally, $r\equiv0$ means that $\Phi'(u_1+\dots+u_d)$ is a sum of functions of the single $u_i$ on a product of nondegenerate intervals. For a continuous $\Phi'$ this holds if and only if $\Phi'$ is affine on the range, by Pexider's equation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:total}]
Write $S=\sum_it_i^2/2$ and let $V$ be the optimal utility in the benchmark economy. The proof uses two facts from Annex~1: a type with a support of positive slope is a point of differentiability (Lemma~\ref{n:lemreg}), and every type that finds a bundle with all earnings in $(1,4)$ optimal is an interior type (Lemma~\ref{n:leminv}).

At any given total $Y$, cost minimization gives $y_i=Yt_i^2/(2S)$ and cost $Y^2/(4S)$ by Cauchy--Schwarz. Hence the indirect utility has the form $\phi(S)$, convex and nondecreasing as a function of $-1/(4S)$. This property passes to an interior limit of taxes whose values approach the supremum, by the compactness argument in Appendix~\ref{app:exit}, using diagonal types to parametrize $S$. If the total-earnings supremum equals the optimum, the latter must therefore have this form. Its bounded slopes imply that $\phi$ is Lipschitz up to the endpoints. Where differentiable put $a(S)=\sqrt{\phi'(S)}$. Then $y_i=a(S)t_i^2$ and $2Sa(S)$ is nondecreasing.

In fact $a\le1$ almost everywhere. Otherwise cap $\phi'$ at one, fixing the lowest utility. This preserves scalar incentives since the new total earnings equal $\min(2Sa(S),2S)$, still nondecreasing. Utility falls by a nonnegative nondecreasing function $D(S)$. Expected surplus increases strictly, by the square loss $S(1-a)^2$ on the portion capped. The certainty equivalent falls by at most $\E D$, by integrating its derivative along the interpolation. Each normalized weight there is nonincreasing in $S$ and has mean one. Restoring budget balance by a common grant would strictly improve the optimum. Scalar slopes can be selected one-sidedly at jumps, and the consumption $\min_S\{\phi(S)+Y^2/(4S)\}$ implements the new utility function $\phi$.

For $1<u<2$ take a type that finds the bundle with all earnings equal to $u^2$ optimal. It is interior by Lemma~\ref{n:leminv}, and $V$ is differentiable there by Lemma~\ref{n:lemreg}. Varying a single productivity shows $\phi$ differentiable at its $S$. Consequently $a(S)\ge u^2/4$ and all $t_i\ge u$. By scalar monotonicity $a(S)\to1$ through differentiability points as $S\uparrow2d$.

For each such $S$ near $2d$ take a type with $t_1=2$ and other equal productivities below two. If $a(S)<1$, all its implied earnings lie in $(1,4)$. Its gradient plane supports on the box by convexity, contradicting Lemma~\ref{n:leminv}. Hence $\phi'=1$ almost everywhere near the top. There $V=S+\mathrm{constant}$ has positive slopes and positive definite Hessian. Arbitrary small smooth interior perturbations of either sign are allowed in \eqref{n:shadow}, because $V>0$ there. The flux $x_i+1/y_i$ vanishes, forcing $\alpha w=1$ throughout an open set where $V$ varies. This contradiction proves the strict inequality.
\end{proof}

\subsection{A fee for working: proof of Proposition~\ref{prop:fee}}\label{app:fee}
Write $u_i=\theta_i$ and $k(u)=u^2/2$. Integrals and expectations refer to the uniform law on $[1,2]^d$.

Put $R=\sum_i k(u_i)-\mu d$ and introduce
\[
 b(t)=\int_1^t(\mu-k(v))\,dv=(t-1)(2-t)(t+3)/6,\quad
 C=\sum_i u_i b(u_i),\quad D=\sum_i b(u_i)(t b(t))'|_{t=u_i}.
\]
Then $0\le b\le 5/24$, $0\le C\le ad$, $\E C=A$ by integration by parts, and $D\le3d/16$ since $t b'(t)\le2/3$. We use
\[
 P(C<A-r)\le d^{-2},\qquad P(R>2r)\le d^{-2/3}.
\]
Indeed the independent bounded summands have respective range lengths at most $a$ and $3/2$. The exponential tail bound at distance $h$ for length $l$ is $\exp(-2h^2/(dl^2))$. To see it, each centered log moment generating function has second derivative a tilted variance bounded by $l^2/4$ (compare with the midpoint), then optimize the exponential Markov bound.

\paragraph{The fee and the rare event it misses.}
At any positive fee $F$ and common rebate, people work exactly when $\sum k>F$ up to null ties, supplying $y_i=u_i^2$ when working. Zero output is always available. We prove $P(R\le-r-L/9)\le p$ including the factor of order $1/\sqrt L$ beyond the elementary exponential estimate.

Write $M=\E e^{-sR}$ and use $\E_s$ for the measure with density $e^{-sR}/M$. Expanding the exponential for each summand gives
\[
 \log M\le As^2/[2(1-2s/9)],\qquad e^{-s(r+L/9)}M\le d^{-1/2}.
\]
For the first inequality use $e^z\le1+z+z^2/[2(1-2s/9)]$ for $z\le2s/3$, by the quadratic Taylor bound for negative $z$ and $j!\ge2\cdot3^{j-2}$ for $j\ge2$ for positive $z$. The second follows by substitution. The vector $b=(b(u_i))_i$ has divergence $-R$ and zero normal component. Integration by parts gives
\[
 \E_s[b\cdot\nabla f]=\E_s[(R+sC)f],\qquad
 \E_s[(R+sC)^2]=\E_s[C+sD]\le d(a+3s/16).
\]
Take $f=s^{-1}\exp(s\min(R+r+L/9,0))$, a Lipschitz test, and use Cauchy--Schwarz. Thus
\[
 \E[C\mathbf 1_{\{R\le-r-L/9\}}]
 \le M e^{-s(r+L/9)}\sqrt{d(a+3s/16)}/s.
\]
Separate $C<A-r$ to obtain the claimed probability. The proposed rebate net of $G$ is therefore funded. All utilities before rebate are at least zero, giving $J_d^*\ge F(1-p)$, also trivially true for $p\ge1$.

\paragraph{A lower bound on the loss.}
Let $v(u)$ be the optimal normalized utility in productivity coordinates and $y$ its assigned output. Write $\mathcal C(v)=-\log \E e^{-\gamma v}/\gamma$. Completing the square in \eqref{eq:J} gives
\[
  \mu d-J_d^*=\E\sum_i\frac{(y_i-u_i^2)^2}{2u_i^2}+\E v-\mathcal C(v).
\]
Move an initially uniform type along the flow $\Phi_z$ with velocity $-b$. The smooth flow consists of diffeomorphisms of the box, since the velocity vanishes in each normal coordinate on its faces. It satisfies $dR/dz=-C$ and $dC/dz=-D$. Draw $H_0$ independently uniformly on $[T-1,T]$. From initial types with $C\ge A-r, R\le2r$, move until $R=-H_0$, staying put if already below that level. All other types stay put. Denote the resulting type by $Y$ and stopping time by $\tau$.

Along each moving path $C\ge c$ and $\tau\le3r/c$. Indeed up to time $3r/c$, $C$ drops by at most $9dr/(16c)\le4r$. By that time $R$ has fallen by at least $3r$ if motion continues. In particular
\begin{equation}\label{a:eq:dimdrift}
 \E\int_0^\tau C(\Phi_z)\,dz\ge T-1-2\sqrt{A+r^2}\,d^{-1/3}.
\end{equation}
Without the initial restrictions the mean target descent $\E(R+H_0)_+$ is at least $T-1$. The lost part is bounded by Cauchy--Schwarz using $\E(R+T)^2\le A+r^2$ and the two tail estimates above.

Let $H$ be the density of expected time on the moving paths, so $\E[Hf]=\E\int_0^\tau f(\Phi_z)\,dz$ for bounded measurable $f$. At any time $z$ the density at $u$ of types still moving is at most the reverse Jacobian
\[
 \exp\!\left(-\int_0^z R(\Phi_{-w}(u))\,dw\right)
 \le e^{-zR(u)-cz^2/2}
\]
on the admitted paths. The determinant identity follows by differentiating the reverse flow in the starting point and using $\operatorname{div} b=-R$. Along the reverse path $R$ increases at speed at least $c$. Integration in time and completing a Gaussian square give, with $R_-=\max(0,-R)$,
\[
 H(u)\le K\exp(R_-^2/(2c))\mathbf 1_{\{R\ge-T\}}.
\]
The same estimate holds if all moving paths continue down to $-T$. The density of $Y$ relative to the uniform measure is bounded by $1+adK\sqrt d$. Indeed types staying put contribute at most one. Conditional on the starting type, integrating the terminal position over $H_0$ in its unit interval amounts for moving types to integrating along the path to $-T$ with weight $C$ on the traversed portion of $[-T,1-T]$ in $R$. This follows by $d(-R)=C\,dz$. Now use $C\le ad$ and $e^{T^2/(2c)}=\sqrt d$.

The entropy inequality in \eqref{eq:gap} or Jensen's inequality under the terminal law gives
\[
  \E v-\mathcal C(v)\ge \E[v(u)-v(Y)]-\gamma^{-1}\log(1+adK\sqrt d).
\]
Global incentive compatibility gives $\partial_i v=y_i^2/u_i^3$ almost everywhere. Since $v$ is Lipschitz, the fundamental theorem along the paths and absolute continuity of the mean occupation measure give
\[
 \E[v(u)-v(Y)]=\E\sum_i H b(u_i)y_i^2/u_i^3 .
\]
Adding the surplus square and minimizing each quadratic pointwise gives
\[
 \E\sum_i\left[\frac{(y_i-u_i^2)^2}{2u_i^2}+\frac{H b(u_i)y_i^2}{u_i^3}\right]
 \ge \E\sum_i\frac{H u_i b(u_i)}{1+2H b(u_i)/u_i}
 \ge \E\frac{HC}{1+aH}.
\]
Compared with $\E[HC]$ in \eqref{a:eq:dimdrift}, the loss here is the path integral of $aH/(1+aH)$ against $C\,dz=-dR$. For $R\ge0$ this costs at most $aK \E R_+\le aK\sqrt A/2$. For $R\le0$ it costs at most
\[
 \int_0^T \frac{aK e^{w^2/(2c)}}{1+aK e^{w^2/(2c)}}\,dw
 \le \frac{2c}{T}\log(1+aK\sqrt d).
\]
For the last inequality replace $w^2$ by $T^2-T(T-w)$ and integrate. This proves the lower bound. Finally $r-T=O(L)$, $K=O(d^{-1/2})$ and $p=O(1/\sqrt{dL})$, which gives the last statement. \hfill$\square$

\begin{remark}
The bounds in Proposition~\ref{prop:fee} hold for every $\gamma$, also one that depends on $d$. The expansion holds uniformly for $\gamma\ge\epsilon(\log d)^{3/2}/\sqrt d$ for each fixed $\epsilon>0$. The bounds also hold with nonnegative consumption and exit whenever $F(1-p)\ge G$. The lower bound on the loss is inherited, since
the extra constraints only shrink the feasible set. For the upper bound use $T(y)=\min\{\sum_iy_i,\;G-F(1-p)+F\,\one_{\{\sum_iy_i>0\}}\}$. Consumption is then nonnegative at every $y$. A bundle whose tax was lowered gives consumption $0$ and utility at most $0$, which is no more than the utility $F(1-p)-G\ge0$ of not working, so choices
(up to a null set) and revenue do not change.
\end{remark}

\subsection{The second term: proof of Theorem~\ref{thm:many}(a)}\label{app:second}
In this subsection $t=\theta$, $k(t)=t^2/2$, $S=\sum_ik(t_i)$, $r=hL=\sigma\sqrt{d\log d}$, $R=S-\mu d$ and $z=(-R-r)/h$; $K$ and $M$ are local constants. We show
\begin{equation}\label{eq:second}
 \mu d-J_d^*=r+h\log\kappa_0+o(h).
\end{equation}
\paragraph{A tax on the total with a smooth transition.}
Use $a(z)=\kappa_0e^{-z}/(1+\kappa_0e^{-z})$ and let
\[
 \phi(s)=\int_{d/2}^{s}a((\mu d-r-v)/h)^2\dd v,\qquad
  K=\mu d-G-\E[S(1-a(z))^2+\phi(S)] .
\]
For all sufficiently large $d$, $K>0$ as proved below. Offer the consumption
\[
 c(Y)=K+\min_{d/2\le s\le 2d}\{\phi(s)+Y^2/(4s)\},
 \qquad T(y)=Y-c(Y).
\]
Every deviation has utility at most $K+\phi(S)$ by using $s=S$ and the cost formula in Section~\ref{sec:separate}. Total earnings $2Sa(z)$ attain it since $2s\sqrt{\phi'(s)}$ is increasing. Use this bundle in ties, including at endpoints, with the unique cost-minimizing split. Revenue is exactly $G$. Utility is at least $K$, and so is its certainty equivalent for every $\gamma$. For large $d$ the policy is therefore admissible with exit and nonnegative consumption as well.

\paragraph{Evaluation under a tilted law.}
The policy calculation needs a relative estimate on a small population. Tilt the product probability by $e^{-R/h}/M$ where $M=\E e^{-R/h}$. Let $\E_*$ denote tilted expectation. Boundedness and the Taylor formula for the single-coordinate log moment generating function give
\[
 \log M=L/2+O(d/h^3),\quad
 \E_*R=-r+O(d/h^2),\quad
 \operatorname{Var}_*R=\sigma^2d+O(d/h).
\]
For every fixed integrable function $f$ of bounded variation on the real line,
\[
 \sqrt L\,\E_*f(z)\longrightarrow (2\pi)^{-1/2}\int f(v)\dd v .
\]
Indeed the Berry--Esseen inequality gives a uniform distribution-function error $O(d^{-1/2})$ relative to the matching Gaussian, since the summands are independent, uniformly bounded and have variance bounded below. Integration by parts costs at most that error times total variation. For the Gaussian, the density times $\sqrt L$ converges pointwise to $(2\pi)^{-1/2}$ and stays bounded. Point values at jumps do not matter for these continuous laws.

Since $R/h=-L-z$ exactly, the likelihood that restores the original law is
\[
 \frac{\dd P}{\dd P_*}=Me^{R/h}=Md^{-1}e^{-z}=\bigl(1+O(L^{3/2}/\sqrt d)\bigr)\,d^{-1/2}e^{-z},
\]
uniformly in $z$. Hence for every fixed nondegenerate bounded interval $I$,
\[
 \frac{d}{h}P\{z\in I\}\ \to\ \frac1{\sigma\sqrt{2\pi}}\int_I e^{-v}\dd v,
 \qquad
 \frac1h\E[S(1-a)^2]\ \to\ \int_{\R}\frac{\kappa_0e^{-v}}{(1+\kappa_0e^{-v})^2}\dd v=1.
\]
For the second limit use $S/d\to\mu$ uniformly for bounded $z$, then truncate using $S/d\le2$ and the integrable bounded-variation majorant $2e^{-z}(1-a)^2$.

Next, $\E(R+r)_+=r+\E(-R-r)_+$ and $(|R|-r)_+\le R^4/r^3$. As $\E R^4=O(d^2)$ and $d^2/r^3=O(\sqrt d\,L^{-3/2})=o(h)$, the expectation of $(R+r)_+$ is $r+o(h)$. Compare the integrand defining $\phi$ with the step $\mathbf1_{\{z<0\}}$. The lower endpoint in $s$ corresponds to $z\to+\infty$, and the random endpoint $z(S)$ tends to $-\infty$ in probability. The difference of integrands is absolutely integrable. More precisely, $\phi(S)-(R+r)_+=h\int_{z(S)}^{z(d/2)}(a(v)^2-\mathbf1_{\{v<0\}})\dd v$ is at most $h$ times a constant in absolute value, and $z(S)\to-\infty$ in probability because $r/h=L$ while $R/h$ has standard deviation $\sqrt L$. Thus
\[
 \frac{\E\phi(S)-r}{h}\longrightarrow
 \int_{\R}\big(a(v)^2-\mathbf1_{\{v<0\}}\big)\dd v=\log \kappa_0-1 ,
\]
because $a+\log(1-a)$ is a primitive of $a^2$. These calculations give $K=\mu d-G-r-h\log \kappa_0+o(h)$ and the upper bound on the loss. We next prove the converse against all joint taxes.

\paragraph{A lower bound by moving through the type space.}
For the optimum write $U(t)=V(x(t))$. Budget equality gives
\[
  \mu d-J_d^*=\E\sum_i\frac{(y_i-t_i^2)^2}{2t_i^2}+\E U-C(U) .
\]
Move types along a smooth coordinatewise velocity $-v(t_i)$ vanishing at both endpoints. We use two successive motions on disjoint ranges of $R$. For each leg let $H(t)$ be the density of expected time along moving paths relative to the uniform law. If the terminal type $Y$ has density at most $D$, Jensen's inequality gives $C(U)\le\E U(Y)+\gamma^{-1}\log D$. The two velocities act on disjoint sets of types, those with $R$ above and below $-r+Mh$, so the bounds for the two motions may be added, and Jensen's inequality is used once, for the final type. The drop in utility along a path integrates $\sum_i v(t_i)y_i^2/t_i^3$ because $U$ is Lipschitz, and the occupation measures below are absolutely continuous. Adding the surplus loss and minimizing each quadratic in $y_i$ yields the following lower bound, summed over the two legs, with $\gamma^{-1}\log D$ subtracted once,
\begin{equation}
 \E\sum_i\frac{H v(t_i)t_i}{1+2H v(t_i)/t_i}.
 \label{v:flowbound}
\end{equation}
The speeds $v$ are nonnegative. The integral of $H\sum t_iv(t_i)$ is precisely the expected descent in $R$.

Fix $M>1$. First use $b(t)=\int_1^t(\mu-k(u))\dd u=(t-1)(2-t)(t+3)/6$ until $R=-r+Mh$. Next use any fixed smooth $c$ vanishing at the ends with $0<c(t)\le t$ inside. Stop at $R=-r-Mh-J$ where $J$ is independent uniform on $[0,1]$. Write
\[
 B=\sum t_i b(t_i),\quad C=\sum t_i c(t_i),\quad
 \Gamma=\sum c'(t_i),\quad m=\E[t c(t)]>0 .
\]
Then $\E B=\sigma^2d$, $\E C=md$, $\E \Gamma=0$, and $\E\sum b(t_i)c''(t_i)=-md$, by integration by parts. Include as starting types only those with $R>-r+Mh$, $|R|\le 2r$, the three sums $B,C,\sum b c''$ within $d^{3/4}$ of their means, and $|\Gamma+mR/\sigma^2|\le\sqrt d\, L^{1/4}$. All others stay put.

Bounded independent summands give probability $o(L^{-k})$ of failing these tests for any fixed exponent $k>0$, by the exponential bound $2\exp(-2x^2/(d l^2))$ at distance $x$ for range length $l$. This follows by bounding the second derivative of the log moment generating function by $l^2/4$. Thus expected first descent is $r-Mh+o(h)$ by Cauchy--Schwarz. The second descent covers the entire interval $[-M,M]$ in $z$ with probability tending to one.

\paragraph{The Jacobians on the two portions of the path.}
All estimates here take $d\to\infty$ with $M,c$ fixed. The first leg has length in time $O(r/d)$ and $B=\sigma^2 d+O(d^{3/4})$ throughout, since every smooth sum changes at speed $O(d)$ and $-R$ increases at speed $B$. Indeed over time $8r/(\sigma^2 d)$ these bounds persist and the required descent is at most $3r$. The second leg similarly takes $O_M(h/d)$ and $C=md+O(d^{3/4})$. The subscript allows dependence on the fixed velocity.

\emph{Approach to the transition.}
At a given point on the first leg the Jacobian of the backward flow at elapsed time $u$ is $\exp(-\int_0^u R_{\rm back}(s)\dd s)$ since $\sum b'=-R$. On contributing paths $R_{\rm back}(s)\ge R+(\sigma^2d-O(d^{3/4}))s$. Restricting to allowed starts only reduces the occupation density. Integrating that upper Gaussian bound over time gives
\[
 H_1\le(1+o(1))\frac{\sqrt{2\pi}}{\sigma\sqrt d}
                \exp\!\left(\frac{R_-^2}{2\sigma^2d}\right)=:H_+(R)
\]
uniformly, where $R_-=\max(-R,0)$ and the relative error uses $L d^{-1/4}\to0$. The loss relative to first descent in \eqref{v:flowbound} is bounded by integrating $2\max(b/t)H_+(R)$ against $-dR$ along paths. On the positive side the expectation is $O(1)$ since $\E R_+\le\sigma\sqrt d$. On $0\le -R\le r-Mh$, the exponential divided by $\sqrt d$ is at most $\exp(-(r+R)/(2h))$. To see this put $-R=r-\xi h$ with $M\le\xi\le L$; then $R^2/(2\sigma^2d)=L/2-\xi+\xi^2/(2L)\le L/2-\xi/2$. The loss there is at most $C_1 h e^{-M/2}$ with $C_1$ independent of $M,c$.

\emph{The distribution on the entry level.}
Use surface measure divided by $|\nabla R|$ on $R=-r+Mh$. The hitting density $j$ relative to this measure is bounded by
\[
 B H_+(-r+Mh)\le(1+o(1))\sigma\sqrt{2\pi}\, d e^{-M}.
\]
Indeed parametrize starting points by the hit $v$ and the time run backward. The volume element is the backward Jacobian times $B(v)$ times this surface measure and time, by the normal velocity at $v$. The parametrization is injective by strict decrease of $R$ in the interior. This uses the same Gaussian bound right up to the hit and requires no trace theorem for a density specified only almost everywhere.

\paragraph{The second term.}
Along the first leg
\[
 \frac{\dd}{\dd s}\Bigl(\Gamma+\frac{mR}{\sigma^2}\Bigr)=-\sum_ib(t_i)c''(t_i)-\frac{mB}{\sigma^2}=O(d^{3/4}),
\]
because $\E\sum_ib(t_i)c''(t_i)=-md$ and $\E B=\sigma^2d$. The leg lasts $O(r/d)$, so $\Gamma+mR/\sigma^2=o(r)$ at the hit, where $R=-r+Mh$ and $h=o(r)$. Hence $\Gamma=mr/\sigma^2+o(r)$ there. On the second leg $|\dd\Gamma/\dd s|=|\sum_ic(t_i)c''(t_i)|=O(d)$ for a time $O_M(h/d)$, so $\Gamma$ changes by $O_M(h)=o(r)$, and $\Gamma=mr/\sigma^2+o(r)$ uniformly on it.

Starting at an entry point $v$, write $\tau$ for elapsed second-leg time. The volume element is $C(v)\exp(-\int_0^\tau \Gamma)\dd\tau$ times the entry surface measure divided by $|\nabla R|$. Consequently at level $z$ the occupation density is at most
\[
 \frac{j(v)}{C(v)}\exp\!\left(\int_0^\tau \Gamma\right)
 \le (1+o(1))\frac{\sigma\sqrt{2\pi}}{m} e^z ,
\]
since $\tau=(z+M)h/(md)(1+o(1))$ and $rh=\sigma^2d$, so that $\int_0^\tau\Gamma=z+M+o(1)$. The random stopping level can only decrease this bound. The terminal density for movers is bounded by the same expression times $C$ on the final unit interval in $R$, by changing from time to $J$. Adding the stationary part gives $D=O_{M,c}(d)$, so $\gamma^{-1}\log D=O(\log d)=o(h)$.

As $c(t)/t\le1$, \eqref{v:flowbound} on the second leg is at least the expected integral of $1/(1+2H_2)$ against $-dR$. Keeping just $-M\le z\le M$ yields
\[
 \liminf_{d\to\infty}\frac{\mu d-J_d^*-r}{h}
 \ \ge -M-C_1 e^{-M/2}
     +\int_{-M}^M\frac{\dd z}{1+(2\sigma\sqrt{2\pi}/m)e^z}.
\]
Take smooth cutoffs $c(t)$ tending to $t$ inside, so $m\to2\mu$, then $M\to\infty$. With $m=2\mu$ the integrand is $1/(1+e^z/\kappa_0)$, whose integral over $[-M,M]$ is $M+\log \kappa_0+o_M(1)$. So the right side tends to $\log \kappa_0$. This proves \eqref{eq:second}. The argument uses only incentive compatibility and the budget, so it holds with or without exit. \hfill$\square$

\subsection{The gain from joint taxation: lower bound}\label{app:lower}
This subsection proves Theorem~\ref{thm:many}(b) and the first inequality in (c). The next one proves the second inequality in (c). In both, $u_i=\theta_i$, $S=\sum_iu_i^2/2$, and
\[
 m=\mu d,\qquad r=hL,\qquad s_0=m-r,\qquad\delta=L^{-1/2},
\]
so that $h\delta=\sigma\sqrt d/\log d$. Other letters are local. We prove
\begin{equation}\label{eq:sumprecise}
 J_d^{\rm sum}=s_0-h\log\kappa_0+o(h\delta),\qquad J_d^*\ge J_d^{\rm sum}+c_*h\delta
\end{equation}
for all large $d$, with a numerical $c_*>0$.

\paragraph{A density estimate.}
Write $p$ and $B$ for the density and upper tail of $S$, and set $t=(s-s_0)/h$. We use, for each fixed $K$, uniformly on $|s-m|\le Kr$,
\begin{equation}\label{y:eq:dens8}
 p(s)=\frac1{\sigma\sqrt{2\pi}\,d}
       \exp(t-t^2/(2L))\left(1+O_K(L^{3/2}/\sqrt d)\right).
\end{equation}
To prove this take $\kappa(\lambda)=\log \E e^{\lambda u^2/2}$ for a single uniform draw. Under tilt by $e^{\lambda u^2/2-\kappa(\lambda)}$, the density of the sum of $n$ copies at its mean is $(2\pi n\kappa''(\lambda))^{-1/2}(1+O(n^{-1/2}))$, and its supremum is $O(n^{-1/2})$, uniformly near $\lambda=0$. Indeed the centered characteristic function has logarithm $-\kappa''(\lambda)v^2/2+O(|v|^3)$ near zero by boundedness. It is bounded in modulus strictly below one on compact annuli by continuity and absolute continuity of the law, and by $C/|v|$ at infinity by integration by parts in the one-variable density. Fourier inversion of the $n$th power now gives both estimates. On a small fixed interval the integral of the Gaussian approximation error is bounded by $C\int n |v|^3 e^{-cnv^2}dv=O(1/n)$, and the rest has exponentially small integral by splitting at $2C$. Choose $\kappa'(\lambda)=s/d$, so $\lambda=(s-m)/(d\sigma^2)+O_K(L/d)$. Removing the tilt multiplies by $\exp(-(s-m)^2/(2d\sigma^2)+O_K(L^{3/2}/\sqrt d))$, proving \eqref{y:eq:dens8}. The same exponential tilt and Markov give $\Pr(|S-m|\ge Kr)\le 2\exp(-K^2 L/2+o(1))$ for fixed $K$.

\paragraph{The best tax on the total.}
A household delivering total $Y$ produces $Y u_i^2/(2S)$ in each activity. With indirect utility $F(S)$, $F'=Y^2/(4S^2)$ almost everywhere, as follows from the supporting inequalities in $-1/(2S)$. The function $F$ is increasing and locally absolutely continuous in the interior. The surplus loss is $S(1-\sqrt{F'})^2$. Put $a_-=m-3r$. The certainty equivalent is at most $F(a_-)-\log\Pr(S\le a_-)/\gamma=F(a_-)+O_\gamma(L)$, by \eqref{y:eq:dens8} on a unit interval just below $a_-$. Since $F$ need not be nonnegative in this normalization, the lower tail needs an argument. We may restrict attention to taxes with $Y\le4d$. To see this, note that surplus $Y-Y^2/(4S)$ decreases in $Y$ beyond $2S\le4d$. Replace $q=Y^2/2$ by $\min(q,8d^2)$; the removed part $P_0\ge0$ of $F$ is nondecreasing. By concavity of the certainty equivalent $C$, $C(F)-C(F-P_0)\le \E[wP_0]$ with $w\propto e^{-\gamma(F-P_0)}$ and $\E w=1$. As $w$ is nonincreasing and $P_0$ nondecreasing in $S$, $\E[wP_0]\le \E P_0$. So $C(F)-\E F$ does not fall and surplus rises. Thus $F'\le16$, and $\E(F(a_-)-F(S))_+=o(1)$. Integration of $F'$ against $B$ and pointwise minimization give
\[
 m-J_d^{\rm sum}\ \ge\
 \int_{a_-}^{2d}\frac{s p(s) B(s)}{s p(s)+B(s)}\,ds-O_\gamma(L).
\]
For the reverse comparison define
\[
 \alpha(t)=\frac{\kappa_0e^t}{1+\kappa_0e^t},\qquad
 F(s)=h f(t),\qquad f(t)=\int_{-\infty}^{t}\alpha(v)^2\,dv .
\]
It is increasing convex in $s$ and hence also convex in the incentive index. It implements $Y=2S\alpha(t)$ and is nonnegative. Its loss before crediting the certainty equivalent is
\[
 D_0+\E F,\qquad D_0=\E[S(1-\alpha)^2],\qquad
 D_0+\E F=\int_\mathbb R \big[s p(s)(1-\alpha)^2+B(s)\alpha^2\big]ds ,
\]
where $p$ is extended by zero.

Both integrals for the loss equal $r+h\log \kappa_0+o(h\delta)$. To check this, subtract $\int_{s_0}^{2d}B(s)ds=r+o(h\delta)$, the latter by Cauchy--Schwarz and the lower tail probability at $s_0$. On $|t|\le 5\log L$, replace $B$ by one and $s p$ by $\kappa_0e^t$. The relative errors are $O((\log L)^2/L)$ by \eqref{y:eq:dens8} and the exponential tail bound (or its derivation with $K=1-5\log L/L$). Both integrands then become $\alpha$, so the resulting total error is $O(h(\log L)^3/L)=o(h\delta)$. For $t<-5\log L$ each integral costs $O(h L^{-5})+o(1)$ by $sp\le C e^t$ from \eqref{y:eq:dens8} down to $a_-$ and the probability bound farther down, together with $\alpha^2\le C e^{2t}$. For $t>5\log L$ the trial integrand differs from $B$ by $O(e^{-t})$ through $m+3r$, and has negligible integrated error farther up by the tail bound. For the minimized integrand the discrepancy is at most $B^2/(sp)$ on the support. Up to $m$, $sp\ge c e^{t/2}$. For $m\le s\le m+3r$, exponential Markov with the matching tilt gives $B\le C e^{-(s-m)^2/(2d\sigma^2)}$, so $B^2/(sp)\le C/\sqrt d$. The remaining tail has negligible integral. Finally $\int_\mathbb R(\alpha(t)-\mathbf1_{\{t>0\}})dt=\log \kappa_0$. This proves the first claim in \eqref{eq:sumprecise}, and with it part (b) of the theorem.

\paragraph{A joint menu.}
Set $g(u)=(u-2+\delta)_+$ and let $\E_-$ denote the tilt of every coordinate by $\lambda=-1/h$. Define
\[
 N=\#\{i:u_i>2-\delta\},\quad M=\sqrt{d\delta^3},
 \qquad Z=\sum_i(g(u_i)-\E_-g)+K_0 M
\]
with a sufficiently large fixed integer $K_0$. Let $\xi$ be a nonnegative, piecewise linear Lipschitz function bounded by one, supported strictly inside $(0,1)$ and equal to one on a neighborhood of $\{\alpha(t)^2:|t|\le1\}$. For a small fixed rational $\eta>0$ use
\begin{equation}\label{y:eq:offers8}
 V=\max_{0\le a\le1}\left[a(S-s_0)-h f^*(a)+\eta \xi(a)Z_+\right],
 \qquad f^*(a)=\sup_t(at-f(t)).
\end{equation}
The positive part can equivalently be taken by including unmodified options. Each modified option is convex increasing in the incentive coordinates since $u_i=(-x_i)^{-1/2}$ is so. Therefore $V$ is implementable by a tax. Write $A$ for a winning $a$, $b=\eta \xi(A)\mathbf1_{\{Z>0\}}$, $a_0=\alpha(t)^2$, $W=V-F(S)$. At differentiability points, up to null seams,
\[
 \frac{y_i}{u_i^2}=\sqrt{A+b\,g'(u_i)/u_i},\qquad
 \nabla_u W=(A-a_0)u+b\nabla_u Z .
\]
The unmodified maximizer is $a_0$. Since $f''\le 2$, its conjugate is strongly convex with constant at least $1/2$ on $[0,1]$, including the ends by continuity. Comparing $A$ with $a_0$ gives
\[
  0\le W\le\eta Z_+,\qquad |A-a_0|\le C\eta Z_+/h .
\]
The second bound follows from $\frac h4(A-a_0)^2\le\eta Z_+(\xi(A)-\xi(a_0))\le C\eta Z_+|A-a_0|$, by strong convexity on the left and the Lipschitz property of $\xi$ on the right.
If $|t|\le1$ and $Z>0$, then $A=a_0$ and $b=\eta$.

We record the estimates needed for this menu. All unspecified constants below are independent of $d$ and $0<\eta\le1$ once $K_0,\xi$ are fixed. Let $D=\{W>0\}$. For some fixed $T>2$,
\begin{align}
 \Pr(|t|\le1,\ Z>0,\ N\ge d\delta/2)&\ge c h/d,\label{y:eq:band8}\\
 \E\!\left[\mathbf1_D(1+e^{-2t})(1+|t|)^2
       \left(1+Z^2/M^2+N^2/(d\delta)^2\right)\right]&\le C h/d .\label{y:eq:tilt8}
\end{align}
In the second line the same expression restricted to $|t|>T$ is $o(\delta^k h/d)$ for every fixed $k>0$.

We verify these estimates. The density ratio of the true law $P$ to the tilt $P_-$ is, on $S=s_0+ht$,
\[
\frac{dP}{dP_-}=e^{S/h}\bigl(\E e^{-u^2/(2h)}\bigr)^d=\exp\bigl(t-L/2+O(L^{3/2}/\sqrt d)\bigr),
\]
with an error that does not depend on $t$. Under the tilt each half of the sample has a density for its sum of $u^2/2$ bounded by $C/\sqrt d$, by the Fourier estimate. Thus requiring $j\le t<j+1$ in addition to any event depending on just one half costs a factor at most $Ch/\sqrt d$ under the tilt, by conditioning on that half. Also $\E_-g^2\le C\delta^3$, and the tilted probability of $u>2-\delta$ is $(1+o(1))\delta$. Applied to the centered sums in each half, the bounded-variable exponential moment bound gives, with $U=\sum_i(g(u_i)-\E_-g)$,
\[
 \Pr_-(j\le t<j+1,\ |U|>vM)
 \le C(h/\sqrt d)\exp[-c\min(v^2,v M/\delta)]\quad (v\ge0).
\]
Indeed for a centered variable of absolute size at most $l$ and variance at most $s^2$, expansion gives log moment at most $s^2 z^2$ when $|z|l\le1/2$. Use $z$ of either sign with magnitude the smaller of $1/(2l)$ and the target divided by twice the summed variance bound. A union bound over the halves suffices. The analogous bound for $|N-\E_-N|>v\sqrt{d\delta}$ has $\sqrt{d\delta}$ instead of $M/\delta$. Hence on each unit interval, with the factor $C h/\sqrt d$, the normalized variables in \eqref{y:eq:tilt8} have bounded fourth moments under the tilt. Formula \eqref{y:eq:dens8} gives mass at least $c h/d$ on $|t|\le1$ under the true law. The half-sample bounds and the density ratio prove \eqref{y:eq:band8} on choosing $K_0$ large enough.

For $|t|>T$, an option in the support of $\xi$ loses at least $c h(1+|t|)$ against the unmodified maximum before the bonus, by the limiting slopes zero and one of $f$. Thus on $D$ we need $U\ge c h(1+|t|)$ there for large $d$, since $M/h=\sqrt\delta/\sigma$. On each such unit interval the tilted probability has an additional factor at most $C\exp[-c(1+|j|)/\delta]$ by the preceding bound. Cauchy--Schwarz with the fourth moments retains this factor with a smaller $c$. Transform back, multiply by the weights in \eqref{y:eq:tilt8} and sum. This proves all the estimates.

\paragraph{The gain and the cost of changing the common rate.}
Put $H(t)=1/\alpha(t)-1=\kappa_0^{-1}e^{-t}$. All modified winners with $b>0$ have $A$ in the support of $\xi$, so $A$ is bounded away from zero; on the fixed band $|t|\le T$ so is $a_0$. Taylor expansion of the surplus in the squared earnings ratios about $a_0$ gives a lower bound on the change in mean receipts of
\begin{align*}
 &\E\left[S H(t)(A-a_0)-W+\tfrac12 H(t)b\sum_i u_i g'(u_i)\right]\\
 &\hspace{12mm} -C \E\left[d(A-a_0)^2+b^2N\right]-o(h\delta).
\end{align*}
The baseline is $m-D_0-\E F$. To see the expansion, a squared ratio $z$ gives surplus $u_i^2(\sqrt z-z/2)$ with derivative $u_i^2 H(t)/2$ at $a_0$. Outside the band the absolute surplus change is at most $Cd$ on $D$, and the linear terms involving $H$ cost at most $Cd(1+e^{-t})$ there. Their expectations on this tail are negligible by \eqref{y:eq:tilt8}. On $W=0$ the gradient change vanishes almost everywhere, and an unmodified winner may be used. The last positive term inside the first expectation gives at least $c\eta h\delta$ by \eqref{y:eq:band8}. The quadratic cost is at most $C\eta^2 h\delta$ by \eqref{y:eq:tilt8} and $M^2/h^2=\delta/\sigma^2$. Also $\E W=O(\eta M h/d)=o(h\delta)$.

It is essential to cancel the potentially larger signed linear term $\E[SH(A-a_0)]$. Use the field $b_0(u)=(u-1)(2-u)(u+3)/6$ from Section~\ref{app:fee}, applied componentwise, and put $C_1=\sum u_i b_0(u_i)$, $A_1=d\sigma^2$, $P(s)=s H((s-s_0)/h)$. Then
\[
 \E[P(A-a_0)]
 = \E[P(A-a_0)(1-C_1/A_1)]
 -\E\left[\frac{P b}{A_1}\sum b_0(u_i)g'(u_i)\right]
 -\E\left[W\operatorname{div}_u(P b_0/A_1)\right].
\]
This follows by integration by parts with zero normal field, valid for the Lipschitz $W$. Except on a set of probability $O(e^{-c L^2})$, $|C_1-A_1|\le\sqrt d L$ by bounded independence. The exceptional set costs negligibly on $|t|\le T$, and on its complement in position, $|t|>T$, the three integrands require a little care because of the divergence. Explicitly
\[
 \operatorname{div}_u(P b_0/A_1)=
 \frac{P}{A_1}\left[-ht+(A_1-C_1)/h+C_1/S\right],
\]
since $\operatorname{div}b_0=m-S$ and $r=A_1/h$. The exceptional probability bound can be used on the entire domain by Cauchy--Schwarz since $|W|,N,C_1,|t|$ are polynomially bounded and $\E e^{-2t}=\exp(O(L))$ by the moment expansion. On the good set the first term costs at most $C h L/\sqrt d$, the second at most $C\eta h\delta^2$ since $b_0(u_i)\le C\delta$ on the support of $g'$, and the third at most
\[
 C\eta (h+\sqrt d L/h+1) M h/d=o(h\delta).
\]
All three bounds use \eqref{y:eq:tilt8}. For the last one $h M/(d\delta)=O(\delta^{3/2})$. This proves the required cancellation. Choose $\eta$ sufficiently small and fixed. The resulting improvement in receipts is at least a fixed positive multiple of $h\delta$. The modified utility is nonnegative, so crediting even zero for its certainty equivalent proves the second claim in \eqref{eq:sumprecise}. \hfill$\square$

\subsection{The gain from joint taxation: upper bound}\label{app:upper}
We keep the notation of Section~\ref{app:lower} and prove $J_d^*\le J_d^{\rm sum}+O(h\delta)$, the second inequality in Theorem~\ref{thm:many}(c). The field $b_0$ in Section~\ref{app:fee} moves the distribution of $S$ at almost the right speed, but it does not move the single sources in the proportions needed for the next term. So the direction of the flow is changed where output responds most to the tax: there it is nearly proportional to productivity, and it is turned off near both ends of the range. The error in the two end regions is balanced against the variation of the density of the flow.

Use $m,r,h,L,s_0,t,\delta,p,B$ from Section~\ref{app:lower}. In particular $r=hL$, $\delta=L^{-1/2}$, and $p$ is the density of $S=\sum u_i^2/2$. Write $I=[m-3r,m+3r]$, $T=\lceil 6\log L\rceil$, $s_\pm=s_0\pm hT$. Work at sufficiently large $d$ so these two levels and $s_--h$ lie inside $I$. We show
\begin{equation}\label{z:eq:sumbound8}
 m-J_d^*\ \ge\
 \int_I \frac{s p(s) B(s)}{s p(s)+B(s)}\,ds-O_\gamma(h\delta).
\end{equation}
The scalar calculation in Section~\ref{app:lower} evaluates this integral as $r+h\log \kappa_0+o(h\delta)$, since the omitted upper tail has integral at most $2d\Pr(S>m+3r)$. This will suffice.

\paragraph{Directions at different levels.}
Run paths downwards using $S$ as the independent variable, so that $du/ds=v_s(u)$, where
\[
 v_{s,i}=\frac{b(u_i)}{C_b},\qquad C_b=\sum_i u_i b(u_i),\qquad u\cdot v_s=1.
\]
Above $s_+$ use $b=b_0$. On a band $j\le (s-s_0)/h<j+1$ below $s_+$ down to $s_--h$, take
\[
 \lambda_j=\min\{1/8,\delta e^{|j|/4}\},\qquad
 b_j^\circ(u)=u\,\chi((u-1)/\lambda_j)\chi((2-u)/\lambda_j).
\]
Here $\chi$ is zero below zero, one above one, and $10x^3-15x^4+6x^5$ in between. Write $b=b_j^\circ$ on this band. In particular $b=u$ except within distance $\lambda_j$ of an endpoint, $|b'|\le C/\lambda_j$, and $|b''|\le C/\lambda_j^2$ with the latter supported in the two end intervals. All fields have zero normal component on the box. The letter $C$ without a subscript denotes positive numerical bounds, which can change between uses.

\paragraph{Admissible paths.}
The following restrictions keep all Jacobians controlled, including in the extreme tails of the sums of derivatives. Call a point regular with constant $K$ if
\begin{align*}
 |C_{b_0}-d\sigma^2|&\le K r,\\
 \#\{i:\operatorname{dist}(u_i,\{1,2\})\le 2\lambda_j\}
   &\le Kd\lambda_j,\qquad
 \left|\sum_i (b_j^\circ)'(u_i)\right|\le K r \quad\text{for all bands}.
\end{align*}
We use these conditions only in $I$. Conditional on $S=s$ in $I$, their failure for a sufficiently large fixed $K$ has probability smaller than any fixed negative power of $L$, uniformly in $s$ (up to null sets). To see this take the product tilt with mean sum $s$, with tilt parameter $\tau_s$ satisfying $|\tau_s|\le C/h$ by \eqref{y:eq:dens8} and its proof. The conditional law is unchanged. Any event on one half of the coordinates has conditional probability at most a constant times its tilted probability, by the upper density bound for the other half and the lower density at the mean for the full sample. For $b_0$ the tilted expectation of $C_{b_0}$ differs from $d\sigma^2$ by $O(d/h)=O(r)$. For $b=b_j^\circ$ integration by parts gives $\E_{\tau_s} b'=-\tau_s \E_{\tau_s}(u b)$, and $\E_{\tau_s}(b')^2\le C/\lambda_j$. The bounded-variable estimate of Section~\ref{app:lower} on each half gives probabilities at most $C\exp(-c L\lambda_j)$ for the derivative tests and $C\exp(-cL)$ for the first test. The counts have means at most $Cd\lambda_j$ and exponentially small upper tails in $d\lambda_j$. Use $L\lambda_j\ge\sqrt L$ and sum over the $2T+1$ bands.

On $C_{b_0}\ge d\sigma^2/2$ all denominators are at least $c d$. Indeed $u b_0(u)\le(5/3)\operatorname{dist}(u,\{1,2\})$, so a fixed positive fraction of the coordinates have distance at least $\sigma^2/10$ from the ends, where every $b_j^\circ$ is bounded below. Hence from a regular point the path in either direction through $I$ has displacement per coordinate at most $Cr/d$ and $C_{b_0}=d\sigma^2+O_K(r)$ throughout, by continuation using the bounded derivative of $u b_0(u)$. There is no crossing of a box side by uniqueness. The counts within distance $\lambda_j$ anywhere on the path are bounded by the original counts for $2\lambda_j$. Along any portion of the path the derivative sum for $b_j^\circ$ changes by at most
\[
 C_K d\lambda_j\,\lambda_j^{-2}\,r/d=C_K r/\lambda_j .
\]
To keep the derivative sums $O(r)$ on all the thin bands, impose the derivative tests at the entry to these bands, as detailed next.

Take as moving starts just points with $s_+\le S\le m+3r$, $|C_{b_0}-d\sigma^2|\le K_1 r$, whose downward path to $s_+$ meets the regularity tests there with a fixed large constant $K_2$. Until $s_+$ only $b_0$ is used. For $C_{b_0}=d\sigma^2+O(r)$ the spatial divergence, taking $s$ fixed, satisfies
\begin{align}
 \operatorname{div}v_s
 &=\frac{\sum_i b'(u_i)}{C_b}
    -\frac{\sum_i b(u_i)(b(u_i)+u_i b'(u_i))}{C_b^2},\label{z:eq:div8}\\
 \operatorname{div}v_s
 &=\frac{m-s}{d\sigma^2}+O(L/d)\qquad (s>s_+).\nonumber
\end{align}
We used $\sum b_0'=m-S$. Thus the Jacobian from level $s$ to $s'\ge s\ge s_+$ relative to the measure $d\Sigma_s=d\mathcal H^{d-1}/|\nabla S|$ on the level is
\begin{equation}\label{z:eq:jac8}
 \exp\left(\int_s^{s'}\operatorname{div}v_z(u(z))\,dz\right)
   =\frac{p(s')}{p(s)}(1+O(L^{3/2}/\sqrt d)).
\end{equation}
For the exact exponential use the ordinary flow determinant formula in each band, obtained by differentiating the flow in the initial point. The full map takes a neighboring level to the level with the identical offset since $u\cdot v_s=1$, so the determinant is also the indicated surface Jacobian, by adjoining a transverse coordinate $S$. Multiplying across bands preserves the formula. The estimate uses \eqref{y:eq:dens8}. Bounds conditional on $S=s_+$ hold there as well by the convolution argument with the continuous half-sample densities.

Consequently the excluded starts above $s_+$ have total probability $o(L^{-k})$ for every fixed $k$, including those above $m+3r$. Indeed the first restriction follows by the conditional estimates and tail bound. Among starts satisfying it, pull the failures of the entry restriction back from $s_+$ to each higher level by \eqref{z:eq:jac8}. Dividing by the level densities gives a bounded change of conditional measure. Starts below $s_+$ will stay put. Their probability is $d^{-1/2+o(1)}$ by exponential Markov. Thus the total stationary fraction is $o(L^{-k})$ for each fixed $k$.

The changes over the thin bands together cost at most $C_{K_2}h T/\lambda_j=o(r)$ in any one derivative sum, by the same displacement estimate with $h(2T+1)$ in place of $6r$. Thus each moving path there has $|\operatorname{div}v_s|\le C r/d$ by \eqref{z:eq:div8}. All moving paths stop at a common random level chosen uniformly on $[s_--h,s_-]$, independently of the start. The terminal law has density bounded by a polynomial in $d$ relative to the uniform law. Indeed on all moving paths the exponential Jacobian in either direction is bounded by $\exp(Cr^2/d)=d^{O(1)}$. Integrate the reverse Jacobian over possible starting levels of length at most $6r$ and divide by $h$ for the terminal density, adding at most one for stationary types. Its relative entropy is $O(L)$.

\paragraph{Variation of the occupation density.}
Let $D(u)$ be the density, with respect to uniform volume, of the moving paths integrated in absolute level increments $|ds|$. Write $\E_s$ for conditional uniform expectation given $S=s$. Thus $p(s)\E_s D=B_{\rm mov}(s)$, the probability that a moving path crosses $s$, by disintegration using $d\Sigma_s$. Throughout $s_-\le s\le m+3r$,
\[
 0\le B(s)-B_{\rm mov}(s)=o(L^{-k})
 \quad\text{for every fixed }k.
\]
For $s\ge s_+$ we have $D(u)\le C B(s)/p(s)$ by integrating \eqref{z:eq:jac8} over admissible higher starts. In the central band $s_-\le s\le s_+$, we claim
\begin{equation}\label{z:eq:densityvariance8}
 \E_s\,|p(s) D-1|^2\le C\delta.
\end{equation}

To prove this fix the present point $u$ on level $s$. Write $b=b_j^\circ$ in the following sum, using the corresponding field for each $j$,
\[
 X(u)=\sum_{j=-T-1}^{T-1}\frac{h}{d}
       \left|\sum_i\left[b'(u_i)-u_i b(u_i)/h\right]\right| .
\]
On every path contributing to $D(u)$, the error in replacing the integral of the divergence between $s$ and $s_+$ by that of $(m-z)/(d\sigma^2)$ is at most
\begin{equation}\label{z:eq:flowerror8}
 C\big[X(u)+T^2\delta+T^2/L+hT/d\big].
\end{equation}
In fact use \eqref{z:eq:div8} and subtract $1/h$ first. The second fraction costs $O(1/d)$ by the count bound. The first fraction after subtraction costs the centered sum divided by $C_b\ge cd$. Replacing the position in that sum by $u$ costs $C hT/\lambda_j$ in the derivative sum and $C T$ in $C_b/h$, by the count estimate and $O(hT/d)$ displacement. Integrated over the bands after division by $cd$ this costs at most $C h^2 T^2/(d\delta)+C h T^2/d=O(T^2\delta)$. Finally the two comparison speeds differ by $O(T/hL)$.

For every fixed $K'>0$ we have, uniformly on these levels,
\begin{equation}\label{z:eq:xmom8}
 \E_s X^4=O(\delta^2),\qquad \E_s e^{K'X}=O_{K'}(1).
\end{equation}
Use the tilt $\tau_s=-1/h+O(T/(hL)+L/d)$ from the expansion in \eqref{y:eq:dens8}. Integration by parts, with $b=0$ at both ends, gives for each summand in $X$ the mean $\E_{\tau_s}[b'-ub/h]=-(\tau_s+1/h)\E_{\tau_s}[ub]=O(T/(hL)+L/d)$. Multiplied by $(h/d)d$ and summed over the bands, the total contribution of the means to $X$ is $O(T^2/L+ThL/d)=o(\sqrt\delta)$. For each half-sample and each $j$, divide the centered sum by $\sqrt{d/\lambda_j}$. Its absolute value has uniformly bounded exponential moments of every fixed order for all large $d$ by the bounded-variable estimate, since the normalized individual summands are $O(1/\sqrt{d\lambda_j})$ and total variance is bounded. These conclusions persist conditionally by the half-sample comparison. The sum of the multiplying weights over both halves is
\[
 2\sum_j h/\sqrt{d\lambda_j}
       \le C\big(\sqrt\delta+T\delta\big)=O(\sqrt\delta).
\]
Jensen for their normalized weights proves \eqref{z:eq:xmom8}, with no independence across bands required.

For the discarded starts, choose a fixed large $K$ in the regularity estimates and strengthen the count test for the present point by using $3\lambda_j$ in place of $2\lambda_j$. The same conditional bound holds after increasing $K$. Except for probability smaller than every power of $1/L$ under $\E_s$, such a point has a reverse trajectory to $s_+$ passing the entry tests with $K_2$ sufficiently large compared with $K$. Indeed the counts are preserved with the smaller window, the change in the derivative sums is $o(r)$, and $C_{b_0}$ changes by $O(hT)$. Then take $K_1$ large enough that every continued reverse trajectory to $m+3r$ passes the first test, using the $O(r/d)$ displacement. Thus all higher starting levels from $s_+$ to $m+3r$ are included for these points. For all other points we still have the upper bound from integrating over only admissible paths. There is no need to continue an inadmissible trajectory on a singular denominator.

Combining \eqref{z:eq:jac8}, \eqref{z:eq:flowerror8} and \eqref{y:eq:dens8}, the upper bound on $p(s)D$ is
$\exp(C X+O(T^2\delta+L^{3/2}/\sqrt d))$.
Off the exceptional set the corresponding lower bound has the negative exponent times $\int_{s_+}^{m+3r}p(z)\,dz=1-d^{-1/2+o(1)}$. Now use $|e^x-1|\le |x|e^{|x|}$, Cauchy--Schwarz and \eqref{z:eq:xmom8}. The square of $T^2\delta$ is $o(\delta)$, and the exceptional set costs $o(\delta)$ by the bounded fourth moment of the upper bound. This proves \eqref{z:eq:densityvariance8}.

\paragraph{Pricing all deviations.}
Apply the entropy inequality to the terminal type as in Section~\ref{app:fee}. The utility drop along the paths is the integral of $\sum_i v_{s,i}y_i^2/u_i^3$ with density $D$. The chain rule is valid for almost every path at almost every level by the absolutely continuous occupation law. Minimizing the sum of the drop and the surplus square pointwise in each income now gives
\[
 m-J_d^*\ge \int_{s_-}^{m+3r}
   s p(s)\,\E_s\sum_i\pi_i\,\phi(q_i)\,ds-O_\gamma(L),\qquad
 \pi_i=\frac{u_i^2}{2s},\quad q_i=\frac{2D v_{s,i}}{u_i},\quad
 \phi(q)=\frac q{1+q}.
\]
Here take $q_i=0$ off the moving support and drop the nonnegative contribution below $s_-$. On $D>0$ the weights $\pi_i$ average the $q_i$ to $D/s$. For $s\ge s_+$ the bound $q_i\le C B/(sp)$ and $\phi(q)\ge q-q^2$ give the lower integrand bound $B_{\rm mov}-CB^2/(sp)$. The integral of $B^2/(sp)$ there is $o(h\delta)$ by the upper-tail calculation in Section~\ref{app:lower}. Below $s_-$ the target integral in \eqref{z:eq:sumbound8} is at most $\int_{m-3r}^{s_-} sp\,ds=O(h e^{-T})$ by \eqref{y:eq:dens8}.

In a central band put $q=B/(sp)$. We have
\[
 \E_s\sum_i\pi_i (q_i/q-1)^2\le C(\delta+\lambda_j).
\]
Indeed on moving paths $q_i/q=(pD/B)(2s b(u_i)/(C_b u_i))$. The factor in parentheses involving $b$ is bounded and differs from one by $O(\lambda_j)$ except at the $O(d\lambda_j)$ coordinates in the end intervals, since $|2s-C_b|\le C d\lambda_j$. Use \eqref{z:eq:densityvariance8} and $1-B\le d^{-1/2+o(1)}$. Where $D=0$ the same bound is covered by the density error. The exact identity for the loss from the tangent line is
\[
 \phi(q)+\phi'(q)(v-q)-\phi(v)
 =\frac{(v-q)^2}{(1+q)^2(1+v)}\qquad(v\ge0).
\]
The integrated linear discrepancy is bounded by $\int_I |B_{\rm mov}-B|\,ds$ with the integral restricted to $[s_-,m+3r]$, which is $o(h\delta)$. On the central bands the quadratic discrepancy per unit level is at most
\[
 C sp\,\frac{q^2}{(1+q)^2}(\delta+\lambda_j)
 \le C e^{-|t|}(\delta+\lambda_j).
\]
Here $sp$ is comparable to $e^t$ by \eqref{y:eq:dens8}. The integrated bound is $O(h\delta)$ by summing the geometric series. Since $L=o(h\delta)$, this proves \eqref{z:eq:sumbound8} and Theorem~\ref{thm:many}(c). \hfill$\square$

\begin{remark}
Parts (b) and (c) of Theorem~\ref{thm:many} also hold with nonnegative consumption and exit for each fixed $G$. The upper bounds on $J_d^{\rm sum}$ and $J_d^*$ are inherited, since the
constraints shrink the feasible set. The two policies used for the lower bounds have $V\ge0$, hence consumption $V-x\cdot q\ge0$ before the common shift (as $x\le0\le q$), and
the shift, mean receipts less $G$, is positive for large $d$. So both respect the floor and leave every type with positive utility. For bundles that nobody chooses use the
consumption $\min_z\{V(z)-z\cdot q\}$ plus the shift, which is also nonnegative. The parameter $\gamma$ enters only through terms $O(L/\gamma)$, so (b) and (c) are uniform for $\gamma\ge\gamma_d$ whenever $\gamma_d\sqrt d/(\log d)^2\to\infty$.
\end{remark}

\setcounter{section}{0}
\renewcommand{\thesection}{N\arabic{section}}
\section{Annex 1. The Geometry and Computational Limits of Optimal Multidimensional Taxation}\label{annex:geometry}

When the optimal tax pools, who shares a bundle with whom? Can one see from the tax itself that a type pools? And what does it take to compute a tax that is nearly optimal when there are many sources? This annex collects what we can prove. Its first half describes the set of types that choose the same bundle: the distribution of types inside it, a local test that detects it, bounds on bundles that a positive share of people choose, and a lower bound on the
share of people who have no partner. The second half gives a finite linear program for a nearly optimal tax, the order of the number of contracts that a nearly optimal list needs, and upper and lower bounds on the information about the distribution of types that any method needs. None of the results gives the exact pooled share or its location at a given $d$.

\emph{Related work.} For mechanisms that sell goods, the number of contracts that approximate the optimal revenue has been studied by \citet{hartnisan2019}, \citet{babaioffetal2022} and \citet{gonczarowski2018}, and nonlinear pricing with finite information by \citet{bergemannetal2021}. \citet{daskalakisetal2014} study the complexity of optimal mechanisms. \citet{cenerietal2026} use linear optimization for taxes in a model with multidimensional types. We know the first four from their bibliographic data and the last two from their abstracts, and we claim no comparison with their results.

\subsection{Setting}\label{n:setting}
Unless something else is said, the economy is the benchmark economy of Definition~\ref{def:econ}(a) with $d\ge2$ sources. We use from the main text the reformulation of incentives as convexity (Proposition~\ref{prop:ic}), existence, uniqueness and bounded slopes of the optimum (Propositions~\ref{prop:exist} and~\ref{prop:exit}), regularity in the interior of the type box (Proposition~\ref{prop:interior}), the local test in Proposition~\ref{prop:local}, and the comparison functions of Appendix~\ref{app:dim}.

Productivities are written $t_i=(-x_i)^{-1/2}$. The box of transformed types is $X=[a,b]^d$ with $a=-1$ and $b=-\frac14$, and $X^\circ$ is its interior. We also write $a$ for the lowest type $(a,\dots,a)$. $P$ is the law of types. Its density with respect to volume $\dd x$ is $\rho(x)=2^{-d}\prod_i(-x_i)^{-3/2}$. $V$ is the optimal utility, $q=\nabla V$, $y_i=\sqrt{2q_i}$ and $\nu_i=1/y_i$, and more generally $\nu(s)=(2s)^{-1/2}$ for $s>0$ and $\nu(p)=(\nu(p_i))_i$. For a slope $p$ let
\[
 D(p)=\{x\in X:\ p\in\partial V(x)\}
\]
be the set of types that find the bundle with slope $p$ optimal. It is convex and compact, and we call it a \emph{cell}. A type has a partner if its cell has more than one point.

As in \eqref{n:shadow}, $V$ maximizes $\alpha C(U)-\E\,\ell(U)$ over convex nondecreasing $U\ge0$, with $\alpha\in[0,1]$. Put $w=e^{C(V)-V}$, so that $\E w=1$, and $h_i=x_i+\nu_i$. Appendix~\ref{app:mass} writes the same first-order condition with the weight $g$. Both $g$ and $\alpha w$ are constant multiples of $e^{-V}$.

\paragraph{The first variation.}\label{n:high}
The first variation satisfies
\begin{equation}
 \mathcal L(W-V):=\E[(\alpha w-1)(W-V)+h\cdot\nabla(W-V)]\le0\label{n:firstvar}
\end{equation}
for any nonnegative, convex, nondecreasing Lipschitz $W$. To justify it, first mix toward a nonnegative affine envelope with every slope one. The output difference quotients increase as the weight decreases to zero and are bounded below by $-y_i$. Optimality forces $\E\sum\nu_i<\infty$ by monotone convergence. The same argument gives the displayed variation for every such $W$.

\paragraph{Supporting planes and capped fluxes.}\label{n:transport}
At every point let $\Gamma(x)$ be the set of limits of interior gradients at points of differentiability that approach $x$. Its graph is compact because slopes are bounded. These slopes give supporting planes, and the maximum of all such planes is $V$. We call them \emph{limit planes}. For a slope $q$ at $x$ write $\ell_{x,q}(z)=V(x)+q\cdot(z-x)$.
Inside $X$ the distribution of $\mathcal L$ is the locally finite measure
\[
 D=\rho(\alpha w-1-d-\nabla\log\rho\cdot h)\dd x
       +\rho\sum_i(-\partial_i\nu_i),\qquad h_i=x_i+\nu_i .
\]
The measures $-\partial_i\nu_i$ are positive by monotonicity along slices. Local finiteness follows by bounding the variation on a shorter line by the integral on the full line divided by the margin to its ends. The singular part of $D$ is therefore positive. Integration against $D$ represents $\mathcal L$ on compactly supported Lipschitz changes, by smoothing.

For $N>1$ replace each $\nu_i$ by $\nu_i^N=\min(\nu_i,N)$, with value $N$ at zero slope. Write $\mathcal L_N$ for the resulting functional and $D_N$ for its measure on the closed box. Slicing gives the preceding interior formula with the capped fields and the surface term
\[
 \rho\, h^N\cdot n\dd S,\qquad h_i^N=x_i+\nu_i^N .
\]
Here $n$ is the outward unit normal, with traces taken from inside. The bounded monotone slices have finite total variation uniformly. Fubini and one-dimensional integration by parts give the formula for all Lipschitz tests. The normal trace of $q_i$ is the endpoint one-sided derivative. At almost every face point the other components are fixed by tangential differentiability. The vector of these components and the normal derivative belongs to $\Gamma$ almost everywhere, by approaching on generic normal slices.

\subsection{The distribution of types inside a pool}\label{n:pool}
In this subsection and the next one $V$ may be the optimal utility of the benchmark economy, or of the economy with signed transfers for any $\gamma>0$; then $g$ is the weight of Appendix~\ref{app:mass}.

\begin{proposition}[Conditional law of a pool]\label{prop:pool}
Draw $x$ from the population and observe the slope $p=\nabla V(x)$ of its bundle. For almost every observed $p$ let $k=\dim D(p)$. If $k=0$, the conditional law of $x$ is a point mass. Otherwise it has a density with respect to $k$-dimensional volume on $D(p)$ that is proportional to
\[
 \rho(x)P_p(x),\qquad\deg P_p\le d-k,
\]
where $P_p$ is a polynomial of degree at most $d-k$ on the affine hull of $D(p)$ that is nonnegative on $D(p)$ and vanishes there only on a set of $k$-dimensional volume zero. The relative boundary of $D(p)$ has conditional probability zero, and the conditional covariance matrix of $x$ has rank $k$.
\end{proposition}

For instance a codimension-one pool has an affine density multiplier, while an atom of the earnings distribution has constant multiplier on its full-dimensional cell. Covariance rank distinguishes an interval from a sheet without requiring the ordinary Hessian to have full transverse rank. The result concerns the conditional distribution over types, not a discrete approximation to the tax.

\begin{proof}
Let $F(p)=\max_{x\in X}(p\cdot x-V(x))$. Then
\[
 C(p):=D(p)=\partial F(p)=\{x\in X:V(x)=p\cdot x-F(p)\}.
\]
The equality follows by differentiating the maximum directionally. The maximizers are convex, and their support function is exactly that derivative. Distinct cells have disjoint interiors relative to the open type box in the sense that no interior type belongs to two cells. This follows from Proposition~\ref{prop:interior}. A flat segment in $x$ generally becomes a curved arc in $t$ under $t_i=(-x_i)^{-1/2}$. At a relative interior point of a segment, every support touches both endpoints.

\emph{Contracted cells.} First use ordinary volume $\dd x$ on the type box. Let $\mu$ be its image by $p=\nabla V$, and disintegrate into probability measures $\xi_p$ on $C(p)$. Conditional probabilities exist on these finite-dimensional Borel spaces. The graph is closed, so the dimension strata and the charts below are measurable. For example the existence of an affine simplex of a given positive minimum volume is a compact projection on bounded label sets.

Fix $k\ge1$ and a projection $\pi$ onto $k$ coordinates that is one-to-one on the affine hull. Its image $Z_p=\pi C(p)$ has interior. Choose a rational nondegenerate $k$-simplex $B\subset\operatorname{int} Z_p$ with vertices $b_0,\ldots,b_k$. Restrict labels to a chart on which these choices work and the lifts $y_j(p)$ are in $X^\circ$. This loses no relevant labels. Every cell seen from the open box has its relative interior there, and rational simplices cover the projected interior. Measurability can also be checked by exhausting strict inequalities by positive margins. In particular injectivity follows by requiring projected dimension $k$ on a $k$-cell.

\emph{The polynomial identity.} Define $G_j$ as the conjugate with maximization restricted to the compact slice $\pi x=b_j$. On the chart $\partial G_j(p)=\{y_j(p)\}$, since a global maximizer occurs on that slice and is unique there. For $r>0$, $s_j\ge0$, $r+\sum s_j=1$, put $u=\sum s_j b_j$. For positive definite $W$ and $\tau\ge0$ set
\[
 \Psi=rF+\sum_j s_jG_j+\tfrac{\tau}2p^\top Wp.
\]
Its subgradient on the chart is $rC(p)+\sum_j s_jy_j(p)+\tau Wp$. Before the translation, this is the portion of $C(p)$ above $rZ_p+u$, by the affine inverse of $\pi$. For $r<1$ it lies in the open box.

For a finite convex function $f$ the measure $M_f(A)=|\partial f(A)|$ is the Monge--Amp\`ere measure. Overlaps of subgradient images have zero volume by almost-everywhere uniqueness for the dual problem. We use the fact that $M_\Psi$ depends polynomially on the coefficients of this nonnegative linear combination, of total degree at most $d$. For clarity, convolve each summand with the same smooth kernel. For smooth convex functions the assertion follows by integrating the Hessian determinant, by the area formula. The measures converge weakly on compactly supported continuous tests under locally uniform convergence of finite convex functions. Indeed closed subgradient graphs in the limit and local slope bounds give the compact-set upper inequality. For the open-set lower inequality, almost every slope attained there has a unique contact. A small closed ball about that contact gives strict separation on the sphere, preserved by uniform approximation, so the slope is eventually attained inside. Fatou gives the lower inequality. Finite polynomial interpolation now passes the coefficient identity to the limit as a measure identity.

For a measurable subset of the chart, integrating this measure is equivalently integrating
\begin{equation}\label{n:poly}
 \int_{\pi x\in rZ_p+u}\det(I+\tau W H(x))\,\dd\xi_p(x),
 \qquad H=D^2V,
\end{equation}
over its labels against $\mu$. Indeed $x\mapsto x+\tau W\nabla V(x)$ is one-to-one by monotonicity paired with $W^{-1}$, locally Lipschitz by Proposition~\ref{prop:interior} and has positive Jacobian almost everywhere. The area formula proves the identity by exhaustion. Null sets for the Hessian are discarded by disintegration. At $\tau=0,r=1$ the same assertion holds because the extra boundary points have ambient volume zero.

Thus for almost every label, \eqref{n:poly} is polynomial in $(r,u,\tau)$ of total degree at most $d$, initially for rational parameters in the open range. To see this, interpolate at finitely many rational points. The resulting coefficient measures have densities against $\mu$ on the chart. Enforce all rational identities on one common full-measure set. The coefficient of $\tau^j$ has degree at most $d-j$ in $(r,u)$ because the $s_j$ are affine functions of $(r,u)$. One can take all rational positive definite $W$ simultaneously. No claim of smooth dependence on $p$ is needed.
For $0<r<1$ the set $\{x\in C(p):\pi x\in rZ_p+u\}$ is a compact subset of $X^\circ$: each of its points is a convex combination, with weight $1-r>0$ on interior points, of points of $X$. There $H$ is bounded by the local $C^{1,1}$ estimate, so the integral in \eqref{n:poly} is finite. The value $r=1$ (then $s=0$, $u=0$) is used only with $\tau=0$; the points of $\partial X$ that it adds have volume zero.

\emph{Conditional density.} For a fixed such label write $Z=Z_p$. For $0<r<1$, $u/(1-r)\in\operatorname{int}B$, the polynomial identity extends by squeezing between rational homothets. Indeed first shrink and enlarge about an interior point of $rZ+u$, and then perturb the parameters slightly, retaining containment. The determinant and its coefficients are nonnegative since $W^{1/2}HW^{1/2}$ is positive semidefinite. These integrals are locally finite over the projected interior. The case $\tau=0$ with center fixed inside $B$ and $r\uparrow1$ gives mass one to $\operatorname{int} Z$ by the polynomial identity at $r=1$.

Let $\xi$ denote the projected conditional measure, or the measure obtained by weighting it by the $j$th determinant coefficient. For any continuous $\varphi$ supported compactly in $\operatorname{int} B$,
\[
 \lim_{r\downarrow0}r^{-k}\int\varphi(u)\xi(rZ+u)\dd u
       =|Z|\int\varphi(z)\dd\xi(z).
\]
This follows by writing $u=z-rv$ and integrating $v$ over $Z$. For small $r$ all nonzero tests lie in the parameter range above. Polynomiality forces the coefficients of powers below $k$ to vanish, and the coefficient of $r^k$ divided by $|Z|$ is the density. Its degree is at most $d-k-j$. On overlapping simplex interiors these polynomials agree and therefore patch on the connected interior of $Z$. Returning to the affine hull changes volume by a constant. For $j=0$ the polynomial has mass one, hence its zero set has relative volume zero. Reweighting by the strictly positive $\rho$ gives the stated conditional law. A linear functional has zero conditional variance precisely when it is constant on the cell, proving the rank assertion.
\end{proof}

\emph{A further restriction on shape.}
On almost every such cell, $P_p H$ is polynomial of degree at most $d-k-1$ in affine coordinates. This is the coefficient of $\tau$ for a spanning family of $W$. More generally $P_p$ times each order-$j$ principal minor in any fixed orthonormal frame is polynomial of degree at most $d-k-j$, by taking $W$ to the corresponding projection. These assertions hold simultaneously for all frames by finite-dimensional polynomial interpolation in $W$.

At points of second differentiability in the relative interior the range of $H$ is common along the cell. Indeed if $x=\alpha y+(1-\alpha)z$ in that cell with $0<\alpha<1$, moving $y$ by $h/\alpha$ and using convexity after subtracting the common plane gives $H(x)\preceq H(y)/\alpha$. Interchange $x,y$ for the reverse comparison. All tangent directions are null. If the rank equals $d-k>0$, the inverse on the common normal space is affine along the cell. In that frame $P_p\det H_{\rm normal}$ is a nonzero constant and $P_p\operatorname{adj}H_{\rm normal}$ is affine by the preceding minor formulas and polarization. Their ratio is the claimed inverse. No rank assumption is needed for the density theorem.

\subsection{Detecting a pool from the local residual}\label{n:detect}
Let $\mathcal R$ be the residual of the first-order equation in \eqref{e:q11}. At points of second differentiability with $H=D^2V$ it is
\begin{equation}\label{n:dens}
 \frac{\mathcal R}\rho=g-1+\frac d2-\frac32\sum_i\frac{\nu_i}{-x_i}+\sum_i\nu_i^3H_{ii}.
\end{equation}

\begin{proposition}[A local test for pooling]\label{prop:detect}
Consider the benchmark economy with $d\ge4$.
\begin{enumerate}[label=(\alph*),nosep]
\item $\mathcal R=0$ at almost every type without a partner. So almost every type with $\mathcal R\ne0$ pools, and $P(\mathcal R\ne0)>0$.
\item For $d=4$ a type pools if and only if $\mathcal R\ne0$, up to a set of types of probability zero.
\item For $d\ge5$ suppose that $\mathcal R=0$ almost everywhere on a cell of dimension $k\ge1$. Then, except for cells that together have probability zero, utility is constant on the cell, at least $2k+2$ coordinates of the type vary on it, and $2k+2<d$ if all coordinates vary.
\end{enumerate}
\end{proposition}
The proposition is an identity and not a test of finite accuracy: $\mathcal R$ is computed from the exact optimum, its second derivatives and the multiplier. For $d\ge5$ we do not know whether a cell as in (c) exists. That $\mathcal R\ne0$ has positive probability is computer-assisted for $4\le d\le9$, through the comparison functions of Appendix~\ref{app:dim}, and analytic for $d\ge10$.

\begin{proof}
\emph{Part (a).} The first sentence is Proposition~\ref{prop:local}; no assumption on the pooled share is needed for it. Suppose that $\mathcal R=0$ almost everywhere. Steps~4 and~5 of Section~\ref{e:s6} use the hypothesis of a zero pooled share only through this equation: the flux terms are integrable and have integrable traces, the first variation reduces to face terms with density $\rho\,h\cdot n$, these are nonpositive by Proposition~\ref{prop:interior}, and
they vanish. Hence $V$ solves the relaxed problem and the weight of the lowest type is at most $d+1$. For $d\ge10$ this contradicts the lower bound $(192/151)^d>d+1$ for this weight, and for $4\le d\le9$ it contradicts the comparison functions of Appendix~\ref{app:dim}, which use only the first-order equation and the bound $d+1$. So $P(\mathcal R\ne0)>0$.

\emph{A dichotomy.}
On almost every positive-dimensional cell, multiplying \eqref{n:dens} by the density polynomial and by $\prod_i(-x_i)$ gives a polynomial plus a polynomial times $e^{-p\cdot x}$ in affine coordinates. This follows from Section~\ref{n:pool} and the common supporting plane. Thus either the residual vanishes conditionally almost everywhere or its conditional zero set is null. The first case is impossible if utility varies along the cell. Indeed along a generic line the exponential has nonzero rate and cannot agree on an interval with a rational function, as seen by taking a logarithmic derivative at infinity. In particular almost every point of every full-dimensional pool is detected by the residual.

Call a cell of positive dimension \emph{undetected} if its residual vanishes conditionally almost everywhere. By the dichotomy this accounts for all exceptions up to sets of probability zero.

\emph{Slicing at constant utility.}
Fix the set of $h$ coordinates varying on the cell. Freeze the other coordinates and fix the value of $V$. For almost every constant-utility cell of this pattern,
\[
                    \deg P_p\le h-1-k.
\]
Here and below we use the unweighted conditional law before reweighting by $\rho$. To prove this, single out a varying coordinate $x_i$ and write $z$ for the other $h-1$ active coordinates. Locally the level $V=v$ is the graph $x_i=-f(z)$, with the frozen coordinates suppressed. The function $f$ is convex by convexity of the sublevel set, and locally $C^{1,1}$ by the positive derivative in $x_i$. Work on closed rectangles in $z$ inside such a chart. There is a countable cover by choosing rational rectangles and rational brackets for $x_i$ between which the level is crossed strictly over the whole rectangle. The case $h=1$ cannot occur since all slopes are positive.

In each chart, after conditioning on the frozen coordinates and $v$, the volume element in $z$ is proportional to $1/p_i$ by change of variables. The gradient of $f$ is the ratio of the other active slopes to $p_i$. Its contacts are precisely the projected contacts of $V$ on the level. Indeed a tangent equality for $f$ means the original supporting plane has value $v$ at the other graph point, so it supports there too. In particular the full $p$ is fixed, and so is $1/p_i$. Conversely, on the indicated cells the frozen coordinates, value and ratios are fixed by $p$. Thus the two ways of conditioning agree on these cells after restriction to the chart. More explicitly each chart label determines the original label, and on the selected family the chart label is a function of the original one. Uniqueness of conditional laws gives the assertion on every positive-mass restriction of a fiber.

Apply the volume proof of Section~\ref{n:pool} to $f$ in dimension $h-1$ and use the constant Jacobian for the affine lift on each contact. The polynomial on the original cell agrees up to scale on a relatively open patch with one of degree at most $h-1-k$, hence has this degree everywhere. Countably many charts suffice, and there are finitely many choices of frozen coordinates.
For fixed frozen coordinates $x_I$ and value $v$ the exceptional labels of $f_{x_I,v}$ form a null set. The set of $x$ whose cell has a conditional density of degree at most $h-1-k$ is measurable, because this is a condition on the finitely many coefficients of $P_p$, which are measurable in $p$. By Fubini's theorem in the coordinates $(x_I,v,z)$, whose Jacobian is $1/p_i$, the exceptional $x$ form a null set in $X$.
The proof of the conditional law uses only that the function is convex, continuous on a compact box and $C^{1,1}$ inside, so it applies to $f_{x_I,v}$ on each rectangle.

\emph{Distinct poles.} Partition the varying coordinates into $m$ groups by proportionality of their affine functions $x_i$ on the cell. On an undetected cell utility is constant, so $g$ is constant, and
\[
 P_p\Bigl[g-1+\tfrac d2+\sum_i\nu(p_i)^3H_{ii}\Bigr]=\tfrac32P_p\sum_i\frac{\nu(p_i)}{-x_i}.
\]
The left side is a polynomial. Write $x_i=c_i\ell_j$ with $c_i>0$ for $i$ in group $j$, where $\ell_1,\dots,\ell_m$ are nonconstant affine functions, negative on the cell, no two of them proportional. The right side is a polynomial plus $\tfrac32P_p\sum_j\kappa_j/(-\ell_j)$ with $\kappa_j=\sum_{i\in j}\nu(p_i)/c_i>0$. Multiply by $\prod_j\ell_j$ and restrict to $\ell_j=0$: since
$\kappa_j\neq0$ and no other $\ell_l$ vanishes identically there, $\ell_j$ divides $P_p$. Hence $m\le\deg P_p$. The map $x\mapsto(\ell_1,\dots,\ell_m)$ is one-to-one on the cell, and constant utility gives $\sum_j(\sum_{i\in j}c_ip_i)\ell_j=\text{const}$ with positive coefficients; so the image has dimension $k\le m-1$. Thus
\[
 k+1\le m\le\deg P_p\le h-k-1 .
\]
This proves $h\ge2k+2$.

\emph{All coordinates vary and $m=k+1$.}
We exclude this case for almost every undetected cell. Express the coordinates of group $j$ as $x^{(j)}=-s_j z_j$, using its first coordinate to set the scale $s_j>0$ and fixing the first entry of $z_j$ at one. Write $z$ for the free ratios in all groups. Since $k=m-1$, the affine hull in scale coordinates is exactly the hyperplane $p\cdot x=\text{constant}$. Its normal has no zero component in those coordinates. Use local coordinates
\[
                   (v,z,s_2,\ldots,s_m),\qquad v=V(x).
\]
The map and inverse are locally Lipschitz with continuous derivatives, because $\partial V/\partial s_1=-p^{(1)}\cdot z_1<0$. Around each relative interior point on such a cell, the function $p=\nabla V$ in these coordinates is constant in the last $m-1$ variables at the given $(v,z)$.

For precision, take countably many open product boxes compactly within these charts, with rational endpoints. On a given box consider the set of $(v,z)$ where $p$ is constant throughout the last factor. This is measurable by continuity. There $p$ agrees with a locally Lipschitz function $P(v,z)$ obtained by evaluating at a fixed point of the last factor. The derivatives agree almost everywhere on this set times the last factor, by differentiation at density points. These sets cover the relative interiors under consideration. By Section~\ref{n:pool} almost every relevant cell therefore has a relatively open patch on which, almost everywhere,
\[
 H=(\partial_v P)p^\top+\sum_{j=1}^m B_j/s_j .
\]
Indeed derivatives of ratios have precisely this scale dependence. The matrices $B_j$ are constant on the patch and kill every group radial direction, meaning a vector which varies just one scale at fixed ratios.

The functions $1,1/s_1,\ldots,1/s_m$ are linearly independent on the patch by the same distinct-pole argument. Symmetry of $H$ forces the constant matrix to be symmetric, hence $\alpha pp^\top$. Testing $H$ on a radial direction gives $\alpha\ge0$. But the constant term of \eqref{n:dens} is then $g-1+d/2+\alpha\sum_i\nu(p_i)^3p_i^2>0$. This is impossible. In particular $h=d=2k+2$ forces precisely the excluded case. In dimension four this disposes of every possible miss.
\end{proof}

\subsection{The gradient near a bundle with positive slopes}\label{n:regpos}
The next three subsections do not use Appendix~\ref{app:mass}. They need a local estimate of their own, which works directly with the multiplier $\alpha$. In this subsection the letter $g$ denotes a test function.

\begin{lemma}[A positive support]\label{n:lemreg}
Let $x\in X^\circ$ and let $V$ have at $x$ a supporting slope with all components positive. Then this slope is the only one at $x$, and $\nabla V$ is Lipschitz near $x$.
\end{lemma}
\begin{proof}\label{n:atomineq}
\emph{The section inequality.} Let $L$ be an affine function below $V$ with positive slope $m$. Put $g=(L+\delta-V)_+$ and $S=\{g>0\}$. Compare $V$ with $V+g$ and integrate by parts using the smooth field $h_m=x+\nu(m)$ where $\nu_i(m)=1/\sqrt{2m_i}$. For $q=\nabla V$ this gives
\begin{equation}
 \int_S\rho\sum_i(\nu_i(q)-\nu_i(m))(m_i-q_i)\label{n:section}
 \le\int_S g[\diver(\rho h_m)-\rho(\alpha w-1)]
     -\int_{\partial X}g\rho h_m\cdot n\,\dd S .
\end{equation}
The bound on the slopes of $V$ gives a lower bound by a positive constant times $\int_S |q-m|^2$ for bounded $m$. If $S$ contains an interior point $x$ at distance at least $\eta$ from the boundary, its area on each face is at most $d|S|/\eta$, by the pyramid from $x$. Consequently
$\int_S|\nabla g|^2\le C\delta |S|$ when $m$ is bounded away from the coordinate planes. Constants may depend on $\eta,d$ and the slope bounds.

\emph{Two supports.} Take two supports $p_1,p_2$ at interior points $x,z$, with the first uniformly positive, and use their average plane. Put $D_0=(p_2-p_1)\cdot(z-x)$, the sum of the two contact gaps. Take $\delta\ge D_0$, $\delta>0$. Then $g(x)\ge\delta/2$ and $S$ lies in a slab of width $4\delta/|p_1-p_2|$ along the slope difference when it is nonzero. The half-size contraction of $S$ toward $x$ has volume $2^{-d}|S|$, height $g\ge\delta/4$ and boundary distance at least $\eta/2$. If the slab is narrower than $\eta/2$, every chord parallel to the difference meeting this contraction ends at zero height on both sides. Cauchy--Schwarz along the chords gives $\int_S|\nabla g|^2\ge c_d|S||p_1-p_2|^2$.

Taking $\delta\downarrow0$ for $x=z$ proves uniqueness. Nearby supports then stay uniformly positive by compactness. For nearby $x,z$ use $\delta=D_0$ or take the zero limit if $D_0=0$. The width condition follows from $D_0\le |p_1-p_2||z-x|$. Thus $|p_1-p_2|^2\le C D_0\le C|p_1-p_2|\,|z-x|$, and the gradient is Lipschitz near $x$.
\end{proof}
If $D(p)$ is the cell of a slope $p$ with positive components, the lemma applies at every point of $D(p)\cap X^\circ$, including the points of the boundary of $D(p)$ inside the open box.

\subsection{Bundles that a positive share of people choose}\label{n:atoms}
Recall that an atom is a bundle that a set of types of positive probability chooses. We do not know whether an atom exists for any $d$. If one exists, it has to satisfy a restriction.

\begin{proposition}[An integral test]\label{prop:atomtest}
In the benchmark economy with $d\ge2$ let the bundle $y$ with slope $p$, $y_i=\sqrt{2p_i}$, be chosen with positive probability, and let $D=D(p)$ be its cell. Then all $y_i$ are positive, and
\begin{equation}\label{n:atomtest}
 \int_D A(t,y)\dd P\ \le\ \alpha\int_D w\dd P,\qquad A(t,y)=1-\frac d2+\frac32\sum_i\frac{t_i^2}{y_i}.
\end{equation}
\end{proposition}
\begin{proof}\label{n:atomface}
All $p_i$ are positive by Lemma~\ref{lem:active}.
Take the compact graph $\Gamma$ and the capped functional $\mathcal L_N$ of Section~\ref{n:setting}. Fix $N>\max(2,2/\sqrt{\min p_i})$. In the neighborhoods given by Lemma~\ref{n:lemreg} the uncapped and capped fields agree after shrinking the neighborhoods, and the measure has a density there. On the interior of $D$ it is
\[
 \rho(\alpha w-1-d-\nabla\log\rho\cdot (x+\nu(p)))=
 \rho(\alpha w-A(t,y)).
\]
The boundary of $D$ inside the open type box carries no mass, by the local Lipschitz result and its zero volume.

\emph{The sign on the faces.} On the portion of a face belonging to $D$, the component of the trace in its normal coordinate equals $p_i$ almost everywhere there. In fact the slice derivative bounds a supporting component from one side. For the reverse bound take a trace support at a point of tangential differentiability. It has the same tangential components as $p$, and cannot exceed the plane with slope $p$ at any interior point of $D$. This gives equality.

The surface density on $D$ is nonpositive. For an explicit proof lift its plane by $\epsilon(1-k\,\mathrm{dist}(x,F))$ for the face $F$, maximizing with $V$. At fixed $k$ all new slopes are at least half their original values for small $\epsilon$. Where $\nu_i>N$ the old slope component is below half the smallest $p_i$, so capping can only reduce the variation. Dividing the increment by $\epsilon$, the limit is $\mathbf1_D(1-k\,\mathrm{dist}(x,F))_+$. Send $k$ to infinity. Bounded convergence gives nonpositive measure for $D\cap F$. The surface density there has constant sign, since $x_i$ is fixed and the trace equals $p_i$. In particular a low-face intersection of positive area requires $y_i\le1$, and a high-face intersection of positive area requires $y_i\ge4$.

\emph{Lowering the intercepts.} Lower by $\epsilon$ all limit planes whose slopes are within distance $\eta$ of $p$, keeping the others and exit. Take the supremum and write $g_\epsilon$ for the new envelope minus $V$. Use $\eta$ so small that affected slopes are componentwise at least $p/2$. The capped and uncapped variations then agree on the change, since gradients agree almost everywhere on the equality set. Thus $\mathcal L_N(g_\epsilon/\epsilon)\le0$.

Take $\eta\downarrow0$ and $\epsilon\downarrow0$ sufficiently fast. Outside $D$ the quotient is eventually zero, since each point has an active limit plane with a different slope. At each interior point of $D$ it tends to $-1$ since the unique supporting slope is $p$. To choose a common sequence, exhaust the interior by compact subsets. At each step take $\epsilon$ smaller than the strict gaps to exit and to all planes excluded from lowering on the corresponding compact set. The quotient lies between $-1$ and zero, so the nonpositive surface density contributes nonnegatively in the limit inferior. The interior integral converges to $-\int_D(\alpha w-A)\dd P$. This proves \eqref{n:atomtest}.
\end{proof}

\begin{proposition}[All such bundles together]\label{prop:atoms}
In the benchmark economy with $d\ge2$ let $P_d$ be the share of people who choose a bundle that has positive probability. Then $P_d<8/d$.
\end{proposition}
So the probability that two people drawn independently choose the same bundle is at most $P_d^2<(8/d)^2$: it is the sum of the squared probabilities of the atoms. The bound allows any number of atoms and is informative only for $d>8$. It says nothing about whether atoms exist. It also says nothing about pools of lower dimension, in which each bundle has probability zero.

\begin{proof}\label{n:rare}
\emph{Expensive contracts are rare.}
It suffices to treat $d\ge8$, since for $d<8$ the bound exceeds one. Put $C=C(V)$, $F=C-\log(2d)$ and $\ell=c-\sum y_i$. Under the tax $T(y)=\min(1/2,\sum_iy_i)$ type $t$ can choose $y_i=t_i^2$ and obtains $\sum_it_i^2/2-1/2\ge d/2-1/2$. Every type earns at least $1/2$ at its best choice, so revenue is $1/2$ and $C\ge(d-1)/2$. Hence $F\ge(d-1)/2-\log(2d)>0$, because this is $3.5-\log16>0.72$ at $d=8$ and increases in $d$. For each $u\ge C$ delete from the optimal compact menu every contract with $\ell>u$ and add a cash option $F$ at zero earnings. Write $W$ for the resulting envelope. Each deleted type costs at most $u$ now. Any retained type switching to cash had $V\le F$ and costs at most $2d+F-V$ extra by the efficient surplus bound. The cash option is feasible because $F>0$, and $W\ge0$. Ties do not affect integration. For $v\ge0$, $2d+v\le 2d e^v$, hence
\[
 \E[\mathbf1_{\{V\le F\}}(2d+F-V)]\le 2d e^{F-C}=1.
\]
By \eqref{n:shadow} the mean saving is at most $\alpha(C-C(W))$. Since $W\ge F$ and $W\ge V$ for retained types, this is at most $\log(1+2d\,P\{\ell>u\})$. The expected excess $S(u)=\E(\ell-u)_+$ therefore satisfies
\[
 S(u)\le 1+\log(1-2d S'(u))\qquad\text{almost everywhere on }[C,\infty).
\]
Here $S$ is Lipschitz with $S'(u)=-P\{\ell>u\}$ almost everywhere. With $Z=e^{1-S}>0$ we have $S'=-Z'/Z$, so the bound reads $Z\ge(1+2dZ'/Z)^{-1}$, that is $2dZ'\ge1-Z$. Hence $e^{(u-C)/(2d)}(1-Z(u))$ is nonincreasing and $1-Z(C+sd)\le e^{-s/2}$. Therefore $S(C+sd)\le1-\log(1-e^{-s/2})$. Take $s=1/10$ and put $H=\ell-V$. Since $H-d/10=(\ell-C-d/10)+(C-V)$ and $x_+\le e^{x-1}$ with $\E e^{C-V}=1$,
\begin{equation}
 \E(H-d/10)_+\le 1-\log(1-e^{-1/20})+1/e<9/2 .
 \label{n:excess}
\end{equation}
The changed envelope $W$ need not meet the revenue requirement, because \eqref{n:shadow} compares $V$ with every nonnegative envelope.

\emph{Combination with the integral test.}
Write $t_0=3/2$, $u_0=7/3$ and $y_0=26/5$ and define
\[
 k=\frac{3t_0^2}{2y_0^2(y_0/u_0-1)}=\frac{23625}{232544}.
\]
For $y>0$ and $u>0$ the function
\[
 f(t,u,y)=\frac{3t^2}{2y}-\frac12+k\left(\frac{y^2}{2u}-y-\frac1{10}\right)
\]
is convex, as each quadratic divided by a positive variable is convex. The derivative in $y$ vanishes at $(t_0,u_0,y_0)$. Write $a_0=f(t_0,u_0,y_0)$, $b_0=3t_0/y_0$ and $c_0=k(y_0/u_0)^2/2$. The tangent inequality at this point with $u=t^2$ gives
\[
 A(t,y)+k(H-d/10)\ge 1+a_0d+\sum_i Z_i,\qquad
 Z_i=b_0(t_i-t_0)-c_0(t_i^2-u_0),
\]
because $H=\sum_i[y_i^2/(2t_i^2)-y_i]$. The random variables $Z_i$ are independent and centered under the original population. Their variance is
\[
 v_0=b_0^2/12+(34/45)c_0^2-b_0c_0/2
       =\frac{327105}{244985104}.
\]
There are at most countably many atoms. Integrate over their union, using \eqref{n:atomtest}, $\alpha\le1$, $\E w=1$ and \eqref{n:excess}. With $X_0=dP_d$ this gives
\[
 a_0 X_0\le 1+(9/2)k+\sqrt{v_0 X_0}.
\]
Here we dropped the nonnegative term $P_d$, and used Cauchy--Schwarz for the sum of the $Z_i$ times the indicator of the union. No independence conditional on the event is assumed. The integration is legitimate since $\E\sum_i1/y_i<\infty$ by Section~\ref{n:setting}.

Now $a_0=92671/465088$ and $8a_0-1-(9/2)k=63655/465088>\sqrt{8v_0}$. The quadratic in $\sqrt{X_0}$ is negative at zero and positive at $\sqrt8$, so $X_0<8$.
\end{proof}

\subsection{A share of people without partners}\label{n:inverse}
\begin{proposition}[Separated types in every dimension]\label{prop:separated}
In the benchmark economy with any $d\ge2$, a share of at least $e^{-9/5}>0.165$ of the population chooses a bundle that is uniquely optimal for them and optimal for no other type. More precisely, let $u_i=\sqrt{y_i}$. The part of the law of $u$ that comes from these types gives every Borel set of volume $\mathsf v>0$ in $(1,2)^d$ mass at least $\mathsf v\exp[-1-4/(5\mathsf v)]$.
\end{proposition}
The bound does not depend on $d$. Pooling with many sources therefore never extends to the whole population. The proof studies the map from bundles to the types that choose them. Put $\Psi(p)=\max_{x\in X}(p\cdot x-V(x))$.

\begin{lemma}[Bundles inside the range]\label{n:leminv}
Let $\frac12<p_i<8$ for all $i$, that is, all earnings lie in $(1,4)$. Then every maximizer of $p\cdot x-V(x)$ on $X$ is an interior type.
\end{lemma}
\begin{proof}
At a boundary maximizer tilt the supporting slope a little outward in one incident coordinate, retaining $1/2<p_i<8$ for all components. The new plane through the point still supports and its lifted section of height $\delta$ has width $O(\delta)$ in that coordinate. All boundary terms on the left after rearranging the section inequality \eqref{n:section} are nonnegative, since $h_m\cdot n>0$. Thus $\int_S|\nabla g|^2\le C\delta|S|$ with no distance restriction. But $\int_S g^2\ge 2^{-d-2}\delta^2|S|$ by contraction, whereas integration from the inner end of the narrow chords gives $\int_S g^2\le O(\delta^2)\int_S|\nabla g|^2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:separated}]
\emph{A trace bound.} Use $p_i=u_i^4/2$ with $1<u_i<2$.
At almost every $p$ the convex function $\Psi$ has a second-order expansion with unique maximizing type $x$ and Hessian $J\succeq0$. Lemma~\ref{n:lemreg} gives a Lipschitz gradient in a neighborhood of $x$. In particular, using $x+h/L$ as competitor for $p+h$, where $L>0$ bounds that Lipschitz constant, gives
$\Psi(p+h)\ge\Psi(p)+x\cdot h+|h|^2/(2L)$ for small $h$. So $J$ is positive definite. The subgradients at $p+h$ equal $x+Jh+o(|h|)$, uniformly by secants with steps $\epsilon|h|$ followed by $\epsilon\downarrow0$. Substituting the nearby slopes of $V$ gives
\[
 \nabla V(x+v)=p+J^{-1}v+o(|v|),\qquad
 V(x+v)=V(x)+p\cdot v+\tfrac12v^\top J^{-1}v+o(|v|^2).
\]

In the section inequality \eqref{n:section} use the tangent at $x$, divide by $\int g\rho$ and send $\delta$ to zero. Sections shrink to $x$ by uniqueness. Rescaling by $\sqrt\delta$ confines them to a bounded ball. With $A=J^{-1}$, the rescaled height tends to $l(v)=(1-v^\top Av/2)_+$. Since $\int_{\{l>0\}}(Av)_i^2=A_{ii}\int l$ by integration by parts, bounded convergence gives
\begin{equation}
 \sum_i u_i^{-6} A_{ii}\le 1-d/2+\tfrac32\sum_i(t_i/u_i)^2-\alpha w(x).
 \label{n:inverseineq}
\end{equation}

\emph{A lower bound on the density.}
Select a maximizing $x$ measurably at each $p$ and convert to productivity $t(u)$. Almost everywhere its derivative is $B=\diag(t_i^3)J\diag(u_i^3)$. Write $r_i=t_i/u_i$, $b_i=B_{ii}>0$. By \eqref{n:inverseineq},
\[
 \sum_i r_i^3 (B^{-1})_{ii}\le 1+\sum_i(3r_i^2/2-1/2).
\]
The matrix $B$ is diagonally similar to a positive definite symmetric matrix, so $(B^{-1})_{ii}\ge1/b_i$. The same similarity property for $\diag(r_i^3)B^{-1}$ and the arithmetic-geometric mean inequality for its eigenvalues give
\[
 \det B\ge
 \frac{\prod_i r_i^3}{[1+1/d+(3/(2d))\sum_i(r_i^2-1)]^d}
 \ge e^{-1-\sum_i g(r_i)},\qquad
 g(r)=\tfrac32(r^2-1-2\log r).
\]
This lower bounds the density of the separated part of the law in $u$ coordinates. To verify, restrict to a full-measure Borel set of regular $u$ as above. On it $t(u)$ is injective by uniqueness of slopes. It is differentiable there and decomposes into countably many Lipschitz restrictions by bounding the pointwise difference quotients for distances below $1/n$ by $n$, and using boundedness for larger distances. The area formula on disjoint pieces gives volume $\int\det B$ for the image. All these productivities are separated.

\emph{A budget for distortions.}
On a line of fixed other coordinates $t_i$ is nondecreasing by the two maximizing inequalities. Its singular derivative is nonnegative. At ordinary differentiability points,
\[
 \frac{r_i^3}{b_i}+\frac12-\frac32r_i^2
 =-\partial_{u_i}\left(\frac{t_i^2}{2u_i}-\frac{u_i}{2}\right)
       +\frac{r_i(b_i-r_i)^2}{b_i}.
\]
Put $\Phi_i(u)=t_i^2/(2u_i)-u_i/2$. On almost every line $\Phi_i(2-)\le0\le\Phi_i(1+)$, because $1\le t_i\le2$. The total change $\Phi_i(2-)-\Phi_i(1+)\le0$ is the integral of the ordinary derivative plus a nonnegative singular part, so $\int\partial_{u_i}\Phi_i\dd u\le0$. The trace inequality and $(B^{-1})_{ii}\ge1/b_i$ give
$\sum_i r_i(b_i-r_i)^2/b_i\le1+\sum_i\partial_{u_i}\Phi_i$ almost everywhere. Integration yields
\[
 \int_{(1,2)^d}\sum_i\frac{r_i(b_i-r_i)^2}{b_i}\dd u\le 1 .
\]
All singular parts here are one-dimensional. The ordinary partial derivatives agree almost everywhere with the derivatives used above by Fubini. This step is useful because the cost on the right stays fixed as the number of activities increases.

\emph{From distortions to shares.}
On one such line, write $s=u_i$, $r=r_i$, $b=b_i$. Put $f_-=(r-b)_+\mathbf1_{\{r<1\}}$ and $f_+=(r-b)_+\mathbf1_{\{r>1\}}$. Then
\[
 (1-r(s))_+\le\int_1^s f_-(z)\frac{\dd z}{z},\qquad
 (r(s)-1)_+\le\int_s^2 f_+(z)\frac{\dd z}{z}.
\]
Indeed $r$ has nonnegative singular derivative. Only its ordinary decreases contribute to the increases of the first positive part or decreases of the second. This follows also by writing $r$ as an absolutely continuous function plus a nondecreasing function. Use the endpoint signs and $r'=(b-r)/s$.

For the first integral operator $T$, $TT^*$ has kernel $1-1/\min(s,z)$. Its squared kernel integral is $7-10\log2<(4/15)^2$, bounding $\|T\|_{2\to2}^4$. For the second operator the squared kernel integral is $\log2-1/2<4/15$, bounding the squared norm. Also $\int |Tf|^3\le(2-\sqrt2)^2\int|f|^3$ by H\"older. On $1\le r\le2$ we have $g(r)\le3(r-1)^2$ by differentiation. On $1/2\le r<1$ use $g(r)\le3(1-r)^2+2(1-r)^3$ by the logarithm series. Since
\[
 r(b-r)^2/b\ge f_-^2+f_+^2+f_-^3,\qquad
 2(2-\sqrt2)^2<4/5 ,
\]
we get $\int\sum_i g(r_i)\dd u\le4/5$. Jensen's inequality on any region of volume $\mathsf v$ gives the stated mass bound, and $\mathsf v=1$ gives $e^{-9/5}$.
\end{proof}

\subsection{Positive slopes and signs on the faces}\label{n:power}
For the next result we need two more facts. They are also contained in Proposition~\ref{prop:interior}. We give the short proofs that match the notation of this annex. The letters $A,B,T,t,m$ in this subsection are used only here.

\begin{lemma}[Slopes inside and on the faces]\label{n:lemsigns}
In the benchmark economy with $d\ge2$, every type in $X^\circ$ has exactly one supporting slope, and all its components are positive. So $\nabla V$ is locally Lipschitz in $X^\circ$. At almost every point of a low face $\{x_i=a\}$ earnings from source $i$, taken from inside, satisfy $y_i\le1$, and at almost every point of a high face $\{x_i=b\}$ they satisfy $y_i\ge4$.
\end{lemma}
\begin{proof}
\emph{Planes with zero components.} Let $m\ge0$ be the slope of a plane $L\le V$, $Z=\{i:m_i=0\}$, $k_i=\nu(m_i)$ for $i\notin Z$ and $k_i=\delta^{-1/2}$ for $i\in Z$. Testing the first variation with $g=(L+\delta-V)_+$ and integrating by parts with the constant field $k$ gives, with $S=\{g>0\}$,
\[
 \int_S\rho\sum_i(\nu_i(q)-k_i)(m_i-q_i)\le\int_Sg\,[\diver(\rho(x+k))-\rho(\alpha w-1)]\dd x-\int_{\partial X}g\rho\,(x+k)\cdot n\dd S .
\]
For $i\in Z$ the summand is $-\sqrt{q_i/2}+q_i/\sqrt\delta\ge-\sqrt\delta/8$. If $S$ contains a point at distance $\eta$ from the boundary, the right side is at most $C_\eta\,\delta\,\delta^{-1/2}|S|$. So $\int_S\sum_{i\notin Z}|q_i-m_i|^2\le C_\eta\sqrt\delta\,|S|$. If $p_1\ne p_2$ support $V$ at the same interior point and $m=(p_1+p_2)/2$, then $p_{1,i}=p_{2,i}=0$ for $i\in Z$, and the slab estimate in the proof of Lemma~\ref{n:lemreg} bounds the left side
below by $c|S||p_1-p_2|^2$, a contradiction for small $\delta$. So the support at each interior point is unique. Boundedness and closedness give continuity of $q$ in $X^\circ$. By permutation symmetry $x_i<x_j$ implies $q_i\le q_j$, and $x_i=x_j$ implies $q_i=q_j$.

\emph{Raising the smallest coordinates.}
At a point $x$ let $t=\min x_i$, and raise all $k$ entries equal to $t$ by $s>0$, remaining smallest, with ties at the new endpoint allowed. Write $A,B$ for the common slopes in this block before and after. All coordinates are at most $T<b=-1/4$, and $a=-1$. Suppose $B>0$, $B\ge2A$ and $B\le (b-T)^2$. Use the average plane with lift $\delta=ks(B-A)$. All average components are at least $B/2$. The section energy is bounded above by
\[
 K_d\delta |S|\left(\frac{1}{(t-a)\sqrt B}+\frac1{b-T}\right)
 \le K_d s\sqrt B |S|/(t-a) .
\]
Indeed negative flux on the upper faces costs a bounded coefficient, and the pyramid bounds on the two sets of faces use the two indicated distances separately.

In the block diagonal direction the slab width is at most $4\sqrt{k}s$. For $s\le c\min(t-a,b-t)$ with small enough $c=c(d)$, chords through the half contraction end at zero since only coordinates of the block move. As in the proof of Lemma~\ref{n:lemreg}, integrate the total variation along these chords, on which the height reaches $\delta/4$ up to equality, and use the volume of the contraction to bound their projected area. This gives an integral of $\sum_{i\ {\rm in\ block}}|q_i-b_i|$ at least $c'_d B|S|$, where here $b_i$ denotes the average slope. Discard terms smaller than $c'_d B/(2k)$. On the rest the reciprocal difference is at least $c''_d/\sqrt B$ by scaling, since $B/2\le b_i\le3B/4$. This contradicts the upper bound after decreasing $c$.

\emph{Positivity.} Let $\eta=\operatorname{dist}(x,\partial X)$ and $T=\max(-5/8,\max_ix_i)$, so $b-T\ge\min(3/8,\eta)$. The preceding paragraph says: if the block at height $t$ is raised by $s\le c\min(t-a,b-t)$, remaining smallest and at most $T$, and the slope $B$ after the step satisfies $0<B\le(b-T)^2$, then the slope $A$ before it satisfies $A>B/2$. If $B>(b-T)^2$, then either $A\ge(b-T)^2$, or by continuity the slope equals $(b-T)^2$ after a shorter step and
$A>(b-T)^2/2$. So always $A\ge\tfrac12\min(B,(b-T)^2)$. After at most $n\le C_d(1+|\log\eta|)$ steps, shortened at mergers and at the end, the point is $(T,\dots,T)$. Its common slope is at least $c_0>0$, the common slope at $(-5/8,\dots,-5/8)$; $c_0>0$, since otherwise $V$ would be constant on a box of positive volume. Hence $\min_iq_i(x)\ge2^{-n}\min(c_0,(b-T)^2)>0$. By Lemma~\ref{n:lemreg} the gradient is locally Lipschitz.

\emph{Signs on the faces.} Let $x$ be in the relative interior of the face, at a point of tangential differentiability, with trace slope $p$, and suppose $p_i>1/2$ on $\{x_i=a\}$ (respectively $p_i<8$ on $\{x_i=b\}$). Lower (raise) $p_i$ by a small $e>0$ so that the strict inequality remains; call the slope $m$ and let $L$ be the plane through $(x,V(x))$ with slope $m$. Then $L\le V$ and $V(z)-L(z)\ge e|z_i-x_i|$ for $z\in X$. Put $g=(L+\delta-V)_+$, $S=\{g>0\}$; $S$ lies within
$\delta/e$ of the face. Use the inequality above for this $m$. The boundary term on this face has a positive factor $(z+k)\cdot n$ and may be dropped. On the other faces the area of $\overline S$ is at most $d|S|/\operatorname{dist}$ by the pyramid with vertex $x$. Hence $\int_S|q_i-m_i|^2\le C\sqrt\delta\,|S|$. On the half contraction of $S$ toward $x$, $g\ge\delta/2$. Every normal chord through it has length at most $\delta/e$ and ends at height zero on the inner side, so
$\int_S|q_i-m_i|\ge\tfrac\delta2\cdot2^{-d}|S|\,\tfrac e\delta=2^{-d-1}e|S|$. By the Cauchy--Schwarz inequality this contradicts the previous bound as $\delta\downarrow0$.
\end{proof}

\subsection{Pools in which each bundle has probability zero}\label{n:thin}
Theorem~\ref{thm:dim} says that a positive share pools for $d\ge4$. It leaves open whether this comes from a few bundles that many people choose. The next result says that it does not come from such bundles alone.

\begin{proposition}[Thin pools]\label{prop:thin}
In the benchmark economy with $d\ge4$, a positive share of people choose bundles that each have probability zero and that are uniquely optimal for almost every type in a cell of dimension between $1$ and $d-1$. This holds under every optimal tax. The proof is analytic for $d\ge10$ and computer-assisted for $4\le d\le9$, through the comparison functions of Appendix~\ref{app:dim}.
\end{proposition}
So pooling would remain if all bundles with positive probability were removed. The proposition does not exclude that such bundles exist as well.

\begin{proof}
Put $H=D^2V$, $J=\sum_i\nu_i^3H_{ii}\ge0$ and
\[
 F=\alpha w-1+d/2-\tfrac32\sum_i t_i^2\nu_i,\qquad
 r=F+J,\qquad g=r-F_+=J+\min(F,0).
\]
By Lemma~\ref{n:lemsigns} the function $r$ is the interior density of the first variation relative to $P$.
Thus $g>0$ requires both $r>0$ and $J>0$. A cell of full dimension has $H=0$ almost everywhere. Types without a partner have $r=0$ almost everywhere, as we show next. So it suffices to prove that $g>0$ on a set of positive probability.

\emph{Types without a partner.} Let $E_0$ be the set of interior $x$ with $D(q(x))=\{x\}$. Every interior type has a unique positive support and $q$ is locally Lipschitz, so the first variation has the density $r$ inside. Let $K\subset E_0$ be compact. Raising by $\epsilon$ all planes based in $K$ gives an admissible change whose quotient is in $[0,1]$ and tends to $\mathbf1_K$, with support in a fixed interior neighborhood; so $\int_Kr\dd P\le0$. Let $O\supset K$ be open with closure inside. Lower by $\epsilon$
all planes based in $O$, keeping the others and exit. For small $\epsilon$ the change is $-\epsilon$ on $K$: otherwise planes based outside $O$ would have contact gaps on $K$ tending to zero, and a limit plane would touch $V$ at a point of $K$ and at a point outside $O$. The change vanishes outside $O$. So $\int_Kr\dd P\ge-\int_{O\setminus K}|r|\dd P$, and $O\downarrow K$ gives $\int_Kr\dd P\ge0$. By regularity $r=0$ almost everywhere on $E_0$.

\emph{A uniform floor for the slopes.}
Assume for contradiction that $g\le0$ almost everywhere. Then $J\le(-F)_+\le K_d/m$ with $m=\min(1,\min_i\sqrt{2q_i})$ and a constant $K_d$ that depends on the optimum in dimension $d$. At almost every interior point, for $H=D^2V$,
\[
 H_{ii}\le K_d q_i^{3/2}/\sqrt{\min_j q_j},
 \qquad |H_{ij}|\le \sqrt{H_{ii}H_{jj}} .
\]
In particular the minimum slope is bounded below uniformly, even on approach to edges. Here is a proof that deals with the null set of coordinate ties.

Raise a block $I$ of tied smallest coordinates together along a line until the next merger. On each compact subsegment inside the open box, all $q_i$ with $i\in I$ are equal to the minimum by symmetry and positive by Lemma~\ref{n:lemsigns}. The right sides of the two estimates are continuous functions of $q$ there. Mollify the locally Lipschitz gradient, integrate the bound for $\sum_{j\in I}H_{ij}$ and take the limit. Between any two positions on the subsegment the absolute change in $q_i$ is at most $K'_d$ times the integral of $q_i$ in the common coordinate. Thus the slope can increase by at most a factor $\exp(K'_d l)$ over length $l$. This applies also at endpoints by continuity. Merge the next coordinate at each tie and continue to a diagonal point at least as high as the midpoint. Total length is at most $3/4$. The final slope has a positive lower bound by convexity on the diagonal. This proves the uniform floor. The Hessian bound now gives a globally Lipschitz gradient extending to the closed box, and every limit plane at a point has this slope.

The uniform floor implies $\alpha=1$. Indeed if $V$ vanishes at the corner, its sublevel $V\le\epsilon$ has volume $O_d(\epsilon^d)$ by the floor. Test the first variation with $(V-\epsilon)_+$. The gradient correction divided by $\epsilon$ vanishes in the limit because $d\ge2$, leaving $1-\alpha\le0$. If the minimum is positive use translation directly.

\emph{There is at most one atom.}
On the open set $F>0$ the hypothesis $g\le0$ forces $J=0$ almost everywhere. Positive semidefiniteness gives $H=0$ there. Since the gradient is Lipschitz, it is constant on every connected component. With slope fixed and the utility affine, $F$ strictly decreases in each coordinate. Every such component therefore contains the whole lower open rectangle below any of its points. Indeed on descending along one coordinate the value of $F$ increases, so continuity prevents a first interior exit. Any two such rectangles overlap, so there is at most one component.

Each atom must meet this open set in its interior. By \eqref{n:atomtest} its integral of $F$ is nonnegative, while on an atom $F$ strictly decreases in every coordinate and cannot vanish on a set of positive volume. Hence there is at most one atom. If it exists, its slope is symmetric and its cell contains a relative neighborhood of the lowest corner, by taking the closure of a lower rectangle.

\emph{Balance over bundles.}
The signed measure of the first variation is now
\[
       r\,\dd P+\rho h\cdot n\,\dd S,\qquad h_i=x_i+\nu_i,
\]
with bounded densities. By Lemma~\ref{n:lemsigns} the surface density is nonpositive. The image of the signed measure under the continuous gradient $q$ is zero. To see this, shift the supporting planes by $\epsilon f(p)$ for any continuous function of their slope, retaining exit. The quotient of the envelope change tends boundedly to $f(q)$ except possibly at the lowest corner, null for both measures. All active limit planes at a point have its unique continuous slope, up to a null set; this is shown below. Apply both signs and use uniqueness of finite measures determined by their continuous integrals.

Outside the one possible atom, $r\le0$ almost everywhere, because the positive region of $F$ is contained in that cell. Consequently both the interior and surface densities vanish there almost everywhere. If there is no atom, $\mathcal L$ vanishes on all Lipschitz functions, with $\alpha=1$. By concavity $V$ then maximizes the relaxed problem of Proposition~\ref{prop:foc}(i), so it equals the $C^2$ solution of Proposition~\ref{prop:relaxed} up to a constant. This solution is convex in $x$, and by Proposition~\ref{prop:corner} the weight of the lowest type is at most $d+1$. For $4\le d\le9$ this contradicts the comparison functions of Appendix~\ref{app:dim}, and for $d\ge10$ the lower bound on this weight there.

\emph{Contacts on the faces.} We show that a plane touching $V$ has the slope $q$ at the point of contact, up to a null set. Here $V\in C^{1,1}(X)$ and $q=\nabla V$ is continuous on the closed box. Let $x$ be in the relative interior of a face $\{x_i=c\}$ and let the plane with slope $p=q(z)$, $z\in X$, touch $V$ at $x$ and at $z$. Tangential differentiability at $x$ gives $p_j=q_j(x)$
for $j\ne i$. Let $c=a$ be the low end; the high end is symmetric. Since $V(x+se_i)\ge V(x)+p_is$, we have $p_i\le q_i(x)$. The plane with slope $q(x)$ supports $V$ at $x$, so $V(z)\ge V(x)+q(x)\cdot(z-x)=V(z)+(q_i(x)-p_i)(z_i-a)$. If $z_i>a$ this gives $q_i(x)\le p_i$. If $z_i=a$ then the plane with slope $q(x)$ also touches $V$ at $z$, hence $V(z+se_i)\ge V(z)+q_i(x)s$ and $p_i=q_i(z)\ge q_i(x)$. In both cases $p=q(x)$. At interior points the support is
unique. The remaining points, where two coordinates are at an end, are null for $P$ and for surface measure.

\emph{The case of one atom.}
Suppose the atom exists. Write $y_0$ for its common earning in each activity. Contact near the lower corner and the surface sign imply $y_0\le1$. At every face outside the atom the normal earning is efficient almost everywhere by the balance over bundles. Thus on each closed low face the continuous normal earning takes values in $\{1,y_0\}$, first almost everywhere and then everywhere by continuity. On each high face the normal earning is identically four. Indeed $y_0\le1$ excludes a positive-area atom trace on a high face by the surface sign.

If $y_0<1$, connectedness of a low face and the corner contact force its normal earning to be constantly $y_0$. Its strictly negative surface density then requires the atom slope on almost the entire face, hence on the whole face by continuity. Intersect with a high face in another coordinate. The latter coordinate would have earnings both $y_0$ and four. This is impossible.

If $y_0=1$, the entire surface density vanishes. The continuous $F$ is strictly positive at the lowest corner by the descending rectangle property. A small cap there contradicts the first variation. Explicitly, for sufficiently small $\tau>0$ use
\[
 f(x)=\left(\tau-\sum_i(x_i+1)\right)_+ .
\]
The function $V+\epsilon f$ is nonnegative, convex and increasing for sufficiently small $\epsilon>0$ by the uniform slope floor. But $\mathcal L(f)=\int f F\,\dd P>0$ since its support is in the atom and $J=0$ there. This rules out the last case.
\end{proof}

By Proposition~\ref{prop:separated} a share of at least $e^{-9/5}$ of the people have no partner. So for $d\ge4$ the optimal law of earnings in the benchmark economy has both an absolutely continuous part and a nonzero part without atoms that is concentrated on a set of volume zero.

\subsection{A finite linear program for a nearly optimal tax}\label{n:lpsec}
We turn to computation. The optimal tax is given by a minimum over a function that is not known in closed form. A nearly optimal tax can be found with a finite linear program, whose coefficients are rational. In this subsection accuracy is measured in welfare, $\E[-e^{-U}]$, and $W^*$ is the optimal welfare.

\begin{proposition}[A finite linear program]\label{prop:lp}
In the benchmark economy with $d\ge2$ let $0<\epsilon<\frac12$ be rational. The linear program below yields an explicit tax that meets the revenue requirement and whose welfare is within $\epsilon$ of $W^*$. Up to permutations of the sources it consists of at most $\binom{n+d-1}d$ contracts, $n=2\lceil512d/\epsilon\rceil^2$, and the option to stay out. It is found in a number of bit operations that is polynomial in $\binom{n+d-1}d$, $d$, $1/\epsilon$ and the length of the input. If $d\ge1+2\lceil\log_2(1/\epsilon)\rceil$, a single contract is
enough. So over all $d$ the number of contracts and the number of operations are at most
\[
 \operatorname{poly}(\text{input length},d)\exp\bigl(O(1+\log^2(1/\epsilon))\bigr).
\]
\end{proposition}
\begin{proof}
\emph{The program.} Set $m=\lceil512d/\epsilon\rceil$, $\eta=1/m$, $n=2m^2$, $\delta=\eta^2$. Divide each $[1,2]$ axis into $n$ intervals of equal length. The corresponding $x=-t^{-2}$ boxes have coordinate widths at most $\delta$. Let $l_i,u_i$ be their endpoint vectors. For now use all $n^d$ boxes with equal weights and denote the grid average by an overbar. Use nonnegative variables $v_i,Q_{ik},Y_{ik}$ and unrestricted $w_i$. Define
\[
 s_i=\sum_k Q_{ik},\qquad
 R_i=\sum_k Y_{ik}+u_i\cdot Q_i-v_i.
\]
Maximize $\overline w$ subject to the linear inequalities
\begin{align*}
 v_i-v_j&\ge(l_i-u_j)\cdot Q_j \quad(\text{all }i,j),\\
 \overline R&\ge1/2+68d\eta,\quad \overline s\le32d,\quad\overline v\le4d,\\
 Y_{ik}&\le(2Q_{ik}+zz')/(z+z')\quad(\text{all consecutive root knots}),\\
 w_i&\le0,\qquad w_i\le-a_z(1-v_i+z)\quad(\text{all welfare knots}).
\end{align*}

\emph{Rational coefficients.} Root knots are $0,\eta,\eta(1+\eta),\ldots$ through the first knot at least $\sqrt{64d n^d}$. This covers all feasible components by the mean bound. The minimum of the chord lines in $Q$ underestimates $y=\sqrt{2Q}$ by $(y-z)(z'-y)/(z+z')$ on the corresponding interval in $y$. The error is at most $\eta/4$ in the first interval, $\eta^2y/8$ thereafter. Since $\overline{\sum y}\le8d$ by Cauchy--Schwarz, the aggregate loss is at most $2d\eta$.

Welfare knots run from zero in steps of $\eta$ to $\lceil\log_2 m\rceil$. Choose rational $(1-\eta)e^{-z}\le a_z\le e^{-z}$. For example take an odd Taylor lower sum at $-z/k$ for $k=\lceil z\rceil+1$ with next term at most $\eta/(4k)$, then raise to $k$. The relative error is at most $\eta$ by $e<4$ and Bernoulli's inequality. The upper surrogate exceeds $-e^{-v_i}$ by at most $2\eta$, using the preceding knot below $v_i$ or the zero bound beyond the last knot. It lies above the true value because a tangent to the concave objective does, and scaling it toward zero retains this property wherever the tangent is negative.

\emph{Comparison with every tax.} Let $L$ be the optimal grid value. Mix the optimal envelope with weight $280d\eta<1$ on the reference $U^0=\sum t_i^2/2-3/4$ of receipts $3/4$. By concavity this gives a budget margin $70d\eta$. Average utilities and slopes in each cell. Averaging the supporting inequality for independent points in any two cells gives the first grid inequalities. The upper endpoints only raise the computed receipts, and concavity of the root raises average output before the chord approximation. The mean bounds follow from $\sqrt{2Q}-Q/4\le4-Q/8$ and nonnegativity. The root error consumes at most $2d\eta$. Jensen's inequality for welfare and the surrogate give
\[
                         W^*\le L+280d\eta .
\]

\emph{Reconstruction.} A grid solution offers $y^j_k=\sqrt{2Q_{jk}}$ and
\[
 c_j=v_j-u_j\cdot Q_j-\delta s_j+\eta R_j .
\]
Discard negative consumption and include the outside option with zero earnings. At any true type in box $i$ the own offer gives at least $v_i-2\delta s_i+\eta R_i$, even if one must use exit to dominate a discarded offer. Every offer $j$ gives at most $v_i+\eta R_j$ by the grid inequality. Thus a chosen $j$ satisfies $R_j\ge R_i-2\delta s_i/\eta$. Its receipts are at least $(1-\eta)R_j+\delta s_j\ge R_i-2\delta s_i/\eta-4d\eta$, since $R_j\le4d$. If exit wins then $R_i\le2\delta s_i/\eta$, so the same receipt bound holds. Averaging proves feasibility for every maximizing selection.

The loss of utility relative to $v_i$ is at most $2\delta s_i+\eta(R_i)_-$, with $a_-=\max(0,-a)$. Since $\overline{R_-}\le4d$ and welfare is unit Lipschitz for nonnegative utilities, the recovered welfare is at least $L-2\eta-68d\eta$. The two bounds enclose the optimum with width less than $\epsilon$.

\emph{All earnings, including unlisted ones.} Extend consumption continuously by
\[
 C(y)=\max\left(0,\max_j\left[c_j-\sum_k((y^j_k)^2-y_k^2)_+\right]\right).
\]
At a point different from the center of its winning term, going to that center strictly increases utility. Each decrease of squared earnings away from the center costs one per unit, exceeding any benefit $1/(2t_k^2)$, and each increase strictly increases effort cost. The zero term gives at most zero. Thus only original menu maximizers can win, with their original consumption, allowing zero and exit. Duplicates retain the largest consumption. Accept a contract before exit and break remaining ties lexicographically. This formula uses only rational coefficients for rational $y$. For permutation classes, matching sorted coordinates minimizes the positive-part sum, by the rearrangement inequality for absolute distances.

\emph{Size.} Permuting coordinates and averaging preserves feasibility and the objective. Use the
\[
                   N=\binom{n+d-1}{d}
\]
sorted cell representatives with their multinomial probabilities. Within a representative arrange $Q_j$ in increasing order, carrying the corresponding $Y$ values with it. This maximizes $u_j\cdot Q_j$ and leaves the maximum of $l_i\cdot Q_j$ over permutations unchanged. Average tied blocks. The maximum cannot increase, and the upper endpoint product is unchanged. Thus the full LP is equivalent to the sorted one with ordering, equality at tied indices and just one ordered pair comparison per pair of representatives. All permutations in the recovery are implicit.

There are $O(m\log(64dn^d m^2))$ root knots, $O(m\log m)$ welfare knots and polynomial bit length in $d,m$ and the rational input length. The objective and feasible bounds allow $-1\le w_i\le0$ at optimality. Standard rational linear programming therefore solves the problem in polynomial bit time in $N,d,m$ and input length. No exact square-root comparison of sums is needed to implement the continuous schedule.

\emph{Many sources.} For $d\ge1+2\lceil\log_2(1/\epsilon)\rceil$, one listed positive contract suffices. Set $y_i=1$ and $c=d-1/2$. Everyone obtains at least $(d-1)/2$, and the budget binds. The welfare upper bound zero is then within $\epsilon$. Otherwise $d=O(1+\log(1/\epsilon))$, so the bit cost and the number of contracts above are at most the bound in the proposition.
\end{proof}
The shortcut for many sources uses the absolute scale of exponential welfare, which is close to zero for everybody when there are many sources. It is of little use when accuracy is measured in units of consumption.

\subsection{How many contracts a nearly optimal list needs}\label{n:lists}
Suppose the tax must be written as a list of contracts, where permutations of the sources are understood and need not be listed. How long is the list? There are two answers, for two limits and two units, and they should not be mixed.

\begin{proposition}[Number of contracts]\label{prop:lists}
Consider the benchmark economy.
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Fixed $d$, units of consumption.} For $d\ge2$ let $N_d(\varepsilon)$ be the smallest number of earnings vectors, up to permutation, in a feasible tax whose certainty equivalent is within $\varepsilon$ of the optimum. For each fixed $d$ there are positive constants $c_d,C_d$ with
\begin{equation}\label{n:listsharp}
 c_d\,\varepsilon^{-d/2}\le N_d(\varepsilon)\le C_d\,\varepsilon^{-d/2}\qquad\text{for all small }\varepsilon .
\end{equation}
\item \emph{The worst $d$, units of welfare.} For $d=\lfloor\log(1/\epsilon)/8\rfloor$ and small $\epsilon$, a list whose welfare is within $\epsilon$ of $W^*$ needs at least $\exp(c\log^2(1/\epsilon))$ contracts, with an absolute constant $c>0$. By Proposition~\ref{prop:lp} the order in the exponent is sharp.
\end{enumerate}
\end{proposition}
The constants $C_d$ are not computed; the proof shows only that they exist. In (b) the bound holds for lists, including taxes defined at all earnings under which people choose only listed bundles. It is not a bound for taxes that are given by a formula. A tax on total earnings, for example, is a simple formula that offers a continuum of bundles.

\begin{proof}[Proof of the lower bounds]
\label{n:list}\emph{The loss of a rival.} For a feasible $W$ with bounded slopes and earnings $Y$, $\E\,\ell(W)\le-\frac12=\E\,\ell(V)$. With $\mathcal J=\alpha C-\E\,\ell$, concavity of $C$, the identity $Y_i-y_i-(Y_i^2-y_i^2)/(2y_i)=-(Y_i-y_i)^2/(2y_i)$ and $\mathcal L(W-V)\le0$ give
\[
 \alpha\,(C(W)-C(V))\le\mathcal J(W)-\mathcal J(V)\le-\E\sum_i\frac{(Y_i-y_i)^2}{2y_i}.
\]
Since $V$ is optimal, $C(V)-C(W)\ge0$, and $0\le\alpha\le1$ gives $C(V)-C(W)\ge\E\sum_i(Y_i-y_i)^2/(2y_i)$. Every finite list has bounded slopes.

\emph{Part (a).}
If at most $N$ earnings vectors are used up to permutations, including any zero option used, there are at most $d!N$ centers in earnings-root space. Balls of radius $\sqrt d/[10(d!N)^{1/d}]$ cover volume at most $2^{-d}$ by the unit ball volume bound $(2\pi e/d)^{d/2}$, obtained by integrating a Gaussian. Outside these balls Proposition~\ref{prop:separated} gives probability at least $(3/4)e^{-4}$. The loss integrand is at least half the squared distance to the nearest center. Therefore the loss exceeds
\[
 \frac{d}{16000(d!N)^{2/d}} .
\]
If the loss is at most $\varepsilon$, then $(d!N)^{2/d}\ge d/(16000\,\varepsilon)$, which is the lower bound in \eqref{n:listsharp}.

\emph{Part (b).} Let $F$ and $C(p)$ be as in the proof of Proposition~\ref{prop:pool}. By Lemma~\ref{n:leminv}, for every slope $p\in(1/2,8)^d$ the cell is contained in the interior.
For almost every such $p$, $F$ is differentiable and the maximizer is unique. The exceptional $x$ where $V$ has no second derivative or $\det D^2 V=0$ have gradient image of volume zero, by local Lipschitz continuity and the area formula. Write $u_i=\sqrt{Y_i}$ at the inverse type, so $p_i=u_i^4/2$. At almost every such point $\mathcal R=0$ by Proposition~\ref{prop:local}, because the contact is a singleton. The image of the exceptional null subset of the singleton types has zero volume as well. Thus, with $H=D^2V$,
\[
 \sum_i u_i^{-6}H_{ii}
  =1-g+\sum_i[-1/2+3t_i^2/(2u_i^2)]\le 1+5.5d .
\]
Using the arithmetic-geometric mean inequality on the rescaled Hessian,
\[
 \left|\det \frac{\partial u}{\partial t}\right|
   =\frac{\det H}{\prod_i u_i^3 t_i^3}
   \le6^d\prod_i(u_i/t_i)^3\le48^d.
\]
The area formula now gives $\Pr(u\in A,\ \text{singleton})\ge48^{-d}|A|$ for all measurable $A\subset(1,2)^d$.

For any feasible rule with $N$ listed bundles including exit, its vector of square roots of earnings has at most $d!N$ values. Balls of radius $r=\sqrt d/[10(d!N)^{1/d}]$ about them cover at most $2^{-d}$ of the unit cube by the bound $(2\pi e/d)^{d/2}$ on unit-ball volume. Let $\lambda$ be the multiplier in Lemma~\ref{e:lem}. Then $\lambda\ge\E e^{-V}\ge e^{-7d/6}$, by $\mathcal L(1)\le0$ and Jensen's inequality. As above, the loss of welfare is at least $\lambda$ times the mean of the tangent losses $(y-Y)^2/(2Y)\ge(\sqrt y-\sqrt Y)^2/2$, where now $Y$ is the optimum and $y$ the rival. This gives
\[
 W^*-W\ \ge\ \frac{d}{400(48e^{7/6})^d(d!N)^{2/d}} .
\]
For $d=\lfloor\log(1/\epsilon)/8\rfloor$ and small $\epsilon$, this requires $\log N=\Omega(\log^2(1/\epsilon))$.
\end{proof}

\begin{proof}[Proof of the upper bound in (a)]
The difficulty is that the reciprocal of earnings enters receipts, and earnings can be small near the low faces. The proof first bounds the area on which this happens. It uses the letters $A_k$, $D_k$, $G$, $\varphi$, $b$ as defined here. Constants $C$ can change between occurrences and depend on the optimum in dimension $d$, and $|\cdot|$ on a face denotes surface area.

\label{n:alltail}\emph{Small earnings on the low faces.} Let $H=D^2V$, let $y_{(k)}$ be the $k$th smallest of the $y_i$, and use interior traces for these quantities on a face. Let $L_i=\{x_i=a\}$ and put
\[
 A_k(s)=\sum_i|\{x\in L_i:y_{(k)}\le s\}|,\quad A_{d+1}=0,
 \qquad \ell(s)=1+\log^+(1/s).
\]
We claim that for $1\le k\le d$ and $0<s\le1$,
\begin{equation}
                  A_k(s)\le C s\,\ell(s)^{d-k}.
                 \label{n:newtail}
\end{equation}

\emph{A projection.} Fix a set $I$ of $k$ coordinates, $i\in I$. Project the interior set $y_l\le s$ for $l\in I$ onto $L_i$ parallel to the $i$th axis. The projected area is at most $C A_k(Cs)$. The assertion needs no monotonicity of the other earnings in $x_i$.

Indeed fix all the coordinates outside $I$, and use $z_l=x_l-a$ in the remaining cube. Write $R$ for the supremum of $\max_{l\in I}z_l$ at qualifying points in this slice, zero for an empty slice. At any such point the supporting inequality bounds the increase of $V$ over its value at $z=0$ by $k s^2 R/2$. By symmetry, monotonicity and passage to the limit the same bound holds on every axis up to $R$, hence by convexity on the whole simplex $\sum z_l\le R$. If $R>0$, the face box $0<z_l<R/(4k)$ for $l\ne i$ in $I$ therefore has all $k$ trace earnings at most $\sqrt{2k}\,s$. Use a forward secant of length $R/2$ in each coordinate, including the normal. The projection in this slice has volume at most $R^{k-1}$. Comparison and integration prove the claim, with counting measure in zero dimensions. The projections are measurable by compact exhaustion.

Put $J_i=\nu_i^3H_{ii}=-\partial_i\nu_i$. Slicing in $i$ and using the projection gives
\[
 \int_{\{y_{(k)}\le s,\ y_i\le s\}}H_{ii}\dd x\le C s^2 A_k(Cs).
\]
Take the union over choices of $I$ containing $i$. On a line the increase of $q_i$ while $y_i\le s$ is at most $s^2/2$.

\emph{One reform for each $k$.} If $y_{(k)}<s$ and $u< y_j\le 2u$ for $u\ge s$, then at least $k+1$ coordinates including $j$ have earnings at most $2u$. The projection estimate, now for $k+1$, and total variation of $\nu_j$ on the band give
\[
 \sum_j\int_{\{y_{(k)}<s,\ y_j>s\}} J_j\dd x
 \le C\sum_{n\ge0}\frac{A_{k+1}(C2^ns)}{2^n s}=:D_k(s).
\]
Choose $C$ large enough. This bound is zero when $k=d$.

For $0<s<1$, put
\[
 G(p)=\left[\sum_i(s-\sqrt{2p_i})_+-(k-1)s\right]_+,
 \qquad \varphi(p)=ds-G(p).
\]
The function $\varphi$ is concave and nondecreasing with values in $[0,ds]$, since each positive-part deficit is convex and bounded by $s$. Where $G(q)>0$, at least $k$ earnings are below $s$. Put $b_i=\nu_i\mathbf1_{\{y_i<s\}}$ here and on the rest of the open box. We claim
\begin{equation}
        \int_{\{G(q)>0\}} b^\top H b\,\dd x
                  \le C s(1+D_k(s)). \label{n:tailenergy}
\end{equation}
First use thresholds $s$ for which all $\{y_i=s\}$ are volume null. Only countably many thresholds are excluded.

\emph{The test.} With $\Psi(p)=\max_{x\in X}(p\cdot x-V(x))$, maximize $x\cdot p-\Psi(p)+\tau\varphi(p)$ over a closed nonnegative slope cube strictly larger than the gradient range at its upper ends. Denote the maximum by $W_\tau$ and a winning slope by $p_\tau$. For $\tau>0$ the envelope is an admissible rival in the first variation since $W_\tau\ge V$. Write $g_\tau=(W_\tau-V)/\tau-ds$. Then $-G(q)\le g_\tau\le0$ in the interior. At a point of unique old slope, $p_\tau\to q$ by compactness. At almost every point $p_\tau=\nabla W_\tau$, using a fixed sequence $\tau\downarrow0$.

On $G(q)>0$ the gain comparison gives $b\cdot(p_\tau-q)\ge\varphi(p_\tau)-\varphi(q)\ge0$ by concavity. Elsewhere $g_\tau=0$ and its gradient vanishes almost everywhere there. On the strict set, away from threshold ties, $\varphi$ is smooth near $q$. For small $\tau$ the new slope is interior and
$x+\tau\nabla\varphi(p_\tau)\in\partial\Psi(p_\tau)$ by optimality. This shifted point is in the open box, so $p_\tau$ is its gradient of $V$. Hence $b\cdot\nabla g_\tau\to b^\top H b$ almost everywhere on the strict set.

Apply $\mathcal L$ to $ds+g_\tau$. The level term and the integrated $x\cdot\nabla g_\tau$ each cost at most $Cs$ by boundedness and ordinary integration by parts. The remaining high-earning part of the gradient term is
\[
 \sum_j\int \rho\,\nu_j\mathbf1_{\{y_j>s\}}\partial_j g_\tau\,\dd x
 \ \ge\ -Cs(1+D_k(s)).
\]
In fact the field on each line is zero until a crossing, jumps upward there and thereafter has derivative $-J_j$. The jump contributes nonnegatively since $g_\tau\le0$. The low endpoint has favorable sign, and at the high endpoint $\nu_j\le1/4$ by Lemma~\ref{n:lemsigns}. The derivative of $\rho$ costs at most $Cs\E\sum\nu_j$. The $J_j$ term occurs only where $G(q)>0$. This proves the inequality, and Fatou on the nonnegative low part proves \eqref{n:tailenergy}.

On a low face $L_i$ with $y_{(k)}\le s/(2k)$, the normal earning is among the smallest by ordering and $G\ge s/2$. Follow the inward $i$-line up to its first crossing of $y_i=s$, which exists by continuity and the high trace. If $G$ is positive at the crossing there are $k$ other earnings below $s$. This is impossible for $k=d$ and otherwise costs area at most $C A_{k+1}(Cs)$ by projection. Otherwise $G$ has dropped by at least $s/2$. Integrate its absolute derivative up to the crossing, first on compact interior intervals and then to the endpoint. On $G>0$ this derivative has magnitude $|(Hb)_i|$ almost everywhere. Use $|(Hb)_i|^2\le H_{ii} b^\top H b$, the estimate for $H_{ii}$ above and \eqref{n:tailenergy}. Summing over faces and dividing by $s$ gives
\[
 A_k(s/(2k))\le C A_{k+1}(Cs)
       +C\sqrt{A_k(Cs)\,s(1+D_k(s))}.
\]
For an arbitrary small argument $r$, choose a good $s$ strictly between $2kr$ and $4kr$. Descend from $k=d$ to $1$. By the assertion already proved at $k+1$, the dyadic sum is at most $C\ell(r)^{d-k}$, using bounded area above unit scale. For $k=d$ it vanishes. Thus $U(r)=A_k(r)/(r\ell(r)^{d-k})$ satisfies $U(r)\le C(1+\sqrt{U(Br)})$ for some fixed $B>1$ and all sufficiently small $r$. Starting on a compact interval away from zero, the bound propagates down successive factors $B$ since $C(1+\sqrt M)\le M$ for large $M$. This proves \eqref{n:newtail}.

\emph{A list with varying mesh.} Take $\delta=4^{-n}$. At each interior contact round the smallest earning, clipped to $[\sqrt\delta,1]$, up to the next dyadic scale $s=2^{-j}$, $0\le j\le n$, keeping exact grid values. Specify one minimizing coordinate $i$, breaking ties arbitrarily. Within each group use
\[
 b_j=\delta\,2^{-\lceil j/d\rceil},\qquad
 z_l=x_l/r_l+r_l p_l,\quad
 r_i=1/s,\quad r_l=1\ \ (l\ne i),\quad p=\nabla V(x).
\]
Subdivide $z$ into cubes of side $\sqrt{b_j/d}$. Keep one supporting plane per occupied cube, add $b_j$ to its intercept and include all permutations. Write $W$ for the maximum. For two contacts in one cube, square completion gives
\[
 0\le V(x)-V(x')-p'\cdot(x-x')
 \le (p-p')\cdot(x-x')\le |z-z'|^2/4\le b_j/4 .
\]
Consequently $0\le E=W-V\le\delta$ throughout the closed box by continuity and symmetry. The excess at a winner is at most that plane's own lift.

The $i$th range of $z$ is $O_d(s)$ since $p_i\le s^2/2$ when $s<1$. Other ranges are bounded by constants depending only on $d$. As $\sqrt{b_j}\le\sqrt\delta\le s$, the total count, including the coordinate choice and permutations, is at most
\[
 C_d\sum_{j=0}^n s b_j^{-d/2}
 \le C'_d\delta^{-d/2}\sum_{j=0}^\infty 2^{-j/2}.
\]
The small lift on a low-earning group will pay for the possibility of large reciprocal normal earnings at the bottom of the box.

\emph{Receipts.} Set $U=W+\delta\sum_i(x_i-a)$. This raises all slopes by $\delta$ and leaves the winning indices unchanged. Write $y_i=\sqrt{2V_i}$ and $Y_i=\sqrt{2U_i}$. On each coordinate line the exact secant
\[
                 f_i=\frac{2}{Y_i+y_i}
\]
is nonincreasing. Thus
\[
 \int_X\rho(Y_i-y_i)\dd x
 =\int_X \rho f_i(\partial_i E+\delta)\dd x
 \ge -\int_{x_i=a}\rho E f_i\dd S-C_d\delta .
\]
Indeed the upper face and the variation of $-f_i$ give nonnegative terms. The derivative of $\rho$ costs $O_d(\delta)$ since $f_i\le2/y_i$ and $\E(1/y_i)<\infty$. Use one-sided traces on each line. The linear part of receipts also changes by $O_d(\delta)$ by ordinary integration by parts applied to $U-V$.

Let $v$ be the normal earning of the true rule at a low face. At a winner from scale $s$ the new normal earning is at least $s/2$, including the last scale because of the added $\delta$. Thus $f_i\le4/\max(s,v)$. By \eqref{n:newtail}, summing the bands from $s$ to one gives
\[
 \int_{x_i=a}\frac{\dd S}{\max(s,v)}\le C_d(1+j)^d .
\]
The part below $s$ costs at most $A_1(s)/s$, the part from $2^l s$ to $2^{l+1}s$ costs at most $A_1(2^{l+1}s)/(2^ls)$ and the part above one costs at most the area. Use $E\le b_j$ on each winning trace, taking any plane realizing the inner normal derivative. Summing bounds the lost receipts by
\[
                  C_d\delta\sum_{j\ge0}2^{-j/d}(1+j)^d=O_d(\delta).
\]
No unweighted integrability assertion at exponent one is needed.

\emph{Exact feasibility.} The new utility dominates $V$. Let its mean receipts be at least $\frac12-\Delta$ with $\Delta=O_d(\delta)$. Mix each plane of the list with the plane of the single contract $y=\one$, $c=d/2$, using the weight $\lambda=\Delta/(d/2-1/2+\Delta)\le2\Delta$ on the latter. Concavity of earnings in the slopes gives receipts at least $(1-\lambda)(\frac12-\Delta)+\lambda d/2=\frac12$. Concavity of $C$, $C(U)\ge C(V)$ and $C\le2d$ give a loss of at most $2d\lambda=O_d(\delta)$ in certainty equivalent.
Consumption in the list is nonnegative, since each intercept is $V(x')-p'\cdot x'+b_j-a\,d\,\delta\ge0$ with $a=-1$. Keep the largest consumption at duplicate earnings, zero off the list, and the first listed winner ahead of exit. The envelope checks every deviation. Letting $\delta$ run through powers of $\frac14$ gives \eqref{n:listsharp}.
\end{proof}

\subsection{Computation for a general distribution of types}\label{n:finite}
The next two results allow any joint distribution of productivities. Correlation is therefore allowed, and a method has to learn the distribution as well as the tax. Accuracy is measured in total certainty equivalent unless we say otherwise.

\begin{proposition}[An upper bound]\label{prop:compute}
Let $d\ge2$, $\gamma=1$, and let productivities have any joint density on $[1,2]^d$ that is bounded above and below by positive constants. Consumption is nonnegative at every earnings vector, people may stay out, and the revenue requirement is $\frac12$. For every $\epsilon\in(0,1]$ a feasible deterministic menu and an interval of width $\epsilon$ that contains the optimal certainty equivalent can be computed from
\[
 (d/\epsilon)^{O(d)}
\]
probabilities of boxes, with as many bit operations times a polynomial in the length of the input. Each probability is needed only to a number of bits that is polynomial in $d$, $1/\epsilon$ and the length of the input. For the independent uniform law no probabilities have to be supplied.
\end{proposition}
For fixed $d$ the bound is polynomial in $1/\epsilon$. The method does not need to know the bounds on the density.

\begin{proof}
\emph{A cutoff for the slopes.} Set $\eta=\epsilon/(32d)$, $M=8d/\eta$, $L=128d^2/\eta^2$ and $Q=8(L+4d)$. Let $V$ be an optimum, $C=C(V)$ and $F=\max(0,C-\log M)$. Use the optimal compact menu, which exists by Appendix~\ref{app:exit}. Keep offers with cost $\ell=c-\sum y_i\le L$, retain exit and add cash $F$ at zero earnings. This is an existence comparison, so knowledge of $C$ is unnecessary for running the program.

For the resulting envelope $W$ all chosen slopes have sum at most $Q$ since $c\ge\sum q_i/4$ on original offers and $\sqrt{2q_i}\le q_i/8+4$. Retained consumption and $W$ are at most $Q$. Also $F\le2d$ by the surplus bound. Deletion displaces only choices more costly than any new choice, up to null ties. Since $\ell\ge-2d$ and $\E\ell\le-1/2$, the deleted probability is at most $2d/L$. A retained worker switching to cash costs at most $2d+F-V$ extra. As in the proof of Proposition~\ref{prop:atoms}, when $F>0$ the expected extra cost is at most $2de^{F-C}=2d/M$. For $F=0$ the zero option was already available. Therefore
\[
 \E T_W\ge\tfrac12-\eta/4,\qquad
 C(W)\ge C-\log(1+2d M/L)\ge C-\eta/8.
\]
For the second estimate, $W\ge V$ on retained types and $e^{C-W}\le M$ everywhere.

\emph{A linear program on cells.} Set $\lambda=\eta/(4Q)$ and choose $m=\lceil 40Q/(\eta\lambda)\rceil$. Use $m$ equal bins per productivity. For each of the $m^d$ cells choose the transformed lower corner $z_i$. Every transformed type inside is within $h=2/m$ in sup norm. Write $b=hQ\le\eta\lambda/20$ and put
\[
 \sigma=\eta\,4^{-\lceil Q\rceil}/(128Q).
\]
Use nonnegative rational weights $\widehat P_i$ summing to one within total absolute error $\sigma$ of the true cell probabilities. Use one common dyadic precision. Query each to error $\sigma/(4m^d)$, project to $[0,1]$ and normalize. The triangle inequality proves the requirement. This costs $O(Q+d\log m+\log(Q/\eta))$ bits per answer. Write $\widehat\E$ for the resulting average. In the independent uniform case use $m^{-d}$ exactly.

Impose
\[
 \begin{aligned}
 &0\le v_i\le Q,\quad q_i\ge0,\quad \|q_i\|_1\le Q,\qquad c_i=v_i-z_i\cdot q_i,\\
 &v_i\ge v_j+(z_i-z_j)\cdot q_j-2b,\qquad
 \widehat\E\{\textstyle\sum_l U(q_{il})-c_i\}\ge1/2-b-\eta/2 .
 \end{aligned}
\]
Here $U$ is a rational piecewise affine concave upper approximation to $\sqrt{2q}$ on $[0,Q]$, with error at most $\eta/d$. Minimize the average of a rational convex piecewise affine lower approximation to $e^{-v_i}$ of relative error at most $\eta$. Denote the optimum by $J$. These are linear programs by introducing auxiliary variables for minima and maxima of affine functions. The averages of $W$ and its gradients on the cells satisfy all constraints. Indeed average the two supporting inequalities at independent draws from cells $i,j$. The error in the scalar products is at most $2b$. Averaging the consumption identity costs at most $b$. Jensen's inequality bounds mean earnings above by the square roots of twice the average slopes. Changing weights for true grid receipts costs at most $2Q\sigma$ since $0\le c_i\le2Q$ and $\sum_l\sqrt{2q_{il}}\le\sqrt{2dQ}\le Q$. These errors fit the indicated budget allowance.

Jensen applied to utility gives $J\le\E e^{-W}+\sigma$. In particular
\[
 C\le-\log J+3\eta,\qquad J\ge(1-\eta)e^{-Q}.
\]
For the first bound use $C(W)\le Q$ and $\log(1+\sigma e^Q)\le\eta$. The second follows directly from the approximation and the variable bounds.

\label{n:repair}\emph{From the program to a tax.} Offer $q_i$ at consumption $c_i+\lambda R_i$, where $R_i=\sum_l\sqrt{2q_{il}}-c_i$. This is nonnegative by convex combination. Include exit as an offer with zero receipts. For a true type in cell $i$, before the adjustment its own offer gives at least $v_i-b$ and any other gives at most $v_i+3b$. Thus any selected offer $j$ has $R_j\ge R_i-4b/\lambda$. Its actual receipts are $(1-\lambda)R_j$. The expected receipts are at least
\[
 (1-\lambda)(1/2-b-3\eta/2-2Q\sigma-4b/\lambda)\ge 1/2-2\eta .
\]
Here the mean of $R_i$ under the true probabilities is at least $1/2-b-3\eta/2-2Q\sigma$: the constraint gives $1/2-b-\eta/2$, replacing $U$ by the square root costs at most $\eta$, and changing the weights costs at most $2Q\sigma\le\eta/64$. Moreover $4b/\lambda\le\eta/5$, $b\le\eta\lambda/20$ and $\lambda=\eta/(4Q)$, so the expected receipts exceed $1/2-2\eta$. The envelope $W_1$ has $C(W_1)\ge-\log[J/(1-\eta)+\sigma]-b-2\lambda Q\ge-\log J-3\eta$, using $c_i\le2Q$ and the lower bound on $J$. Indeed $W_1\ge v_i-b-\lambda c_i\ge v_i-b-2\lambda Q$ with $2\lambda Q=\eta/2$, and $\sigma/J\le2\sigma e^Q\le\eta/64$; together with $-\log(1-\eta)\le\eta+\eta^2$ the loss is below $3\eta$. Also $C(W_1)\le2d$ by the surplus and receipts bounds.

Mix this envelope with weight $4\eta/(1+4\eta)$ on the affine utility from the single contract $y=\one,c=d/2$. This contract raises $d/2\ge1$, and this utility is nonnegative. Form one deterministic list by mixing each plane, including the zero plane, with that affine plane. The new slopes specify earnings by square roots, and the new intercepts are consumption. Concavity of earnings in slopes gives mean receipts at least $1/2$. Concavity of $C$ gives a loss at most $8d\eta$. Use the largest intercept on duplicate slopes, set consumption to zero off the list and choose the first maximizing listed offer ahead of exit. The maximum-of-planes construction verifies every deviation.

The optimum lies between $-\log J-(3+8d)\eta$ and $-\log J+3\eta$. Its endpoints can be rounded out to width $\epsilon$. For a purely rational linear program take for $U$ the minimum of $q/s+s/2$ at positive multiples $s$ of $\eta/d$ through the first above $\sqrt{2Q}$. Using the first $s\ge\sqrt{2q}$ costs at most $\eta/(2d)$ by the square identity. For $e^{-v}$ use the maximum of zero and tangents at multiples of $\eta/4$ through the first multiple that is at least $Q$, scaling the coefficient $e^{-s}$ in each tangent down to a rational within relative $\eta/4$. Negative tangent values do not matter, and using the next larger mesh point gives relative error at most $\eta$. Range reduction and the exponential and logarithm series require polynomially many bits since $Q$ is polynomial in $d,1/\epsilon$. Standard polynomial-time rational linear programming gives the stated bound. The listed intercepts can be represented exactly by sums of radicals. The time bound covers construction.
\end{proof}

\emph{In units of welfare.}
For welfare, use the flat tax immediately if $2^{-\lfloor(d-1)/2\rfloor}\le\epsilon$. Then the interval from $-\epsilon$ to zero suffices. Otherwise the preceding construction gives a bound $\exp(O(\log^2(2/\epsilon)))$ apart from input reading and writing, since $d=O(\log(2/\epsilon))$. The welfare conversion is $1$-Lipschitz on nonnegative certainty equivalents.

\subsection{How much information is needed}\label{n:hard}
The bound of Proposition~\ref{prop:compute} grows quickly with $d$. The next result shows that this is not a defect of the method. It concerns information and not computing time.

\begin{proposition}[A lower bound on information]\label{prop:info}
Keep the economy of Proposition~\ref{prop:compute}, in which only the joint density of productivities on $[1,2]^d$ varies. Consider a deterministic procedure with access to exact real answers to arbitrary linear measurements of the density. This includes point evaluations, probabilities, moments and integration of any fixed measurable function with finite expectation. A measurement can depend on the previous answers. No computational limit is imposed between queries. A reported tax may have any representation, but it may not depend on the unknown density in any further way.

Let $d\ge4097$, $n=d-1$, let $s\ge1$ be an integer and put $r=s\lfloor\sqrt n\rfloor$. Then for every such procedure there is a density on which it needs more than
\begin{equation}
 \frac{10^{-12}}{ds^4}\frac{(r/5)^n}{nr+1}-1
 \label{n:query}
\end{equation}
measurements to certify the optimum to width $10^{-9}/s^4$ in total certainty equivalent, or to return a feasible law with that accuracy. The same conclusion holds in original welfare units at absolute tolerance $10^{-9}8^{-d}/s^4$. The densities are continuous, have a common set of one-dimensional marginals and lie between $10^{-12}/(ds^4)$ and $(C_0s^6)^d$ for an absolute constant $C_0$. Thus no bound polynomial in $d$ and reciprocal accuracy works in this information model, even for the value alone.
\end{proposition}
The proposition concerns deterministic procedures that are always correct, over densities whose upper bound grows like $(C_0s^6)^d$ and whose lower bound is $10^{-12}/(ds^4)$. It says nothing about the independent uniform law, about densities with a fixed ratio of upper to lower bound, or about methods that may err with a small probability.

\begin{proof}
\emph{Many separated groups with the same surplus.} Use $k_i=t_i^2/2$. In the first $n$ coordinates take labels
\[
 k_i^0=1+j_i/(2r),\qquad j_i\in\{0,\ldots,r-1\}.
\]
Keep a most populous level of $\sum j_i$, with at least $r^n/(nr+1)$ labels, and greedily select labels at pairwise Euclidean distance at least $1/(4s)$ in $k^0$. Each selection removes at most $5^n$ candidates, including itself. Indeed in integer coordinates the removed labels lie in a ball of radius $r/(2s)$. The disjoint unit cubes about them fit in a ball of radius $\sqrt n$, of volume at most $(2\pi e)^{n/2}<5^n$. Write $N$ for the resulting count. The last coordinate has two possible nominal values, $1$ and $1+\Delta$, with $\Delta=10^{-3}/s^2$. Call the two nominal total surpluses $K_0,K_1$ and their mean $\bar K$.

Each label has probability $1/N$. Conditional on label $j$, choose the high last coordinate with probability $(1+\beta_j)/2$, where $-1\le\beta_j\le1$ and $\sum_j\beta_j=0$. In particular $\bar K$ is the same for every vector of biases. The procedure may know all of this in advance.

Let $h=10^{-12}/s^4$, $\eta=h/r$ and $g_0(s)=(1-|s|/\eta)_+$. To each nominal vector add independent-of-label noise $z$ in $k$ coordinates with density proportional to
\[
 g_0(\textstyle\sum_i z_i)\prod_i g_0(z_i).
\]
Thus $|z_i|\le\eta$, $|\sum_i z_i|\le\eta$ and $\|z\|_2\le2h$. The normalizing integral is at least $(3/4)(\eta/4)^d$, by keeping successive partial sums within $[-\eta/4,\eta/4]$. Transform to productivities and mix with probability $\xi=h/d$ of the uniform distribution on the whole box. The component supports are disjoint, the Jacobian is at most $2^d$, and the density is at most $\xi+(4/3)(8/\eta)^d/N\le (C_0s^6)^d$ by the count bound. The density is continuous and its one-coordinate marginals are independent of the biases.

\emph{The case without biases.} First set all biases to zero. Mean efficient surplus is at most $\bar K+2h$. For any feasible tax, subtracting its certainty equivalent from this mean surplus less $1/2$ gives at least
\[
 D+\E U-C(U),\qquad D=\E\sum_i (y_i-t_i^2)^2/(2t_i^2).
\]
If $D\ge10^{-8}/s^4$ this suffices. Otherwise in the group with the low last coordinate at least 95\% have last earnings at least $1.5$. Failure would cost at least $(1-\xi)(0.49)^2/320$. Couple the two groups with identical labels and noise. The high type can imitate the low type, gaining relative to the low utility at least $(x_d^{\rm high}-x_d^{\rm low})y_d^2/2$, with coordinate difference greater than $0.00049/s^2$. Thus the conditional means of utility differ by more than $0.0005/s^2$. Jensen within each group, then concavity of the logarithm across the mixture, give
\[
 \E U-C(U)\ge(1-\xi)\log\cosh(0.00025/s^2)>10^{-8}/s^4.
\]
Here $\log\cosh s\ge s^2/4$ for $0\le s\le1$. In all cases the baseline optimum is at most $\bar K-1/2+2h-10^{-8}/s^4$.

\emph{When most biases are $\pm1$.} Suppose at most $hN/d$ labels have $|\beta_j|<1$. For every remaining label use the value of its last coordinate, which is now certain. Admit all earnings $y_i=2k_i$ with $k$ in that label's closed noise support and charge $K_b-2h$ for that value $b\in\{0,1\}$. Add the zero contract at zero fee. Increase consumption on all admitted offers, including zero, by $B=\bar K-1/2-6h$. Set consumption to zero elsewhere. Consumption is positive on the compact menu. At a tie select zero first if optimal and then use lexicographic minimization of earnings on the compact maximizing set.

A worker's gross surplus at earnings $y$ is exactly $\sum k_i-\sum_i(y_i-2k_i)^2/(4k_i)$. Within her admitted label, the efficient bundle is optimal and earns utility at least $B+h$. For an alternative label the first $n$ coordinates alone entail a loss of at least
\[
 (1/(4s)-4h)^2/2>\Delta
\]
since $k_i\le2$. This exceeds the largest fee saving. Thus the intended earnings strictly beat every other offer including zero.

\emph{The budget.} All workers can secure $B>0$, including those outside the admitted populations. Any unlisted earnings give nonpositive utility and exit yields zero. All chosen fees before the grant are nonnegative, and the probability of unprotected labels or the uniform component is at most $2h/d$. Relative to the nominal mean $\bar K$, the expected fee shortfall is at most $2h+2d(2h/d)=6h$. Thus the rule raises at least $1/2$ and has certainty equivalent at least $B$.

\emph{Adaptive measurements.} Follow the baseline answers to $j$ queries. Each one imposes a homogeneous linear equality on $\beta$ for the law to give the same answer, because its density is affine in $\beta$. Add the equality for their sum. Intersect this kernel with $[-1,1]^N$ and take an extreme point. At most $j+1$ entries are strictly between the endpoints. Otherwise a nonzero vector supported on those entries in the kernel permits a perturbation of both signs. If $j+1\le hN/d$, the resulting law and its opposite bias vector both have the high lower bound $B$. Induction gives the same transcript for all three laws.

The certainty-equivalent separation exceeds $10^{-9}/s^4$. In welfare units the derivative of $-\exp(-z)$ between the two comparison bounds is at least $e^{-2d}>8^{-d}$. This rules out a common value certificate. A common tax also fails. At the baseline it must deliver welfare no higher than the baseline optimum. Its expected welfare at the baseline is the average for the two opposite alternatives, since preferences and the tax are fixed. At least one alternative therefore has a shortfall exceeding the tolerance, including in certainty equivalent by monotonicity and the same two bounds. This proves \eqref{n:query}.
\end{proof}

\paragraph{The order of the exponent.}
For total certainty equivalent this yields $\exp(\Theta(d\log(d/\epsilon)))$ deterministic query complexity in the unrestricted density class for $d\ge4097$ and $0<\epsilon\le10^{-9}$. The upper half is Proposition~\ref{prop:compute}. For the lower half put $s=\lfloor(10^{-9}/\epsilon)^{1/4}\rfloor\ge1$. Then $10^{-9}/s^4\ge\epsilon$, and since $n\ge4096$, $\log(r/5)\ge\log(64/5)$ and $\log(r/5)\ge\log s+\tfrac13\log n-c$ for an absolute constant $c$. Hence $n\log(r/5)\ge c'd\log(d/\epsilon)$ with an absolute $c'>0$, while the other terms of \eqref{n:query} contribute only $O(\log(ds))$ to the logarithm. For the original welfare objective, maximizing query count over dimension gives $\exp(\Theta(\log^2(1/\epsilon)))$ as $\epsilon\downarrow0$. For the lower bound take $s=2^d$ and the largest $d$ with $10^{-9}2^{-7d}\ge\epsilon$. For the upper bound use the paragraph on units of welfare in Section~\ref{n:finite}.

\subsection{Limits}\label{n:limits}
The results of this annex leave the central quantitative question open: we do not know the pooled share for any $d\ge4$, nor where in the type space the pools lie. The residual in Proposition~\ref{prop:detect} becomes informative only once the optimum is known with its second derivatives. The bound $8/d$ says nothing for $d\le8$, and we do not know whether bundles with positive probability exist at all. The two bounds on lists concern lists, and the bound on information concerns unknown distributions. For the independent uniform law we have no lower bound on
the work that a method needs which returns a formula. All results are for the box $[1,2]^d$; except in Propositions~\ref{prop:compute} and~\ref{prop:info} the law is uniform and independent.

\section{Annex 2. Optimal Taxation with Endogenous Prices and Multiple Equilibria}\label{annex:prices}

In the main text a unit of effective labor in each activity is worth one unit of output. When wages depend on what everybody does, a tax changes them, and the same tax may be consistent with more than one vector of wages. This annex asks three questions. What is the best allocation? Which taxes implement it? And what can a government guarantee if it does not know which equilibrium will occur? The answers are: the planner's problem is concave and has the same form as before; a tax that is indexed to wages implements its solution as the only equilibrium; for a tax on nominal earnings this depends on how the tax is extended to earnings that nobody
chooses in the intended equilibrium; and if the tax may depend on earnings only, a best tax need not exist.

\subsection{Setting}\label{p:setting}
We use from the main text the reformulation of incentives (Proposition~\ref{prop:ic}), existence with concave or general resources (Proposition~\ref{prop:exit}), the optimum for two sources (Theorem~\ref{thm:two}, Propositions~\ref{prop:rates} and~\ref{prop:numbers}) and the one-source optimum (Proposition~\ref{prop:sep}). The definitions are those of Section~\ref{sec:prices}: effective inputs $Y_i=\theta_il_i$, aggregates $X=\E Y$, output $F(X)$, wages $p$, earnings $y_i=p_iY_i$, and profit $\Pi=F(X)-p\cdot X$, which belongs to the government. The
revenue requirement $G$ is in units of output. It is met if tax revenue plus profit is at least $G$, or equivalently if
\begin{equation}\label{p:resource}
 \E c+G\le F(X).
\end{equation}
Unless something else is said, $F$ is continuous and concave on $\R^d_+$, and $C^1$ with positive marginal products on the interior. Consumption is nonnegative at every earnings vector and people may stay out. Productivities are independent and uniform on $[1,2]$ and $\gamma=1$. The vector of transformed types is $x$, $x_i=-1/\theta_i^2$, on the box with lowest corner $a=(-1,\dots,-1)$. Let $\mathcal K_+$ be the set of convex nondecreasing functions $V\ge0$ on this box, with $q=\nabla V$, $Y_i(V)=\sqrt{2q_i}$, $c_V=V-x\cdot q$ and
$X(V)=\E Y(V)$.

\paragraph{Two extensions of the benchmark tax.} For two sources at wages $(1,1)$, let $T^*$ be the tax of Theorem~\ref{thm:two} on the square $[1,4]^2$ of earnings that are chosen there. Let $\pi(y)$ replace each component of $y$ by the nearest number in $[1,4]$. The \emph{flat extension} is
\begin{equation}\label{p:flat}
 T^\flat(y)=\min\{T^*(\pi(y)),\,y_1+y_2\}\qquad(y\in\R^2_+).
\end{equation}
Outside the square the marginal rates are zero until the tax reaches income. A \emph{capped} tax instead takes away everything that is earned above the highest intended earnings. Both have the same optimal equilibrium at the intended wages. They differ at other wages.

\begin{lemma}[The flat extension]\label{p:lemflat}
At wages $(1,1)$, $T^\flat$ is an optimal tax in the benchmark economy with $d=2$, and under it every type has exactly one best choice, the one in Theorem~\ref{thm:two}.
\end{lemma}
\begin{proof}
Consumption is nonnegative by construction. On the square $T^*\le0.7973<2\le y_1+y_2$ by Proposition~\ref{prop:numbers}, so $T^\flat=T^*$ there, and by Theorem~\ref{thm:two} every $y$ in the square other than the intended choice gives strictly less than $U^*(\theta)$. Let $y$ be outside the square. If the minimum in \eqref{p:flat} is $y_1+y_2$, consumption is zero and utility is at most $0<U^*(\theta)$. Otherwise utility is $\sum_i[y_i-\frac12(y_i/\theta_i)^2]-T^*(\pi(y))$. The function $s\mapsto s-\frac12(s/\theta_i)^2$
increases strictly on $[0,\theta_i^2]$ and decreases strictly on $[\theta_i^2,\infty)$, and $1\le\theta_i^2\le4$. So replacing $y$ by $\pi(y)$ raises utility strictly, and the first case applies. Staying out gives $0<U^*(\theta)$.
\end{proof}

\subsection{The planner's problem and the indexed tax}\label{p:planner}
\begin{proof}[Proof of Proposition~\ref{prop:planner}]
\emph{Part (a).} At given wages $p$ a tax is a consumption rule for effective inputs, $Y\mapsto p\cdot Y-T(p_1Y_1,\dots,p_dY_d;p)$, and preferences over $(Y,c)$ do not involve $p$. So Proposition~\ref{prop:ic} applies to effective inputs: the utility $V$ in an equilibrium belongs to $\mathcal K_+$ and has $q=\nabla V$ almost everywhere, and an equilibrium that meets the requirement satisfies \eqref{p:resource}, that is $F(X(V))-\E c_V\ge G$. Hence its welfare is at most the planner's value. Conversely, every $V\in\mathcal K_+$ that satisfies \eqref{p:resource} and has $X(V)$ in the interior is the utility in
an equilibrium that meets the requirement: use the consumption rule of Proposition~\ref{prop:ic} in effective inputs at the wages $\nabla F(X(V))$.

\emph{Part (b), existence and uniqueness.} The functions $X_i(\cdot)$ are concave and $F$ is concave and nondecreasing, so $V\mapsto F(X(V))$ is concave, and $\E c_V$ is linear. For a feasible $V$, consumption covers the effort cost, so
\[
 \E c_V\ge\E\Bigl[\tfrac12\sum_iY_i^2/\theta_i^2\Bigr]\ge\tfrac18\sum_i\E Y_i^2\ge\tfrac18|X|^2,
\]
while by concavity $F(X)\le F(\one)+\nabla F(\one)\cdot(X-\one)$ with $\one=(1,\dots,1)$. The constraint \eqref{p:resource} therefore bounds $|X|$, then $\E c_V$, $\E Y_i^2$ and $\E V\le\E c_V$, uniformly over the feasible set. Let $V_k$ be a maximizing sequence. As in Appendix~\ref{app:exit}, a subsequence converges locally uniformly in the open box to some $V\in\mathcal K_+$, with $\nabla V_k\to\nabla V$ almost everywhere and convergence of welfare. The $Y_i(V_k)$ are bounded in $L^2$, hence uniformly integrable, so
$X(V_k)\to X(V)$ and $F(X(V_k))\to F(X(V))$; and $\E c_V\le\liminf\E c_{V_k}$ by Fatou's lemma, both terms of $c_{V_k}$ being nonnegative. Hence $V$ is feasible and optimal. Uniqueness of utility, and hence of the allocation almost everywhere, follows from strict concavity of welfare. Call the solution $V^F$, put $X^F=X(V^F)$, and let $\Pi^F$ be the profit there.

\emph{Part (b), positive inputs.} An equilibrium has wages $\nabla F(X)$ with $X$ in the interior, so its wages are strictly positive. We show that $X^F$ is in the interior. Let $Z=\{i:X^F_i=0\}$ and suppose $Z\neq\varnothing$. Then $q_i=0$ almost everywhere for $i\in Z$. For $\varepsilon>0$ put $V_\varepsilon=V^F+\varepsilon\sum_{i\in Z}(x_i-a_i)$. It is convex, nondecreasing and nonnegative. Inputs in $i\in Z$ become $\sqrt{2\varepsilon}$, the others are unchanged, and mean consumption rises by
$\varepsilon\sum_{i\in Z}(-a_i)$. The function $s\mapsto F(X^F+s\one_Z)$ is concave, continuous at $0$ and has a positive derivative for small $s>0$ or can be bounded below by its chord to a point where it exceeds $F(X^F)$, so for some $c>0$ and small $s$ it exceeds $F(X^F)$ by at least $cs$. Output thus rises by at least $c\sqrt{2\varepsilon}$, more than consumption for small $\varepsilon$. The resource constraint is slack, and a uniform rise in utility improves welfare: a contradiction. So
$p^F=\nabla F(X^F)$ is well defined and strictly positive.

\emph{Part (c).} By concavity $F(X)\le p\cdot X+\Pi$ for $p=\nabla F(\hat X)$ and $\Pi=F(\hat X)-p\cdot\hat X$, with equality at $\hat X$.

\emph{If.} Let $V$ solve the fixed-price problem at the prices $p=\nabla F(\hat X)$, $\hat X=X(V)$, with the requirement $G-\Pi$. Then $V$ is feasible for the planner, and every $U$ that is feasible for the planner satisfies the weaker fixed-price constraint. So no such $U$ has higher welfare, and $V=V^F$.

\emph{Only if.} Take $\hat X=X^F$. Then $V^F$ is feasible for the fixed-price problem. Suppose some $V$ that is feasible for it has $W(V)>W(V^F)$, where $W$ is welfare, and let $V_s=(1-s)V^F+sV$. Then $X(V_s)\ge(1-s)X^F+sX(V)$, and since $F$ is nondecreasing and differentiable at $X^F$,
\[
 F(X(V_s))\ge F(X^F)+s\,p^F\cdot(X(V)-X^F)+o(s).
\]
So $V_s$ violates the resource constraint by at most $o(s)$. If some $U\in\mathcal K_+$ satisfies the resource constraint strictly, mixing $V_s$ with $U$, with a weight $o(s)$ on $U$, restores feasibility at a welfare cost $o(s)$, while $W(V_s)-W(V^F)\ge s(W(V)-W(V^F))$. For small $s$ this contradicts the optimality of $V^F$. Otherwise $G$ is the largest feasible requirement: $F(X(U))-\E c_U\le G$ on $\mathcal K_+$, with equality at $V^F$. For any $V\in\mathcal K_+$ with $\E c_V<\infty$ and $V_s=(1-s)V^F+sV$, the
expansion above gives
\[
 G\ge F(X(V_s))-\E c_{V_s}\ge G+s\bigl\{\Pi^F+p^F\cdot X(V)-\E c_V-G\bigr\}+o(s),
\]
so the brace is at most $0$ on all of $\mathcal K_+$ (it is $-\infty$ if $\E c_V=\infty$, because consumption covers the quadratic cost). It is $0$ at $V^F$. If $V$ is feasible at fixed prices, it is also at least $0$, hence $0$. Every such $V$ therefore maximizes $p^F\cdot X(V)-\E c_V$ over $\mathcal K_+$. This functional is strictly concave in the slopes because $p^F$ is strictly positive, so $V$ and $V^F$ have the same slopes almost everywhere, differ by a constant, and the vanishing brace makes the constant $0$.

\emph{Part (d).} Under the indexed tax a person who supplies $Y$ consumes $c^F(Y)$, whatever $p$ is. The best choice in effective inputs is unique for almost every type and does not depend on $p$. So $X=X^F$ and $p=\nabla F(X^F)=p^F$ in every equilibrium.
\end{proof}

By part (a) and part (d), among taxes that have at least one equilibrium and meet the requirement in every equilibrium, the largest welfare that can be guaranteed is the planner's value, and the indexed tax attains it.

\begin{corollary}[The benchmark optimum in equilibrium]\label{p:corbench}
Let $d\ge2$ and $G=\frac12$, and let $F$ be symmetric and homogeneous of degree one with $\nabla F(\one)=\one$. Then the optimum of the benchmark economy is the planner's optimum, at the wages $\one$.
\end{corollary}
\begin{proof}
The benchmark optimum is symmetric by uniqueness, so its aggregate inputs are equal and positive, $\nabla F=\one$ there, and profit is zero. Apply the direction ``if'' of part (c).
\end{proof}
A symmetric CES technology is an example.

\subsection{When one nominal tax is enough}\label{p:nominal}
A nominal tax cannot react to wages. Whether it has other equilibria depends on its values at earnings that nobody chooses in the intended one. For the flat extension there are none, for a whole class of technologies.

\begin{proposition}[A nominal tax with one equilibrium]\label{prop:flat}
Let $d=2$ and $G=\frac12$, and let $F$ be symmetric and homogeneous of degree one with $\nabla F(1,1)=(1,1)$. If an aggregate input is zero, wages are understood as a supergradient of $F$. Then the nominal tax $T^\flat$ in \eqref{p:flat} has exactly one equilibrium. It is at the wages $(1,1)$ and implements the benchmark optimum. The proof is computer-assisted.
\end{proposition}
The statement concerns $T^\flat$ and not every extension of the benchmark tax. The program encloses $\nabla U^*$ in ball arithmetic and then bounds finite sums in double precision with a relative margin of $10^{-9}$, which is much larger than the rounding error. This is a rigorous bound, but the last part is not ball arithmetic.

\begin{proof}
Let $X(p)$ be aggregate supply under $T^\flat$ at the wages $p$, and
\[
A(p)=\frac{\partial\log(X_1/X_2)}{\partial\log p_1},\qquad B(p)=-\frac{\partial\log(X_1/X_2)}{\partial\log p_2}.
\]
We show that $A\ge0.78$ and $B\ge0.41$ on $[1,2]\times[\frac12,1]$, whatever $F$ is.

\emph{Behavior at prices $p$.} A type $\theta$ behaves like the type $e=p\circ\theta$ at unit prices. If $e_1>2$, then
$u(y;e)-u(y;(2,e_2))=\tfrac12y_1^2(\tfrac14-e_1^{-2})$ is increasing in $y_1$, so the best response of $e$ has
$y_1\ge4$, where the schedule does not depend on $y_1$: $y_1=e_1^2$, and $y_2$ is that of the type $(2,e_2)$. In the
same way $e_2<1$ gives $y_2=e_2^2$ and the $y_1$ of the type $(e_1,1)$ (Lemma~\ref{p:lemflat} covers
$e\in[1,2]^2$). This defines a continuous, piecewise $C^1$ earnings map $y(e)$ on $e\in[1,4]\times[\tfrac12,2]$, and $X$ is
$C^1$.

\emph{The elasticities.} With $\Phi_i(p)=\int_{p_1}^{2p_1}\!\int_{p_2}^{2p_2}y_i(e)\,\dd e_2\,\dd e_1$ one has
$X_i=\Phi_i/(p_1p_2p_i)$, hence
\[
A=p_1\,\partial_{p_1}\big(\log\Phi_1-\log\Phi_2\big)-1,\qquad
\partial_{p_1}\Phi_i=2\!\int_{p_2}^{2p_2}\!y_i(2p_1,e_2)\,\dd e_2-\int_{p_2}^{2p_2}\!y_i(p_1,e_2)\,\dd e_2,
\]
and symmetrically $B=p_2\,\partial_{p_2}(\log\Phi_2-\log\Phi_1)-1$. These expressions involve $y$ only, that is, first
derivatives of $U^*$, which Appendix~\ref{app:enclosure} encloses to $3.3\times10^{-5}$. The program
bounds the integrals from below and above by sums over $768\times384$ cells of $e$, for $p$ in each of $128^2$ boxes
covering $[1,2]\times[\tfrac12,1]$; the resulting lower bounds are $A\ge0.78$ and $B\ge0.41$.

\emph{Uniqueness.} For $p_1\ge2$ one has $A=1$ and $B(p)=B(2,p_2)$, for $p_2\le\tfrac12$ one has $B=1$ and
$A(p)=A(p_1,\tfrac12)$: so $A,B>0$ on $Q=\{p_1\ge1\ge p_2>0\}$, on which $S=\log(X_1/X_2)$ is therefore strictly
increasing in $p_1$ and strictly decreasing in $p_2$. On $Q$ every type works and the cap $y_1+y_2$ in \eqref{p:flat}
does not bind: the lowest utility is that of the type $e=p$, at least $U^*(1,1)-\tfrac12+\tfrac12p_2^2\ge0.28$.
In an equilibrium with $X$ in the interior, $p=\nabla F(X)$ lies on the unit-cost frontier, a symmetric curve through $(1,1)$ along which $p_2$ strictly
decreases as $p_1$ increases; by symmetry it suffices to consider its part in $Q$. Along it $S$ is strictly increasing
in $p_1$, and so is $p_1/p_2$; but $p_1/p_2=F_1/F_2$ is a nonincreasing function of $X_1/X_2=e^{S}$ by concavity. Two
distinct equilibria on the frontier would contradict this.

\emph{No equilibrium with a zero input.} Let $p\ge0$ satisfy $F(X)=p\cdot X$ and $F\le p\cdot(\,\cdot\,)$ at the aggregate supply $X=X(p)$ (because $F$ is homogeneous of degree one, a supergradient at $X$ has these two properties, and $p\ge0$ since $F$ is nondecreasing); by symmetry of the population and of $T^\flat$ let $p_1\ge p_2$. Then $p_1+p_2\ge F(1,1)=2$, so $p_1\ge1$. Under $T^\flat$ a type with effective productivities $(e_1,e_2)$, $e_1\ge1$, obtains at least $U^*(1,1)-\frac12>0$ (from the bundle $(1,0)$), works, and has $y_1\ge1$ (raising $y_1<1$ to $1$ does not change $T^*(\pi(y))$ and raises utility); so $X_1>0$. If $p_2>0$, then $y_2\ge\min(1,e_2^2)>0$, so $X$ is in the interior and
$p=\nabla F(X)$. If $p_2=0$, then $X_2=0$ and $F(X_1,0)=p_1X_1$, that is, $F(1,0)=p_1\ge2$; but $F(0,1)\le p_2=0$ and symmetry gives $F(1,0)=0$, a contradiction.
\end{proof}

\subsection{A nominal tax with a second equilibrium}\label{p:second}
\begin{proof}[Proof of Proposition~\ref{prop:twoeq}]
Here $c_u(y)=\min_\theta\{u(\theta)+y^2/(2\theta^2)\}$, and $u$ is the solution in \eqref{eq:sepode} plus the constant that makes the mean tax $\frac14$. By Appendix~\ref{app:sepproofs}, $y/\theta^2\ge\frac35$, the mean surplus is at least $\frac{21}{25}\cdot\frac76=0.98$ and the mean of $u-u(1)$ is at most $\frac23$. So $u(1)\ge0.98-\frac23-\frac14>0.06$, and by the argument for Proposition~\ref{prop:foc}(iii), with $d=1$ and $\frac14$ in place of $\frac12$, $u$ is the optimum at unit wage for the requirement $\frac14$; its curvature is positive by \eqref{eq:oned}. The technology is defined and concave on $X>0$. At $p=1$ profit is $\bar K-2X^{**}$, so by the
direction ``if'' of Proposition~\ref{prop:planner}(c), which uses only concavity of $F$ on $X>0$, $u$ is the planner's optimum. Since $\bar K>4$, output is positive in both equilibria below.

\emph{Choices.} Let $\hat y$ be the optimal one-source earnings on $[1,2]$: continuous, nondecreasing, $\hat y(1)=1$, $\hat y(2)=4$, $\hat y(e)\le e^2$. Under the capped tax a worker with $e=p\theta$ earns $0$ if $e<1$ (there $c_u(y)\le u(1)+\frac12y^2$ and $u(1)+\frac12y^2(1-e^{-2})$ is decreasing), $\hat y(e)$ if $1\le e\le2$, and $4$ if $e>2$, because $c_u'(y)\ge y/4>y/e^2$ on $(0,4]$. Hence $X(p)=p^{-2}N(p)$, where $N(p)$ is the
integral of earnings over $e\in[p,2p]$. Clearing, $p=B/X(p)^2$ with $B=(X^{**})^2$, is
\[
 h(p):=p^{-3/2}N(p)=X^{**},
\]
and $h(1)=X^{**}$.

\emph{(a) $p\le\frac12$.} Almost every worker earns $0$, so $X=0$ and there is no equilibrium.

\emph{(b) $\frac12<p<1$.} Here $N=\int_1^{2p}\hat y\le(2p-1)\hat y(2p)$, so $pN'/N\ge2p/(2p-1)>2>\frac32$; $h$ is increasing and $h(p)<h(1)$.

\emph{(c) $1\le p\le2$.} Here $N=\int_p^2\hat y+8(p-1)$ and $N'=8-\hat y(p)\ge4$. The function $D=pN'-\frac32N$, which has the sign of $h'$, is strictly decreasing, because its increments are those of $-\frac12\int N'\dd p-\int p\dd\hat y$. So $h$ is increasing, or increasing then decreasing, or decreasing. Moreover $h(1)=X^{**}\le\frac73<2\sqrt2=h(2)$. Hence $h>X^{**}$ on $(1,2]$, and there is no equilibrium there.

\emph{(d) $p\ge2$.} Here $h(p)=4/\sqrt p$ equals $X^{**}$ exactly at $p_b=16/(X^{**})^2>2$.

So there are exactly two equilibria.

\emph{The requirement fails at $p_b$.} There $X=B/4$ and $\E c=4-T(4)$, so the resources left are $\bar K-8+T(4)$. At $p=1$ they are $\bar K-2X^{**}+\frac14$, the requirement. The difference is
\[
 T(4)+2X^{**}-\tfrac{33}4\le2+\tfrac{14}3-\tfrac{33}4<0,
\]
using $4-T(4)=\min_\theta\{u(\theta)+8/\theta^2\}\ge2$. Every worker is better off, since $p_b>1$ and the nominal tax is unchanged.
\end{proof}
Numerically $u(1)=0.38358$, $X^{**}=2.09601$, $p_b=3.64195$, aggregate input in the second equilibrium is $1.09831$, the tax rises from $0.25$ on average to $0.41316$ for everybody, and the resources left to the government fall by $3.6448$. The higher wage bill absorbs the rent of the fixed factor.

\begin{remark}[The cap is what creates the second equilibrium]
In the same economy the flat extension, which leaves the tax constant beyond $4$, has only the intended equilibrium. A person with $e=p\theta$ outside $[1,2]$ then earns $e^2$ or, if utility would be negative, nothing. So $N(p)\le7p^3/3$ and $h(p)\le\frac73p^{3/2}<X^{**}$ for $p\le0.74$, because $X^{**}\ge0.64\cdot\frac73$. For larger $p$ everybody works, and $e^2\ge\hat y(e)\ge0.64e^2$ gives $pN'/N>\frac32$, so $h$ increases. That everybody works for $p\ge0.74$ uses $u(1)>0.23$. We have this only from the numerical value
$u(1)=0.38358$, so the remark is a numerical statement.
\end{remark}

\subsection{Guarantees when any equilibrium may occur}\label{p:selection}
We now allow several clearing wages at the same aggregate inputs, as in the setting before Proposition~\ref{prop:select}. This covers competitive production with external effects. Aggregate inputs are written $L=\E Y$.
\emph{The tax.} A firm pays a public vector $p$ in a compact subset $\mathcal P\subset(0,\infty)^d$. Households take wages as given. Their observable earnings are $y_i=p_iY_i$ with effective inputs $Y_i=\theta_i l_i$. At aggregate inputs $L=\E Y$, the production side permits clearing wages in a nonempty set $P(L)\subset\mathcal P$ with closed graph. Output is continuous $F(p,L)$. The treasury owns the residual $F(p,L)-p\cdot L$ including any losses, so receipts including taxes are $F(p,L)-\E c$. The requirement is $\E c+G\le F(p,L)$.

A tax fixed in advance specifies a Borel $T(p,y)$ and must give well-defined household maximizers and finite aggregates at every wage. Since the law of types has a density, ties do not change those aggregates. Define
\[
 E(T)=\{p:p\in P(L_T(p))\},\qquad
  J(T,p)=C(V_{T,p}) .
\]
Admissibility requires $E(T)\ne\varnothing$ and receipts at least $G$ at \emph{each} clearing wage. All comparisons use this same admissible set. Public-wage schedules may be discontinuous in wages. An arbitrary selection chooses one clearing wage separately for each admissible tax, with no restriction across taxes. There is no budget test at nonclearing wages.

Conditional on $p$, every argument on deviations in the main text applies with $Y_i=y_i/p_i$. To implement an envelope use
\[
 T(p,y)=\sum_i y_i-\min_{x\in X}\{V_p(x)-\textstyle\sum_i x_i(y_i/p_i)^2/2\}.
\]
One may set consumption to zero beyond the support bound, with ties broken in favor of the assigned contract. Public wages make it possible to specify different menus at different prices.

\begin{proof}[Proof of Proposition~\ref{prop:select}]
Write $B^+$ for the largest certainty equivalent that an admissible tax attains in its best equilibrium and $B^-$ for the largest one that it guarantees.
Every clearing outcome is bounded by $\mathcal V(H_+)$. Every $p\in\mathcal C$ necessarily clears and has the additional bound $\mathcal V(H_p)$. For an avoidable wage, closedness gives some nonnegative rational vector $z$ with $p\notin P(z)$. Take the first in a fixed enumeration. This choice is Borel. At this wage, give only the bundle $y_i=p_i z_i$ consumption $1-\sum_i a_i z_i^2/2$, setting consumption to zero elsewhere. Every type strictly chooses that bundle, so the wage cannot clear.

If $\mathcal C$ is empty, take an optimizer at $H_+$ with aggregate $L^*$ and choose $p^*\in P(L^*)$ attaining $H_+(L^*)$. Target its menu at $p^*$ and exclude every other wage. This leaves a unique equilibrium. Otherwise implement a conditional optimizer at each unavoidable wage and exclude the rest. This attains the guarantee. For the optimistic maximum also target the $H_+$ optimizer at $p^*$, replacing its previous menu if necessary. If $p^*$ is unavoidable this menu already attains its conditional upper bound. The constructions impose the budget at every surviving wage.

For measurability on $\mathcal C$, the support bound is common since $F(p,0)$ is bounded. The feasible graph is closed in the product of compact prices and the compact envelope class. Restricted maxima on closed subsets of that class, set to $-\infty$ if empty, are upper semicontinuous by subsequence compactness. Testing equality to the unrestricted value in successive nested finite closed covers selects a Borel optimizer. Taking minima in the displayed tax formula preserves measurability.

\emph{One tax for every selection.} A guarantee of $B^+$ suffices. Conversely the optimistic construction has two distinct versions with the same equilibrium outcomes. At its target wage change a single sufficiently large unused bundle from zero consumption to a small positive amount that gives every type negative utility. Either version attains $B^+$ at its target. Against any proposed tax that is optimal under every selection choose a different such version and select its best equilibrium. The proposed tax must match it at each of its own equilibria, since these can be selected independently. Thus $B^-=B^+$.
\end{proof}
Two features of this result deserve emphasis. The tax may be an arbitrary, possibly discontinuous, function of the public wage, and the budget is tested only at clearing wages. The device that excludes a wage offers every person positive consumption at one unattractive bundle only. This is a statement about what commitment can do in principle. A more modest instrument achieves less, as the next result shows.

\begin{proposition}[Continuous responses]\label{prop:contresp}
In the setting of Proposition~\ref{prop:select}, suppose that only taxes are allowed for which the induced aggregate input $p\mapsto L(p)$ is continuous. Let $\mathcal P$ be convex, and let $H_-(L)=\min_{p\in P(L)}F(p,L)$ have increments per unit of each input between two positive constants, with a feasible requirement. Suppose that there is a correspondence $\mathcal B$ with closed graph and nonempty convex values such that
\[
 \mathcal B(L)\subset\{p\in P(L):F(p,L)=H_-(L)\}\qquad(L\ge0).
\]
Then the largest certainty equivalent that can be guaranteed is $\mathcal V(H_-)$. A tax under which consumption depends only on effective inputs attains it. If there is a continuous choice of a minimizing wage, convexity of $\mathcal P$ is not needed.
\end{proposition}
\begin{proof}
For an admissible tax the map $p\mapsto\mathcal B(L(p))$ has a closed graph and nonempty compact convex values in $\mathcal P$. By Kakutani's theorem it has a fixed point $p_0\in\mathcal B(L(p_0))$. With a continuous minimizing choice $b(L)$ one can instead apply Brouwer's theorem to $L\mapsto L(b(L))$ on a box that contains the range of the aggregate response. At this equilibrium output is $H_-(L(p_0))$, so incentive compatibility and feasibility give the upper bound $\mathcal V(H_-)$. Conversely take a solution for the resources $H_-$ and offer
its menu in effective inputs at every wage. The response is constant, and since output is at least $H_-$ at every clearing wage, the requirement is met there.
\end{proof}
The hypothesis is about the taxes that are allowed. It does not say that clearing wages respond continuously to inputs.

\subsection{Taxes on earnings alone: a guarantee}\label{p:alone}
Suppose the tax may depend on earnings only and not on wages. One schedule then has to work at all wages. In some economies the benchmark tax still gives the best guarantee.

\begin{proposition}[A guarantee without indexation]\label{prop:alone}
Let $d=2$ with the benchmark population and $G=\frac12$. Let $\one\in\mathcal P$, let $p\ge\one$ for all $p\in\mathcal P$, and let $\one\in P(L)$ for every $L$. Suppose $F(\one,L)=L_1+L_2$ and $F(p,L)\ge p\cdot L$ at every clearing pair. Then the tax $T^\flat$ meets the requirement in every equilibrium and guarantees the certainty equivalent $K$. No tax guarantees more.
\end{proposition}
This covers economies in which wages never fall below the base wages and in which the base wages always clear. An example is a competitive linear firm with an external effect, for instance the base technology together with a second clearing wage $(2+e^{-L_1-L_2})\one$.

\begin{proof}
Let $p\ge\one$, $e_i=p_i\theta_i$ and $\tilde e_i=\min(e_i,2)$, and let $Y^*(e)$ be the benchmark earnings of a type $e\in[1,2]^2$. Suppose $e_i>2$. The utility gain of $e$ over $\tilde e$ from this coordinate is $\frac12y_i^2(\frac14-e_i^{-2})$, which increases in $y_i$. Among bundles with $y_i\le4$ in such coordinates the choice $Y^*(\tilde e)$, with $Y_i^*=4$, is therefore best and unique; above $4$ the tax does not depend on $y_i$, and $y_i=e_i^2$ is best. This applies to each such coordinate separately, since for $y_i\ge4$ the cap in \eqref{p:flat} does not bind. So under $T^\flat$ the unique choice is
$y_i=Y_i^*(\tilde e)$ if $e_i\le2$ and $y_i=e_i^2$ if $e_i>2$, and the tax is $T^*(Y^*(\tilde e))$.

On $[1,2]^2$, $T^*(Y^*(\theta))=\sum_i\{Y_i^*-\frac12(Y_i^*/\theta_i)^2\}-U^*(\theta)$ and $\partial_{\theta_j}U^*=(Y_j^*)^2/\theta_j^3$, so
\[
 \partial_{\theta_j}T^*(Y^*(\theta))=\sum_iT_i\,\partial_{\theta_j}Y_i^*\ge0,
\]
where $T_i$ are the marginal rates. They are nonnegative by Proposition~\ref{prop:rates}, own earnings increase by convexity, and $\partial_{\theta_j}Y_i^*\ge0$ for $i\ne j$ because $\partial_1\partial_2U^*\ge0$ by Appendix~\ref{app:rates}. Since $\theta\le\tilde e\le(2,2)$, each worker pays at least $T^*(Y^*(\theta))$. The firm's residual $F(p,L)-p\cdot L$ is nonnegative, so receipts are at least $\frac12$. Keeping the earnings $Y^*(\theta)$ is possible and costs less effort, so utility is at least $U^*(\theta)$. This proves
the guarantee. The wages $\one$ always clear, and there no tax gives more than $K$.
\end{proof}

In the example a second equilibrium does occur under $T^\flat$. At wages $p\one$ with $p\ge2$ everybody earns $y_i=p^2\theta_i^2$, so $L_i=7p/3$, and the equation $p=2+\exp(-14p/3)$ has exactly one solution, in $[2,3]$, numerically $2.0000884$. No two types share a bundle there, and everybody pays $T^*(4,4)$. The proposition does not say that $T^\flat$ is optimal if the better equilibrium could be counted on.

\subsection{Taxes on earnings alone: a best tax need not exist}\label{p:fail}
\begin{proposition}[No best tax on earnings alone]\label{prop:noattain}
There is an economy with the benchmark population for $d=2$, quadratic cost, $G=\frac12$, two possible wage vectors, zero profits, a clearing relation with closed graph and a clearing wage under every tax, in which the following holds. A tax on earnings alone must meet the requirement at every equilibrium that it has. The supremum of the guaranteed certainty equivalent over such taxes and the supremum of the certainty equivalent in the best equilibrium are both $K$, and neither is attained.
\end{proposition}
The condition that the requirement is met at every equilibrium is essential. Without it the optimum at the higher wage would attain $K$. The proof uses the certified values of Proposition~\ref{prop:numbers}.

\begin{proof}
Put $\delta=10^{-4}$ and $a=1-\delta$. Call $(1,1)$ the high wage and $(a,1)$ the low wage. Output is $F(p,L)=p\cdot L$. Write $Y^*(s,t)$ for the benchmark earnings vector at productivities $(s,t)$, and define the constant
\[
 A_0=\frac{\delta+\int_1^{2a}\int_1^2 Y^*_1(s,t)\dd t\dd s}{a^2}.
\]
The high wage always clears. The low wage clears exactly when $L_1\le A_0$. This is a closed-graph production correspondence, fixed independently of the tax. The constant is defined by the benchmark solution. The high wage is unavoidable. The largest resource function is the high-wage linear technology and all coordinate increments are bounded away from zero.

A feasible tax can have both equilibria. Giving only $(1,1)$ consumption $5/4$ and zero elsewhere induces that bundle strictly at both wages. Receipts are $3/4$ and $L_1=1/a\le A_0$ at the low wage. Under any tax each type weakly prefers the high wage, since it lowers effort costs holding earnings fixed. Thus both objectives are bounded above by the benchmark $K$.

\emph{A tax that attains the bound makes the low wage clear.} If the high-wage outcome is optimal, its entire indirect utility is $U^*$ by uniqueness in Theorem~\ref{thm:two}. Throughout the open square its choices are fixed. At the low wage the effective types are $(s,t)=(a\theta_1,\theta_2)$, with density $1/a$ on $[a,2a]\times[1,2]$. All choices in the overlap are therefore fixed almost everywhere. On the new strip $s<1$, compare with any interior $(s',t)$ with $s'>1$. Adding the two incentive inequalities shows that first earnings cannot exceed $Y_1^*(s',t)$. Taking $s'\downarrow1$ bounds first earnings by one. The outside option also satisfies this bound. Dividing by the wage to compute effective inputs gives $L_1\le A_0$, so the low wage clears under \emph{every} extension of a high-wage optimum.

\emph{Lost receipts where the types overlap.} Let $R(s)=\int_1^2 T^*(Y^*(s,t))\dd t$. Put $b=T^*(4,1)=T^*(1,4)$, where $0.5554<b<0.556$ by Proposition~\ref{prop:numbers}. On the square $[1,4]^2$ both marginal taxes are nonnegative. Also $Y_2^*(s,t)\ge1$. Since $Y_1^*\ge 0.8s^2$, its own derivative is
\[
 \partial_sY_1^*=\frac{s^3}{2Y_1^*}(v_{11}+3v_1/s)<10
\]
by the bounds on $v$ in Appendix~\ref{app:two}: $v_{11}\le4.3$ and $3v_1/s\le3.06$, while $s^3/(2Y_1^*)\le s/1.6\le1.25$, so the derivative is at most $9.2$. Since $T^*$ is nondecreasing in $y_2$ and $Y_2^*\ge1$, and since the first marginal rate is at most one,
\[
 T^*(Y^*(s,t))\ge T^*(Y_1^*(s,t),1)\ge T^*(4,1)-(4-Y_1^*(s,t))\ge b-10(2-s).
\]
As $2-s\le2\delta$ on $[2a,2]$, this gives $R(s)\ge b-20\delta$ there. Monotonicity also gives $R(1)\le b$.

\emph{No extension repairs the budget.} For $s\in[a,1)$ a person at the low wage can secure at least
$U^*(1,t)-(s^{-2}-1)/2$ by taking limits of the available contracts at $(s',t)$ as $s'\downarrow1$. The boundary offer itself need not be present. Total surplus at $(s,t)$ is at most $(s^2+t^2)/2$ by completing squares. Comparing these two bounds with the benchmark contract at $(1,t)$ bounds the new tax by
\[
 T^*(Y^*(1,t))+
 \frac{(1-s^2)^2}{2s^2}+\frac{(t^2-Y_2^*(1,t))^2}{2t^2}.
\]
The second remainder averages at most $(7/6)(0.2)^2$ since $0.8t^2\le Y_2^*\le t^2$. Together the two remainders average less than $0.047$. Thus low-wage mean receipts are at most
\[
 \frac{1/2-2\delta(b-20\delta)+\delta(b+0.047)}{a}
 <\frac12 .
\]
The last inequality is equivalent to $b>0.547+40\delta=0.551$. Every candidate attaining the high-wage bound violates the budget at the second equilibrium.

\emph{A sequence that approaches both suprema.} In the coordinates $x$ put
\[
 U_\epsilon(x)=U^*(x)+\epsilon(x_1+1)+\kappa_\epsilon,\qquad
 \kappa_\epsilon=\E\big[\sqrt{(Y_1^*)^2+2\epsilon}-Y_1^*\big]-\epsilon,
 \qquad 0<\epsilon<0.1 .
\]
The slope in the first coordinate increases by $\epsilon$, and consumption increases by $\epsilon+\kappa_\epsilon$. The high-wage budget holds with equality. Offer the supporting-plane consumption on
\[
 [\sqrt{1+2\epsilon},\sqrt{16+2\epsilon}]\times[1,4]
\]
and zero elsewhere. Use the same tax at both wages. Strict convexity and the argument of Lemma~\ref{p:lemflat} give unique choices throughout the base population. On the low-wage strip, the maximizing bundle is the one at the clipped type $(1,t)$. Lowering the effective productivity there increases the cost of every higher first earning by more, and even the clipped bundle retains strictly positive utility by $U^*>0.78$ and the bounds on $\epsilon,a$. This also checks every off-menu action, all of which give at most zero.

Consequently the low-wage first input is strictly larger than $A_0$, since first earnings have increased strictly both in the overlap and on the strip relative to the clipped benchmark. The low wage no longer clears. Every tax in the sequence has just the high equilibrium and is admissible. Uniform convergence of $U_\epsilon$ to $U^*$ gives convergence of both criteria to $K$. The suprema equal the same sharp upper bound and neither is a maximum. In fact, for \emph{each} selection rule the same sequence converges to its supremum $K$ and no tax attains it.
\end{proof}
Here the approximating taxes leave zero consumption outside a slightly shifted square. With a flat extension they would not do: the low wage would clear again. If the tax may depend on the public wage, Proposition~\ref{prop:select} implements the high-wage optimum exactly and excludes the low wage.

\subsection{An example of the value of indexation}\label{p:index}
How much can indexation be worth? The next example is not the model of the rest of this text: activities are zero-one choices, welfare is mean utility, and there is no floor on consumption.

\begin{proposition}[The value of indexation in an example]\label{prop:index}
Two private work costs $t_1,t_2$ are independently uniform on $[0,1]$. Each worker chooses a verified activity vector $z\in\{0,1\}^2$ and receives $p\sum_i z_i-T(z)$, bearing cost $t\cdot z$. The public wage is in $[1/2,3/2]$. Write $L_i=\E z_i$ and $l=(L_1+L_2)/2$. The two clearing branches are
\[
 p=a-l/2,\qquad a\in\{1,3/2\}.
\]
Firms pay their full output at these wages, taking the external productivity index as given. At zero activity the wage is still required to equal the quoted unit productivity $a-l/2$. Require mean receipts at least $G$, allow $|T(z)-G|\le5$ and impose no other participation constraint. For mean utility under arbitrary selection, the largest guarantee without indexation is $1/2-G$. With a tax that may depend on the public wage in any way it is $9/8-G$. Both are attained.
\end{proposition}
\begin{proof}
Only the mean payment matters to a worker. For a tax that is not indexed, two activity vectors tie on a null set at each $p$, so $l(p)$ is single-valued and, by dominated convergence, continuous. The map $p\mapsto1-l(p)/2$ sends $[1/2,3/2]$ into itself. By Brouwer's theorem there is an equilibrium on the low branch.

For given work shares the aggregate cost is at least $\sum_i L_i^2/2\ge l^2$. Indeed $(t_i-L_i)(z_i-\mathbf1_{\{t_i<L_i\}})\ge0$ and integration gives $\E[t_iz_i]\ge L_i^2/2$. Hence welfare at any equilibrium on branch $a$ is at most
\[
 2pl-l^2-G=2al-2l^2-G\le a^2/2-G .
\]
The tax
\[
 T(z)=G-1/4+\tfrac14\textstyle\sum_i z_i
\]
induces work when $t_i<p-1/4$. The unique levels on the low and high branches are $l=1/2,5/6$ respectively, by substituting the threshold clipped to $[0,1]$ into clearing. Receipts reach $G$ at the lower wage and exceed it at the higher one. Indirect utilities are nondecreasing in $p$, so the low-branch upper bound is attained.

For the indexed tax, at $p=9/8$ charge
\[
 T(z)=G-9/16+\tfrac38\textstyle\sum_i z_i.
\]
This induces $l=3/4$, clears on the high branch and attains the upper bound with exact receipts. At $p=3/2$ induce both activities by charging $G-2\sum_i z_i$. At $p=1$ induce just the first activity by charging $G-2z_1+2z_2$. At all remaining prices induce neither by charging $G+2\sum_i z_i$. At $p=1$ the resulting employment share is $l=1/2$, whose clearing wages are $3/4,5/4$. At $3/2$ both activities prevent clearing, and at zero activity only $1,3/2$ could clear. Thus the tax isolates the intended wage.
\end{proof}
The gain of $5/8$ relies on commitment to taxes at wages that do not occur. If the tax had to respond to the wage so that aggregate activity is continuous in it, the low branch could not be avoided, as without indexation.

\subsection{Which conclusions survive several equilibria}\label{p:survive}
The table says how the main conclusions fare when a tax may have several equilibria. The setting is that of Proposition~\ref{prop:planner}, unless a row refers to another result.

\begin{center}\small
\begin{tabular}{@{}p{0.45\textwidth}p{0.49\textwidth}@{}}
\toprule
Conclusion & Status with several equilibria\\\midrule
No tax gives more than the planner's value & holds in every equilibrium that meets the requirement\\
Optimal allocation, aggregates and wages are unique & holds\\
The optimum solves the fixed-price problem at its own wages & holds\\
Ties do not matter & holds within each equilibrium\\
Implementation by a price-indexed tax & holds; the equilibrium is unique\\
Implementation by a nominal tax & depends on the tax at earnings outside the intended range: unique for the flat extension under symmetric constant returns with two sources (Proposition~\ref{prop:flat}); fails for a capped tax (Proposition~\ref{prop:twoeq})\\
The revenue requirement is met & guaranteed under indexation; under a nominal tax it can fail (Proposition~\ref{prop:twoeq})\\
Separation of types, zero rates at the ends, sign of the interaction & describe the optimal allocation; they need not hold in another equilibrium (Proposition~\ref{prop:twoeq})\\
Separate taxes are strictly worse & holds in every equilibrium that meets the requirement, in the setting of Corollary~\ref{p:corbench}\\
One tax is optimal under every selection & if and only if the guaranteed and the best values are equal, with public wages (Proposition~\ref{prop:select})\\
A best tax on earnings alone exists & can fail (Proposition~\ref{prop:noattain})\\
\bottomrule
\end{tabular}
\end{center}

The row on separate taxes has the following reason. An equilibrium that meets the requirement is feasible at the fixed wages $\one$, by concavity of $F$. If a separate tax gave the optimal utility $U^*$, then, as $U^*>0$, this utility would be a sum of functions of the single productivities, which it is not. The bounds of Theorem~\ref{thm:separate} for $d=2$ apply unchanged.

\subsection{Limits}\label{p:limits}
The uniqueness result for a nominal tax covers two sources, symmetric technologies with constant returns, and one extension of the tax. We do not know which extensions work for other technologies. The results on arbitrary selection allow taxes that react to wages without any continuity, and Proposition~\ref{prop:contresp} shows how much depends on this. No adjustment process is modeled, so nothing is said about which equilibrium is likely. The examples in Sections~\ref{p:second}, \ref{p:fail} and~\ref{p:index} are built to show what can happen. They are not estimates of how
often it happens.

\setcounter{section}{7}
\renewcommand{\thesection}{\Alph{section}}

\section{Programs}\label{app:programs}

The programs and the coefficients of all polynomials are in the repository named on the first page. The table says what each program verifies and with which arithmetic. \emph{Exact} means integers and fractions without rounding, or integers with rounding in the safe direction. \emph{Ball} means interval arithmetic with $192$ bits. \emph{Floating point} means ordinary double precision; such programs give numerical values and are not part of a proof. The coefficients were found by numerical search. How they were found does not matter for the proofs, because the programs verify the inequalities for the coefficients as they are listed.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}@{}}
\toprule
Program & What it verifies & Arithmetic\\\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Folder} \prog{two_sources}}\\
\prog{certify.py}, with \prog{trial.json} & Bounds on the polynomial and on its error in the first-order system; the value (Theorem~\ref{thm:two}(a), (e), Proposition~\ref{prop:explicit}) & exact\\
\prog{constants.py} & The numerical inequalities in the estimates of Appendix~\ref{app:two}; the constants for one source and for $d\ge10$ & exact\\
\prog{tax.py} & The explicit tax of Proposition~\ref{prop:explicit} for given types or earnings, with enclosures of the optimal one & exact\\
\prog{enclosure/code/prove_convexity.py}, \prog{ballutil.py}, with \prog{c2_candidate.npz} & The enclosure of the optimum with two derivatives, Proposition~\ref{prop:numbers}, the bounds on $\bar G$ in Proposition~\ref{prop:revenue}; the bounds on $A$ and $B$ in Proposition~\ref{prop:flat} & ball; the sums for $A$ and $B$ in double precision with a safety margin\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{threshold}}\\
\prog{weight_box.py}, with \prog{corner_polynomials.json} & The weight of the lowest type at $\gamma=\frac13$, $1$, $1.324$ and $1.326$ (Theorem~\ref{thm:threshold}(c)) & exact\\
\prog{cut4_check.py} & The same bounds by a second method, and the two polynomial inequalities in the proof of Theorem~\ref{thm:threshold} & exact\\
\prog{flux9_check.py} & The table in Proposition~\ref{prop:table}, and $d=5$ in Corollary~\ref{cor:one} & exact\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{dimensions}}\\
\prog{dimensions.py}, \prog{expand.py}, \prog{dimension.cpp}, with \prog{three.json}, \prog{four.json} & The polynomials for three and four sources (Theorem~\ref{thm:dim}, Proposition~\ref{prop:four}) & exact\\
\prog{dimension_constants.py} & The estimates for three sources in Appendix~\ref{app:three}; the constants in the proof of Proposition~\ref{prop:noattain} & exact\\
\prog{scalar.py}, with \prog{slabs5.json} to \prog{slabs9.json} & The comparison functions for five to nine sources (Theorem~\ref{thm:dim}(b)) & exact\\
\prog{four_bound.py} & The margins in Proposition~\ref{prop:four} & exact\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{separate_taxes}}\\
\prog{verify.py}, \prog{policy.py}, with \prog{witness.json} & The two bounds on the best separate tax in the proof of Theorem~\ref{thm:separate} & exact\\
\prog{crosscheck.py} & The same bounds with other quadrature rules & exact\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{many_sources}}\\
\prog{highdim.py} & The bounds of Proposition~\ref{prop:fee} for given $d$ & exact\\
\prog{polynomial8_check.py}, \prog{transport8_check.py} & Algebraic identities used in the proof of Theorem~\ref{thm:many}, at finitely many rational points. The proof does not rest on them & exact\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{prices}}\\
\prog{separable.py} & The numerical welfare of the best separate tax and of a lump-sum tax; the one-source optimum & floating point\\
\prog{ge_example.py} & The numerical values after Proposition~\ref{prop:twoeq} & floating point\\\midrule
\multicolumn{3}{@{}l}{\emph{Folder} \prog{annex_checks}}\\
\prog{extensions.py} & The rational constants in the proofs of Propositions~\ref{prop:atoms}, \ref{prop:separated}, \ref{prop:lists} and~\ref{prop:info} & exact\\
\end{longtable}}

The program for three and four sources is written in C++ and uses the library GMP. The enclosure uses the Python package \prog{python-flint}. The other exact programs need only the standard library of Python. Each folder has a file that says how to run the programs and what they should print. Propositions~\ref{prop:thin} and~\ref{prop:detect} use the comparison functions in the folder \prog{dimensions} and no program of their own.

\end{document}